\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usepackage[colorlinks=true,linkcolor={blue!45!black},citecolor={green!40!black},urlcolor={blue!60!black}]{hyperref}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\loc}{\mathrm{loc}}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\one}{\mathbb 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathcal E}

\newcommand{\FLL}{F_{\mathrm{LL}}}   
\newcommand{\FL}{F_{\mathrm{L}}}     
\newcommand{\vxc}{v_{\mathrm{xc}}}
\newcommand{\Eion}{E_{\mathrm{ion}}}

\newtheorem{mainresult}{Theorem}

\newtheorem{maincor}[mainresult]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\newtheorem*{heuristic}{Heuristic}

\newcommand{\idea}{\noindent\textit{Idea.}\ }
\begin{document}
\title{The inverse potential in Coulomb ground-state density functional theory}
\author{Jakob Oldenburg\thanks{CEREMADE, Universit\'e Paris Dauphine--PSL \& CNRS. This is an AI-generated report; see the statement on the use of artificial intelligence following the table of contents.}}
\date{December 2026 \quad\textbullet\quad AI-generated report}
\maketitle

\begin{abstract}
We study the inverse problem of ground-state density functional theory for $N$ electrons with Coulomb repulsion of strength $\lambda\geq0$ in $\R^3$ or on a flat torus. For an everywhere positive continuous density $\rho$ with $\sqrt\rho\in H^1$, we prove that $\rho$ is the density of a ground-state ensemble for a real potential $v\in L^2_\loc$ with semibounded one-body form if and only if $\rho\in H^2_\loc$. The potential is then unique up to a constant, every minimizer of Lieb's functional is a ground-state ensemble, and smoothness and analyticity pass between $\rho$ and $v$; on $\R^3$, Lieb's class $L^{3/2}+L^\infty$ does not suffice. Positivity is automatic at zero coupling and for $N\leq2$, which characterizes Kohn--Sham ensemble densities. For molecules the inverse keeps the nuclear poles with a locally Lipschitz remainder, and for $N\geq2$ on $\R^3$ inverses at different couplings never differ by a constant. Given an ensemble inverse, a pure representative exists if and only if the Levy--Lieb and Lieb functionals agree; we construct a nine-electron interacting system in which every ground vector has a density with a Kohn--Sham ensemble potential but no pure Kohn--Sham state. Finally, for $N\geq2$ the map $\Psi\mapsto\sqrt{\rho_\Psi}$ is open onto its range, answering a question of Lieb.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section*{Use of artificial intelligence}\label{sec:disclosure}
\addcontentsline{toc}{section}{Use of artificial intelligence}
This is an AI-generated report. The contributor proposed the analytic inverse problem and directed its extensions to degenerate ground states, local potential classes, pure states and Coulomb nuclei. OpenAI's ChatGPT and Codex developed the arguments, wrote the proofs, compiled the references and prepared a first version of the source on 16--17 December 2026; that version was revised using proof checks by AI agents and two rounds of reports supplied by the contributor, including feedback from Anthropic's Claude.

The present version was proofread and rewritten with Anthropic's Claude (Opus~5.5) over three rounds, using independent AI referee agents for each section and for the bibliography, two further referee reports produced with ChatGPT, and an AI literature audit. These rounds corrected some local errors, added the comparison with prior and concurrent work, replaced proofs of known results by citations, and added a few results (among them Propositions~\ref{c2:twopositive} and~\ref{c4:twocouplings} and the explicit bound in Lemma~\ref{c6:angulardefect}). These checks covered selected calculations and sources and are not a substitute for human peer review. Some literature locators could not be checked against the original sources and are cited without theorem numbers. Corrections and comments are welcome.

\section*{Acknowledgment}
\addcontentsline{toc}{section}{Acknowledgment}
This work has benefited from French State support managed by ANR under the France 2030 program through the MaQuI CNRS Risky and High-Impact Research program (RI)$^2$ (grant agreement ANR-24-RRII-0001).

\section{Introduction}\label{sec:intro}

\subsection{The question}

Ground-state density functional theory rests on two facts and one hope. The first fact, due to Hohenberg and Kohn \cite{HK}, is that, within suitable classes of potentials, two potentials which differ by more than a constant cannot share a ground-state density. The second fact, due to Levy \cite{Levy79} and Lieb \cite{Lieb}, is that the ground-state energy can be written, for potentials in Lieb's class $L^{3/2}+L^\infty$, as a minimization over densities,
\[
 E(v)=\inf_{\rho}\Big\{F(\rho)+\int v\rho\Big\},
\]
with a universal functional $F$ obtained by a constrained search over wave functions or density matrices of density~$\rho$. The hope, formalized by Kohn and Sham \cite{KS}, is that the density of an interacting system can be reproduced by \emph{noninteracting} electrons in a suitable effective potential. Each of the three involves the same inverse problem: given $\rho$, is there a potential $v$ such that $\rho$ is a ground-state density of the corresponding Hamiltonian, and if so, how do we find it? This is the $v$-representability problem.

It was recognized early that the answer depends on what one calls a potential and what one calls a ground state. Levy \cite{Levy82} and Lieb \cite{Lieb} observed that densities of mixtures of degenerate ground states need not be densities of any single ground state, which led Lieb to formulate the theory with ensembles and a convex functional $\FL$. Englisch and Englisch \cite{Englisch,EnglischI,EnglischII} exhibited densities that are not representable within a prescribed class of potentials, showing that the choice of potential space is part of the question, and Ullrich and Kohn \cite{UK,UK02} studied how degeneracy organizes the sets of representable potentials and densities. Surveys of these questions, from the mathematical and the chemical side, are given by van Leeuwen \cite{vL03}, Lewin, Lieb and Seiringer \cite{LLS}, and Penz, Tellgren, Csirik, Ruggenthaler and Laestadius \cite{PTCRL,PTCRL2}. In Lieb's convex framework, ensemble representability by a potential in $L^{3/2}+L^\infty$ is equivalent to the existence of a subgradient of $\FL$ at $\rho$, but $\FL$ is finite on a set with empty interior, and no general criterion for the existence of subgradients was available. One way around this, proposed by Kvaal, Ekstr\"om, Teale and Helgaker \cite{KETH} and developed further in \cite{LPTRKH,Kvaal23}, is to regularize the functional so that every density acquires a potential; the question for the unregularized problem remains. On the computational side, potentials are routinely reconstructed from accurate densities \cite{ZMP,WSBW13,WBSBW14,JW18}, which presupposes that the inverse exists and is unique.

On a finite lattice the picture is clearer. Kohn \cite{Kohn83} studied the local inversion problem near a nondegenerate ground state. Chayes, Chayes and Ruskai \cite{CCR} proved that every fermionic lattice density with all site occupations strictly between zero and the Pauli bound is ensemble representable: such a density is an interior point of the domain of the convex functional, so the functional can be supported there. Penz and van Leeuwen \cite{Graphs} later analyzed the lattice problem on general graphs, including the role of degeneracy. In the continuum, Lammert \cite{Lammert} obtained representability after coarse graining and studied larger classes of one-body operators \cite{LammertLocal}, Garrigue constructed Kohn--Sham potentials by a regularized procedure \cite{Garrigue}, studied the potential-to-ground-state map \cite{GarrigueCMP} and proved the Hohenberg--Kohn theorem by unique continuation \cite{GarrigueU}, Carvalho Corso \cite{CorsoHK} showed that uniqueness for Laplace form-bounded potentials is tied to quasi-everywhere positivity of the density and proved this positivity for noninteracting ground states, and Penz, Tellgren, Csirik, Ruggenthaler and Laestadius \cite{PTCRL} gave a careful account of the structure of the density--potential map. In one dimension, the continuity of $H^1$ functions makes the problem tractable: Sutter, Penz, Ruggenthaler, van Leeuwen and Giesbertz \cite{Sutter} proved ensemble representability of positive $H^1$ densities on a ring with potentials in $H^{-1}$, and Carvalho Corso \cite{Corso} characterized pure-state representability for spinless fermions on an interval. Positive representability results have thus been obtained on lattices, after coarse graining and in one dimension (see also the discussion in \cite{WLPS26}), while uniqueness of the potential for positive densities is known in several classes \cite{LammertHK,CorsoHK}. Very recently, an AI-generated Lean~4 library, FormalChem-PDE \cite{FormalChem}, produced with Gemini, Claude, GPT and DeepSeek and curated by K.~Hu, who takes academic responsibility for it, established periodic Coulomb ensemble inversion on the cubic three-torus for strictly positive densities in $W^{2,p}$, $2<p<3$, with a unique mean-zero potential in $L^p$, by a zero-temperature limit \cite[Theorem~8B(2)]{FormalChem}. The release is not peer reviewed; its machine-checked statements are the Lean declarations, and the theorem numbers we quote refer to a companion manuscript that is not public.

In this paper we characterize the representable densities among those that are everywhere positive and of finite von Weizs\"acker energy, on $\R^3$ and on general flat tori, at the endpoint regularity $p=2$: the potentials are locally square integrable and may be unbounded at infinity in either direction. Below $H^2_\loc$ we still construct a distributional inverse. For one electron the answer is classical: the ground state is the positive function $\sqrt\rho$, and the potential is determined up to a constant by
\begin{equation}\label{eq:one}
 v=\frac{\Delta\sqrt\rho}{2\sqrt\rho}.
\end{equation}
So two derivatives of $\rho$ are needed. Our main result says that for any $N$ and any coupling, the same two derivatives suffice. The difficulty is that for $N\geq2$ the density does not determine the wave function. Fixing the position $x$ of one electron, the wave function becomes a vector in the remaining variables whose length is $\sqrt{\rho(x)/N}$, but whose \emph{direction} is unknown, and changes of direction cost kinetic energy that \eqref{eq:one} does not see. Recovering this missing energy, showing that it is a locally square-integrable function, and showing that the resulting potential places the state at the bottom of the spectrum, is the content of the paper.

\subsection{Setting}

Let $M$ be $\R^3$ or a flat torus $\R^3/\Lambda$. We consider $N\geq1$ electrons of spin $1/2$, so that the state space is the antisymmetric subspace $\bigwedge^N L^2(M;\C^2)$, with no constraint on the total spin. In atomic units the Hamiltonian is
\begin{equation}\label{eq:H}
 H(v)=T+W+\sum_{i=1}^N v(x_i),\qquad
 T=-\frac12\sum_{i=1}^N\Delta_i,\qquad
 W=\lambda\sum_{i<j}w(x_i-x_j),
\end{equation}
where $\lambda\geq0$ is the coupling constant ($\lambda=1$ is the physical value), $w(z)=1/|z|$ on $\R^3$, and on the torus $w$ is the periodic Coulomb kernel, $-\Delta w=4\pi(\delta_0-|M|^{-1})$, normalized by $\min w=0$ (another normalization only shifts energies).

\paragraph{Potentials.} We call a real function $v\in L^2_\loc(M)$ \emph{admissible} if its one-body form is bounded below: for some $C<\infty$,
\begin{equation}\label{eq:admissible}
 \frac12\int_M|\nabla f|^2+\int_M v|f|^2\geq-C\int_M|f|^2\qquad\text{for all }f\in C_c^\infty(M).
\end{equation}
Only the lower bound is global: $v$ may grow or oscillate without bound at infinity, and $v_-$ need not be form bounded with respect to $-\Delta$ with bound less than one; locally, $L^2$ functions are infinitesimally $\Delta$-bounded in three dimensions, so Coulomb singularities are allowed. Condition \eqref{eq:admissible} is necessary and sufficient for $H(v)$ to be bounded below on antisymmetric test functions (Remark~\ref{rem:onebody}), and we denote again by $H(v)$ the Friedrichs extension; it is in fact essentially self-adjoint on test functions (Lemma~\ref{lem:esa}).

\paragraph{Ground states.} A \emph{ground state} of $H(v)$ is an eigenvector for the eigenvalue $\inf\sigma(H(v))$, whether or not this eigenvalue is isolated. A \emph{ground-state ensemble} is a density matrix $\Gamma\geq0$, $\Tr\Gamma=1$, supported on the ground eigenspace. Its density $\rho_\Gamma$ is defined by $\int f\rho_\Gamma=\Tr(\Gamma\sum_if(x_i))$, the spin being summed. We often write $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$ with vectors $\Psi_k$ that need not be orthogonal, and then $\rho_\Gamma(x)=N\sum_k\int|\Psi_k(x,Y)|^2\dd Y$, with $Y=(x_2,\dots,x_N)$ and spins summed.

\paragraph{Densities and functionals.} Throughout, densities belong to
\[
 \mathcal D_N=\Big\{\rho\geq0:\ \int_M\rho=N,\ \sqrt\rho\in H^1(M)\Big\},
\]
the set of densities of $N$-particle states with finite kinetic energy, as shown by Lieb using Harriman's orbitals \cite{Harriman,Lieb}. On $\mathcal D_N$ we use the Levy--Lieb and Lieb functionals \cite{Levy79,Lieb,LLS},
\[
 \FLL(\rho)=\inf_{\substack{\Psi\in H^1_{\rm as},\ \|\Psi\|=1\\ \rho_\Psi=\rho}}\ip{\Psi}{(T+W)\Psi},\qquad
 \FL(\rho)=\inf_{\Gamma:\ \rho_\Gamma=\rho}\Tr\big((T+W)\Gamma\big).
\]
Here $H^1_{\rm as}=H^1(M^N;(\C^2)^{\otimes N})\cap\bigwedge^NL^2(M;\C^2)$ is the form domain of $T$ on fermions, and the second infimum runs over density matrices with finite kinetic energy. When the coupling matters we write $\FLL^\lambda$ and $\FL^\lambda$. Both infima are attained (Lemma~\ref{lem:searchcompact}, following Lieb \cite{Lieb}), and $\FL$ is the closed convex hull of $\FLL$, that is, its largest convex minorant that is lower semicontinuous in $L^1$ at fixed mass \cite{Lieb,LLS}.

\subsection{Main results}

\begin{mainresult}[Local inversion]\label{thm:main}
Let $N\geq1$, $\lambda\geq0$ and $\rho\in\mathcal D_N$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rho$ has an everywhere positive continuous representative, and it is the density of a ground-state ensemble of $H(v)$ for some admissible $v$.
\item $\rho\in H^2_\loc(M)$, and its continuous representative is everywhere positive.
\end{enumerate}
In this case $v$ is unique up to an additive constant, and every minimizer of $\FL(\rho)$ is a ground-state ensemble of $H(v)$. Moreover, on every open set $\Omega\subset M$, $\rho$ is $C^\infty$ (resp.\ real analytic) on $\Omega$ if and only if $v$ is.
\end{mainresult}

The theorem is a statement at the level of $L^2_\loc$; for $2\leq p<\infty$ one has more precisely $v\in L^p_\loc$ if and only if $\rho\in W^{2,p}_\loc$ (Corollary~\ref{cor:locp}). The endpoint $p=2$ is attained: for every $N$ and $\lambda$ there are densities, on $\R^3$ and on the torus, whose inverse is in $L^2_\loc$ and in no $L^p_\loc$ with $p>2$ (Remark~\ref{c4:endpoint}); on the cubic torus they lie outside the range $2<p<3$ of \cite{FormalChem}. On $\R^3$, the external energy of the inverse is absolutely integrable if and only if the density has an integrable Laplacian,
\begin{equation}\label{eq:tail}
 \int|v|\rho<\infty\quad\Longleftrightarrow\quad\Delta\rho\in L^1 .
\end{equation}

Positivity of $\rho$ is assumed in (i). It is automatic for noninteracting electrons, because every ground state contains the lowest orbital, which is positive (Lemma~\ref{lem:lowest}, a version of \cite[Theorem~2.4]{CorsoHK}), and for $N\leq2$ at every coupling (Proposition~\ref{c2:twopositive}, by the Harnack inequality of Aizenman and Simon \cite{AizenmanSimon}). For $\lambda=0$ this answers the Kohn--Sham question.

\begin{mainresult}[Kohn--Sham densities]\label{thm:ks}
Let $\lambda=0$ and $\rho\in\mathcal D_N$. Then $\rho$ is the density of a ground-state ensemble of $H(v)$ for some admissible $v$ if and only if $\rho\in H^2_\loc(M)$ and its continuous representative is everywhere positive. For even $N$ the same condition characterizes the densities of pure ground states, which can moreover be chosen to be real spin singlets.
\end{mainresult}

For $\lambda>0$ and $N\geq3$ we do not know in general whether a ground-state density can vanish (see Section~\ref{sec:lowintro} for molecules). For pure states, the relevant quantity is the gap between the two constrained searches.

\begin{mainresult}[Pure states]\label{thm:pure}
Let $\rho$ satisfy condition \textup{(ii)} of Theorem~\ref{thm:main}, and let $v$ be its inverse. Then $\rho$ is the density of a pure ground state of $H(v)$ if and only if $\FLL(\rho)=\FL(\rho)$. Equality holds for $N=1,2$. For $N=9$ it can fail, even for the positive real analytic density of the normalized ground projection, at $\lambda=1$, of a harmonic trap with a Gaussian perturbation; for this density it fails at every coupling in an interval containing $0$ and $1$.
\end{mainresult}

The criterion is proved in Proposition~\ref{c1:purecriterion}, the example in Proposition~\ref{prop:pure} and Corollary~\ref{c3:trapuniform}; its ground space consists of five spin doublets. The equivalence of purity with equality of the two minima goes back to Levy's use of the ensemble search \cite{Levy82}; on graphs it is stated by Penz and van Leeuwen \cite[Proposition~21]{Graphs}, see also \cite[Section~VI]{PTCRL} and \cite{KvaalHelgaker}. What has to be proved in our setting is Theorem~\ref{thm:distribution}: at a fixed density in $\mathcal D_N$, given one state of finite form energy, finiteness of the closed form is equivalent to finite kinetic energy, and the difference between total and internal energy is the same for all such states, although the external energy need not be a Lebesgue integral. In particular the strict inequality $\FLL(\rho)>\FL(\rho)$ also excludes a pure representative among the distributional potentials of that theorem.

\paragraph{Recovering the potential.} The proof of Theorem~\ref{thm:main} also gives a formula for $v$ which involves only one constrained minimizer and no derivative with respect to the density. Let $\Gamma$ minimize $\FL(\rho)$, write $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$, and move all electrons along a smooth compactly supported vector field $X$: with $\tau_t(z)=z+tX(z)$ and $\gamma_t=\det D\tau_t$, the unitary push-forward is defined by $\Psi_t(\tau_t(x_1),\dots,\tau_t(x_N))=\Psi(x_1,\dots,x_N)\prod_i\gamma_t(x_i)^{-1/2}$ (for each $\Psi_k$). The derivative at $t=0$ of the internal energy is
\begin{equation}\label{eq:force}
\begin{aligned}
 D_\Gamma(X)={}&-\sum_{i=1}^N\sum_{a,b=1}^3\int\partial_aX_b(x_i)\,\operatorname{Re}\big(\overline{\partial_{x_i^a}\Psi}\cdot\partial_{x_i^b}\Psi\big)\dd R
 +\frac14\int_M\rho\,\Delta\Div X\dd x\\
 &+\lambda\sum_{i<j}\int|\Psi|^2\big(X(x_i)-X(x_j)\big)\cdot\nabla w(x_i-x_j)\dd R ,
\end{aligned}
\end{equation}
where $R=(x_1,\dots,x_N)$, $x_i^a$ is the $a$-th coordinate of $x_i$, and the sums over $k$ and spins are implicit.

\begin{maincor}[Reconstruction]\label{cor:recover}
Under condition \textup{(ii)} of Theorem~\ref{thm:main}, for every smooth compactly supported vector field $Y$,
\begin{equation}\label{eq:inverse}
 \int_M v\,\Div Y=D_\Gamma(Y/\rho),
\end{equation}
where $D_\Gamma$ is extended to compactly supported $H^2$ vector fields by integrating the second term of \eqref{eq:force} once by parts. Pointwise: fix a mollifier $\eta\in C_c^\infty(B_1)$, $\eta\geq0$, $\int\eta=1$, put $\eta_\eps=\eps^{-3}\eta(\cdot/\eps)$ and
\[
 X_\eps(z)=\frac{y-x}{\rho(z)}\int_0^1\eta_\eps\big(z-x-s(y-x)\big)\dd s .
\]
Then, at any two Lebesgue points $x,y$ of $v$ (on the torus, with a periodized mollifier and lifts of $x,y$),
\begin{equation}\label{eq:point}
 v(x)-v(y)=\lim_{\eps\to0}D_\Gamma(X_\eps).
\end{equation}
\end{maincor}

The identity \eqref{eq:inverse} is the weak form of the force balance $\rho\nabla v=-(\text{internal forces})$. It is the ground-state analogue of the differential virial theorem of Baltin \cite{Baltin} and Holas and March \cite{HM} (see also \cite{HMR}), used here as a definition of $v$ rather than as a consequence of the Schr\"odinger equation.

\paragraph{Two electrons.}\phantomsection\label{sec:twointro} For $N=2$ the ground state is simple and much more can be said. Below, $N=2$, $M=\R^3$, $\lambda=1$, and we consider densities with
\begin{equation}\label{eq:class}
 \rho\in C^\infty(M),\qquad \rho>0,\qquad \int_M\rho=N,\qquad\sqrt\rho\in H^1(M).
\end{equation}
We write $g=\sqrt{\rho/2}$, $h=-\Delta/2+v$, $\Eion=\inf\sigma(h)$ and $E=\inf\sigma(H(v))$.

\begin{mainresult}[Two electrons: a bijection]\label{inverse}
Under \eqref{eq:class}, the representing ground state is a simple spin singlet. The map $v\mapsto\rho$ is a bijection from the real analytic admissible potentials modulo constants whose two-electron Hamiltonian has a ground state of finite kinetic energy, onto the real analytic densities satisfying \eqref{eq:class}. (Analyticity on all of $\R^3$ excludes Coulomb nuclei; for molecules see Theorem~\ref{thm:molecule}.)
\end{mainresult}

Theorem~\ref{inverse} is a statement about sets; on the cubic torus, for two-electron singlets, the AI-generated FormalChem-PDE release proves the stronger statement that the density map is a global real-analytic diffeomorphism onto a relatively open set of strictly positive densities in the affine hyperplane of mass two \cite[Theorem~8B(3b--c)]{FormalChem}. Simplicity and the singlet structure are classical; what is new here is the reverse transfer of analyticity on $\R^3$ (Proposition~\ref{prop:analytic}). The potential can also be read off from the unique positive symmetric minimizer $\psi$ of the spatial constrained search: for $x\neq z$ and $y\notin\{x,z\}$,
\begin{equation}\label{recover}
 v(x)-v(z)=B(x,y)-B(z,y),\qquad B(x,y)=\frac{(\Delta_x+\Delta_y)\psi(x,y)}{2\psi(x,y)}-\frac1{|x-y|},
\end{equation}
since the Schr\"odinger equation reads $B(x,y)=v(x)+v(y)-E$.

\begin{mainresult}[Two electrons: the potential at infinity]\label{tail}
Assume \eqref{eq:class} and $\nabla\log\rho\in L^\infty$. Then
\begin{equation}\label{asy}
 v(x)=E-\Eion+\frac{\Delta g(x)}{2g(x)}-u(x),\qquad u\geq0,\qquad \lim_{|x|\to\infty}u(x)=0 .
\end{equation}
The signed form of $v$ is infinitesimally bounded with respect to $-\Delta$: for every $\eps>0$ there is $C_\eps$ with
\begin{equation}\label{signed}
 \Big|\int v|f|^2\Big|\leq\eps\int|\nabla f|^2+C_\eps\int|f|^2\qquad(f\in C_c^\infty(\R^3)).
\end{equation}
The distance from the ground energy to the bottom of the essential spectrum is determined by the density:
\begin{equation}\label{threshold}
 \inf\sigma_\ess(H(v))-E=\lim_{R\to\infty}\ \inf_{0\neq f\in C_c^\infty(\{|x|>R\})}\frac{\int\rho|\nabla f|^2}{2\int\rho|f|^2}.
\end{equation}
In particular, if $\rho(x)=ce^{-\alpha|x|}(1+o(1))$ with $c,\alpha>0$, then $\inf\sigma_\ess(H(v))-E=\alpha^2/8$.
\end{mainresult}

In the gauge $v_s=\Delta g/(2g)$ of the doubly occupied Kohn--Sham orbital, \eqref{asy} gives $\vxc=v_s-v-v_{\rm H}=\Eion-E+u-v_{\rm H}$, which tends to the constant $\Eion-E$ at infinity since $v_{\rm H}=\rho*|x|^{-1}\to0$; no decay rate follows once this constant is removed. The estimate \eqref{signed} concerns the signed form: by Proposition~\ref{prop:tail}, $v_+$ and $v_-$ need not be form bounded separately. Excited eigenvalues may lie below the threshold, and a simple ground state need not be isolated (end of Section~\ref{spectral}). The proof follows an idea of T.~Hoffmann-Ostenhof \cite{THO}: project the conditional one-electron state onto the ground state of the ion.

\subsection{Further results}\label{sec:lowintro}

\paragraph{Lieb's potential class is too small.} On $\R^3$, Lieb's space $L^{3/2}+L^\infty$, the dual of $L^1\cap L^3$, contains all molecular potentials, but not all inverses, even for analytic Schwartz densities. With $s=\sqrt{1+|x|^2}$, let
\begin{equation}\label{rhoexample}
 \rho(x)=C_{N,\delta}\,e^{-s}\Big(1+\delta\frac{\sin(s^2)}{s}\Big),\qquad 0<\delta<\tfrac14,\qquad\int\rho=N .
\end{equation}
This density is positive, radial and strictly decreasing, but two derivatives amplify its small oscillations: $\Delta g/(2g)=-\delta s\sin(s^2)+O(1)$ pointwise (Figure~\ref{fig:tail}), and for every $N$ and $\lambda$ the averages of $v_\pm$ over translated test functions $f_R=f(\cdot-Re_1)$ grow, $\int v_\pm|f_R|^2=\frac{\delta R}{\pi}\|f\|_2^2+O(1)$, while the signed averages $\int v|f_R|^2$ stay bounded. Thus neither $v_+$ nor $v_-$ is form bounded with respect to $-\Delta$, and no potential in $L^{3/2}+L^\infty$ represents $\rho$ (Proposition~\ref{prop:tail}). For one electron this obstruction is immediate from \eqref{eq:one}; the work is to control both sign parts for every $N$ and $\lambda$. A related example, an analytic radial density with a faster oscillation whose Laplacian is not integrable, so that no interacting ensemble potential in Lieb's class exists for $N\geq2$, was given by He \cite{He26}; our density has $\Delta\rho\in L^1$, so that test does not apply. For two electrons with full repulsion the ground state is nevertheless simple and isolated, at distance $1/8$ from the essential spectrum, and \eqref{signed} holds. A three-electron molecular density with no noninteracting ground ensemble in Lieb's class was constructed in the AI-generated preprint \cite{OpenAI278}, and Haycraft \cite{Haycraft} represented it by a Kohn--Sham Aufbau determinant for a Friedrichs-extended potential outside that class. Theorem~\ref{thm:ks} gives a general criterion for ensembles with potentials in $L^2_\loc$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[name=left,width=0.47\linewidth,height=4.2cm,xmin=0,xmax=8,ymin=0,ymax=1.05,xlabel={$|x|$},title={\small density $\rho(x)/\rho(0)$},tick label style={font=\footnotesize},label style={font=\footnotesize}]
\addplot[thick,blue!60!black,samples=300,domain=0:8] {exp(-sqrt(1+x^2))*(1+0.2*sin(deg(1+x^2))/sqrt(1+x^2))/(exp(-1)*(1+0.2*sin(deg(1))))};
\end{axis}
\begin{axis}[at={(left.east)},anchor=west,xshift=1.2cm,width=0.47\linewidth,height=4.2cm,xmin=0,xmax=8,ymin=-1.7,ymax=1.7,xlabel={$|x|$},title={\small leading term of $\Delta g/(2g)$},tick label style={font=\footnotesize},label style={font=\footnotesize}]
\addplot[thick,blue!60!black,samples=900,domain=0:8] {-0.2*sqrt(1+x^2)*sin(deg(1+x^2))};
\end{axis}
\end{tikzpicture}
\caption{The density \eqref{rhoexample} with $\delta=1/5$ and the leading term $-\delta s\sin(s^2)$ of $\Delta g/(2g)$.}\label{fig:tail}
\end{figure}

\paragraph{Lower regularity and point nuclei.} For a positive continuous density with $\sqrt\rho\in H^1$ but $\rho\notin H^2_\loc$, the inverse exists and is unique as a scalar distribution whose fermionic form is semibounded and closable, and every minimizer of $\FL(\rho)$ is a ground-state ensemble of the associated operator (Theorem~\ref{thm:continuous}). For molecules,
\[
 v_{\rm nuc}(x)=-\sum_{\nu=1}^m\frac{Z_\nu}{|x-R_\nu|},
\]
a ground-state density at $\lambda=1$ has a Kohn--Sham ensemble potential in our class if and only if it is everywhere positive, and in that case it has, \emph{at every coupling} $\lambda\geq0$, an inverse of the form $v_{\rm nuc}+b_\lambda$ with $b_\lambda$ locally Lipschitz and real analytic away from the nuclei (Theorem~\ref{thm:molecule}). Since the remainder $q$ in $v=\Delta g/(2g)+q$ is H\"older continuous, the poles of $v$ are those of $\Delta g/(2g)$, so the inversion recovers the nuclear charges, in agreement with Kato's cusp condition \cite{KatoCusp}. Moreover, on $\R^3$ and for $N\geq2$, the inverses of a fixed positive density at two different couplings never differ by a constant (Proposition~\ref{c4:twocouplings}, a virial argument at fixed density in the spirit of \cite{LaestadiusVirial}). Hence no ground-state density of attractive point charges at positive coupling is a noninteracting ground-state density of any attractive point charges, even up to a constant: no molecular density, helium included, has a Kohn--Sham potential that is a sum of point charges (Corollary~\ref{cor:purepoint}). Positivity holds for two electrons in any admissible potential, by the classical Perron--Frobenius argument (Proposition~\ref{c2:twopositive}), and for rotationally averaged atomic densities (Corollary~\ref{cor:atom}, which removes the decay assumption of \cite{Positive}); for general molecules with $N\geq3$ it is expected, see Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite[Remark~1.3(iii)]{Positive}. The term of the remainder at a nucleus that is homogeneous of degree one, including its angular part, is computed in Proposition~\ref{prop:nuclearQ}. Its spherical average reproduces the slope formula derived by Qian \cite[Eq.~(2)]{Qian} (see also \cite{QianSahni,QianSahni00}), and for two electrons the spherical average of $\vxc$ has a strictly positive slope at each nucleus. Under positivity, Theorem~\ref{thm:molecule} also proves that the exact $\vxc$ is continuous at the nuclei of any molecule. Moore and Staroverov \cite{Moore} derived the cancellation of the directional jumps analytically in the complete-basis limit; what we add is the existence of the ensemble inverse and its local Lipschitz regularity. The pole-and-remainder scheme follows the cusp analysis of Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite{FHHSdensity}; what is new is its use for the inverse and the persistence of the poles when the coupling is changed.

\paragraph{Lieb's openness question.} Lieb \cite[Theorem~1.3]{Lieb} proved that $\Psi\mapsto\sqrt{\rho_\Psi}$ is continuous from $H^1$ to $H^1$, and asked \cite[Question~2]{Lieb} whether this map is open. Its range on normalized states, $\{f\in H^1(M;\R):f\geq0,\ \|f\|_2^2=N\}$, has empty interior in $H^1$, so the question concerns openness onto this range with the relative topology. We show that the map is open in this sense for every $N\geq2$, in every nonzero permutation-invariant spin sector, including spinless fermions, and also for families with a fixed number of members, which may be zero or nonorthogonal (Theorem~\ref{thm:stable}). For one electron the answer depends on the number of complex components: with two or more it is again yes, but for a single scalar orbital on $\R^3$ the map is not open at a vortex (Example~\ref{ex:vortex}), because of the phase-lifting obstruction of Bourgain, Brezis and Mironescu \cite{BBM}. By an argument of Bindini \cite[Theorem~5.1.2]{Bindini}, openness implies that $\FLL$ and $\FL$ are continuous on $\mathcal D_N$ for the distance $\|\sqrt\rho-\sqrt\sigma\|_{H^1}$; this proves a case of a conjecture of Garrigue \cite[Conjecture~3.8]{Garrigue}, but does not settle continuity in $L^1$. Bindini and De Pascale \cite{BD} proved the lifting for nonnegative and for real symmetric wave functions, by removing the excess density and then filling the deficit. We follow this two-step plan, but the refill near the diagonal, which is where antisymmetry matters, is new.

\paragraph{Pure Kohn--Sham states.} The pure-state result we want to emphasize is Theorem~\ref{thm:pureKS}(iii): there is an interacting nine-electron system in which \emph{every} normalized ground vector has a positive real analytic density, which a local Kohn--Sham potential, unique up to a constant, realizes by a ground ensemble, but no pure Kohn--Sham ground vector realizes, even allowing coherent superpositions of determinants. That such densities might exist has long been suggested by numerical and model studies in quantum chemistry \cite{SchindlmayrGodby,SGB98,SGB99,Morrison02,KRS04,Kraisler09,NPMvL26}. Those examples use single determinants, real orbitals or fixed spin, and mostly an even number of electrons, where Theorem~\ref{thm:evenpure} below always provides a pure multi-determinant singlet; this is why $N$ is odd here. The relation between interacting and noninteracting representable densities is listed as open in \cite{PTCRL}.

The other pure-state results have closer precedents. That degeneracy obstructs pure representability goes back to Levy \cite{Levy82} and Lieb \cite[Theorem~3.4]{Lieb}, and Lieb \cite[Theorem~4.8]{Lieb} already gives a noninteracting density for which the minimum over determinants exceeds the pure minimum.
For even $N$, every fermionic ensemble of finite kinetic energy has the density and kinetic energy of a real spin singlet (Theorem~\ref{thm:evenpure}); in finite orbital dimension this is contained in the pure-state theorem of Altunbulak and Klyachko \cite[Theorem~4]{AltunbulakKlyachko}, and our proof uses the paired determinants of Coleman \cite{Coleman} and Smith \cite{SmithPair}. In particular, if an interacting Coulomb Hamiltonian has a simple ground state, its density has a pure Kohn--Sham state as soon as it is positive (Corollary~\ref{cor:puresimple}). What we add for odd $N$ are explicit spinful constructions with quantitative intervals of coupling, and the extension of the obstruction to singular scalar potentials. They give a strict gap $\FLL^\lambda(\rho)-\FL^\lambda(\rho)>0$ at the indicated couplings. At zero coupling this excludes a pure Kohn--Sham state; whenever an ensemble inverse exists at that coupling, every representing ground ensemble is mixed.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}clll@{}}
\hline
$N$ & external field & gap at & mechanism\\ \hline
$9$ & harmonic trap with a Gaussian & $0\leq\lambda\leq c'\tau$ & one $d$ electron (Proposition~\ref{prop:pure}, Corollary~\ref{c3:trapuniform})\\
$27$ & one nucleus, $Z$ large & $0\leq\lambda\leq\delta Z$ & one $3d$ hole (Proposition~\ref{prop:pureatom})\\
$9$ & charges near a large sphere & $\lambda=0$ & angular cost (Theorem~\ref{thm:pureKS})\\ \hline
\end{tabular}
\end{center}
In the first row $\tau$ is the (large) inverse length scale of the trap, and the interval of couplings contains $0$ and $1$; the same holds for $0\leq\lambda\leq\delta Z$ in the second row. The first two densities are averages over a degenerate eigenspace or over rotations, the third is the density of any single interacting ground vector; for the point charges included in the third row, the existence of an ensemble inverse is left open. The $s$ and $p$ shells hold $2(1+3)=8$ electrons, and a ninth electron in a $d$ orbital is described by two complex spin components, hence by at most four real directions, while a uniform $d$-shell density needs five. In Section~\ref{sec:pureKS} nine interacting electrons are confined near a sphere of large radius $t$, and at zero coupling the angular kinetic energy detects the missing fifth direction: the kinetic gap $\mathcal G(\rho)=\FLL^0(\rho)-\FL^0(\rho)$ satisfies $t^2\mathcal G(\rho)\to A-9$, where $9$ and $A$ are the ensemble and pure kinetic minima at uniform density on the unit sphere, and $1/450\leq A-9\leq2/9$ (Theorem~\ref{thm:pureKS} and Lemma~\ref{c6:angulardefect}).

\paragraph{Summary.} For densities $\rho\in\mathcal D_N$ and admissible potentials, the representability question is answered as follows. An entry ``$=$'' means that a pure representative exists exactly when $\FLL(\rho)=\FL(\rho)$ at the given coupling.
\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccccc@{}}
\hline
&\multicolumn{2}{c}{$\lambda>0$}&\multicolumn{3}{c}{$\lambda=0$}\\
density & ensemble & pure & ensemble & pure, even $N$ & pure, odd $N$\\ \hline
positive, $H^2_\loc$ & yes & $=$ & yes & yes & $=$\\
not $H^2_\loc$\,$^{\dagger}$ & no & no & no & no & no\\
$H^2_\loc$ with zeros & open$^{\ddagger}$ & open$^{\ddagger}$ & no & no & no\\
molecular ($\lambda=1$), positive & yes & $=$ & yes & yes & $=$\\ \hline
\end{tabular}
\end{center}
\noindent{\small $^\dagger$ in the admissible class; positive continuous densities still have distributional inverses (Theorem~\ref{thm:continuous}). $^\ddagger$ for $N\geq3$; for $N\leq2$ the answer is no (Proposition~\ref{c2:twopositive}).}

\paragraph{Conventions on purity.} Ullrich and Kohn \cite{UK} call a noninteracting density pure-state representable if it is the density of a single ground-state Slater determinant. We allow any vector in the ground eigenspace, so fractional orbital occupations may occur in a pure state; the two notions differ already for hydrogenic shells (Proposition~\ref{prop:hydrogendet}). We do not require the spin state or the two spin densities to be preserved.

\subsection{What is new}\label{c0:new}
To separate our contributions from the tools we borrow, we classify the results; each section states precisely what it takes from the literature.
\begin{itemize}[leftmargin=*]
\item \emph{New.} Theorem~\ref{thm:main} on $\R^3$ and on general flat tori at the endpoint $p=2$ (on the cubic torus for $2<p<3$, the existence and uniqueness statements overlap with \cite{FormalChem}), through the supporting functional in relative variables, its representation by a function $q$, and the critical estimate $q\in L^2_\loc$ (Sections~\ref{sec:multiplier}--\ref{sec:critical}); the transfer of smoothness and analyticity from $\rho$ to $v$ without a spectral gap (Proposition~\ref{prop:analytic}(a)); the nuclear expansion of the inverse (Proposition~\ref{prop:nuclearQ}), with the Lipschitz remainder at every coupling and the strict two-electron slope; openness of the density map for fermions (Theorem~\ref{thm:stable}); and the single-vector obstruction of Theorem~\ref{thm:pureKS}.
\item \emph{New statements with standard proofs, or extensions.} The fixed-density comparison for semibounded distributional potentials (Theorem~\ref{thm:distribution}), whose length-only mechanism is new but whose conclusion is immediate for potentials with a finite pairing; uniqueness and reconstruction in our classes of potentials (compare \cite{LammertHK,CorsoHK}); the distributional inverse below $H^2_\loc$; Theorem~\ref{inverse} (given Theorem~\ref{thm:main} and Proposition~\ref{prop:analytic}); Theorem~\ref{tail} (a general-potential version of classical two-electron asymptotics); distinct couplings and point charges (Proposition~\ref{c4:twocouplings}, Corollary~\ref{cor:purepoint}); the oscillating-tail example (compare He \cite{He26}); positivity of averaged atoms without a decay assumption (Corollary~\ref{cor:atom}, after \cite{Positive}); and the nine-electron trap and the $27$-electron ion (spinful versions, with quantitative coupling intervals, of the degeneracy obstructions of Levy and Lieb, and of the large-$Z$ analysis of Friesecke and Goddard \cite{FGlarge}).
\item \emph{Known, recalled for completeness or cited.} Attainment of the constrained searches, essential self-adjointness, the first step of the Hohenberg--Kohn argument, the purity criterion, forward analyticity, two-electron simplicity, positivity and singlet structure, positivity of noninteracting densities (Lemma~\ref{lem:lowest}, after \cite{CorsoHK}), Kato's cusp condition, and the pairing construction for even $N$.
\end{itemize}

\subsection{Ideas of the proofs}\label{sec:antecedents}

These are sketches; the proofs are in the sections cited.

\paragraph{The missing energy.} Let $\Psi$ be a ground state of $H(v)$ with density $\rho$, and write $\Psi(x,Y)=g(x)\Phi(x,Y)$ with $g=\sqrt{\rho/N}$, so that the conditional state $\Phi(x,\cdot)$ has norm one in the remaining variables $Y$ for every $x$.
\begin{heuristic}
Taking the real part of the inner product of the Schr\"odinger equation with $\Phi(x,\cdot)$ in the $Y$ variables, at almost every $x$, the mixed derivative term drops out because $\|\Phi(x,\cdot)\|=1$ forces $\operatorname{Re}\ip{\Phi}{\partial_j\Phi}=0$, and one obtains
\[
 v(x)=\frac{\Delta g(x)}{2g(x)}+q(x),\qquad
 q(x)=E-\frac12\|\nabla_x\Phi(x,\cdot)\|^2-\ip{\Phi(x,\cdot)}{H_{\rm rest}(x)\Phi(x,\cdot)},
\]
where $H_{\rm rest}(x)$ contains all terms of $H(v)$ except the kinetic and external energies of the first electron (but including its interaction with the others). The computation is formal: it differentiates $\Phi$ twice and uses the equation, which is what we want to prove.
\end{heuristic}
This identity, with $\Phi$ the conditional amplitude of Hunter \cite{Hunter,HunterIon}, underlies the density inequality of M.~and T.~Hoffmann-Ostenhof \cite{HO}, the density equation of Levy, Perdew and Sahni \cite{LPS} and the decomposition of the Kohn--Sham potential by Buijse, Baerends and Snijders \cite{BBS89}. The energy of the normalized conditional state is also the key quantity in the a priori bounds of \cite{FormalChem}. As a prescription for $v$ it is circular, since $H_{\rm rest}$ contains $v$. We instead obtain $q$ from a convex variational problem in which $v$ does not appear.

\paragraph{Relative variables.} In Lieb's setting the natural space is $L^1\cap L^3$, but the nonnegative densities have empty interior there, even at fixed mass: subtracting $2\rho$ on a tiny ball and returning the removed mass in a fixed disjoint bump is a small perturbation that makes the density negative. This is why supporting functionals are hard to find in the continuum (see also Lammert \cite{LammertDiff}). Following the lattice argument of Chayes, Chayes and Ruskai \cite{CCR}, which is also behind Lammert's coarse-grained result \cite{Lammert} and the one-dimensional theorem of Sutter et al.\ \cite{Sutter}, we look for a setting in which $\rho$ is an interior point; in three dimensions there is no topological interior, and we use an algebraic one. We divide the wave function by $g$ in \emph{every} variable, $U=\Psi/\prod_ig(x_i)$, and work in $L^2(\mu^N)$ with the probability measure $d\mu=g^2\dd x$. The constraint becomes that the relative density $r_U$ is identically $1$, and the kinetic energy of the factors $g$ splits off as the von Weizs\"acker term $\frac N2\int|\nabla g|^2$. For $\phi$ in the space $\mathcal X=H^1(\mu)\cap L^\infty(\mu)$ of real variations, $1+t\phi$ stays positive for small $t$ of either sign (competitors are not normalized, so the mass plays no role), and Harriman's orbitals \cite{Harriman} with Lieb's kinetic estimate \cite{Lieb} realize it at finite energy. So $1$ is an algebraic interior point, and the algebraic Hahn--Banach theorem gives a supporting linear functional $\ell$ on $\mathcal X$, without choosing a dual topology.

\paragraph{Why the functional is a function.} Back in physical variables, the support inequality proves the ground-state property; the difficulty is to show that $\ell(\phi)=\int q\phi\dd\mu$ for a function $q$. Varying a minimizer $U$ by the factor $1+t\sum_i\phi(x_i)$ gives
\[
 \ell(\phi)+(N-1)\ell(K\phi)=-\int\phi\,e_U\dd\mu,
\]
where $K\phi(x)$ is the conditional average of $\phi(x_2)$ given $x_1=x$ and $e_U\geq0$ is the conditional energy. A determinant with one free orbital $f$ gives $\ell(f^2)\geq-\frac12\int|\nabla f|^2\dd\mu-C\int f^2\dd\mu$. For $f=\sqrt{K\phi}$, $\phi\geq0$, the kinetic cost is at most that of the other $N-1$ electrons, which is part of $e_U$ and drops out; this gives $\ell(\phi)\leq C\int\phi\dd\mu$, and inserting this bound for $K\phi$ in the identity gives $\ell(\phi)\geq-\int(e_U+(N-1)C)\phi\dd\mu$. Hence $\ell$ is given by a function $q\in L^1(\mu)$, which need not be in $L^1(dx)$.

\paragraph{The kinetic energy of a change of direction.} To show that $q\in L^2_\loc$ we need a strict gain, because $q_-$ is controlled by the scalar kinetic energy with exactly the coefficient $1/2$ of the equation. The gain comes from the direction of the unit vector $U(x)\in L^2(\mu^{N-1})$. Subtracting the scalar estimate for the length of a difference quotient $d$ from the vector estimate for $d$ leaves
\[
 \sum_j\Big(\|\partial_jd\|^2-\big|\partial_j\|d\|\big|^2\Big)\geq0;
\]
where $d\neq0$, the left side equals $\|d\|^2\sum_j\|\partial_j(d/\|d\|)\|^2$ and measures the change of direction. Averaging the difference quotient over directions $\omega\in\mathbb S^2$ does two things at once: Newton's theorem gives the right sign for the Coulomb terms, and the averaged quantity, which is bounded in $L^2_\loc$, converges to $\int_{\mathbb S^2}\|\omega\cdot\nabla U\|^2\frac{d\omega}{4\pi}=\frac13\|\nabla U\|^2$. Thus $\|\nabla U\|^4$ is locally integrable, which is what $q\in L^2_\loc$ requires.

\paragraph{Uniqueness without unique continuation.} Once $v=\Delta g/(2g)+q$ is in $L^2_\loc$, the support inequality bounds the energy from below on all fermionic test functions, and Lemma~\ref{lem:transfer} places every constrained minimizer in the closed form domain with equality, so that it is a ground state (Section~\ref{sec:physical}). Uniqueness of $v$ follows by moving all electrons along a common vector field as in \eqref{eq:force}; since $\rho>0$ is in $H^2_\loc$, an arbitrary test field can be divided by $\rho$, which identifies $\nabla v$. This sidesteps the unique continuation property of many-body eigenfunctions used in the Hohenberg--Kohn theorem by Garrigue \cite{GarrigueU}; see also Penz et al.\ \cite{PTCRL}, who separate the step producing a common ground state from the step identifying the potentials. Uniqueness from positivity of the density is known in other classes, by Lammert \cite[Theorem~4.2]{LammertHK} for Kato-class potentials and by Carvalho Corso \cite[Theorem~2.2]{CorsoHK} for form-bounded ones; the new points here are a different class of potentials and the transport argument.

\paragraph{Regularity.} To pass derivatives from $\rho$ to $v$ we solve the Schr\"odinger equation with a parameter, translating all electrons together near a point and keeping them fixed outside a small ball, which avoids differentiating the Coulomb singularities. Even at a degenerate eigenvalue, a positive penalty on the configurations where no electron moves makes the translated problem uniquely solvable. The linearization in the potential has leading term $(\rho/N)f$, invertible because $\rho>0$, and the implicit function theorem transfers smoothness and analyticity. Localized common translations are the distortions of Hunziker \cite{Hunziker} and of Klein, Martinez, Seiler and Wang \cite{KMSW}; Jecko \cite{Jecko} used exactly this device to prove analyticity of molecular densities, which is the forward direction ($v\Rightarrow\rho$) of our regularity statement, first proved by Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite{FHHS}. The reverse direction ($\rho\Rightarrow v$), with the potential increment as the unknown of the implicit function theorem, is new; see also Angenent's parameter trick \cite{Angenent} as developed by Shao \cite{Shao}. The question of an analytic static inverse was motivated by recent time-dependent work \cite{LLOLetter,LLO,LLOSob}, which uses global translations (see also Ruggenthaler, Penz and van Leeuwen \cite{RPvL15}). In one dimension Carvalho Corso and Laestadius \cite{CL} proved joint analyticity of the inverse in the density and the coupling; the sum of a multiplication and a pair-density operator that appears in our linearization also appears there and in the work of Canc\`es et al.\ \cite[Eq.~(39)]{Cances}.

\paragraph{Changing the density without interference.} For openness we modify a wave function to reach a nearby density at small $H^1$ cost. Following the plan of Bindini and De Pascale \cite{BD}, we first remove the excess mass and then fill the deficit; the refill is different from theirs. Adding a correction to a single vector usually creates an interference term in the density; with two or more particles we make room for the correction by removing a thin neighborhood of the diagonal, where Hardy's inequality makes the cost small. Determinants ordered by a common coordinate combine into one fermionic vector, and since they vanish at ordering ties, the sign changes cost no kinetic energy, even without spin (compare Girardeau's mapping \cite{Girardeau60}).

\subsection{Open questions}\label{sec:limitations}
\begin{enumerate}
\item Is every interacting ground-state density strictly positive when $N\geq3$, for instance for molecules? More generally, which densities with zeros admit a local interacting inverse?
\item What replaces \eqref{asy} and \eqref{threshold} for three or more electrons, where several ionization channels may compete?
\item Can a pure ground state of a \emph{neutral} odd-electron molecule have a density that requires a mixed Kohn--Sham state? (For a simple interacting ground state, $N$ must be even and Corollary~\ref{cor:puresimple} applies.)
\item Which of the results survive when the two spin densities are prescribed separately?
\item For $1<p<2$, which directions of the correspondence $v\in L^p_\loc\Leftrightarrow\rho\in W^{2,p}_\loc$ hold without first assuming $\rho\in H^2_\loc$?
\end{enumerate}

\subsection{Organization}

Part~I proves Theorems~\ref{thm:main}, \ref{thm:pure}, \ref{inverse} and~\ref{tail}, and Theorem~\ref{thm:ks} with Lemma~\ref{lem:lowest} and Theorem~\ref{thm:evenpure}. Section~\ref{sec:multiplier} constructs the supporting functional and $q$, Section~\ref{sec:critical} proves $q\in L^2_\loc$, Section~\ref{sec:physical} proves existence (by transferring the support inequality to test functions, Lemma~\ref{lem:transfer}), uniqueness and the reconstruction formula, and Section~\ref{sec:regularity} the regularity statements. Sections~\ref{sec:two}--\ref{spectral} treat two electrons, and Sections~\ref{sec:limits}--\ref{sec:rough} contain the counterexamples and the fixed-density comparison for distributional potentials. Part~II (Sections~\ref{sec:low}--\ref{sec:molecules}) treats densities below $H^2_\loc$ and point nuclei, Part~III (Section~\ref{sec:stability}) openness and continuity, using only Section~\ref{sec:prelim}, and Part~IV (Sections~\ref{sec:occupations}--\ref{sec:pureKS}) pure Kohn--Sham states. Appendix~\ref{sec:checks} verifies the exact arithmetic used in Part~IV.

\paragraph{Notation.} $C$ denotes a constant that may change from line to line. $C_c^\infty(M)$ is the space of smooth compactly supported functions (smooth functions on the torus). A function is real analytic ($C^\omega$) on an open set if it agrees locally with a convergent power series; no uniform radius is required. Spin variables are summed in $|\Psi|^2$ and in inner products throughout. The symbols $g=\sqrt{\rho/N}$, $d\mu=g^2\dd x$, $\Phi=\Psi/g(x_1)$, $U=\Psi/\prod_ig(x_i)$, $r_U$, $\mathcal X$, $\ell$, $q$, $K$ and $e_U$ of Section~\ref{sec:antecedents} are used throughout Part~I, and $d(\rho,\sigma)=\|\sqrt\rho-\sqrt\sigma\|_{H^1}$ is the distance on $\mathcal D_N$.

\begin{remark}[The one-body lower bound is necessary]\label{rem:onebody}
Sufficiency is clear since $W\geq0$. Conversely, test $H(v)$ with a Slater determinant of a spin-up orbital $f\in C_c^\infty$ and $N-1$ fixed orthonormal spin-down orbitals in $C_c^\infty$: there is no exchange between opposite spins, the direct field of the fixed electrons on $f$ is bounded, and all other contributions are multiples of $\|f\|_2^2$, so a lower bound gives \eqref{eq:admissible}.
\end{remark}

\part*{Part I. The local inverse problem}
\addcontentsline{toc}{part}{Part I. The local inverse problem}

\section{From the constrained search to an integrable multiplier}\label{sec:multiplier}

This section and the next prove the analytic core of Theorem~\ref{thm:main}, along the lines sketched in Section~\ref{sec:antecedents}. In the relative variables $U=\Psi/G$ the search $\FL(\rho)$ has a supporting linear functional $\ell$ (Lemma~\ref{lem:support}), and $\ell$ is integration against a function $q\in L^1(\mu)$ (Lemma~\ref{lem:q}). Section~\ref{sec:critical} shows that $q\in L^2_\loc$ when $\rho\in H^2_\loc$, and Section~\ref{sec:physical} returns to physical variables.

\paragraph{Conventions for Part I.} We write $R=(x,Y)$ with $x=x_1$ and $Y=(x_2,\dots,x_N)$. A decomposition $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$, with $\Psi_k$ not necessarily orthogonal, is regarded as one function $\Psi$ on $M^N$ with values in $\mathfrak h=(\C^2)^{\otimes N}\otimes\ell^2$ (spins and the index $k$), antisymmetric under simultaneous permutations of positions and spins, and called a \emph{family}; pure states are families with one member. The pointwise norm $|\Psi(R)|$ is that of $\mathfrak h$, so $\Tr\Gamma=\int|\Psi|^2$, the density of $\Gamma$ is $N\int|\Psi(x,Y)|^2\dd Y$, and the expectation of a nonnegative quadratic form in $\Gamma$ is the sum of its values on the $\Psi_k$. Functions may take values in separable Hilbert spaces, and $\operatorname{Re}$ denotes the real part of their inner products. Test functions are $C_c^\infty$ functions (smooth functions on the torus), and sums over an empty range are zero.

\paragraph{Standing hypothesis.} Throughout Sections~\ref{sec:multiplier}--\ref{sec:physical}, $\rho\in\mathcal D_N$ and
\begin{equation}\label{c1:hyp}\tag{H}
 g=\sqrt{\rho/N}\ \text{ is continuous and strictly positive on } M,\qquad g\in H^1(M),\qquad \int_M g^2=1 .
\end{equation}
Thus $g$ and $1/g$ are bounded on every compact set. We write $G(R)=\prod_{i=1}^Ng(x_i)$ and $d\mu=g^2\dd x$, a probability measure on $M$, with products $\mu^{N}$, $\mu^{N-1}$. Since $g>0$, the conditional vector $U(x,\cdot)=\Psi(x,\cdot)/G(x,\cdot)$ of a family of density $\rho$ has norm one in $L^2(\mu^{N-1})$ for almost every $x$; for densities with zeros this normalization holds only almost everywhere on $\{g>0\}$.

\subsection{Preliminaries in physical coordinates}\label{sec:prelim}

The four facts of this subsection do not require a positive density; they are used again in Section~\ref{sec:stability}.

\paragraph{Hardy's inequality.} For the Coulomb kernel $w$ in either geometry and $f\in H^1(M)$ with values in a separable Hilbert space,
\begin{equation}\label{eq:Hardy}
 \sup_{y\in M}\|w(\cdot-y)f\|_{L^2(M)}\leq 2\|\nabla f\|_2+C_M\|f\|_2 .
\end{equation}
In free space this is Hardy's inequality, with $C_M=0$. On the torus, $w(z)-|z|^{-1}$ is real analytic near the origin (it is harmonic after subtracting a quadratic polynomial accounting for the background) and $w$ is real analytic away from the lattice, so Hardy's inequality for $\chi(\cdot-y)f$, with a cutoff $\chi$ equal to one near the origin and supported inside the injectivity radius, gives \eqref{eq:Hardy}. Hilbert-valued $f$ are treated coordinatewise. When $y$ is another particle's position, we apply \eqref{eq:Hardy} at fixed $y$ and integrate in $y$. Recall that $w\geq0$ in both geometries.

\begin{lemma}[Derivative of a length]\label{lem:length}
Let $Z\in H^1_\loc$ take values in a separable Hilbert space, let $\partial$ be a first-order partial derivative, and put $n=Z/\|Z\|$ where $Z\neq0$ and $n=0$ elsewhere. Then $\|Z\|^2\in W^{1,1}_\loc$ and $\|Z\|\in H^1_\loc$, with
\[
 \partial\|Z\|^2=2\operatorname{Re}\ip{Z}{\partial Z},\qquad \partial\|Z\|=\operatorname{Re}\ip{n}{\partial Z},\qquad \big|\partial\|Z\|\big|\leq\|\partial Z\|,
\]
and
\begin{equation}\label{eq:lengthcost}
 \|\partial Z\|^2-\big|\partial\|Z\|\big|^2=\big\|\partial Z-n\,\partial\|Z\|\big\|^2 .
\end{equation}
\end{lemma}

This is the Hilbert-space version of $|\nabla|f||\leq|\nabla f|$. Where $Z\neq0$, the right side of \eqref{eq:lengthcost} equals $\|Z\|^2\|\partial(Z/\|Z\|)\|^2$: it measures the change of direction of $Z$, and it is the source of the gain in Section~\ref{sec:critical} and in the nine-electron example.

\begin{proof}
On almost every line parallel to the axis of $\partial$, $Z$ is locally absolutely continuous with derivative $\partial Z$ (coordinatewise), so $\|Z\|$ is absolutely continuous with speed at most $\|\partial Z\|$, $\partial\|Z\|=\operatorname{Re}\ip n{\partial Z}$ off the zero set and $\partial\|Z\|=0$ almost everywhere on it. Fubini's theorem places the derivatives in the stated spaces, and expanding the square gives \eqref{eq:lengthcost}, also on the zero set, where both sides equal $\|\partial Z\|^2$.
\end{proof}

\begin{lemma}[Compactness of the constrained searches]\label{lem:searchcompact}
Let $\mathfrak V$ be a closed subspace of $\bigwedge^NL^2(M;\C^2)$, for instance a spin sector, and define $\FLL^{\mathfrak V}(\rho)$ and $\FL^{\mathfrak V}(\rho)$ as $\FLL(\rho)$ and $\FL(\rho)$, with pure states in $\mathfrak V$, respectively density matrices with range in $\mathfrak V$ ($+\infty$ if there is no such state of finite kinetic energy). Then $\FLL^{\mathfrak V}$ and $\FL^{\mathfrak V}$ are lower semicontinuous for $L^1$ convergence of densities, and each is attained wherever it is finite.
\end{lemma}

\begin{proof}
For the full space on $\R^3$, attainment is \cite[Theorem~2]{LLS}, and lower semicontinuity of $\FL$ is \cite[Theorem~4.4]{Lieb}, whose proof is attributed there to B.~Simon. We recall the compactness argument, which carries over: states of densities $\rho_n\to\rho$ in $L^1$ with bounded energy are bounded in $H^1$ (as $W\geq0$) and tight, uniformly in $n$ (by the union bound, the mass outside the product of balls of radius $r$ is at most $\int_{|x|>r}\rho_n\leq\int_{|x|>r}\rho+\|\rho_n-\rho\|_1$, and twice that for the kernels below), hence precompact in $L^2$ by Rellich's theorem; a limit has norm one and density $\rho$, and the energy is weakly lower semicontinuous (Fatou's lemma for the interaction). These properties persist for a closed, hence weakly closed, subspace $\mathfrak V$, and on the torus, where tightness is automatic. For ensembles we apply the argument to the kernel $\Gamma^{1/2}(R,R')=\sum_j\sqrt{p_j}\,\Psi_j(R)\overline{\Psi_j(R')}$ of $\Gamma=\sum_jp_j|\Psi_j\rangle\langle\Psi_j|$ (orthonormal $\Psi_j$) rather than to a decomposition, along which mass could escape to high indices. By orthogonality, $\Gamma^{1/2}\in H^1(M^N\times M^N)$ with $\|\nabla_R\Gamma^{1/2}\|_2^2=\Tr(-\Delta\Gamma)$, its density and energy in the variable $R$ are those of $\Gamma$, and it lies in $\mathfrak V\otimes L^2(dR')$. A limiting kernel $\mathcal K$ defines the family $\Psi_k=\int\mathcal K(\cdot,R')e_k(R')\dd R'$ in $\mathfrak V$, for an orthonormal basis $(e_k)$, with the same density and energy by Parseval. Applied to near-minimizers along a sequence realizing a finite lower limit, and to a minimizing sequence at fixed density, this proves both claims.
\end{proof}

\begin{lemma}[Harriman's orbitals]\label{rem:harriman}\label{c1:harriman}
Let $f\in H^1(M)$ with $f\geq0$ and $\|f\|_2=1$. Let $\theta$ be the first Cartesian coordinate on $\R^3$; on the torus let $\theta$ be either the first lattice coordinate $s\in[0,1)$ (lattice period one) or its folded version $\min(s,1-s)$. Let $m$ be the density of the distribution of $\theta$ under $f^2\dd x$ and $\tau$ its cumulative distribution function, starting at the left endpoint. Then $\|m\|_\infty\leq C(1+\|\nabla f\|_2)$ with $C$ depending only on $M$, the function $\tau\circ\theta$ is uniformly distributed on $[0,1]$ under $f^2\dd x$, and the phases $\Theta_k(x)=\exp(2\pi ik\,\tau(\theta(x)))$, $k=0,\dots,N-1$, are orthonormal in $L^2(f^2\dd x)$, Lipschitz, and satisfy $\|\nabla\Theta_k\|_\infty\leq C_{M,N}(1+\|\nabla f\|_2)$.
\end{lemma}

These are Harriman's orbitals \cite{Harriman}, with Lieb's kinetic bound \cite{Lieb}. The folded coordinate is continuous across the periodic seam; it is needed only in Section~\ref{sec:stability}.

\begin{proof}
Let $m_0$ be the density of the unfolded coordinate $s$ under $f^2\dd x$. Since $\sqrt{m_0(s)}$ is, up to a constant, the $L^2$ norm of $f$ on the slice $\{s=\mathrm{const}\}$, Lemma~\ref{lem:length} gives $\|m_0'\|_1\leq2\|(\sqrt{m_0})'\|_2\leq 2C\|\nabla f\|_2$, and as $\int m_0=1$, $\|m_0\|_\infty\leq1+2C\|\nabla f\|_2$; in the folded case $m(t)=m_0(t)+m_0(1-t)$. For continuous $\varphi$ with primitive $\Phi$, integrating the derivative of $\Phi\circ\tau$ gives $\int\varphi(\tau(\theta(x)))f(x)^2\dd x=\int\varphi(\tau(t))\,m(t)\dd t=\int_0^1\varphi(\sigma)\dd\sigma$, even if $m$ vanishes on intervals. This proves uniformity and orthonormality. Finally $\nabla\Theta_k=2\pi ik\,m(\theta)\nabla\theta\,\Theta_k$ with $|\nabla\theta|$ bounded, and for the unfolded coordinate $\tau(0)=0$, $\tau(1)=1$, so $\Theta_k$ is continuous across the seam.
\end{proof}

\subsection{The relative variables and a supporting functional}

For a family $Z$ on $M^N$ we define the \emph{relative density} and the \emph{relative energy}
\begin{align}
 r_Z(x)&=\int|Z(x,Y)|^2\dd\mu^{N-1}(Y),\label{eq:r}\\
 \E(Z)&=\int\Big(\tfrac12\sum_{i=1}^N|\nabla_iZ|^2+W|Z|^2\Big)\dd\mu^N .\label{eq:energy}
\end{align}
If $\Psi=GU$ is antisymmetric, its density is $Ng^2r_U$, so $\rho_\Psi=\rho$ reads $r_U=1$ almost everywhere; also $\|\Psi\|_2=\|U\|_{L^2(\mu^N)}$.

\paragraph{The kinetic cost of the prescribed density.}
Let $\Psi=GU$ be fermionic with $r_U=1$. By antisymmetry the marginal of $|U|^2$ in every position $x_i$, not only in $x_1$, is $r_U=1$, and this is used for each $i$ below. Then $\Psi$ has finite kinetic energy if and only if $\E(U)<\infty$, and in that case
\begin{equation}\label{eq:product}
 \ip\Psi{(T+W)\Psi}=\E(U)+\frac N2\int|\nabla g|^2\dd x,
\end{equation}
where the last term is the von Weizs\"acker energy $\frac18\int|\nabla\rho|^2/\rho$. Indeed, $G$ and $1/G$ are in $H^1_\loc\cap L^\infty_\loc$, $U$ is in $H^1_\loc$ if $\E(U)<\infty$, and $\Psi$ is if it has finite kinetic energy; products of two locally $H^1$ functions are in $W^{1,1}_\loc$, so in either direction the product rule $\nabla_i\Psi=G\nabla_iU+\beta(x_i)\Psi$, with $\beta=\nabla g/g$, holds in $L^1_\loc$. Integrating over all positions except $x_i$ and using $r_U=1$ gives $\|\beta(x_i)\Psi\|_2^2=\int|\nabla g|^2$, so $\nabla_i\Psi\in L^2$ if and only if $\nabla_iU\in L^2(\mu^N)$. When we square, the cross term vanishes, since $2\operatorname{Re}\ip{U(x,\cdot)}{\nabla_xU(x,\cdot)}_{L^2(\mu^{N-1})}=\nabla r_U(x)=0$ by Lemma~\ref{lem:length}. The interaction energies agree by the change of measure and are finite by \eqref{eq:Hardy}.

On the real vector space $\mathcal X=H^1(\mu;\R)\cap L^\infty(\mu;\R)$, where $H^1(\mu)$ consists of the functions which, with their distributional gradients, are square integrable for $\mu$, we define $\mathcal F(r)=\inf\{\E(Z):\ r_Z=r\}$, where $Z$ runs over antisymmetric, not necessarily normalized, families with $\|Z\|_{L^2(\mu^N)}<\infty$ and $\E(Z)<\infty$, and $\inf\varnothing=+\infty$. Taking direct sums of families and multiplying them by constants shows that $\mathcal F$ is subadditive and positively homogeneous, hence convex, with $\mathcal F(0)=0$; and $\mathcal F(r)=+\infty$ if $r$ is negative on a set of positive measure.

\begin{lemma}[Attainment and support]\label{lem:support}
Assume \eqref{c1:hyp}. Then $\FL(\rho)$ and $\FLL(\rho)$ are finite and attained, $\mathcal F(1)=\FL(\rho)-\frac N2\int|\nabla g|^2$, and there is a real linear functional $\ell$ on $\mathcal X$ such that
\begin{equation}\label{eq:support}
 \E(Z)+N\ell(r_Z)\geq0,\qquad \E(U)+N\ell(1)=0,
\end{equation}
for every competitor $Z$ in the definition of $\mathcal F$ with $r_Z\in\mathcal X$, and for every $U=\Psi/G$ where $\Psi$ is a normalized family whose density matrix minimizes $\FL(\rho)$.
\end{lemma}

We call such $U$ a \emph{minimizer}. A priori $\ell$ is a choice; Remark~\ref{c1:ellunique} shows that it is unique.

The scheme (an interior point of the domain gives a supporting functional) is the lattice argument of Chayes, Chayes and Ruskai \cite{CCR}, used by Lammert after coarse graining \cite{Lammert} and by Sutter et al.\ in one dimension, where positive $H^1$ densities are interior points \cite{Sutter}. In three dimensions there is no interior point for the usual topologies; the new point is the choice of space, in which $1$ is an \emph{algebraic} interior point, enough for the algebraic Hahn--Banach theorem. (For bounded interactions, Lammert \cite{LammertLocal} represents arbitrary densities by a much larger class of local one-body Hamiltonians than $-\frac12\Delta+v$.)

\begin{proof}
\emph{Finiteness.} Let $r\in\mathcal X$ with $\ess\inf r>0$ and, by homogeneity, $\int r\dd\mu=1$. Then $f=g\sqrt r\in H^1(M)$, since $\sqrt r$ is bounded and $\nabla\sqrt r=\nabla r/(2\sqrt r)\in L^2(\mu)$, and $\|f\|_2=1$. With the phases $\Theta_k$ of Lemma~\ref{rem:harriman}, the functions $\sqrt r\,\Theta_k$, all with the same spin, are orthonormal in $L^2(\mu)$, bounded, and have square integrable gradients for $\mu$. Their normalized Slater determinant $Z$ has relative density $r$ and finite relative energy, since $|Z|$ is bounded and $W\in L^1(\mu^N)$ by \eqref{eq:Hardy} applied to $g$. Thus $\mathcal F(r)<\infty$.

\emph{Attainment.} The bijection $U\mapsto GU$ between competitors with $r_U=1$ and families of density $\rho$ with finite kinetic energy, together with \eqref{eq:product}, gives the formula for $\mathcal F(1)$. Hence $\FL(\rho)<\infty$, and $\FLL(\rho)<\infty$ because the determinant above with $r=1$ is a pure state. Both infima are attained by Lemma~\ref{lem:searchcompact}.

\emph{Support.} We shift $\phi\in\mathcal X$ by a constant until it becomes feasible and subtract the cost of the shift: $p(\phi)=\inf_{c\in\R}\{\mathcal F(\phi+c)-c\,\mathcal F(1)\}$. For large $c$, $\phi+c$ is bounded below by a positive constant, so $p(\phi)<\infty$ by the first step. Adding shifts and using subadditivity of $\mathcal F$ shows that $p$ is subadditive, and rescaling the shift that it is positively homogeneous. On constants, $\mathcal F(d)=d\,\mathcal F(1)$ for $d\geq0$ and $\mathcal F(d)=+\infty$ for $d<0$, whence $p(d)=d\,\mathcal F(1)$, and $0=p(0)\leq p(\phi)+p(-\phi)$ shows that $p$ is finite, hence sublinear. By the algebraic Hahn--Banach theorem, which needs no topology on $\mathcal X$, the functional $d\mapsto d\,\mathcal F(1)$ on the constants extends to a linear functional on $\mathcal X$ dominated by $p$, which we write as $-N\ell$. The shift $c=0$ gives $p\leq\mathcal F$, so $-N\ell(r_Z)\leq\mathcal F(r_Z)\leq\E(Z)$ for every competitor $Z$ with $r_Z\in\mathcal X$, and $-N\ell(1)=\mathcal F(1)=\E(U)$ for every minimizer $U$, by \eqref{eq:product}.
\end{proof}

\subsection{The multiplier}

Fix a minimizer $U$. Its conditional energy and, for $N\geq2$, the conditional average of a function of a second electron are
\begin{align*}
 e_U(x)&=\int\Big(\tfrac12\sum_{i=1}^N|\nabla_iU|^2+W|U|^2\Big)(x,Y)\dd\mu^{N-1}(Y),\\ K\phi(x)&=\int\phi(x_2)\,|U(x,Y)|^2\dd\mu^{N-1}(Y),
\end{align*}
so that $e_U\geq0$ and $\int e_U\dd\mu=\E(U)$.

\begin{lemma}[The multiplier]\label{lem:q}
Assume \eqref{c1:hyp} and fix $\ell$ as in Lemma~\ref{lem:support}. There are $q\in L^1(\mu)$ and constants $C_0,C_1\geq0$, depending on $\ell$ but not on a minimizer, such that $\ell(\phi)=\int q\phi\dd\mu$ for all $\phi\in\mathcal X$ and, for every minimizer $U$,
\[
 -e_U-(N-1)C_0\leq q\leq C_0\qquad\text{almost everywhere}.
\]
Moreover, for every $f\in H^1(\mu)$ (with values in any separable Hilbert space),
\begin{equation}\label{eq:scalar}
 \int q_-|f|^2\dd\mu\leq\frac12\int|\nabla f|^2\dd\mu+C_1\int|f|^2\dd\mu .
\end{equation}
\end{lemma}

Identity \eqref{eq:Euler} below is a weak, dual form of the density equation of Levy, Perdew and Sahni \cite{LPS}, and $q\leq C_0$ is an equation-free counterpart of the ionization bound behind the inequality of M.~and T.~Hoffmann-Ostenhof \cite{HO}. The new point is that $\ell$ is a function: the trial orbital $\sqrt{K\phi}$ carries at most the kinetic energy of the spectators, which cancels.

\begin{proof}
\idea A determinant with one free orbital $f$ bounds $-\ell(f^2)$ by the kinetic energy of $f$. For $f=\sqrt{K\phi}$ this is at most the kinetic energy of the spectators in $\int\phi\,e_U\dd\mu$, which therefore drops out of the first variation \eqref{eq:Euler}, leaving an upper bound; inserting the upper bound for $K\phi$ back into \eqref{eq:Euler} gives the lower bound.

\emph{One free orbital.} Fix $N-1$ test functions $\varphi_2,\dots,\varphi_N$, orthonormal in $L^2(\mu)$, and take the Slater determinant $Z$ of a real $f\in\mathcal X$ with spin up and the $\varphi_j$ with spin down. As there is no exchange between opposite spins, $f$ need not be normalized or orthogonal to the $\varphi_j$, $Nr_Z=f^2+\|f\|_{L^2(\mu)}^2\sum_j|\varphi_j|^2$, and the kinetic energy of $f$ appears exactly once in $\E(Z)$. The Coulomb potentials of the bounded, compactly supported densities $g^2|\varphi_j|^2$ are bounded, so all other contributions to \eqref{eq:support}, including $\ell(\sum_j|\varphi_j|^2)$, are bounded by a constant times $\|f\|_{L^2(\mu)}^2$, and \eqref{eq:support} gives
\begin{equation}\label{eq:orbital}
 \ell(f^2)\geq-\frac12\int|\nabla f|^2\dd\mu-C\int f^2\dd\mu\qquad(f\in\mathcal X\ \text{real}),
\end{equation}
with $C\geq0$ depending on $\ell$ and the fixed orbitals. This is the relative-variable form of Remark~\ref{rem:onebody}.

\emph{First variation.} Let $N\geq2$. Then $K1=r_U=1$ and $\int K\phi\dd\mu=\int\phi\dd\mu$. For bounded real $\phi$, $K\phi(x)=\ip{U(x,\cdot)}{\phi(x_2)U(x,\cdot)}$, and polarizing Lemma~\ref{lem:length} gives $|\nabla K\phi(x)|\leq2\|\phi\|_\infty\|\nabla_xU(x,\cdot)\|_{L^2(\mu^{N-1})}$, so $K$ maps bounded real functions into $\mathcal X$. For real $\phi\in\mathcal X$ put $V=\big(\sum_i\phi(x_i)\big)U$ and $Z_t=U+tV$, $t\in\R$. Both $U$ and $V$ have bounded fiber norms, $\|U(x,\cdot)\|=1$ and $\|V(x,\cdot)\|\leq N\|\phi\|_\infty$, and square integrable weighted first derivatives; the only new term, $\nabla\phi(x_i)U$ in $\nabla_iV$, has squared norm $\int|\nabla\phi|^2\dd\mu$. Since also $W|V|^2\leq N^2\|\phi\|_\infty^2W|U|^2$, $Z_t$ is a competitor, and by Lemma~\ref{lem:length} and polarization the three coefficients of $r_{Z_t}=1+2t(\phi+(N-1)K\phi)+t^2r_V$ lie in $\mathcal X$. Since $\ell$ is linear, $t\mapsto\E(Z_t)+N\ell(r_{Z_t})$ is a quadratic polynomial; no continuity of $\ell$ is needed. It is nonnegative and vanishes at $t=0$, so its derivative there vanishes. In the derivative of $\E(Z_t)$, the terms containing $\nabla\phi$ pair with $\nabla r_U=0$, and by symmetry the remaining terms give $2N\int\phi\,e_U\dd\mu$. Hence
\begin{equation}\label{eq:Euler}
 \ell(\phi)+(N-1)\ell(K\phi)=-\int\phi\,e_U\dd\mu .
\end{equation}

\emph{The case $N=1$.} A constant times a unit spinor has relative density one and zero relative energy, so $\E(U)=0$ and $e_U=0$ for every minimizer. Then \eqref{eq:Euler}, which holds for $N=1$ without the term containing $K$, gives $\ell=0$, and we take $q=0$, $C_0=C_1=0$.

\emph{Upper bound.} Let $N\geq2$ and $\phi\in\mathcal X$ with $\phi\geq0$. The vector $\sqrt{\phi(x_2)}\,U(x,\cdot)$ has length $\sqrt{K\phi(x)}$, and its $x$-derivative involves no derivative of $\phi$. By Lemma~\ref{lem:length}, $\sqrt{K\phi}\in\mathcal X$ and, after exchanging $x_1$ and $x_2$, $\int|\nabla\sqrt{K\phi}|^2\dd\mu\leq\int\phi(x_2)|\nabla_1U|^2\dd\mu^N=\int\phi(x_1)|\nabla_2U|^2\dd\mu^N$. By \eqref{eq:orbital} for $f=\sqrt{K\phi}$ and the symmetry of $|\nabla_jU|^2$ under permutations fixing $x_1$,
\[
 -(N-1)\ell(K\phi)\leq\frac12\sum_{j=2}^N\int\phi(x_1)|\nabla_jU|^2\dd\mu^N+(N-1)C\int\phi\dd\mu .
\]
The first term on the right is at most the spectator part of $\int\phi\,e_U\dd\mu$. Inserting this into \eqref{eq:Euler}, with $C_0=(N-1)C$ and $W\geq0$, gives $\ell(\phi)\leq C_0\int\phi\dd\mu-\int\phi(x_1)(\tfrac12|\nabla_1U|^2+W|U|^2)\dd\mu^N\leq C_0\int\phi\dd\mu$.

\emph{Lower bound and representation.} Applying the upper bound to $K\phi\geq0$ in \eqref{eq:Euler} and using $\int K\phi\dd\mu=\int\phi\dd\mu$ gives
\begin{equation}\label{eq:squeeze}
 -\int\big(e_U+(N-1)C_0\big)\phi\dd\mu\leq\ell(\phi)\leq C_0\int\phi\dd\mu\qquad(\phi\in\mathcal X,\ \phi\geq0).
\end{equation}
Applied to $\phi_\pm$, this gives $|\ell(\phi)|\leq\int|\phi|\,(1+e_U+NC_0)\dd\mu$ on $\mathcal X$. Test functions are dense in $L^1$ of the finite measure $(1+e_U+NC_0)\dd\mu$, so $\ell$ extends to a bounded functional on this space and is represented by a function $q$ with $|q|\leq 1+e_U+NC_0$; in particular $q\in L^1(\mu)$, and $\ell(\phi)=\int q\phi\dd\mu$ on $\mathcal X$ by continuity. Since $\ell$ and $C_0$ do not depend on the minimizer, \eqref{eq:squeeze} for each minimizer and nonnegative test functions gives the pointwise bounds.

\emph{The scalar inequality.} For bounded real $f\in H^1(\mu)$, \eqref{eq:orbital} and $q_+\leq C_0$ give \eqref{eq:scalar} with $C_1=C+C_0$. For general real $f$ we truncate at $\pm n$ and use monotone convergence on the left; for complex or Hilbert-valued $f$ we sum over the real and imaginary parts of the coordinates.
\end{proof}

\subsection{The weak equation}\label{sec:weak}

Let $\mathcal H$ be the space of families $Z$ on $M^N$ (with no symmetry imposed) with finite \emph{energy norm} $\|Z\|_{H^1(\mu^N)}^2+\|\sqrt WZ\|_{L^2(\mu^N)}^2$. On $\mathcal H$,
\begin{equation}\label{eq:Q}
 Q[Z]=\E(Z)+\sum_{i=1}^N\int q(x_i)|Z|^2\dd\mu^N
\end{equation}
is a bounded quadratic form: $q_+\leq C_0$, and \eqref{eq:scalar} in each position, with Fubini's theorem, controls the negative part.

\begin{lemma}[Approximation in the energy norm]\label{lem:approx}\label{rem:approximation}
In each statement the approximants can be chosen symmetric or antisymmetric when the given function has this symmetry.
\begin{enumerate}
\item[(i)] Families of test functions with finitely many nonzero members are dense in $\mathcal H$.
\item[(ii)] Families $P/G$, where $P$ is a family of test functions with finitely many nonzero members, are dense in $\mathcal H$.
\item[(iii)] In $H^1$ or $H^2$ of any number of positions, with values in a separable Hilbert space, test functions with finitely many nonzero coordinates are dense. For a compactly supported function the approximants can be supported in any given open neighbourhood of its support.
\end{enumerate}
\end{lemma}

\begin{proof}
(iii) is standard: truncate the expansion in an orthonormal basis of the target space (for fermionic families only the index $k$), cut off with $\prod_i\chi(x_i/r)$ as in (i), and mollify; for compactly supported input omit the cutoff.

(i) Keep finitely many members, and in free space multiply by $\prod_i\chi(x_i/r)$, with $\chi$ smooth, equal to one on the unit ball and zero outside the ball of radius two; its derivatives cost $O(r^{-1})\|Z\|_{L^2(\mu^N)}$, and the interaction term only decreases. Now $Z$ is supported in a compact set $K$; convolve in all positions with a common mollifier (periodized on the torus) of radius at most one. All mollifications are supported in the $1$-neighbourhood $K'$ of $K$, where $g^2$ is bounded above and below, so there the norms of $H^1(\mu^N)$ and $H^1(dx^N)$ are equivalent and mollification converges. Only translates of the compactly supported input enter, so no bound on translations of the weight is needed. For the interaction, \eqref{eq:Hardy} gives $\int W|Z'|^2\dd\mu^N\leq C\|Z'\|_{L^2(dx^N)}\|Z'\|_{H^1(dx^N)}$ for $Z'$ supported in a fixed compact set, which we apply to differences. Cutoffs and mollifiers are permutation invariant.

(ii) Let $Z$ be as in (i). On a compact neighbourhood of the projections of its support, mollifications $g_n$ of $g$ converge uniformly and in $H^1$, so by the local lower bound on $g$, $g_n/g\to1$ uniformly and in $H^1$ there, also for products over positions. Thus $P_n=(\prod_ig_n(x_i))Z$ satisfies $P_n/G\to Z$ in $\mathcal H$ (in the interaction term by uniform convergence), and a diagonal argument completes the proof.
\end{proof}

\paragraph{First variation at a zero of the form.}
For a family $Z$ of test functions with finitely many members, $r_Z\in\mathcal X$, and by antisymmetry $N\ell(r_Z)=\sum_i\int q(x_i)|Z|^2\dd\mu^N$. Thus \eqref{eq:support} says $Q[Z]\geq0$ for such antisymmetric $Z$, and by Lemma~\ref{lem:approx}(i), $Q\geq0$ on the antisymmetric elements of $\mathcal H$, while $Q[U]=\E(U)+N\ell(1)=0$ for every minimizer $U$. The Cauchy--Schwarz inequality for $Q$ gives $Q(U,Z)=0$ for antisymmetric $Z\in\mathcal H$, and since $Q$ commutes with simultaneous permutations, $Q(U,Z)=Q(U,\mathcal AZ)=0$ for all $Z\in\mathcal H$, where $\mathcal A$ is the antisymmetric projection. This weak equation, $Q(U,\cdot)=0$ on $\mathcal H$, is what we use below.

\section{The critical estimate for arbitrary particle number}\label{sec:critical}

Throughout this section we assume \eqref{c1:hyp} and $g\in H^2_\loc(M)$, fix a minimizer $U$ and the function $q$ of Lemma~\ref{lem:q}, and prove that $q\in L^2_\loc$ (Proposition~\ref{prop:critical}). Since \eqref{eq:scalar} has the same coefficient $1/2$ as the kinetic energy, the gain must come from the change of direction of the unit vector $U(x,\cdot)$. We use only the finite relative energy of $U$, $\|U(x,\cdot)\|=1$, $q\leq C_0$, \eqref{eq:scalar} and the weak equation $Q(U,\cdot)=0$ on $\mathcal H$, not the lower bound on $q$, so the proof applies in Part~II, in the presence of nuclear cusps.

The energy of the normalized conditional state \eqref{eq:qformula}, read off from the components of its equation along and orthogonal to the state, and a one-body lower bound tested on trial orbitals are also the basis of the a priori bound of the AI-generated FormalChem-PDE release \cite[Theorem~8A]{FormalChem}, on the cubic torus, for potentials in $L^p$ with $2<p<3$; there the wave function has second derivatives and the estimate closes by Sobolev absorption. Our route differs: no potential is given, the starting point is the algebraic support at relative density one (Lemma~\ref{lem:support}), and $p=2$ is critical. We apply the scalar bound \eqref{eq:low-square} to the length of a difference quotient of $U$; the vector-minus-scalar remainder measures the change of direction and supplies the gain; averaging over directions gives the Coulomb terms a sign by Newton's theorem.

\subsection{Fixing one electron}

We regard $U(x)=U(x,\cdot)$ as a vector in $L^2(\mu^{N-1};\mathfrak h)$, write $\|\cdot\|$ for its norm and $\ip\cdot\cdot$ for the \emph{real part} of its inner product, and $\|\nabla U\|^2=\sum_{k=1}^3\|\partial_kU\|^2$, where $\partial_k$ differentiates in the $k$-th coordinate of $x=x_1$. Thus $\|U(x)\|=1$ almost everywhere. We split off the interaction of the first electron, $V_x(Y)=\lambda\sum_{j=2}^Nw(x-x_j)$, and write $W_Y$ for the interaction among the remaining positions. Let $\mathcal V$ be the space of $Z\in L^2(\mu^{N-1};\mathfrak h)$ with finite norm
\[
 \|Z\|_{\mathcal V}^2=\|Z\|^2+\sum_{j=2}^N\|\nabla_jZ\|^2+\|\sqrt{W_Y}Z\|^2,
\]
and on $\mathcal V$ consider the \emph{spectator form}
\begin{equation}\label{c1:spectator}
 A[Z]=\frac12\sum_{j=2}^N\|\nabla_jZ\|^2+\|\sqrt{W_Y}Z\|^2+\int\Big(c+\sum_{j=2}^Nq(x_j)\Big)|Z|^2\dd\mu^{N-1},\qquad c=(N-1)C_1 .
\end{equation}
By \eqref{eq:scalar} in each $x_j$, $A\geq0$ on $\mathcal V$ without any symmetry assumption, and with $q\leq C_0$ it is bounded on $\mathcal V$. For $N=1$ we put $A=0$ and $c=0$. Let $u=c-q$ and $\beta=\nabla\log g$. Returning the first position to Lebesgue measure, that is, testing $Q(U,\cdot)=0$ with $Z=g(x)^{-2}F$, leads to the \emph{conditional equation}
\begin{equation}\label{eq:conditional}
 -\tfrac12\Delta U-\beta\cdot\nabla U+AU+V_xU=u(x)\,U,
\end{equation}
understood weakly, with $AU$ the functional $A(U,\cdot)$ on $\mathcal V$.

\paragraph{Admissible tests.}
We test with $F$ of compact support in $x$ such that, with $dx$ in the first position, $F\in H^1(M;L^2(\mu^{N-1};\mathfrak h))$ and $F\in L^2(M;\mathcal V)$. By Fubini's theorem and the local bounds on $g$ and $1/g$, $U$ has these properties locally.\footnote{For measurability in $\mathcal V$, embed $\mathcal V$ isometrically into a finite product of copies of $L^2(\mu^{N-1};\mathfrak h)$ by adjoining the derivatives and $\sqrt{W_Y}Z$. In particular $A[U(\cdot)]\in L^1_\loc(dx)$.} The drift $\beta$ is in $H^1_\loc\subset L^6_\loc$, since $\nabla\beta=\nabla^2g/g-\nabla g\otimes\nabla g/g^2$ and $\nabla g\in L^6_\loc$; and multiplication by $1/g$ or $1/g^2$ preserves admissible tests, since the derivative of the multiplier is in $L^6_\loc$ and the length of a test is in $L^3$ by Sobolev's inequality. (Both facts follow by approximating $g$ by local mollifications, which converge uniformly and in $W^{1,6}$ on compact sets.)

For an admissible test $F$, $Z=g(x)^{-2}F$ lies in $\mathcal H$: multiplication by $g(x)^{-2}$ is bounded on $\mathcal V$ over the support, and \eqref{eq:Hardy} in $x$, for each $j\geq2$, followed by integration in $Y$, gives $\int\|w(x-x_j)F(x)\|^2\dd x\leq C\int(\|\nabla F\|^2+\|F\|^2)\dd x$. This places $V_xF$ in $L^2$, and applied to a cutoff times $U$ it shows $\|V_xU(x)\|\in L^2_\loc(dx)$. The pairings with $q$ are absolutely integrable by \eqref{eq:scalar}, and the drift pairing by H\"older's inequality with exponents $6,2,3$. Since $\nabla_x(g^{-2})\,g^2=-2\beta$, the identity $Q(U,Z)=0$ becomes
\[
 \int\Big(\tfrac12\ip{\nabla U}{\nabla F}-\ip{\beta\cdot\nabla U}{F}+A(U,F)+\ip{V_xU}{F}\Big)\dd x=\int u\ip UF\dd x ,
\]
which is the weak form of \eqref{eq:conditional}.

\paragraph{The conditional energy.}
Take $F=\varphi U$ with $\varphi$ a real scalar test function. The derivative of $\varphi$ and the drift pair with $\ip U{\nabla U}=\frac12\nabla\|U\|^2=0$, and since $\varphi$ is arbitrary,
\begin{equation}\label{eq:qformula}
 u(x)=\tfrac12\|\nabla U(x)\|^2+A[U(x)]+\ip{U(x)}{V_xU(x)}\qquad\text{almost everywhere}.
\end{equation}
All three terms are nonnegative, so $u\geq\frac12\|\nabla U\|^2$. Applying \eqref{eq:scalar} to $f/g$, for $f\in H^1(M)$ supported in a compact set $\Omega$, and using $\nabla(f/g)\,g=\nabla f-\beta f$, gives
\begin{equation}\label{eq:low-square}
 \int u|f|^2\dd x\leq\frac12\int|\nabla f-\beta f|^2\dd x+(c+C_1)\int|f|^2\dd x\leq C_\Omega\|f\|_{H^1}^2 .
\end{equation}
In the leading terms below we keep the entire square, including the drift. We also record the ground-state representation, for $f\in H^1$ with compact support,
\begin{equation}\label{eq:conjugate}
 \frac12\int|\nabla(f/g)|^2\dd\mu=\frac12\int|\nabla f-\beta f|^2\dd x=\frac12\int|\nabla f|^2\dd x+\int\frac{\Delta g}{2g}|f|^2\dd x .
\end{equation}
For test functions it follows by integrating $-\beta\cdot\nabla|f|^2$ by parts, with $\Div\beta+|\beta|^2=\Delta g/g$; in general we approximate $f$ in $H^1$, hence in $L^4$, by Lemma~\ref{lem:approx}(iii), since $\Delta g/g\in L^2_\loc$.

\begin{remark}[The conditional state of the introduction]\label{c1:dictionary}
The conditional state $\Phi=\Psi/g(x)$ of Section~\ref{sec:antecedents} is the image of $U$ under multiplication by $\prod_{j\geq2}g(x_j)$, a unitary map from $L^2(\mu^{N-1})$ to $L^2(dY)$ not involving $x$. Hence $\|\nabla_x\Phi(x,\cdot)\|=\|\nabla U(x)\|$, by \eqref{eq:conjugate} formally $A[U(x)]-c=\ip{\Phi(x,\cdot)}{(H_{\rm rest}(x)-V_x)\Phi(x,\cdot)}$, and since the ground energy will be zero (Lemma~\ref{lem:transfer}), \eqref{eq:qformula} is the rigorous form of the formula for $q$ in Section~\ref{sec:antecedents}. Formally, this decomposition of the effective potential of $\sqrt\rho$ through the conditional amplitude, with kinetic term $\frac12\|\nabla_x\Phi\|^2$, is due to Buijse, Baerends and Snijders \cite{BBS89} (see also \cite{Hunter,HO,LPS}); \eqref{eq:qformula} is a weak version for a minimizer of $\FL(\rho)$, obtained without $v$.
\end{remark}

\subsection{A difference estimate for a unit vector field}

\begin{proposition}[The critical estimate]\label{prop:critical}
Assume \eqref{c1:hyp} and $g\in H^2_\loc(M)$. Let $U$ be a minimizer as in Lemma~\ref{lem:support}, let $q$ be as in Lemma~\ref{lem:q}, and let $A$ and $c$ be as in \eqref{c1:spectator}. Then
\[
 \|\nabla_xU(x,\cdot)\|\in L^4_\loc(M),\qquad A[U(x,\cdot)]^{1/2}\in H^1_\loc(M),\qquad u=c-q\in L^2_\loc(M).
\]
In particular $q$ and $v=\Delta g/(2g)+q$ belong to $L^2_\loc(M)$.
\end{proposition}

\begin{heuristic}
For smooth $U$ and $d=\omega\cdot\nabla U$, differentiate \eqref{eq:conditional} in the direction $\omega$ and test with $d$. The bound \eqref{eq:low-square} for $\|d\|$ absorbs the kinetic energy of the length of $d$, and by \eqref{eq:lengthcost} and $\ip Ud=0$ the rest is at least $|\ip U{\nabla d}|^2=|\ip{\nabla U}{d}|^2$, whose spherical average is at least $\frac19\|\nabla U\|^4$ by Jensen's inequality. The proof replaces the formal differentiation by difference quotients.
\end{heuristic}

\begin{proof}
Fix $r_0>0$, smaller than a quarter of the injectivity radius on a torus, and a real cutoff $\chi\in C_c^\infty(M)$ with support $\Omega$, and let $\Omega_\delta$ be the closed $\delta$-neighbourhood of $\Omega$. For $0<r<r_0$ and $\omega\in\mathbb S^2$ we write $f_+(x)=f(x+r\omega)$ (modulo the lattice on the torus), and
\[
 d=\frac{U_+-U}r,\qquad \bar U=\frac{U_++U}2,\qquad d_\beta=\frac{\beta_+-\beta}r,\qquad \bar\beta=\frac{\beta_++\beta}2 .
\]
Constants $C_\chi$ may depend on $N,\lambda,g,\ell,\chi$ and $r_0$, but not on $r$ and $\omega$. From $\|U\|=\|U_+\|=1$ we get $\ip{U_+}d=-\ip Ud=r\|d\|^2/2$, hence
\begin{equation}\label{eq:orthog}
 \ip{\bar U}d=0,\qquad \Big\langle\frac{u_+U_+-uU}r,d\Big\rangle=\frac12(u_++u)\|d\|^2 .
\end{equation}

\emph{The energy of the direction.} Let $L=(L_k)_{k=1}^3$ with $L_k=\ip{\partial_k\bar U}d$. Then
\begin{equation}\label{eq:direction}
 J:=\|\nabla d\|^2-|\nabla\|d\||^2\geq|L|^2 .
\end{equation}
Indeed, by \eqref{eq:lengthcost}, $J=\sum_k\|\partial_kd-n\,\partial_k\|d\|\|^2$ with $n=d/\|d\|$ (or $0$). Taking the inner product with $\bar U$, which satisfies $\|\bar U\|\leq1$ and $\ip{\bar U}n=0$, gives $J\geq\sum_k|\ip{\bar U}{\partial_kd}|^2$, and $\ip{\bar U}{\partial_kd}=-L_k$ by differentiating $\ip{\bar U}d=0$ (polarized Lemma~\ref{lem:length}). Note that $L$ involves only first derivatives of $U$.

\emph{Uniform bounds.} The segment formula $d(x)=\int_0^1\omega\cdot\nabla U(x+sr\omega)\dd s$ holds in $L^2(\Omega,dx;L^2(\mu^{N-1}))$ (apply it to the approximants of Lemma~\ref{lem:approx}(iii) of a cutoff of $U$ and pass to the limit with Jensen's inequality). Hence $\int_\Omega\|d\|^2\dd x\leq\int_{\Omega_{r_0}}\|\nabla U\|^2\dd x$, and similarly $d_\beta$ is bounded in $L^2(\Omega)$, uniformly in $r,\omega$. Moreover $\|d\|^2$ inherits a scalar form bound: for $f\in H^1$ supported in $\Omega$, Jensen's inequality, $\|\nabla U\|^2\leq2u$ and \eqref{eq:low-square} for the translated tests give
\begin{equation}\label{eq:lowdiff}
 \int|f|^2\|d\|^2\dd x\leq2\int_0^1\!\!\int u(z)\,|f(z-sr\omega)|^2\dd z\dd s\leq 2C_{\Omega_{r_0}}\|f\|_{H^1}^2 .
\end{equation}
With $f$ the components of $\chi\beta$ and $\chi\beta_+$, this controls $|\beta|^2\|d\|^2$.

\emph{Step 1: scalar cancellation.} We subtract \eqref{eq:conditional} from its translate, divide by $r$ and test with $\chi^2d$. (The translated equation is obtained by testing at $z$ with $(\chi^2d)(z-r\omega)$ and substituting $z=x+r\omega$; the measure $dx$ and the form $A$ are unchanged.) For fixed $r$ this test is admissible, and since $\|d\|\leq2/r$, Lemma~\ref{lem:length} gives $\chi\|d\|\in H^1$ and $\chi^2\|d\|^2(u_++u)\in L^1$. The difference quotient of $\beta\cdot\nabla U$ is $\bar\beta\cdot\nabla d+d_\beta\cdot\nabla\bar U$. Using $\ip d{\nabla d}=\|d\|\nabla\|d\|$ and \eqref{eq:orthog}, the tested equation reads
\[
 \int\Big\{\tfrac12\chi^2\|\nabla d\|^2+\chi\|d\|(\nabla\chi-\chi\bar\beta)\cdot\nabla\|d\|-\chi^2d_\beta\cdot L+\chi^2A[d]\Big\}\dd x+I(\omega)=\frac12\int\chi^2\|d\|^2(u_++u)\dd x,
\]
where $I(\omega)=r^{-1}\int\chi^2\ip{V_{x+r\omega}U_+-V_xU}d\dd x$. We bound the right side by the first inequality of \eqref{eq:low-square}, applied to $\chi\|d\|$ for the term with $u$ and to $(\chi\|d\|)(\cdot-r\omega)$ for the term with $u_+$. Expanding the two squares,
\begin{align*}
 &\tfrac14|\nabla(\chi\|d\|)-\beta\chi\|d\||^2+\tfrac14|\nabla(\chi\|d\|)-\beta_+\chi\|d\||^2\\
 &\quad=\tfrac12\chi^2|\nabla\|d\||^2+\chi\|d\|(\nabla\chi-\chi\bar\beta)\cdot\nabla\|d\|+\tfrac14\|d\|^2\big(|\nabla\chi-\chi\beta|^2+|\nabla\chi-\chi\beta_+|^2\big).
\end{align*}
The terms linear in $\nabla\|d\|$ cancel exactly against those on the left, and the last term has integral at most $C_\chi$ by \eqref{eq:lowdiff} and the bound on $\int_\Omega\|d\|^2$. What remains of the kinetic terms is $\frac12\chi^2J$, and $|d_\beta\cdot L|\leq|d_\beta|^2+J/4$ by \eqref{eq:direction}. We obtain
\begin{equation}\label{eq:diff}
 \frac14\int\chi^2J\dd x+\int\chi^2A[d]\dd x+I(\omega)\leq C_\chi .
\end{equation}

\emph{Step 2: Coulomb repulsion.} In a fixed direction the second difference of the interaction has no sign; after averaging over directions, the superharmonicity of the Coulomb kernel gives one, up to a quadratic correction on the torus. We show that $\int_{\mathbb S^2}I(\omega)\,d\omega/4\pi\geq-C_\chi$. (We take Borel representatives of $U$ in $\mathcal V$ and of its $x$-derivatives; the translates are then jointly measurable in $(x,\omega)$, and translated null sets have product measure zero.)

Consider one pair, drop its coefficient $\lambda\geq0$, and write $V(x)=w(x-y)$, where $y$ is the spectator position. In this step $|\cdot|$ and $\operatorname{Re}\langle\cdot,\cdot\rangle$ refer to $\mathfrak h$ only, before integration in $Y$. With $\zeta$ a cutoff equal to one on $\Omega_{r_0}$ and supported in $\Omega_{2r_0}$, \eqref{eq:Hardy} applied in $x$ to $\zeta U$, with center $y-z$, and integration in $Y$ give the cutoff Hardy bound
\[
 \int\!\!\int_{\Omega_{r_0}}w(x+z-y)^2|U(x,Y)|^2\dd x\dd\mu^{N-1}(Y)\leq C_\chi\qquad(|z|\leq r_0).
\]
By translation it also bounds the integrals over $\Omega$ of $V^2|U_+|^2$ and $V_+^2|U_+|^2$, so that for fixed $r$ all terms below are absolutely integrable in $(x,Y,\omega)$. Pointwise,
\[
 \frac{\operatorname{Re}\langle V_+U_+-VU,U_+-U\rangle}{r^2}=\frac12(V_++V)|d|^2+\frac{(V_+-V)(|U_+|^2-|U|^2)}{2r^2}.
\]
The first term is nonnegative. In the spherical average of the second term we change variables in the part containing $|U_+|^2$ by $(x,\omega)\mapsto(x+r\omega,-\omega)$, which preserves $dx\,d\omega$ and maps $\chi^2(V_+-V)|U_+|^2$ to $\chi_+^2(V-V_+)|U|^2$. The total coefficient of $|U(x,Y)|^2/r^2$ under the average is therefore
\begin{equation}\label{eq:second}
 \frac12(\chi^2+\chi_+^2)(V-V_+)=\chi^2(V-V_+)+\frac12(\chi_+^2-\chi^2)(V-V_+).
\end{equation}
For the first term on the right we use the mean value inequality
\[
 \int_{\mathbb S^2}w(z+r\omega)\,\frac{d\omega}{4\pi}\leq w(z)+\frac{\kappa r^2}6,\qquad \kappa=0\ \text{on }\R^3,\quad\kappa=\frac{4\pi}{|M|}\ \text{on the torus}.
\]
In free space this is Newton's theorem: the spherical mean of $1/|z+r\omega-a|$ is $1/\max(|z-a|,r)\leq1/|z-a|$, also when the pole lies on the sphere. On the torus, in the Euclidean lift, $w(z')-\kappa|z'-z|^2/6$ minus the Coulomb pole in $B(z,r_0)$ (if any) is harmonic in $B(z,r_0)$, and the mean value property and Newton's theorem give the claim. Hence the average of $\chi^2(V-V_+)$ is at least $-\kappa r^2\chi^2/6$. For the cutoff error, $|\chi_+^2-\chi^2|\leq C_\chi r\,\one_{\Omega_{r_0}}$ and $|V_+-V|\leq Cr(1+V^2+V_+^2)$. The latter follows near a pole from $\big||z+r\omega|^{-1}-|z|^{-1}\big|\leq r/(|z||z+r\omega|)$; on the torus, if one endpoint is within $r_0$ of a pole, both lie in its $2r_0$-ball, where the regular part is smooth, and otherwise the segment stays at distance at least $r_0/2$ from all poles, where $w$ has bounded gradient. (The same argument gives $|\nabla w|\leq C(1+w^2)$.) Thus the error term in \eqref{eq:second}, times $|U|^2/r^2$, is bounded by $C(1+V^2+V_+^2)|U|^2\one_{\Omega_{r_0}}$, whose integral is bounded by the cutoff Hardy estimate. Summing over pairs proves the lower bound on the mean of $I$, and with \eqref{eq:diff} and \eqref{eq:direction},
\[
 \int\chi(x)^2\int_{\mathbb S^2}\big(|L(x)|^2+A[d(x)]\big)\,\frac{d\omega}{4\pi}\dd x\leq C_\chi .
\]

\emph{Step 3: two spherical averages.} Write $\mathbb E_\omega$ for the normalized average over $\omega\in\mathbb S^2$. By Jensen's inequality, $\int\chi^2\big|\mathbb E_\omega(\omega\cdot L)\big|^2\dd x\leq C_\chi$. As $r\to0$, $d\to\omega\cdot\nabla U$ and $\nabla\bar U\to\nabla U$ in $L^2(\Omega\times\mathbb S^2;L^2(\mu^{N-1}))$, since by the segment formula and Jensen's inequality both errors are bounded by $\sup_{|z|\leq r}\|\nabla U(\cdot+z)-\nabla U\|_{L^2(\Omega)}\to0$. Hence, using $\mathbb E_\omega\,\omega_k\omega_l=\delta_{kl}/3$,
\[
 \mathbb E_\omega(\omega\cdot L)=\mathbb E_\omega\ip{\omega\cdot\nabla\bar U}d\longrightarrow\mathbb E_\omega\|\omega\cdot\nabla U\|^2=\frac13\|\nabla U\|^2\quad\text{in }L^1(\Omega).
\]
After multiplication by $\chi$, the $L^1$ limit coincides with every weak subsequential limit in $L^2$, so $\chi\|\nabla U\|^2\in L^2$. Since $\chi$ may be equal to one on any given compact set, $\|\nabla U\|\in L^4_\loc$.

For the second assertion let $a=A[U]^{1/2}\in L^2_\loc$. Since the square root of a nonnegative quadratic form is a seminorm and $A$ does not depend on $x$, $|a_+-a|^2/r^2\leq A[d]$. This time we average $a$ over balls:
\[
 a_r(x)=\frac1{|B_r|}\int_{B_r}a(x+y)\dd y,\qquad \nabla a_r(x)=3\,\mathbb E_\omega\Big[\omega\,\frac{a(x+r\omega)-a(x)}r\Big],
\]
in the sense of distributions, by the divergence theorem in $y$ ($3/r$ is the ratio of the area of $\partial B_r$ to the volume of $B_r$, and the subtracted term averages to zero). Jensen's inequality and Step~2 give $\int\chi^2|\nabla a_r|^2\leq9\int\chi^2\mathbb E_\omega A[d]\leq C_\chi$, and since $a_r\to a$ in $L^2_\loc$, weak compactness gives $a\in H^1_\loc$.

Finally, by Sobolev's embedding $A[U]=a^2\in L^3_\loc$, and $|\ip{U(x)}{V_xU(x)}|^2\leq\|V_xU(x)\|^2\in L^1_\loc$ by the cutoff Hardy estimate. All three terms in \eqref{eq:qformula} are therefore in $L^2_\loc$, and so is $u$. Since $g\in H^2_\loc$ is locally bounded below, $\Delta g/(2g)\in L^2_\loc$ as well.
\end{proof}

\section{The Hamiltonian, reconstruction and uniqueness}\label{sec:physical}

We return to Lebesgue measure, in three steps taken in this order. \emph{Existence} (Section~\ref{sec:fried}): the support inequality \eqref{eq:support} transfers to all fermionic test functions, of every density, as nonnegativity of the form of $H(v)$, and Lemma~\ref{lem:transfer} places every minimizing family in the closed form domain with energy zero. \emph{A common ground ensemble} (Section~\ref{sec:fixedcomparison}): for every admissible $b$ representing $\rho$, the states of density $\rho$ and finite kinetic energy have the same external energy, even when $\int|b|\rho=\infty$ (Corollary~\ref{cor:fixedenergy}), so all such $b$ have the minimizers of $\FL(\rho)$ as ground states. \emph{Uniqueness} (Section~\ref{sec:forcefull}): transporting a common minimizer along a vector field identifies $\nabla b$. The second step cannot replace the first, since comparing states of one density bounds nothing for competitors of other densities.

\subsection{Existence as a ground state}\label{sec:fried}

The form of $H(v)$ on test functions must be closable, and its closure must contain the zero-energy vectors found in the relative variables. We prove the second for every $g$ satisfying \eqref{c1:hyp}, for reuse in Section~\ref{sec:rough}. Define the distribution
\begin{equation}\label{eq:v}
 v=\frac{\Delta g}{2g}+q,\qquad \Big\langle\frac{\Delta g}{2g},\varphi\Big\rangle=-\frac12\int\nabla g\cdot\nabla(\varphi/g)\dd x .
\end{equation}
With $\beta=\nabla g/g\in L^2_\loc$ it reads $v=\tfrac12\Div\beta+\tfrac12|\beta|^2+q$ with $|\beta|^2+|q|\in L^1_\loc$, so it acts continuously on continuous $H^1$ functions with fixed compact support, for the sum of the uniform and $H^1$ norms. For a scalar test function $f$, expanding the square as in \eqref{eq:conjugate} gives
\[
 \frac12\|\nabla f\|_2^2+\langle v,|f|^2\rangle=\frac12\int|\nabla(f/g)|^2\dd\mu+\int q\,|f/g|^2\dd\mu\geq-C_1\|f\|_2^2
\]
by \eqref{eq:scalar}. For a fermionic family $P$ of test functions with finitely many members we put $\mathfrak q[P]=\tfrac12\sum_{i=1}^N\|\nabla_iP\|_2^2+\int W|P|^2+\langle v,\rho_P\rangle$. 
\begin{lemma}[Transfer to the closure]\label{lem:transfer}
Assume \eqref{c1:hyp}. If the form $\mathfrak q$ on fermionic test functions is closable, then the self-adjoint operator associated with its closure is nonnegative and has $0$ as an eigenvalue. Every minimizer of $\FL(\rho)$ is a ground-state ensemble of this operator.
\end{lemma}

\begin{proof}
Multiplication by $G$ is unitary from $L^2(\mu^N)$ onto $L^2(dx^N)$ and commutes with permutations. For a fermionic family $P$ of test functions with finitely many members, $P/G\in\mathcal H$, and expanding the square in each position as in \eqref{eq:conjugate} gives the exact identity $\mathfrak q[P]=Q[P/G]\geq0$, the term containing $\Div\beta$ being evaluated on the smooth marginal $\rho_P$. Let $\Psi=GU$ be a normalized family whose density matrix minimizes $\FL(\rho)$. By Lemma~\ref{lem:approx}(ii) there are such $P_n$ with $P_n/G\to U$ in $\mathcal H$, and the identity and the continuity of $Q$ give $\|P_n-P_m\|_2^2+\mathfrak q[P_n-P_m]\to0$ and $\mathfrak q[P_n]=Q[P_n/G]\to Q[U]=0$. As $P_n\to\Psi$ in $L^2$, $\Psi$ lies in the domain of the closure, with value $0$. If $H_0\geq0$ is the associated operator, $\sum_k\|H_0^{1/2}\Psi_k\|^2=0$, so every member of $\Psi$ lies in $\ker H_0$; since $\sum_k\|\Psi_k\|^2=1$, zero is the bottom of the spectrum and an eigenvalue, and $\sum_k|\Psi_k\rangle\langle\Psi_k|$ is a ground-state ensemble.
\end{proof}

\paragraph{The locally square integrable case.}
Under condition (ii) of Theorem~\ref{thm:main}, $g\in H^2_\loc$ by the chain rule, since $\rho$ is locally bounded below and $\nabla\rho\in L^6_\loc$. Proposition~\ref{prop:critical} gives $q\in L^2_\loc$, so $v\in L^2_\loc$ and the scalar inequality above is \eqref{eq:admissible}. Then $H(v)$ is a symmetric operator on fermionic test functions, bounded below since $\mathfrak q\geq0$, so its form is closable (Friedrichs); the associated operator is the Friedrichs extension of Theorem~\ref{thm:main}, and by Lemma~\ref{lem:esa} the only self-adjoint extension. Lemma~\ref{lem:transfer} therefore proves (ii)$\Rightarrow$(i) in Theorem~\ref{thm:main}: every minimizer of $\FL(\rho)$ is a ground-state ensemble of $H(v)$, with ground energy $0$. The converse is proved in Section~\ref{sec:low}, and closability for continuous $g$ without second derivatives in Section~\ref{sec:rough}.

Since $q\in L^1(\mu)$, that is $\int|q|\rho<\infty$, \eqref{eq:v} also gives
\[
 \int|v|\rho<\infty\iff g\Delta g\in L^1\iff\Delta\rho\in L^1,
\]
because $\Delta\rho=2N(g\Delta g+|\nabla g|^2)$ and $\nabla g\in L^2$. This proves \eqref{eq:tail}.

\subsection{The form domain in one and in all positions}

From here on, integrals over positions are with respect to Lebesgue measure, and $b$ denotes an arbitrary admissible potential. On test functions, \eqref{eq:admissible} bounds $\int b_-|f|^2$ by $\frac12\|\nabla f\|_2^2+\int b_+|f|^2+C\|f\|_2^2$ only with coefficient one, which cannot be improved in general (for the potential of Proposition~\ref{prop:tail}, see \eqref{parts}). The KLMN theorem therefore need not apply, and we close the whole signed one-body form before adding nonnegative forms.

Choose $c_b\geq0$ with $-\frac12\Delta+b+c_b\geq1$ on test functions, let $h$ be the Friedrichs extension of this operator, and write $h[f]=\|h^{1/2}f\|_2^2$, with $h[f]=+\infty$ for $f\notin D(h^{1/2})$. For a separable Hilbert space $\mathfrak K$ we write $h_x=h\otimes1$ for the operator acting in one position $x$ on $L^2(M;\mathfrak K)$, and $h_x[Z]$ for its form; when $\mathfrak K$ is $L^2$ of the remaining variables we write $L^2_{\rm rest}$, and $h_i$ when $x=x_i$.

\begin{lemma}[Localization and the form core]\label{lem:forms}
The following hold for functions with values in any separable Hilbert space, in particular for families.
\begin{enumerate}
\item[(i)] For each $\zeta\in C_c^\infty(M)$ there is $C_\zeta$ such that
\begin{equation}\label{eq:H1}
 \|\zeta Z\|_{H^1_x(L^2_{\rm rest})}^2\leq C_\zeta\,h_x[Z].
\end{equation}
\item[(ii)] A function in $H^1_x(L^2_{\rm rest})$ with compact support in $x$ belongs to $D(h_x^{1/2})$, and $h_x$ is given there by the usual integral formula.
\item[(iii)] On $L^2(M^N)$, without symmetry constraint, the closure of the form of $T+W+\sum_ib(x_i)+Nc_b$ on test functions is the closed form
\[
 \mathfrak s[Z]=\sum_{i=1}^Nh_i[Z]+\|\sqrt WZ\|_2^2\quad\text{on}\quad\bigcap_{i=1}^ND(h_i^{1/2})\cap D(\sqrt W).
\]
\item[(iv)] The same holds with different admissible potentials in different positions, each shifted separately.
\item[(v)] For identical potentials, the antisymmetric projection reduces the operator associated with $\mathfrak s$.
\item[(vi)] The restriction of this operator to fermions is the Friedrichs extension of $H(b)+Nc_b$.
\end{enumerate}
\end{lemma}

Once the form core is identified, (iii)--(vi) are standard facts about sums of closed forms (Kato); the main tool is the IMS localization formula \eqref{ims} of Ismagilov, Morgan, Simon and Sigal.

\begin{proof}
\emph{One position.} In an orthonormal basis of $\mathfrak K$, $h_x[Z]=\sum_jh[Z_j]$ for the coefficients $Z_j$, so finite sums of test functions times basis vectors form a core. For $F\in H^1_x(\mathfrak K)$ supported in $x$ in a compact set $\Omega$, interpolation of $\|F\|$ between $L^2$ and $L^6$, Sobolev's inequality, Lemma~\ref{lem:length} and Young's inequality give, with constants independent of $\mathfrak K$,
\begin{equation}\label{eq:local-b}
 \int|b(x)|\,\|F(x)\|^2\dd x\leq\|b\|_{L^2(\Omega)}\big\|\|F\|\big\|_{L^4}^2\leq\eps\|\nabla_xF\|_2^2+C_{\eps,\Omega,b}\|F\|_2^2 .
\end{equation}
The approximants of $F$ given by Lemma~\ref{lem:approx}(iii), supported in a fixed compact set, are therefore Cauchy in the form norm, which proves (ii).

Let $\chi_{\rm in},\chi_{\rm out}$ be smooth and real with $\chi_{\rm in}^2+\chi_{\rm out}^2=1$ and bounded gradients. On the core, $\chi_{\rm in}\nabla\chi_{\rm in}+\chi_{\rm out}\nabla\chi_{\rm out}=0$ gives the IMS formula
\begin{equation}\label{ims}
 h_x[\chi_{\rm in}Z]+h_x[\chi_{\rm out}Z]=h_x[Z]+\frac12\int\big(|\nabla\chi_{\rm in}|^2+|\nabla\chi_{\rm out}|^2\big)\|Z(x)\|^2\dd x ,
\end{equation}
and since both terms on the left are nonnegative and $h_x\geq1$, it extends to $D(h_x^{1/2})$. For (i), take $\chi_{\rm in}$ compactly supported and equal to one near $\supp\zeta$ (e.g.\ $\chi_{\rm in}=\cos\vartheta$, $\chi_{\rm out}=\sin\vartheta$). On core vectors \eqref{eq:local-b} with $\eps=1/4$ gives $\tfrac14\|\nabla_x(\chi_{\rm in}Z)\|_2^2\leq h_x[\chi_{\rm in}Z]+C\|\chi_{\rm in}Z\|_2^2\leq C'h_x[Z]$, which extends to the form domain; $C'$ depends on the cutoffs, $\|b\|_{L^2(\supp\chi_{\rm in})}$ and $c_b$.

\emph{All positions.} The form $\mathfrak s$ is closed, as a sum of closed nonnegative forms, and on test functions it is the shifted form of $T+W+\sum_ib(x_i)$, the interaction being finite by \eqref{eq:Hardy}. For the core property, let in free space $\chi_R$ be a cutoff with $\chi_R=1$ on $B_R$, $\chi_R=0$ outside $B_{2R}$, and $\chi_R$, $\sqrt{1-\chi_R^2}$ smooth with gradients $O(1/R)$, and put $\Pi_R=\prod_i\chi_R(x_i)$ ($\Pi_R=1$ on the torus). In the $i$-th form the factors with $j\neq i$ are contractions commuting with $h_i$, so \eqref{ims} gives $h_i[\Pi_RZ]\leq h_i[Z]+CR^{-2}\|Z\|_2^2$, while the interaction can only decrease. Thus $\limsup_R\mathfrak s[\Pi_RZ]\leq\mathfrak s[Z]$, and since $\Pi_RZ\to Z$ in $L^2$, the convergence holds weakly and then strongly in the form space; the same holds for $\chi_R$ in one position with any $\mathfrak K$. A compactly supported element of the domain is in $H^1$ in all positions by \eqref{eq:H1}, and the approximants of Lemma~\ref{lem:approx}(iii) converge to it in each one-body form by \eqref{eq:local-b} and in the interaction, since $\|\sqrt WF\|_2^2\leq\|F\|_2\|WF\|_2\leq C\|F\|_2\|F\|_{H^1}$ by \eqref{eq:Hardy}. This proves (iii), and (iv) since the potentials in different positions were never compared.

\emph{Restriction to fermions.} For identical potentials, simultaneous permutations of positions and spins preserve $\mathfrak s$, so $\mathfrak s(\mathcal AZ,F)=\mathfrak s(Z,\mathcal AF)=\ip{\mathcal AS_{\mathfrak s}Z}F$ for $Z$ in the domain of the associated operator $S_{\mathfrak s}$, and $\mathcal A$ commutes with $S_{\mathfrak s}$, which is (v). Since $\mathcal A$ maps the core of test functions onto the fermionic test functions, the restriction of $\mathfrak s$ to fermions is the closure of the fermionic form, and its operator is the restriction of $S_{\mathfrak s}$, which is (vi).
\end{proof}

\begin{lemma}[Essential self-adjointness]\label{lem:esa}\label{rem:esa}
For every admissible $b$, test functions form an operator core for the Friedrichs extension of $T+W+\sum_ib(x_i)$, both on $L^2(M^N)$ and on the fermionic subspace. In particular $H(b)$ is essentially self-adjoint on fermionic test functions.
\end{lemma}

\begin{proof}
This is Simader's theorem \cite{Simader78} on semibounded Schr\"odinger operators whose potential has a nonnegative part in $L^2_\loc$ and a locally $\Delta$-bounded negative part, in the version of Braverman, Milatovic and Shubin for operators on bundles over complete manifolds \cite[Theorem~2.13]{BMS}. Local square integrability of $V_-$ alone would not suffice in dimension $3N\geq5$ (see the example in \cite[Appendix~D]{BMS}); the one-body structure of $V_-$ gives the local bound \eqref{eq:krone}. We check the hypotheses for $2(T+W+\sum_ib(x_i))=-\Delta+V$ on $L^2(M^N;(\C^2)^{\otimes N})$, where $M^N$ is complete and the principal symbol is scalar. Write $V=V_++V_-$ with $V_+=2W+2\sum_ib_+(x_i)\geq0$ and $V_-=-2\sum_ib_-(x_i)\leq0$; both are in $L^2_\loc(M^N)$, since $b\in L^2_\loc(M)$ and $|z|^{-1}\in L^2_\loc(\R^3)$. For $b_0\in L^2(M)$ with compact support and $3/2<\alpha<2$, Cauchy--Schwarz in the Fourier integral or series (so that $H^\alpha\subset L^\infty$ in three dimensions) and $(1+|p|^2)^{\alpha/2}\leq\eps|p|^2+C_\eps$ give
\begin{equation}\label{eq:krone}
 \|b_0(x_i)F\|_2\leq C_\alpha\|b_0\|_2\|F\|_{H^\alpha_{x_i}(L^2_{\rm rest})}\leq C_\alpha\|b_0\|_2\big(\eps\|\Delta_{x_i}F\|_2+C_\eps\|F\|_2\big).
\end{equation}
Applied to $b_0=b_-\one_{K_i}$, with $K_i$ the projections of a compact $K\subset M^N$, and with $\|\Delta_{x_i}F\|_2\leq\|\Delta F\|_2$, this is the local relative bound of \cite[Assumption~A]{BMS}, with any constant $a_K>0$. Assumption~B there (the maximal domains of $-\Delta+V$ and $-\Delta+V_+$ lie in $H^1_\loc$) then holds by \cite[Theorem~2.3(ii)]{BMS}, and the operator is bounded below on test functions by \eqref{eq:admissible} and $W\geq0$. (The semibound is needed on all test functions, without symmetry: there $T+\sum_ib(x_i)\geq-NC$ by \eqref{eq:admissible} in each position and Fubini's theorem.) Hence the operator is essentially self-adjoint on test functions without symmetry, and its closure is the Friedrichs extension. By Lemma~\ref{lem:forms}(v)--(vi), the fermionic Friedrichs extension is the part of this operator on fermions; applying the antisymmetric projection $\mathcal A$, which commutes with the operator on test functions, to a graph-norm approximating sequence gives the fermionic statement.
\end{proof}

\subsection{Comparison at fixed density}\label{sec:fixedcomparison}

\begin{lemma}[The contribution fixed by the marginal]\label{lem:defect}
Let $Z\in L^2(M;\mathfrak K)$ be locally $H^1$, and let $m_Z(x)=\|Z(x)\|$. Then, as an equality in $[0,\infty]$,
\begin{equation}\label{eq:defect}
 h_x[Z]=h[m_Z]+\frac12\int J_Z(x)\dd x,\qquad J_Z=\|\nabla_xZ\|^2-|\nabla m_Z|^2\geq0 .
\end{equation}
In particular, $h_x[Z]<\infty$ if and only if $h[m_Z]<\infty$ and $\int J_Z<\infty$.
\end{lemma}

\begin{proof}
$J_Z\geq0$ by \eqref{eq:lengthcost}. For a real $\eta\in C_c^\infty(M)$, $\eta Z$ and $\eta m_Z$ are in the form domains by Lemma~\ref{lem:forms}(ii), and the integral formulas give $h_x[\eta Z]=h[\eta m_Z]+\frac12\int\eta^2J_Z\dd x$, since the potential terms and the terms containing $|\nabla\eta|^2$ agree, and so do the cross terms, because $\operatorname{Re}\ip Z{\nabla_xZ}=m_Z\nabla m_Z$ by Lemma~\ref{lem:length}. Now take $\eta=\chi_R$ as in the proof of Lemma~\ref{lem:forms} (or $\eta=1$ on the torus). For every $f\in L^2$, $h[\chi_Rf]\to h[f]$ in $[0,\infty]$, by the proof of Lemma~\ref{lem:forms}(iii) if $h[f]<\infty$, and otherwise by lower semicontinuity of the closed form $h$. Finally $\int\chi_R^2J_Z\to\int J_Z$ by Fatou's lemma, since $\chi_R^2\leq1$.
\end{proof}

\begin{corollary}[External energy at fixed density]\label{cor:fixedenergy}
Let $\rho=Ng^2$ with $g\geq0$, $g\in H^1(M)$, $\|g\|_2=1$, let $b$ be admissible, and let $h$ and $c_b$ be as above.
\begin{enumerate}
\item[(a)] If $h[g]<\infty$, then every normalized fermionic family of density $\rho$ and finite kinetic energy lies in the form domain of $H(b)$, and its energy equals its internal energy $\ip\Psi{(T+W)\Psi}$ plus
\begin{equation}\label{eq:const}
 N\Big(h[g]-c_b-\frac12\|\nabla g\|_2^2\Big).
\end{equation}
\item[(b)] Suppose that $b$ represents $\rho$, that is, $H(b)$ has a ground-state ensemble of density $\rho$. Then $h[g]<\infty$, every ground-state family of density $\rho$ has finite kinetic energy, and the ground-state ensembles of density $\rho$ are exactly the minimizers of $\FL(\rho)$.
\end{enumerate}
\end{corollary}

Given (a), part~(b) is the first step of the Hohenberg--Kohn argument \cite{HK} in Lieb's formulation \cite{Lieb}; see also \cite{GarrigueU,PTCRL}. When $\int|b|\rho<\infty$, (a) amounts to subtracting $\int b\rho$. What we add is (a) for merely admissible $b$, where $\int|b|\rho$ may be infinite and the difference between energy and internal energy is not an integral, together with the finiteness statements in (b); Theorem~\ref{thm:distribution} extends this to distributions.

\begin{proof}
(a) Let $\Psi$ be such a family. In each position $x_i$, $m_\Psi=g$ and $\int J_\Psi\leq\|\nabla_i\Psi\|_2^2<\infty$, so Lemma~\ref{lem:defect} gives $h_i[\Psi]=h[g]+\frac12\int J_\Psi<\infty$. The interaction is finite by \eqref{eq:Hardy}, so $\Psi$ is in the form domain by Lemma~\ref{lem:forms}(iii) and (vi). Summing over $i$, using $\|\nabla_i\Psi\|_2^2=\int J_\Psi+\|\nabla g\|_2^2$ and subtracting the shift $Nc_b$ gives \eqref{eq:const}.

(b) A ground-state family $Z$ has a finite form value, since its members lie in the ground eigenspace and their squared norms sum to one. By Lemma~\ref{lem:forms} each $h_i[Z]$ is finite and $Z$ is locally $H^1$ in each position, so Lemma~\ref{lem:defect} with $m_Z=g$ gives $h[g]<\infty$ and $\int J_Z<\infty$, and $Z$ has finite kinetic energy. By (a), every family of density $\rho$ and finite kinetic energy has energy equal to its internal energy plus the same constant, and this energy is at least that of $Z$; hence the density matrix of $Z$ minimizes $\FL(\rho)$. Conversely, every other minimizer has the same energy as $Z$, the bottom of the spectrum, and is therefore supported in the ground eigenspace.
\end{proof}

\begin{proposition}[Pure ground states]\label{c1:purecriterion}\label{rem:singlet}
Assume \eqref{c1:hyp} and $g\in H^2_\loc$, and let $b$ be any admissible potential representing $\rho$, for instance $v$ of \eqref{eq:v}. Then $\rho$ is the density of a pure ground state of $H(b)$ if and only if $\FLL(\rho)=\FL(\rho)$. Equality holds for $N=1$ and $N=2$.
\end{proposition}

The criterion is known for regular potentials: Levy \cite{Levy82} used the ensemble search to exclude pure representatives, it is proved on graphs in \cite[Proposition~21]{Graphs} and discussed for the constrained searches in \cite[Section~VI]{PTCRL}, and for molecular potentials it follows from the results of Kvaal and Helgaker on minimizing densities \cite{KvaalHelgaker}. The proof below is the usual one; our contribution is the form-domain statement it rests on, Corollary~\ref{cor:fixedenergy}(a), and Theorem~\ref{thm:distribution} for distributions. Together with Proposition~\ref{prop:pure} and Corollary~\ref{c3:trapuniform} this proves Theorem~\ref{thm:pure}. For $N=2$ the singlet below is admissible only because no spin sector is prescribed (compare question~4 in Section~\ref{sec:limitations}).

\begin{proof}
Both infima are attained by Lemma~\ref{lem:support}, and $\FL\leq\FLL$. If $\FLL(\rho)=\FL(\rho)$, a minimizer of $\FLL(\rho)$ is a pure state minimizing $\FL(\rho)$, hence a ground state of $H(b)$ by Corollary~\ref{cor:fixedenergy}(b). Conversely, a pure ground state $\Psi$ of density $\rho$ minimizes $\FL(\rho)$ by Corollary~\ref{cor:fixedenergy}(b), so $\FL(\rho)=\ip\Psi{(T+W)\Psi}\geq\FLL(\rho)$.

For $N=1$, every state of density $\rho$ has kinetic energy at least $\frac12\|\nabla g\|_2^2$ by Lemma~\ref{lem:length}, with equality for $g$ times a unit spinor. For $N=2$, let $\Psi$ be a family minimizing $\FL(\rho)$ and $\psi=|\Psi|$ its pointwise norm over both spins and the family index. Exchanging $x_1,x_2$ together with the two spins maps $\Psi$ to $-\Psi$, and the norm runs over all spin pairs, so $\psi$ is symmetric. It has the same density and interaction energy as $\Psi$, and by Lemma~\ref{lem:length} no larger kinetic energy. The spin singlet $\chi_0=(\uparrow\downarrow-\downarrow\uparrow)/\sqrt2$ is normalized and antisymmetric, so $\psi\chi_0$ is a pure fermionic state with $|\psi\chi_0|=\psi$ and $|\nabla_i(\psi\chi_0)|=|\nabla_i\psi|$; it has the density, kinetic energy and interaction energy of $\psi$. Hence $\FLL(\rho)\leq\FL(\rho)$.
\end{proof}

\subsection{First variation, uniqueness and reconstruction}\label{sec:forcefull}

Throughout this subsection we assume condition (ii) of Theorem~\ref{thm:main}, so that $g\in H^2_\loc$, and fix a minimizer $\Gamma$ of $\FL(\rho)$ with a normalized family $\Psi$. By Corollary~\ref{cor:fixedenergy}(b), $\Psi$ is a ground-state family for \emph{every} admissible potential $b$ representing $\rho$, and by Section~\ref{sec:fried}, $v$ of \eqref{eq:v} is one of them. Moving all electrons along a common vector field changes the external energy only locally, so stationarity determines $\nabla b$, even when $\int|b|\rho=\infty$.

\paragraph{The transported states.}
Let $X$ be a real smooth vector field with compact support and $\tau_t(z)=z+tX(z)$. For $|t|\,\|\nabla X\|_\infty<1$, $\tau_t$ is a diffeomorphism of $M$ (on the periodic lift for the torus) with Jacobian $\gamma_t=\det D\tau_t>0$. The unitary transport in every position,
\[
 \Psi_t(\tau_t(x_1),\dots,\tau_t(x_N))=\Psi(R)\prod_{i=1}^N\gamma_t(x_i)^{-1/2},
\]
preserves antisymmetry, and $\Psi_t$ has density $\rho_t$, where $\rho_t(\tau_t(x))\gamma_t(x)=\rho(x)$; in particular $\rho_t=\rho$ outside $\supp X$. Let $I(t)=\ip{\Psi_t}{(T+W)\Psi_t}$ be the internal energy.

\begin{lemma}[Transport of a minimizer]\label{c1:transport}
Let $b$ be an admissible potential representing $\rho$. For small $|t|$, $\Psi_t$ is in the form domain of $H(b)$ and
\[
 \ip{\Psi_t}{H(b)\Psi_t}-\ip\Psi{H(b)\Psi}=I(t)-I(0)+\int b\,(\rho_t-\rho),
\]
where the last integral is absolutely convergent. Both terms on the right are differentiable at $t=0$, with
\[
 \frac{d}{dt}I(t)\Big|_{t=0}=D_\Gamma(X),\qquad \frac{d}{dt}\int b\,(\rho_t-\rho)\Big|_{t=0}=-\int b\,\Div(\rho X),
\]
where $D_\Gamma(X)$ is given by \eqref{eq:force}.
\end{lemma}

\begin{proof}
The derivative of $I$ is the differential virial theorem of Baltin \cite{Baltin} and Holas and March \cite{HM}; we only justify it for a minimizer. \emph{Kinetic energy.} After the change of variables, the $i$-th gradient of $\Psi_t$ becomes $D\tau_t(x_i)^{-T}(\nabla_i\Psi-\tfrac12\nabla\log\gamma_t(x_i)\,\Psi)$ (chain rule, extended from test functions by Lemma~\ref{lem:approx}(iii), the coefficients being uniformly bounded with their derivatives), so $\Psi_t\in H^1$. At $t=0$ the derivative of $D\tau_t^{-T}$ gives the first term of \eqref{eq:force}, and $\partial_t\log\gamma_t|_{t=0}=\Div X$ gives $-\frac14\int\nabla\rho\cdot\nabla\Div X$, that is, the second term; the uniform bounds justify differentiating under the integral.

\emph{Interaction.} For each pair, the $t$-derivative of $w(\tau_t(x)-\tau_t(y))$ is bounded by $C(1+w(x-y))$ uniformly for small $t$, because the velocity difference is bounded by $C|x-y|$ and the transported distance is comparable to the original one (on the torus we use nearest lifts near the diagonal). Since $W$ has finite expectation, dominated convergence gives the last term of \eqref{eq:force}.

\emph{External energy.} Let $g_t=\sqrt{\rho_t/N}$. Then $g_t-g\in H^1$ has support in $\supp X$, so $g_t-g\in D(h^{1/2})$ by Lemma~\ref{lem:forms}(ii); since $h[g]<\infty$ by Corollary~\ref{cor:fixedenergy}(b), also $h[g_t]<\infty$, and Corollary~\ref{cor:fixedenergy}(a) for $g_t$ shows that $\Psi_t$ is in the form domain, with energy $I(t)+N(h[g_t]-c_b-\frac12\|\nabla g_t\|_2^2)$. Choose $\chi_{\rm in}$ in \eqref{ims} with compact support and equal to one near $\supp X$. Then $\chi_{\rm out}g_t=\chi_{\rm out}g$, and $g_t=g$ where the gradients of the cutoffs do not vanish, so \eqref{ims} and the integral formula for compactly supported functions give
\[
 h[g_t]-h[g]=h[\chi_{\rm in}g_t]-h[\chi_{\rm in}g]=\frac12\big(\|\nabla g_t\|_2^2-\|\nabla g\|_2^2\big)+\frac1N\int b\,(\rho_t-\rho),
\]
the shift $c_b$ cancelling because $\int\rho_t=\int\rho$. This proves the energy identity. For the derivative, differentiating $\int\varphi(\tau_s(x))\rho(x)\dd x$ gives $\rho_t-\rho=-\int_0^t\Div(\rho_s\,(X\circ\tau_s^{-1}))\dd s$, with an integrand supported in $\supp X$ and continuous in $L^2$ at $s=0$, because $X\circ\tau_s^{-1}\to X$ in $C^1$ and $\rho_s=(\rho/\gamma_s)\circ\tau_s^{-1}\to\rho$ in $H^1_\loc$ (mollify $\rho$ and use the uniform change-of-variables bounds). Since $b\in L^2_\loc$, the derivative at $t=0$ is $-\int b\,\Div(\rho X)$.
\end{proof}

Since $\Psi_t$ is normalized and in the form domain, its energy is minimal at $t=0$; so for every admissible $b$ representing $\rho$ and every smooth compactly supported $X$,
\begin{equation}\label{eq:lowforce}
 D_\Gamma(X)=\int b\,\Div(\rho X).
\end{equation}

\paragraph{Uniqueness.}
Let $b$ be an admissible potential representing $\rho$. Subtracting \eqref{eq:lowforce} for $v$ from that for $b$ gives $\int(b-v)\Div(\rho X)=0$ for all smooth compactly supported $X$. The left side is continuous in the $H^1$ norm of $X$ on a fixed compact support, because $\Div(\rho X)=\rho\Div X+\nabla\rho\cdot X$ with $\rho\in L^\infty_\loc$, $\nabla\rho\in L^3_\loc$, $X\in L^6$ and $b-v\in L^2_\loc$. For a smooth compactly supported $Y$, the field $Y/\rho$ is in $H^1$ with compact support, so approximating it by smooth fields gives $\int(b-v)\Div Y=0$. Thus $\nabla(b-v)=0$, and since $M$ is connected, $b-v$ is constant. This proves the uniqueness assertion of Theorem~\ref{thm:main}; it uses only that $I$ is differentiable at $t=0$.

Uniqueness from positivity of the density, without unique continuation of the wave function, is known in other classes: for Kato-class potentials by Lammert \cite[Theorem~4.2]{LammertHK}, and for Laplace form-bounded potentials and general interactions by Carvalho Corso, who shows that it holds if and only if the density is positive quasi-everywhere \cite[Theorem~2.2]{CorsoHK}. Admissible potentials may grow or oscillate without bound at infinity, so the admissible class is contained in neither, and $\int|b|\rho$ may be infinite. What is new is uniqueness in this class and the transport argument, which also gives the reconstruction formula below.

\begin{remark}[The supporting functional is unique]\label{c1:ellunique}
Under \eqref{c1:hyp}, $\ell$ in Lemma~\ref{lem:support} is unique. Indeed, every $\ell$ satisfying \eqref{eq:support} yields, through Lemma~\ref{lem:q} and Section~\ref{sec:fried}, a potential $v_\ell=\Delta g/(2g)+q_\ell$ representing $\rho$: in $L^2_\loc$ by Proposition~\ref{prop:critical} if $\rho\in H^2_\loc$, and in general a distribution whose fermionic form is closable by Lemmas~\ref{c3:lem:closable} and~\ref{lem:fermclosure} (this is the existence proof of Theorem~\ref{thm:continuous}). By uniqueness (above, respectively Theorem~\ref{thm:continuous}, whose proof in Section~\ref{sec:lowerunique} does not use this remark), $q_\ell-q_{\ell'}$ is constant, and the constant vanishes because $\int q_\ell\dd\mu=\ell(1)=-\mathcal F(1)/N$. Consequently the relative functional $\mathcal F$ is G\^ateaux differentiable at $1$ along $\mathcal X$. The linear functionals dominated by the sublinear $p$ of the proof of Lemma~\ref{lem:support} are exactly the $-N\ell$ with $\ell$ as in \eqref{eq:support}, and for each $\phi$ the Hahn--Banach theorem gives one with value $p(\phi)$ at $\phi$, so $p=-N\ell$ is linear. By subadditivity, $\mathcal F(\phi+c)-c\mathcal F(1)$ decreases to $p(\phi)$ as $c\to+\infty$, so with $s=1/c$ and homogeneity, $p(\phi)=\lim_{s\downarrow0}s^{-1}(\mathcal F(1+s\phi)-\mathcal F(1))$. For the physical functional, Lammert \cite{LammertDiff} showed that at strictly positive $V$-representable densities in $H^2$ with an $H^2$ ground state the directional derivatives of $\FL$ are given by $-v$.
\end{remark}

\paragraph{Reconstruction.}
We now prove Corollary~\ref{cor:recover}. On a fixed compact support, write the second term of \eqref{eq:force} as $-\frac14\int\nabla\rho\cdot\nabla\Div X$. The first term pairs $\nabla X$ with a locally square integrable tensor, since in each position $x=x_i$ the product rule and $\|U(x,\cdot)\|=1$ give $\|\nabla_i\Psi(x,\cdot)\|_{L^2(dY)}\leq|\nabla g(x)|+g(x)\,\|\nabla_iU(x,\cdot)\|_{L^2(\mu^{N-1})}\in L^4_\loc(dx)$ by Proposition~\ref{prop:critical}. In the interaction term, $|\nabla w|\leq C(1+w^2)$ and \eqref{eq:Hardy} give a bound $C_\Psi\|X\|_\infty$. Hence $D_\Gamma$, with its second term integrated by parts, extends continuously to compactly supported $X\in H^2$ ($H^2\subset L^\infty$ in three dimensions), and so does \eqref{eq:lowforce}, whose right side is even $H^1$-continuous. For smooth compactly supported $Y$, $Y/\rho$ is such a field, since $\rho$ is locally bounded below, $\rho\in H^2_\loc$ and $|\nabla\rho|^2\in L^2_\loc$. With $X=Y/\rho$ and $b=v$, \eqref{eq:lowforce} becomes $\int v\,\Div Y=D_\Gamma(Y/\rho)$, which is \eqref{eq:inverse}, the weak form of the force balance of Baltin \cite{Baltin} and Holas and March \cite{HM}. Finally, the field $X_\eps$ of Corollary~\ref{cor:recover} has $\rho X_\eps$ smooth with compact support and $\Div(\rho X_\eps)=\eta_\eps(\cdot-x)-\eta_\eps(\cdot-y)$, so \eqref{eq:inverse} gives $\int v\,(\eta_\eps(\cdot-x)-\eta_\eps(\cdot-y))=D_\Gamma(X_\eps)$, and at Lebesgue points $x,y$ of $v$ the left side converges to $v(x)-v(y)$, which proves \eqref{eq:point}.

\section{Local regularity without a spectral gap}\label{sec:regularity}

We prove that the one-particle density of every ground-state ensemble is in $H^2_\loc$ and that, where it is positive, it is exactly as regular as the potential (Proposition~\ref{prop:analytic}). Section~\ref{sec:heat} collects elliptic estimates with an operator-valued potential, used in Sections~\ref{exterior} and~\ref{sec:lowerreg}.

The forward direction, part~(b) below, is known for Coulomb molecules: analyticity of the density away from the nuclei is due to Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite{FHHS}, with a short proof by Jecko \cite{Jecko} that covers every eigenfunction; see also \cite{Jecko22} for all reduced densities and Hearnshaw and Sobolev \cite{HearnshawSobolev} for the one-particle density matrix. The new statement is the reverse direction, part~(a). Both are proved by differentiating in a parameter $t\in\R^3$ that translates every electron near a point $x_0$ by $t$ and leaves the others fixed, $x\mapsto x+\theta(x)t$. This localized common translation is the distortion of Hunziker \cite{Hunziker} and of Klein, Martinez, Seiler and Wang \cite{KMSW}, in the form used by Jecko \cite[Sect.~2, Eq.~(2.3)]{Jecko}; the time-dependent work \cite{LLO} uses instead a global translation of all electrons. Regularity by differentiation in such a parameter is Angenent's trick \cite{Angenent,Shao}. Part~(a) needs three further ingredients, which are new: the change of the potential is an independent unknown in $L^2$ of a small ball, recovered from the density by the implicit function theorem; a penalty on the configurations with no electron near $x_0$ makes the Hamiltonian invertible without a spectral gap or nondegeneracy, where in one dimension Carvalho Corso and Laestadius \cite{CL} needed a gap; and the linearization of the density in the potential is multiplication by $p$ up to a pair-density term and a divergence term that are small on small balls. Part~(a) concerns regularity in the space variable, not regularity of the map $\rho\mapsto v$, which is real analytic in one dimension \cite{CL} and, on the positive nondegenerate branch on the cubic torus, by the AI-generated FormalChem-PDE release \cite[Theorem~8B(3b--c)]{FormalChem}.

\paragraph{Families.} We write a ground-state ensemble as $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$ with orthogonal ground vectors, $\sum_k\|\Psi_k\|^2=1$, and regard the family $\Psi=(\Psi_k)_k$ as one vector in a direct sum of $N$-particle spaces; operators act componentwise, and norms and inner products include the sums over $k$ and over all spins. A \emph{test family} has finitely many nonzero members, each smooth and compactly supported. A family is fermionic if each member is antisymmetric, and $\mathcal H_{\rm f}$ denotes the space of fermionic families.

\begin{proposition}\label{prop:analytic}
Let $v\in L^2_\loc(M)$ be admissible, and let $\Psi$ be a family representing a ground-state ensemble of $H(v)$. The one-particle probability $p(x)=\|\Psi(x,\cdot)\|^2$ $(=\rho_\Gamma(x)/N)$ belongs to $H^2_\loc(M)$. Moreover, on every open set $\Omega\subset M$:
\begin{enumerate}
\item[(a)] if $p>0$ on $\Omega$, then $p\in C^\infty(\Omega)$ implies $v\in C^\infty(\Omega)$, and real analyticity of $p$ on $\Omega$ implies real analyticity of $v$ on $\Omega$;
\item[(b)] if $v$ is smooth, respectively real analytic, on $\Omega$, then so is $p$, also at its zeros.
\end{enumerate}
\end{proposition}

Part~(b) is the theorem of Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite{FHHS}, in the form proved by Jecko \cite[Theorem~1.1, the remarks after it, and Sect.~2]{Jecko}, localized to $\Omega$. Jecko treats eigenfunctions in $H^2(\R^{3N})$ of Coulomb Hamiltonians at any eigenvalue, and remarks that a suitable analytic external potential may be added. Here $v$ is only in $L^2_\loc$ off $\Omega$, so ground states need not lie in $H^2$, and we allow the torus and ensembles; with the operators built for (a) the proof takes a few lines.

\paragraph{The shifted operator.} Let $E$ be the fermionic ground energy and $\bar v=v-E/N$, so that $H(\bar v)=H(v)-E$. Let $\bar H_{\rm d}$ be the Friedrichs operator of $H(\bar v)$ on families of \emph{distinguishable} particles (spin and family indices included), and $\bar H$ its part on $\mathcal H_{\rm f}$. By Lemma~\ref{lem:forms}(v)--(vi), $\bar H$ is the fermionic Friedrichs operator of $H(v)-E$, so $\bar H\geq0$, $\bar H\Psi=0$, and
\[
 \mathcal D:=D(\bar H)=D(\bar H_{\rm d})\cap\mathcal H_{\rm f},\qquad
 \bar H_{\rm d}Z=\bar HZ\quad(Z\in \mathcal D),\qquad
 \|Z\|_{\mathcal D}=\|Z\|+\|\bar HZ\|.
\]
The operator $\bar H_{\rm d}$ itself is only bounded below. Fermionic test families are dense in $\mathcal D$, by truncating the family and Lemma~\ref{lem:esa}.

\subsection{Local operator control}

The following lemma does not use antisymmetry. We state it for an arbitrary number of positions, so that it also applies to $N-1$ electrons without symmetry constraint (Section~\ref{sec:lowerreg}) and to other couplings and potentials.

\begin{lemma}[Local $H^2$ bound]\label{lem:graph}
Let $N\geq1$, $\lambda\geq0$, let $v$ be admissible, let $\mathfrak K_0$ be a separable Hilbert space of passive variables (spins, a family index), and let $\widetilde H$ be the Friedrichs operator of $T+W+\sum_{i=1}^Nv(x_i)$ on $L^2(M^N;\mathfrak K_0)$ without symmetry constraint, as in Lemma~\ref{lem:forms}(iii). Put $\|Z\|_{\widetilde H}=\|Z\|+\|\widetilde HZ\|$. Single out a position $x=x_j$, and let $L^2_Y$ be the $L^2$ space of the other positions $Y$ tensored with $\mathfrak K_0$. For every $\zeta\in C_c^\infty(M)$ and all $Z\in D(\widetilde H)$,
\begin{equation}\label{eq:graph}
 \|\zeta(x)Z\|_{H^2_x(L^2_Y)}\leq C_\zeta\|Z\|_{\widetilde H} .
\end{equation}
On a relatively compact ball $B$, the continuous representative $x\mapsto Z(x)\in L^2_Y$ satisfies
\begin{equation}\label{eq:emb}
 \sup_{x\in B}\|Z(x)\|+
 \|\nabla_x Z\|_{L^6_x(B;L^2_Y)}\leq C_B\|Z\|_{\widetilde H} ,
\end{equation}
and $\mathcal R(Z)(x)=\|Z(x)\|^2$ is a continuous quadratic map $D(\widetilde H)\to H^2(B)$. The constants depend on $\zeta$ or $B$, $M$, $N$, $\lambda$ and $v$, but not on $\mathfrak K_0$.
\end{lemma}

In this section we use the lemma with $\bar v$ in place of $v$ and $\mathfrak K_0$ the space of spin and family indices, so that $\widetilde H=\bar H_{\rm d}$ and $\|Z\|_{\widetilde H}=\|Z\|_{\mathcal D}$ for $Z\in\mathcal D$.

\begin{proof}
\idea As in Jecko's proof \cite[Eq.~(1.5)]{Jecko}, we regard the eigenvalue equation as an equation in the single position $x$ with operator-valued coefficients. The vector $\zeta Z$ solves $(-\frac12\Delta_x+H_Y+\text{local terms})\zeta Z=$ $L^2$ data, where the spectator operator $H_Y$ commutes with $\Delta_x$. The domain of $-\frac12\Delta_x+H_Y$ is $H^2_x(L^2_Y)\cap L^2_x(D(H_Y))$, and the local terms are small perturbations by Kato--Rellich. Jecko and Klein et al.\ \cite{KMSW} can use the global $H^2$ regularity of Coulomb eigenfunctions instead; for admissible $v$ this is not available, and the lemma replaces it.

\emph{Step 1: a localized operator.} We may take $j=1$ and $\zeta$ real. Choose $s\geq1$ with $h=-\frac12\Delta+v+s\geq1$. The form $\mathfrak q$ of $\widetilde H+Ns\geq N$ is given by Lemma~\ref{lem:forms}(iii), and for $Z\in D(\widetilde H)$,
\begin{equation}\label{eq:graph-to-form}
 \mathfrak q[Z]=\sum_{i=1}^N h_i[Z]+\|\sqrt W Z\|^2=\ip{Z}{(\widetilde H+Ns)Z}
   \leq (Ns+1)\|Z\|_{\widetilde H}^2 .
\end{equation}
Take a real $\chi\in C_c^\infty(M)$ equal to one near $\supp\zeta$; then $v_0=\chi v$ is square integrable with compact support, hence admissible by \eqref{eq:local-b}. Let $H_Y$ be the Friedrichs operator on $L^2_Y$ of the positions $Y$, with the field $v$ in each of them and their mutual repulsions, but without their interaction with $x$ ($H_Y=0$ if $N=1$). With $c_N=(N-1)s+1$ we have $H_Y+c_N\geq1$. The two summands of
\[
 Q=-\tfrac12\Delta_x+(H_Y+c_N)
\]
act on different factors, commute and are nonnegative, so the joint spectral theorem gives
\[
 D(Q)=H^2_x(L^2_Y)\cap L^2_x(D(H_Y)),\quad
 D(Q^{1/2})=H^1_x(L^2_Y)\cap L^2_x\big(D((H_Y+c_N)^{1/2})\big),
\]
and $\frac12\|\Delta_xF\|+\|(H_Y+c_N)F\|\leq2\|QF\|$ for $F\in D(Q)$. Let $V_x=\lambda\sum_{j=2}^N w(x-x_j)$ ($V_x=0$ if $N=1$). Hardy's inequality \eqref{eq:Hardy} in $x$ at fixed spectator positions gives $\|V_xF\|\le C(\|\nabla_x F\|+\|F\|)$, and $\|\nabla_x F\|^2\le\|F\|\|\Delta_x F\|\leq2\|F\|\|QF\|$. With Young's inequality and \eqref{eq:krone} for $v_0$, for every $\eps>0$,
\begin{equation}\label{eq:small-graph}
 \|v_0 F\|+\|V_x F\|\le\eps\|Q F\|+C_\eps\|F\|
 \qquad(F\in D(Q)),
\end{equation}
with $C_\eps$ depending only on $\eps,M,\|v_0\|_2,N,\lambda$. By the Kato--Rellich theorem,
\[
 \bar H_\chi:=Q+v_0(x)+V_x-c_N,\qquad D(\bar H_\chi)=D(Q),
\]
is self-adjoint, and it is the Friedrichs operator with the field $v_0$ in the position $x$ and $v$ in the others: by Lemma~\ref{lem:forms}(iv), \eqref{eq:local-b} and Hardy's inequality the form domain of the latter is $D(Q^{1/2})$, and for $F\in D(Q)$ its form is the $L^2$ pairing with $\bar H_\chi F$; so it extends $\bar H_\chi$, and two self-adjoint operators one of which extends the other coincide.

\emph{Step 2: localization.} For a test function $Z$ (a finite sum of smooth compactly supported functions times vectors of $\mathfrak K_0$), $\zeta Z$ is again one, and since $v_0=v$ near $\supp\zeta$, the product rule gives
\begin{equation}\label{eq:cutoff-equation}
 \zeta Z\in D(\bar H_\chi),\qquad
 \bar H_\chi(\zeta Z)=\zeta \widetilde HZ-\nabla\zeta\cdot\nabla_x Z
                       -\tfrac12(\Delta\zeta)Z .
\end{equation}
By \eqref{eq:H1} and \eqref{eq:graph-to-form}, $\|\chi Z\|_{H^1_x(L^2_Y)}\leq C\|Z\|_{\widetilde H}$, so the right side of \eqref{eq:cutoff-equation} has norm at most $C(\|\zeta\|_{C^2})\|Z\|_{\widetilde H}$. Test functions form an operator core of $\widetilde H$ (Lemma~\ref{lem:esa}, with the passive variables carried along by tensoring with the identity as in Lemma~\ref{lem:forms}), so \eqref{eq:cutoff-equation} extends to all $Z\in D(\widetilde H)$ because $\bar H_\chi$ is closed. For $F\in D(\bar H_\chi)$, \eqref{eq:small-graph} with $\eps=1/2$ gives $\|QF\|\leq2\|(\bar H_\chi+c_N)F\|+C\|F\|$, hence, with $\|F\|_{H^2_x(L^2_Y)}=\|(1-\Delta_x)F\|$,
\[
 \|F\|_{H^2_x(L^2_Y)}\leq \|F\|+2\|QF\|\leq 4\|\bar H_\chi F\|+C\|F\| .
\]
Applied to $F=\zeta Z$, this and \eqref{eq:cutoff-equation} prove \eqref{eq:graph}. Besides $N,\lambda,M$, the constant depends only on the cutoffs, $s$, $\|v_0\|_2$ and the constant in \eqref{eq:H1}.

\emph{Step 3: continuity and the marginal.} Take $\zeta=1$ near $\overline B$. Since $H^2_x(L^2_Y)$ embeds into bounded continuous functions, Sobolev's embedding applied to $\nabla_x(\zeta Z)$ gives \eqref{eq:emb}. The fiber pairing $(F,G)\mapsto\ip{F(x)}{G(x)}$ maps $H^2_x(L^2_Y)\times H^2_x(L^2_Y)$ continuously into $H^2(M)$: for smooth functions with values in a finite-dimensional subspace, differentiate twice and bound the products by $L^2\cdot L^\infty$ (two derivatives on one factor) and by $L^4\cdot L^4$ (one on each, by Sobolev and interpolation); such functions are dense by Lemma~\ref{lem:approx}(iii). Apply this to $\zeta Z$ and restrict to $B$.
\end{proof}

\subsection{An equation with the local potential as only unknown}

Fix $x_0\in\Omega$ and a relatively compact coordinate ball $B\ni x_0$ with $\overline B\subset\Omega$. Let $D$ be a ball centered at $x_0$ with $\overline D\subset B$, to be shrunk before any deformation is chosen. Let $\Omega_D$ be the set of configurations with at least one electron in $D$ and $\Pi=1-\one_{\Omega_D}$; both multiplications preserve $\mathcal H_{\rm f}$. The kernel of $\bar H$ may be degenerate, even at the threshold of the essential spectrum, but $\bar H+1$ is invertible, and we can replace $1$ by $\Pi$. Indeed, by antisymmetry and \eqref{eq:emb},
\begin{equation}\label{eq:penalty}
 \|\one_{\Omega_D}Z\|\leq
 \Big(N\int_D\|Z(x)\|^2\,dx\Big)^{1/2}\leq C_B\sqrt{N|D|}\,\|Z\|_{\mathcal D} ,
\end{equation}
and $\|(\bar H+1)^{-1}\|_{\mathcal H_{\rm f}\to \mathcal D}\leq2$. Hence $\bar H+\Pi=\big(I-\one_{\Omega_D}(\bar H+1)^{-1}\big)(\bar H+1)$ has an inverse $\mathcal H_{\rm f}\to \mathcal D$ of norm at most four once $2C_B\sqrt{N|D|}\leq1/2$. A change of coordinates supported in $D$ leaves $\Pi\Psi$ unchanged.

\paragraph{The deformation.} Let $\theta$ be a real smooth function supported in $D$ and equal to one near $x_0$ (on a torus, its periodic lift). For $t\in\R^3$ near zero put
\[
 F_t(x)=x+\theta(x)t,\qquad j_t=\det F_t',\qquad
 S_t Z(x_1,\dots,x_N)=\prod_{i=1}^N j_t(x_i)^{1/2}\,
             Z(F_t(x_1),\ldots,F_t(x_N)).
\]
For $\|\nabla\theta\|_\infty |t|<1/2$, $F_t$ is a bi-Lipschitz diffeomorphism (invert $x=y-\theta(x)t$ by contraction), equal to the identity off $D$, mapping $D$ onto itself, with Jacobians bounded above and below uniformly in $t$. The operators $S_t$ are unitary and preserve antisymmetry. The increment $b_t=v\circ F_t-v=\bar v\circ F_t-\bar v$ vanishes off $D$, and $\|b_t\|_{L^2(D)}\to0$ as $t\to0$: approximate $v$ in $L^2(D)$ by smooth $v_n$, use $\|(v_n-v)\circ F_t\|_{L^2(D)}\leq C\|v_n-v\|_{L^2(D)}$ and the uniform convergence $v_n\circ F_t\to v_n$.

\paragraph{A composition rule.} Let $K$ be a compact subset of a coordinate chart, $X$ a $C^2$ map on $K$ with values in $M$, and $\Theta$ a real $C^2$ function on $K$. If $f$ is smooth, respectively real analytic, near $X(K)$, then $t\mapsto f(X+\Theta t)$ is smooth, respectively real analytic, near $t=0$ with values in $C^2(K)$; for analytic $f$ the Cauchy estimates $|\partial^\alpha f|\le CA^{|\alpha|}|\alpha|!$ near $X(K)$ make the Taylor series in $t$ converge in $C^2(K)$; compare the proof of \cite[Lemma~2.1]{Jecko}, which uses such estimates for $|\cdot|^{-1}$ \cite[Eq.~(2.18)]{Jecko}. With values in the supremum norm, bounded $\Theta$ suffices. On a torus one uses local lifts.

\paragraph{The change of the internal operator.} With $T$ and $W$ as in \eqref{eq:H}, define on test families
\[
 \mathcal B(t)=S_t(T+W)S_t^{-1}-(T+W).
\]
We claim that $t\mapsto \mathcal B(t)$ extends to a real analytic map into $\mathcal L(\mathcal D,\mathcal H_{\rm f})$ near $t=0$ with $\mathcal B(0)=0$. This is the computation of Klein, Martinez, Seiler and Wang \cite{KMSW}, who obtain smoothness, and of Jecko \cite[Eqs.~(2.11)--(2.15) and Lemma~2.1]{Jecko}, who obtains analyticity with values in operators from $H^2$ (kinetic part) or $H^1$ (Coulomb part) to $L^2$; we only indicate the two changes, namely that the bounds are taken in the graph norm of $\mathcal D$, through Lemma~\ref{lem:graph}, and that on the torus the kernel $w$ is not homogeneous.

\emph{Kinetic part.} In each moved coordinate,
\[
 S_t(-\tfrac12\Delta)S_t^{-1}=-\tfrac12 j_t^{-1/2}\Div\big(j_t(F_t')^{-1}(F_t')^{-T}\nabla(j_t^{-1/2}\,\cdot\,)\big).
\]
Since $F_t'$ is affine and $j_t$ polynomial in $t$, its coefficients minus those of $-\frac12\Delta$ are analytic in $t$ with values in $C^0$, supported in $D$ and zero at $t=0$, and by \eqref{eq:graph} this part of $\mathcal B(t)$ is analytic into $\mathcal L(\mathcal D,L^2)$.

\emph{Pair part.} For positions $x,y$ at distance $r>0$ put $\Theta=\theta(x)-\theta(y)$ and $\kappa=\Theta/r$, so that $|\kappa|\le\|\nabla\theta\|_\infty$, and $\Theta=0$ if neither position is in $D$. In free space put $z=x-y$; on the torus, let $z$ be the shortest lift of $x-y$ near the pole. With $\omega=z/r$,
\begin{equation}\label{eq:pairseries}
 \frac1{|z+\Theta t|}-\frac1r
 =\frac1r\left[(1+2\kappa\,\omega\cdot t+\kappa^2|t|^2)^{-1/2}-1\right],
\end{equation}
and the bracket is analytic in $t$ with values in $L^\infty$ of the two positions, every term vanishing unless $x\in D$ or $y\in D$. Since $r^{-1}\leq w(x-y)+C_M$, \eqref{eq:Hardy} in $x$ at fixed $y$, \eqref{eq:H1} and \eqref{eq:graph-to-form} give $\|\one_D(x)r^{-1}Z\|\le C_B\|Z\|_{\mathcal D}$, and likewise with $x$ and $y$ interchanged; since a bounded factor supported where $x\in D$ or $y\in D$ is dominated by $\one_D(x)+\one_D(y)$, \eqref{eq:pairseries} is analytic in $\mathcal L(\mathcal D,L^2)$. On the torus choose $r_0>0$ with $4r_0$ below the injectivity radius, so that $w(z)=|z|^{-1}+w_{\rm reg}(z)$ with $w_{\rm reg}$ real analytic for $|z|<4r_0$, and take $2\|\theta\|_\infty|t|<r_0$; for $r<2r_0$ use \eqref{eq:pairseries} and the composition rule for $w_{\rm reg}$, and for $r\ge2r_0$ the composition rule for $w$. The bounds give the continuous extension from test families to $\mathcal D$, which preserves fermions because the same map acts in every position.

\paragraph{Elimination of the state.} For real $b\in L^2(D)$, extended by zero, put $\widehat b=\sum_{i=1}^N b(x_i)$; by \eqref{eq:emb}, $\|\widehat b Z\|\leq N C_B\|b\|_{L^2(D)}\|Z\|_{\mathcal D}$. Factoring
\[
 \bar H+\Pi+\mathcal B(t)+\widehat b=\big(I+(\mathcal B(t)+\widehat b)(\bar H+\Pi)^{-1}\big)(\bar H+\Pi),
\]
a Neumann series and the analyticity of inversion give a real analytic map from a neighborhood of $(0,0)$ in $\R^3\times L^2(D;\R)$ into $\mathcal D$,
\begin{equation}\label{eq:eliminate}
 \Psi_{t,b}=(\bar H+\Pi+\mathcal B(t)+\widehat b)^{-1}\Pi\Psi ,
\end{equation}
with $\Psi_{0,0}=\Psi$ since $(\bar H+\Pi)\Psi=\Pi\Psi$.

\begin{lemma}\label{lem:true}
If $t\in\R^3$ is so small that $(t,b_t)$ lies in the neighborhood where \eqref{eq:eliminate} is defined, then $\Psi_{t,b_t}=S_t\Psi$.
\end{lemma}

\begin{proof}
First, $S_t\Pi=\Pi S_t=\Pi$, because $F_t(x_i)\in D$ if and only if $x_i\in D$, and $F_t(x_i)=x_i$, $j_t(x_i)=1$ off $D$. On fermionic test families, the change of variables gives
\begin{equation}\label{eq:pull-form}
 S_t(\bar H+\Pi)S_t^{-1} Z=(\bar H+\Pi+\mathcal B(t)+\widehat b_t)Z ,
\end{equation}
since the external field becomes multiplication by $\bar v\circ F_t=\bar v+b_t$. The left operator, with domain $S_t\mathcal D$, is closed, and along test families converging in $\mathcal D$ the right sides converge in $L^2$, so it extends the right one. Since it is injective and the right one is onto $\mathcal H_{\rm f}$ by the Neumann series, the two coincide. Since $S_t^{-1}\Pi=\Pi$,
\[
 \Psi_{t,b_t}=S_t(\bar H+\Pi)^{-1}S_t^{-1}\Pi\Psi
            =S_t(\bar H+\Pi)^{-1}\Pi\Psi=S_t\Psi .
\qedhere\]
\end{proof}

\subsection{The derivative is multiplication up to a small error}

Put $p_t=j_t\,(p\circ F_t)$; a change of variables in the spectator coordinates gives $\mathcal R(S_t\Psi)=p_t$. For part (a), assume that $p>0$ on $\Omega$ and that $p$ is smooth or real analytic there. By the composition rule with $X(x)=x$ and $\Theta=\theta$, the map $t\mapsto p_t$ has the same regularity with values in $C^2(\overline D)\subset H^2(D)$. By Lemma~\ref{lem:true}, $b_t$ solves
\begin{equation}\label{eq:G}
 G(t,b):=\tfrac14\Delta\big(\mathcal R(\Psi_{t,b})-p_t\big)\big|_D=0
                      \qquad\text{in }L^2(D;\R).
\end{equation}
This equation is weaker than the density constraint and needs no boundary data: we only use that $b_t$ solves it and that its solutions near $(0,0)$ are unique. The map $G$ is real analytic (smooth, if $p$ is only smooth) near $(0,0)$, as a composition of \eqref{eq:eliminate}, the quadratic map $\mathcal R:\mathcal D\to H^2(B)$ of Lemma~\ref{lem:graph}, $t\mapsto p_t$ and $\Delta:H^2(D)\to L^2(D)$.

Since the derivative of $\mathcal R$ at $\Psi$ in the direction $Z$ is $2\operatorname{Re}\ip{\Psi(x)}{Z(x)}$, $D_bG(0,0)f=\frac12\Delta_x\operatorname{Re}\ip{\Psi(x)}{Z(x)}$ with
\[
 Z=D_b\Psi_{0,0}f=-(\bar H+\Pi)^{-1}\widehat f\,\Psi,\qquad
 \|Z\|_{\mathcal D}\leq 4NC_B\|f\|_{L^2(D)},
\]
for $f\in L^2(D;\R)$ extended by zero, uniformly as $D$ shrinks. By \eqref{eq:cutoff-equation} with a cutoff equal to one near $\overline D$, for almost every $x\in D$,
\[
 -\tfrac12\Delta_x\Psi(x)+(H_Y+\bar v(x)+V_x)\Psi(x)=0,\qquad
 -\tfrac12\Delta_x Z(x)+(H_Y+\bar v(x)+V_x)Z(x)=-\widehat f\Psi(x) ,
\]
where $H_Y$ is built from $\bar v$; the penalty drops out since $\Pi Z=0$ when $x\in D$. Each term lies in $L^2_x(D;L^2_Y)$ by $D(\bar H_\chi)=D(Q)$ and \eqref{eq:small-graph}. Pairing the first equation with $Z(x)$ and the second with $\Psi(x)$, taking real parts and subtracting, the terms with $H_Y$ and $\bar v(x)+V_x$ cancel. With the product rule $\frac12\Delta_x\operatorname{Re}\ip{\Psi}{Z}=\frac12\operatorname{Re}(\ip{\Psi}{\Delta_xZ}-\ip{\Delta_x\Psi}{Z})+\Div_x\operatorname{Re}\ip{\nabla_x\Psi}{Z}$ and since $f$ is real, we get
\begin{equation}\label{eq:Gprime}
 (D_bG(0,0)f)(x)=p(x)f(x)+\sum_{j=2}^N\ip{\Psi(x)}{f(x_j)\Psi(x)}
                   +\Div_x\operatorname{Re}\ip{\nabla_x\Psi(x)}{Z(x)} .
\end{equation}
No derivative of $f$ occurs.

The last two terms of \eqref{eq:Gprime} tend to zero in operator norm on $L^2(D;\R)$ as $D$ shrinks to $x_0$. For a pair summand, $|\ip{\Psi(x)}{f(x_j)\Psi(x)}|\leq\|\one_D(x_j)\Psi(x)\|\,\|f(x_j)\Psi(x)\|$, and the marginal of $\Psi$ in position $j$ is $p$, so its $L^2(D)$ norm is at most
\[
 \sup_{x\in D}\|\one_D(x_j)\Psi(x)\|\,
                 \|p\|_{L^\infty(B)}^{1/2}\|f\|_{L^2(D)} .
\]
The supremum is at most $\sup_{x\in D}\|\Psi(x)-\Psi(x_0)\|+\|\one_D(x_j)\Psi(x_0)\|$, which tends to zero by continuity in the fiber and absolute continuity of the integral. The divergence term is bounded by
\[
 C_B\left(\|\Delta_x\Psi\|_{L^2_x(D;L^2_Y)}
        +\|\nabla_x\Psi\|_{L^3_x(D;L^2_Y)}\right)\|Z\|_{\mathcal D} ,
\]
by the product rule, H\"older's inequality and \eqref{eq:emb}, and both coefficients tend to zero by absolute continuity. Finally $p\geq p(x_0)/2$ on small $D$, so multiplication by $p$ has inverse bounded by $2/p(x_0)$, and $D_bG(0,0)$ is invertible for small $D$. All constants come from the fixed ball $B$; the order of choices is: first $D$, then $\theta$, then $t$.

\begin{proof}[End of the proof of Proposition~\ref{prop:analytic}]
The assertion $p\in H^2_\loc$ is the last statement of Lemma~\ref{lem:graph}.

\emph{Part (a).} By the real analytic implicit function theorem between real Banach spaces \cite{Whittlesey} (the classical one in the smooth case), there are neighborhoods $\mathcal U\ni0$ in $\R^3$ and $\mathcal V\ni0$ in $L^2(D;\R)$ and an analytic (smooth) map $t\mapsto b(t)$ such that $b(t)$ is the unique solution of $G(t,b)=0$ in $\mathcal V$ for $t\in\mathcal U$. Since $b_t\to0$ in $L^2(D)$, uniqueness forces $b_t=b(t)$ for small $t$. On a ball $B'$ around $x_0$ where $\theta=1$ we have $F_t(x)=x+t$, so $t\mapsto v(\cdot+t)\in L^2(B')$ has the asserted regularity, and $\partial_t^\alpha v(\cdot+t)|_{t=0}=\partial^\alpha v$ in distributions on $B'$. Hence all derivatives of $v$ are in $L^2(B')$, and $v$ is smooth near $x_0$. In the analytic case, convergence of the $L^2(B')$-valued power series gives $\|\partial^\alpha v\|_{L^2(B')}\le C\alpha!\,r_1^{-|\alpha|}$, Sobolev's embedding on a smaller ball converts this into uniform factorial bounds at the cost of a polynomial factor in $|\alpha|$, and Taylor's formula proves analyticity near $x_0$.

\emph{Part (b).} By the composition rule applied to $v$, $t\mapsto b_t$ is smooth or analytic with values in $C^2(\overline D)\subset L^2(D)$. By \eqref{eq:eliminate} and Lemma~\ref{lem:true}, so is $t\mapsto S_t\Psi=\Psi_{t,b_t}\in\mathcal D$, and hence $t\mapsto p_t\in H^2(D)$. Where $\theta=1$, $p_t=p(\cdot+t)$, and the translation argument of part~(a) applies to $p$. This follows the structure of Jecko's argument \cite[Sect.~2]{Jecko}, with the parametrix and H\"ormander's analytic elliptic regularity replaced by the Neumann series \eqref{eq:eliminate}; no division by $p$ and no implicit function theorem are needed.
\end{proof}

Applied to the ground-state ensemble of Section~\ref{sec:fried}, Proposition~\ref{prop:analytic} gives the regularity assertion of Theorem~\ref{thm:main}, and applied to an arbitrary one the necessity of $\rho\in H^2_\loc$ (compare Section~\ref{sec:lowcritical}). For smooth $\rho$, continuity gives the formula of Corollary~\ref{cor:recover} at every point.

\subsection{Elliptic estimates with an operator-valued potential}\label{sec:heat}

This subsection is independent of the rest of the section. We consider functions of one position $x\in\R^3$ that solve $(-\frac12\Delta_x+A)F=b$, where $A\geq1$ is a fixed self-adjoint operator on a separable Hilbert space $\mathcal K$ of values (in the applications, the Hamiltonian of the other electrons); under the heat flow one power of $A^{1/2}$ costs as much as one spatial derivative. Let $R_A=(-\tfrac12\Delta_x+A)^{-1}$ on $L^2(\R^3;\mathcal K)$. On the torus one works in a Euclidean lift and multiplies the equation by a cutoff $\chi$ supported in the chart, which adds $-\nabla\chi\cdot\nabla F-(\Delta\chi)F/2$ to the right side. $C^{k,\alpha}$ denotes functions with bounded continuous derivatives up to order $k$ whose derivatives of order $k$ are $\alpha$-H\"older, and a log-Lipschitz bound is a modulus of continuity $C|\delta|(1+|\log |\delta||)$ for $0<|\delta|\leq1/2$.

\begin{lemma}[One-position estimates]\label{lem:heat}
Let $b\in L^2(\R^3;\mathcal K)$ and $F=R_A b$. The constants below do not depend on $A\geq1$ or on $\mathcal K$.
\begin{enumerate}
\item If $b\in L^3$ has compact support and $1\leq q<\infty$, then
\[
 \|\nabla F\|_q+\|A^{1/2}F\|_q\le C_q\|b\|_3 ,
\]
where for $q<3$ the constant also depends on the volume of the support.
\item If $b\in L^p$ with $3<p<\infty$, then
\[
 \|\nabla F\|_{C^{0,1-3/p}}+\|A^{1/2}F\|_{C^{0,1-3/p}}
 \le C_p\|b\|_p .
\]
If $b$ is bounded, these two functions have supremum norms and log-Lipschitz constants bounded by $C\|b\|_\infty$, and $\partial^k A^\sigma F$ is continuous with supremum norm at most $C_{k,\sigma}\|b\|_\infty$ whenever $k+2\sigma<2$, where $\partial^k$ is any derivative of order $k\geq0$ and $\sigma\geq0$.
\item If $b\in C^{0,\alpha}$ with $0<\alpha<1$, then
\[
 \|F\|_{C^{2,\alpha}}+\|A^{1/2}F\|_{C^{1,\alpha}}+
 \|AF\|_{C^{0,\alpha}}\le C_\alpha\|b\|_{C^{0,\alpha}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\idea Each spatial derivative and each power $A^{1/2}$ of the heat semigroup costs $t^{-1/2}$, $A\geq1$ gives exponential decay for large $t$, and H\"older data gain $t^{\alpha/2}$ at the endpoint.

Let $P_t=e^{t\Delta/2}$ be convolution with the Gaussian $G_t$ of covariance $tI$. By the spectral theorem and the Fourier transform, $F=\int_0^\infty e^{-tA}P_t b\,dt$, and for $k+2\sigma\leq2$ the truncated integrals over $\eps<t<1/\eps$, after applying $\partial^k A^\sigma$, converge in $L^2$ to $\partial^kA^\sigma F$.

Let $m=k+2\sigma$, $1\le p\le q\le\infty$ and $T_t=\partial^k A^\sigma e^{-tA}P_t$. Since $\|A^\sigma e^{-tA}\|\le C_\sigma t^{-\sigma}e^{-t/2}$ and $\|\partial^k G_t\|_\ell\le C_{k,\ell}t^{-k/2-\frac32(1-1/\ell)}$, Young's inequality with $1+1/q=1/\ell+1/p$ gives
\begin{equation}\label{eq:heatmaster}
 \|T_t b\|_q\le C e^{-t/2}t^{-m/2-\frac32(1/p-1/q)}\|b\|_p .
\end{equation}
For a spatial increment $\delta$, $T_tb(\cdot+\delta)-T_tb$ obeys the same bound times $C\min(1,|\delta|/\sqrt t)$, by the triangle inequality or by integrating the next derivative along the segment. Splitting at $t=\delta^2$ and $t=1$ gives, for $0<\delta\le1/2$,
\[
 \int_0^\infty e^{-t/2} t^{-1+\alpha/2}
              \min(1,\delta/\sqrt t)\,dt\le
 \begin{cases}
     C_\alpha \delta^\alpha,&0<\alpha<1,\\
     C \delta(1+|\log \delta|),&\alpha=1 .
 \end{cases}
\]

\emph{(1) and (2).} For $m=1$, $p=3$ and $3\le q<\infty$ the power of $t$ in \eqref{eq:heatmaster} is $-1+3/(2q)>-1$, so the time integral converges; smaller $q$ follow with $p=q$ and $\|b\|_q\le|\supp b|^{1/q-1/3}\|b\|_3$. For $p>3$ and $q=\infty$ the power is $-1+\alpha/2$ with $\alpha=1-3/p$ ($\alpha=1$ for bounded data), and the integration rule gives the moduli of continuity. For bounded data and any $m<2$, $p=q=\infty$ gives a uniformly convergent integral of continuous functions.

\emph{(3).} For H\"older data and $k\ge1$, $\int\partial^k G_t=0$, so subtracting $b(x)$ inside the convolution gives $\|\partial^k P_t b\|_\infty\leq[b]_\alpha\int|\partial^k G_t(z)|\,|z|^\alpha\,dz\leq C[b]_\alpha t^{(\alpha-k)/2}$. For $\partial^2F$ and $\nabla A^{1/2}F$ the power of $t$ thus improves from $-1$ to $-1+\alpha/2$, also for increments, and the integration rule gives their $\alpha$-H\"older bounds. Lower derivatives are bounded by (2), and $AF=b+\frac12\Delta F$. The continuous weak derivatives are classical, since spatial mollification converges locally uniformly.
\end{proof}

The next lemma applies this to a vector of norm one. The unknown scalar $u$ in its equation is eliminated by pairing with the vector itself, which leaves a source quadratic in the first derivatives.

\begin{lemma}[Regularity of a unit conditional vector]\label{lem:commonboot}
Let $A\geq1$ be self-adjoint on a separable Hilbert space $\mathcal K$. On a ball $B'\subset\R^3$, suppose that $F\in H^2_{\loc}(B';\mathcal K)\cap L^2_{\loc}(B';D(A))$, $\|F(x)\|=1$, $\beta$ is a real vector field in $L^6_{\loc}(B')$ and
\[
 (-\tfrac12\Delta+A)F=\beta\cdot\nabla F+uF-V_xF
\]
with a real function $u$. Here either $V_x=0$, or $\mathcal K$ consists of square integrable functions of spectator variables including positions $y$, and $V_x$ is a finite sum of pair multipliers $w(x-y)$, $w$ the Coulomb kernel of \eqref{eq:H}, with real constant coefficients, each satisfying
\[
 \|w(x-y)\phi\|\le C\|A^{1/2}\phi\|\qquad(\phi\in D(A^{1/2}))
\]
locally uniformly in $x$. Then $\nabla F$, $A^{1/2}F$ and $u$ are locally $\frac12$-H\"older continuous. If $\beta$ is locally bounded, they are locally log-Lipschitz, and $\partial^k A^\sigma F$ is locally bounded and continuous for $k+2\sigma<2$. On a smaller concentric ball the estimates depend only on the two radii, the pair bounds and coefficients, and the $L^6(B')$ norms of $\nabla F$, $A^{1/2}F$ and $\beta$; the stronger ones also on $\|\beta\|_{L^\infty(B')}$.
\end{lemma}

\begin{proof}
Since $\|F(x)\|=1$, the product rule of Lemma~\ref{lem:graph} gives $\operatorname{Re}\ip{F}{\nabla F}=0$ and $\operatorname{Re}\ip{F}{\Delta F}=-\|\nabla F\|^2$, so the real part of the fiber pairing of the equation with $F$ gives
\begin{equation}\label{eq:unitenergy}
 u=\tfrac12\|\nabla F\|^2+\|A^{1/2}F\|^2+\ip{F}{V_xF} .
\end{equation}
Put $n=\|\nabla F\|+\|A^{1/2}F\|$. For $\chi\in C_c^\infty(B')$, $A^{1/2}(\chi F)\in H^1$ by $|\xi|^2a\leq(|\xi|^4+a^2)/2$ in the joint Fourier and spectral variables, so $n\in L^6_\loc$ by Sobolev's embedding. By \eqref{eq:unitenergy} and the pair bound, $\|V_xF\|+|\ip{F}{V_xF}|\leq Cn$, so the localized source satisfies
\[
 \|(-\tfrac12\Delta+A)(\chi F)(x)\|
       \leq C_\chi\big(1+|\beta(x)|+n(x)\big)\big(1+n(x)\big).
\]
Writing $\chi F=R_A\big((-\frac12\Delta+A)(\chi F)\big)$ and using H\"older's inequality and Lemma~\ref{lem:heat} on successively smaller balls, with a new cutoff each time and the factor $1+|\beta|+n$ always estimated in $L^6$, we obtain:
\[
\begin{array}{c|c|c}
 n\text{ known in}&\text{source in}&
                \nabla F,\ A^{1/2}F\text{ obtained in}\\ \hline
 L^6 & L^3 & L^{12}\ \text{(by (1))}\\
 L^{12} & L^4 & L^\infty\ \text{(by (2))}\\
 L^\infty & L^6 & C^{0,1/2}\ \text{(by (2))}
\end{array}
\]
If $\beta$ is bounded, the last source is bounded, and Lemma~\ref{lem:heat}(2) gives the stronger estimates. Since the powers of $A$ are closed, the domain statements hold at every point.

It remains to treat the last term of \eqref{eq:unitenergy} when $V_x\neq0$; its poles move with $x$. For nearby $x,z$,
\[
 |w(x-y)-w(z-y)|\leq C|x-z|\big(1+w(x-y)^2+w(z-y)^2\big),
\]
in free space by $\big||a|^{-1}-|b|^{-1}\big|\leq\frac12|a-b|(|a|^{-2}+|b|^{-2})$, and on the torus, for $|x-z|<r_0$ with $r_0$ as in the pair part above, by the same bound near a pole and the bounded gradient of $w$ at distance $r_0/2$ from the poles. Cauchy--Schwarz and the pair bound give, for $\phi_1,\phi_2\in D(A^{1/2})$,
\begin{equation}\label{eq:weakVangular}
 |\ip{\phi_1}{(V_x-V_z)\phi_2}|
 \leq C |x-z|\,\|A^{1/2}\phi_1\|\,\|A^{1/2}\phi_2\|.
\end{equation}
With $\|F(x)-F(z)\|\le C|x-z|$ and $\|V_zF(x)\|+\|V_zF(z)\|\le C$, this makes $x\mapsto\ip{F(x)}{V_xF(x)}$ locally Lipschitz. The two squared norms in \eqref{eq:unitenergy} inherit the modulus of continuity of their bounded factors.
\end{proof}

\section{Two electrons, simplicity and uniform local estimates}\label{sec:two}

We show that two-electron ground states are simple spin singlets with a positive spatial part and an everywhere positive continuous density, for every admissible potential, coupling and geometry (Proposition~\ref{c2:twopositive}), add the Jastrow factorization for molecules (Lemma~\ref{lem:sharedsinglet}), prove Theorem~\ref{inverse}, and derive local estimates for the conditional state that are uniform as the observation point recedes to infinity.

\subsection{Positivity, simplicity and the spin singlet}

That the two-electron ground state is simple, positive and a spin singlet is classical: it is the Perron--Frobenius argument (the modulus of a ground vector is a ground vector, and a Harnack inequality makes it positive) combined with exchange symmetry. For potentials that are only locally square integrable, the lifts to configuration space are of local Kato class, and the Harnack inequality of Aizenman and Simon \cite{AizenmanSimon} applies. Let $H_{\rm sp}$ be the Friedrichs operator of $H(v)$ on $L^2(M^2)$, without spin and without symmetry constraint (Lemma~\ref{lem:forms}(iii)).

\begin{proposition}[Two electrons: positivity and simplicity]\label{c2:twopositive}
Let $M$ be $\R^3$ or a flat torus, $\lambda\geq0$, and $v$ admissible.
\begin{enumerate}
\item[(i)] For $N=2$, $H_{\rm sp}$ and the fermionic operator $H(v)$ have the same spectral bottom $E$, and one attains it if and only if the other does. Then both ground spaces are one-dimensional: that of $H_{\rm sp}$ is spanned by a symmetric $\psi>0$ with $\operatorname{ess\,inf}_K\psi>0$ for every compact $K\subset M^2$, and that of $H(v)$ by $\psi$ times the spin singlet.
\item[(ii)] For $N\in\{1,2\}$, the density of every ground state or ground-state ensemble of $H(v)$ has an everywhere positive continuous representative.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the two infima ($N=2$).} For a test function $f$ on $M^2$, the symmetrized squared modulus $f_{\rm sym}=(\frac12|f(x,y)|^2+\frac12|f(y,x)|^2)^{1/2}$ has the same norm, interaction energy and external energy as $f$, and no larger kinetic energy by \eqref{eq:lengthcost} applied to $(f(x,y),f(y,x))/\sqrt2$; it is a compactly supported $H^1$ function, hence in the form domain with the integral formula (Lemma~\ref{lem:forms}(ii)--(iii)). Attaching the normalized singlet (as in the \hyperref[rem:singlet]{singlet construction} of Section~\ref{sec:fixedcomparison}) preserves this energy, so the fermionic infimum is at most the spatial one. Conversely, the fermionic form is the restriction of the sum of the spatial forms of the four spin components $Z_{\sigma\tau}$. So the infima agree, and the nonzero components of a fermionic ground vector are ground vectors of $H_{\rm sp}$.

\emph{Step 2: the modulus.} $H_{\rm sp}$ is real, so real and imaginary parts of ground vectors are ground vectors. If $f$ is a real ground vector and $f_n\to f$ in form norm are real test functions, then $|f_n|$ are compactly supported $H^1$ functions with the same form values, and $|f_n|\to|f|$ in $L^2$; by lower semicontinuity of the closed form, $|f|$ is a ground vector.

\emph{Step 3: Harnack's inequality.} Let $u\geq0$ be a nonzero real ground vector of $H_{\rm sp}$ and $V(x,y)=v(x)+v(y)+\lambda w(x-y)-E$. Since $u\in H^1_\loc$ by \eqref{eq:H1}, and $V\varphi\in L^2$ for every test function $\varphi$ (as $v,w\in L^2_\loc$), approximating $u$ in form norm by test functions turns the form equation into
\[
 -\tfrac12\Delta u+Vu=0\quad\text{in }\mathcal D'(M^2),\qquad u,\ Vu\in L^1_\loc(M^2).
\]
In local orthonormal coordinates $(s,t)\in\R^3\times\R^3$ with $s=x$, $s=y$ or $s=(x-y)/\sqrt2$ (in charts, on the torus), each term of $V$ is a function $B(s)$ with $B\in L^2_\loc(\R^3)$, because $|z|^{-1}\in L^2_\loc(\R^3)$. Such a lift is of local Kato class in six dimensions: for $B$ supported in a compact set, integrating first in $t$, with $\int_{\R^3}(|s|^2+|t|^2)^{-2}dt=\pi^2/|s|$, and then using Cauchy--Schwarz,
\[
 \int_{|(s,t)-(s_0,t_0)|<r}\frac{|B(s)|\,ds\,dt}{|(s,t)-(s_0,t_0)|^4}
 \leq\pi^2\int_{|s-s_0|<r}\frac{|B(s)|}{|s-s_0|}\,ds
 \leq\pi^2(4\pi r)^{1/2}\|B\|_2 \xrightarrow[r\to0]{}0
\]
uniformly in the center. The Harnack inequality \cite{AizenmanSimon}, applied in charts, gives $\operatorname{ess\,sup}_Bu\leq C_B\operatorname{ess\,inf}_Bu$ on small balls $B$. So the set of points near which $u=0$ almost everywhere is open and closed, hence empty since $M^2$ is connected, and $\operatorname{ess\,inf}_Ku>0$ for every compact $K$.

\emph{Step 4: simplicity and the singlet ($N=2$).} For a real ground vector $f$, $f_\pm=(|f|\pm f)/2$ are nonnegative ground vectors (Step~2) with $f_+f_-=0$, so by Step~3 one vanishes. Two real ground vectors of constant sign are not orthogonal, so the real, hence the complex, ground space is spanned by one $\psi>0$, which is symmetric because the exchange of $x$ and $y$ commutes with $H_{\rm sp}$. Thus $\psi$ times the singlet is a fermionic ground vector, and conversely, by Step~1 and simplicity, a fermionic ground vector has components $Z_{\sigma\tau}=c_{\sigma\tau}\psi$ with $c_{\sigma\tau}=-c_{\tau\sigma}$, that is, it is a multiple of $\psi$ times the singlet.

\emph{Step 5: the density.} For $N=2$, by (i) every ensemble is pure with density $2\int\psi(x,y)^2\,dy$. For $N=1$, a nonzero component of a ground spinor has a nonzero real or imaginary part $f$, a ground vector of $-\frac12\Delta+v$, and Steps~2--3 apply in three dimensions with $V=v-E\in L^2_\loc$, which is of local Kato class by Cauchy--Schwarz. In both cases Step~3 gives $\rho\geq c>0$ almost everywhere near any given point, and $\rho/N\in H^2_\loc(M)$ is continuous by Proposition~\ref{prop:analytic}.
\end{proof}

The Jastrow factor below removes all Coulomb singularities at once. It is the first term in the regularity theory of Coulomb wave functions of Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite{FHHSpsi} and encodes Kato's cusp conditions \cite{KatoCusp}; it is used for molecules in Section~\ref{sec:molecules}.

\begin{lemma}[Two-electron ground states]\label{lem:sharedsinglet}
Let $M=\R^3$ and $\lambda=1$, and let $v$ be admissible with
\[
 v(x)=v_{\rm sm}(x)-\sum_k\frac{Z_k}{|x-R_k|},
 \qquad v_{\rm sm}\in C^\infty(\R^3),\quad Z_k>0,
\]
for finitely many (possibly no) nuclei $R_k\in\R^3$. Then the conclusions of Proposition~\ref{c2:twopositive} hold: $H_{\rm sp}$ and $H$ have the same spectral bottom; if either attains it, both do, each ground space is one-dimensional, and the fermionic ground state is the spin singlet times a strictly positive symmetric $\psi$ with everywhere positive density. Moreover,
\begin{equation}\label{eq:commoncusp}
 \psi(x,y)=e^{J(x,y)}\tilde\psi(x,y),\qquad
 J(x,y)=-\sum_k Z_k\big(|x-R_k|+|y-R_k|\big)
                         +\tfrac12|x-y|,
\end{equation}
with $\tilde\psi>0$ in $C^{1,\alpha}_{\loc}(\R^6)$ for every $0<\alpha<1$.
\end{lemma}

\begin{proof}
Let $V_{\rm sing}$ be the sum of the nuclear attractions in both positions and the pair repulsion, and $\tilde\psi=e^{-J}\psi\in H^1_\loc$. Then $\nabla J$ is bounded and $\Delta J=2V_{\rm sing}$ in distributions on $\R^6$, since $\Delta_z|z|=2/|z|$ in $\R^3$. The weak equation of Step~3 of the proof of Proposition~\ref{c2:twopositive} extends, by mollification and dominated convergence, to bounded compactly supported test functions in $H^1$. Testing it with $e^{-J}\eta$, $\eta\in C_c^\infty(\R^6)$ real, and using $\int \nabla J\cdot\nabla(\tilde\psi\eta)=-2\int V_{\rm sing}\tilde\psi\eta$, the singular terms cancel and
\[
 -\tfrac12\Delta\tilde\psi-\nabla J\cdot\nabla\tilde\psi
          -\tfrac12|\nabla J|^2\tilde\psi
    =\big(E-v_{\rm sm}(x)-v_{\rm sm}(y)\big)\tilde\psi
\]
weakly. The coefficients are locally bounded, also at the triple collisions $x=y=R_k$, so interior $W^{2,p}$ estimates bootstrap in $\R^6$ from $H^2_\loc$ through $W^{2,3}_\loc$ and $W^{2,6}_\loc$ to all $W^{2,p}_\loc$, $p<\infty$, and $\tilde\psi\in C^{1,\alpha}_\loc$ by Morrey's inequality. Since $\operatorname{ess\,inf}_K\psi>0$ on compact sets, the continuous $\tilde\psi$ is positive everywhere.
\end{proof}

\subsection{The bijection}

From here to the end of Section~\ref{spectral}, $N=2$, $M=\R^3$, $\lambda=1$, $W(x,y)=|x-y|^{-1}$, and
\[
 H=h_x+h_y+W,\qquad h=-\tfrac12\Delta+v,\qquad
 E=\inf\sigma(H),\qquad \Eion=\inf\sigma(h),
\]
with $E$ the bottom of the spectrum on the fermionic space; the operators are not shifted.

\begin{proof}[Proof of Theorem~\ref{inverse}]
\emph{The map is well defined.} Let $v$ be admissible and real analytic on $\R^3$, with a ground state of finite kinetic energy. By Proposition~\ref{c2:twopositive}, the ground state is a simple spin singlet with positive spatial part and everywhere positive continuous density $\rho$. Finite kinetic energy gives $\sqrt\rho\in H^1$ by \eqref{eq:lengthcost}, and Proposition~\ref{prop:analytic}(b) gives analyticity of $\rho$. Thus $\rho$ satisfies \eqref{eq:class}, and it does not change if a constant is added to $v$.

\emph{Injectivity} is the uniqueness statement of Theorem~\ref{thm:main}.

\emph{Surjectivity.} If $\rho$ is real analytic and satisfies \eqref{eq:class}, Theorem~\ref{thm:main} gives an admissible $v$, real analytic on $\R^3$, with a ground-state ensemble of density $\rho$. By Corollary~\ref{cor:fixedenergy}, every ground family with this density has finite kinetic energy, and by Proposition~\ref{c2:twopositive} the ground state is simple. So $v$ is in the domain of the map and is mapped to $\rho$.

\emph{Simplicity under \eqref{eq:class}.} For the smooth inverse $v$ of Theorem~\ref{thm:main}, Proposition~\ref{c2:twopositive} shows that the ground-state ensemble is the pure state $\psi$ times the singlet.

\emph{The spatial constrained search.} A nonnegative symmetric $\psi'$ with $2\int\psi'(x,y)^2\,dy=\rho(x)$, times the singlet, is a fermionic state with density $\rho$ and the same internal energy. Conversely, by the \hyperref[rem:singlet]{singlet construction} of Section~\ref{sec:fixedcomparison} the mixed minimum at $\rho$ is attained by such a function times the singlet. So the two minima agree, and every spatial minimizer times the singlet is a ground state of $H(v)$ by Corollary~\ref{cor:fixedenergy}; by simplicity it equals $\psi$.

\emph{The reconstruction formula.} By interior elliptic regularity, $\psi$ is smooth off the diagonal, and dividing the eigenvalue equation by $\psi>0$ gives $B(x,y)=v(x)+v(y)-E$, which is \eqref{recover}.
\end{proof}

\begin{remark}
Theorem~\ref{inverse} is a bijection of sets: it does not assert that $\rho\mapsto v$ is continuous, let alone analytic, in any topology. On the cubic torus, for two-electron singlets, the AI-generated FormalChem-PDE release \cite[Theorem~8B(3b--c)]{FormalChem} proves the stronger statement that the density map is a global real analytic diffeomorphism onto a relatively open set of strictly positive densities in the affine hyperplane of mass two; Theorem~\ref{inverse} concerns $\R^3$, where we only prove the statement about sets. The theorem requires $v$ to be analytic on all of $\R^3$, so molecular potentials are treated separately in Section~\ref{sec:molecules}. Simplicity refers to the ground eigenvalue on the fermionic space, which need not be isolated (see the remark at the end of Section~\ref{spectral}).
\end{remark}

\subsection{The energy of the conditional state}\label{construct}

Assume \eqref{eq:class}. By Theorem~\ref{thm:main}, $v$ is smooth, and by Proposition~\ref{c2:twopositive} there is a unique positive normalized spatial ground state $\psi$. Put
\[
 g=\sqrt{\rho/2},\qquad d\mu=g^2\,dx,\qquad
 U(x,y)=\frac{\psi(x,y)}{g(x)g(y)} ,
\]
the relative wave function of the introduction for $N=2$; $U(x)=U(x,\cdot)$ is the conditional state $\Phi(x,\cdot)$ written in the weighted variable $y$. For every $x$ (first almost every, then every by continuity in the fiber), $U(x)$ is a unit vector in $L^2(\mu)$. Let
\[
 \beta=\nabla\log g,\qquad
 L_g=-\frac1{2g^2}\Div(g^2\nabla)=-\tfrac12\Delta-\beta\cdot\nabla,
 \qquad h_g=g^{-1}(h-\Eion)g\geq0 .
\]
Since multiplication by $g$ is unitary from $L^2(\mu)$ to $L^2(dx)$, $h_g$ is self-adjoint on $L^2(\mu)$ with form core $C_c^\infty$. We let $h_g$ act in $y$ and use real fiber pairings in $L^2(\mu)$. With
\[
 u=E-\Eion+\frac{\Delta g}{2g}-v,\qquad
 W_x(y)=|x-y|^{-1},
\]
we have $h_g=L_g+E-2\Eion-u$ on test functions, since $g^{-1}(-\frac12\Delta)(gf)=L_gf-\frac{\Delta g}{2g}f$. Dividing $H\psi=E\psi$ by $g(x)g(y)$ gives
\begin{equation}\label{cond}
 (L_g)_x U+h_gU+W_x U=uU,
\end{equation}
an identity in $L^2(\mu)$ for almost every $x$, all terms being locally square integrable in $x$: by \eqref{eq:cutoff-equation} and the domain identity in Step~1 of the proof of Lemma~\ref{lem:graph}, $\zeta(x)\psi\in H^2_x(L^2(dy))\cap L^2_x(D(h_y))$ for $\zeta\in C_c^\infty(\R^3)$, division by $g(y)$ maps $D(h)$ onto $D(h_g)$, and division by $g(x)$ preserves local $H^2_x$ regularity. Hardy's inequality in $x$, centered at $y$ and integrated in $d\mu(y)$, gives
\begin{equation}\label{hardy}
 \int\|\zeta W_x U\|^2\,dx
     \leq4\int\|\nabla_x(\zeta U)\|^2\,dx .
\end{equation}
Since $\|U(x)\|=1$, $\ip{U}{\nabla_xU}=0$ and $\ip{U}{\Delta_xU}=-\|\nabla_x U\|^2$, and pairing \eqref{cond} with $U$ gives
\begin{equation}\label{energy}
 u=\tfrac12\|\nabla_x U\|^2+\|\sqrt{h_g}\, U\|^2+
                 \ip{U}{W_xU}
 \qquad\text{almost everywhere}.
\end{equation}
In particular $u\geq0$, everywhere by continuity. Thus \eqref{energy} splits $E-\Eion+\frac{\Delta g}{2g}-v$ into the kinetic cost of the change of direction of the conditional state, the excitation energy of the other electron above the ion, and its repulsion. It corresponds to Hunter's conditional-amplitude picture \cite{Hunter,HunterIon}, to the two-electron case of the decomposition of Buijse, Baerends and Snijders \cite{BBS89}, and to the geometric and environment potentials of the exact electron factorization \cite{KKS20}; here every term is shown to be finite.

\subsection{A positive projection and a strict form bound}\label{strict}

Projecting $U$ onto a positive orbital will give a function $a$ with $L_ga\geq(u-\eta)a$, $\eta$ small. The ground-state substitution with $a$, as in the Allegretto--Piepenbrink theorem (see \cite{JMV}), would bound $\int u|f|^2\,d\mu$ by the kinetic energy with constant exactly $\frac12$; subtracting a constant $\tau>0$ from $a$ leaves $L_ga$ unchanged and leaves a strict margin.

\begin{lemma}[Shifted projection]\label{strictlemma}
Let $\mathcal O\subset\R^3$ be open, $u\geq0$ continuous and $\eta\geq0$ locally bounded on $\mathcal O$. Suppose $a$ is smooth on $\mathcal O$ with
\begin{equation}\label{project}
 0<m_0\leq a\leq1,\qquad L_ga\geq(u-\eta)a .
\end{equation}
Then for $0<\tau<m_0$ and $f\in C_c^\infty(\mathcal O)$,
\begin{equation}\label{subtract}
 \int u|f|^2\dd \mu\le (1-\tau)\left(
 \tfrac12\int |\nabla f|^2\dd \mu+
 \frac{m_0}{m_0-\tau}\int\eta|f|^2\dd \mu\right).
\end{equation}
The same holds with $d\mu$ replaced by $dx$ and $\nabla f$ by $\nabla f-\beta f$. If $\beta$ and $\eta$ are bounded on $\mathcal O$, there are $\vartheta<1$ and $C_0$, depending only on $m_0$, $\tau$ and these bounds, such that
\begin{equation}\label{strictform}
 \int u |f|^2\dd x\leq\tfrac{\vartheta}{2}\int|\nabla f|^2\dd x
                       +C_0\int |f|^2\dd x
 \qquad(f\in H^1_0(\mathcal O)).
\end{equation}
\end{lemma}

\begin{proof}
Test \eqref{project} with $|f|^2/(a-\tau)\geq0$ in $L^2(\mu)$. Since $L_g(a-\tau)=L_ga$, integration by parts and completing the square give
\[
 \int (u-\eta)\frac a{a-\tau} |f|^2\dd \mu
 \leq\tfrac12\int\nabla a\cdot\nabla\Big(\frac{|f|^2}{a-\tau}\Big)\dd \mu
 =\tfrac12\int\left(|\nabla f|^2-\Big|\nabla f-\frac{f\nabla a}{a-\tau}\Big|^2\right)\dd \mu .
\]
Since $1/(1-\tau)\leq a/(a-\tau)\leq m_0/(m_0-\tau)$ and $u\geq0$, this gives \eqref{subtract}. The version in $dx$ follows by applying \eqref{subtract} to $f/g$, since $\nabla(f/g)=g^{-1}(\nabla f-\beta f)$. For \eqref{strictform}, take $\vartheta=(1-\tau)(1+\eps)<1$, use $|\nabla f-\beta f|^2\leq(1+\eps)|\nabla f|^2+(1+\eps^{-1})|\beta|^2|f|^2$, and extend to $H^1_0(\mathcal O)$ by Fatou's lemma.
\end{proof}

\subsection{A uniform estimate from the Laplacian}

Testing \eqref{cond} with a Laplacian gives bounds on moving balls without differentiating $u$ or $\beta$, because the component of $\Delta_x U$ along the unit vector $U$ involves only first derivatives.

\begin{lemma}[Uniform interior estimate]\label{lem:lapuniform}
Suppose \eqref{strictform} holds with constants $\vartheta<1$ and $C_0$ on a ball $B'$. For any smaller concentric ball $B$,
\begin{equation}\label{h2}
 \|U\|_{H^2_x(B;L^2(\mu))}+\|\sqrt{h_g}\, U\|_{H^1_x(B;L^2(\mu))}\leq C ,
\end{equation}
with Lebesgue measure in $x$, where $C$ depends only on the two radii, $\vartheta$, $C_0$, $\|\beta\|_{L^\infty(B')}$ and $\int_{B'} u\,dx$.
\end{lemma}

\begin{proof}
Choose a real $\chi\in C_c^\infty(B')$ equal to one on $B$ and set $U_\chi=\chi U\in H^2_x(L^2(\mu))\cap L^2_x(D(h_g))$. By \eqref{cond},
\begin{equation}\label{model}
 (-\tfrac12\Delta_x+h_g)U_\chi=uU_\chi+S,\qquad
 S=\chi(\beta\cdot\nabla_x U-W_xU)
                -\nabla\chi\cdot\nabla_x U-\tfrac12(\Delta\chi)U .
\end{equation}
By \eqref{energy}, $\int_{B'}(\frac12\|\nabla_x U\|^2+\|\sqrt{h_g}U\|^2)\,dx\leq\int_{B'} u\,dx$, and by \eqref{hardy}, $\|W_xU_\chi\|\leq 2\|\nabla_x U_\chi\|$. So $\|U_\chi\|_{H^1_x(L^2(\mu))}+\|S\|$ is bounded in terms of the allowed quantities.

Pair \eqref{model} with $-\Delta_x U_\chi$. In the joint Fourier and spectral representation the mixed term has the multiplier $|\xi|^2e\geq0$, $e$ the spectral variable of $h_g$, and equals $\|\nabla_x\sqrt{h_g}\, U_\chi\|^2$. For the term with $u$, at almost every $x$,
\[
 -\operatorname{Re}\ip{U_\chi}{\Delta_x U_\chi}
   =\|\nabla_x U_\chi\|^2-\tfrac12\Delta_x\|U_\chi\|^2
   =\|\nabla_x U_\chi\|^2-\tfrac12\Delta(\chi^2).
\]
The cutoff term costs at most $\frac12\|\Delta(\chi^2)\|_\infty\int_{B'} u\,dx$. To the first term apply \eqref{strictform} with $f=\|\nabla_x U_\chi\|\in H^1_0(B')$, for which $\|\nabla f\|_2^2\leq\|\nabla_x^2 U_\chi\|^2=\|\Delta_x U_\chi\|^2$. Consequently
\begin{equation}\label{diff}
 \tfrac{1-\vartheta}{2}\|\Delta_x U_\chi\|^2+
                 \|\nabla_x\sqrt{h_g}\, U_\chi\|^2
 \le C_0\|\nabla_x U_\chi\|^2
    +\tfrac12\|\Delta(\chi^2)\|_\infty\int_{B'} u\,dx
 +\|S\|\,\|\Delta_x U_\chi\| ,
\end{equation}
and Young's inequality absorbs the last term.
\end{proof}

\section{The potential at infinity}\label{exterior}

In this section we prove the statements of Theorem~\ref{tail} about the potential: the decomposition \eqref{asy} with $u\to0$ at infinity, and the bound \eqref{signed} on the signed form of $v$. We assume \eqref{eq:class} and use the notation of Section~\ref{construct}; no limit of the external field at infinity is assumed.

As one electron recedes, the other relaxes into the ground state of the ion (Katriel and Davidson \cite{KD}; Lieb and Simon \cite{LS} for two-cluster asymptotics). For helium, Combes, M.~and T.~Hoffmann-Ostenhof \cite{CHO81} proved that the normalized conditional state converges in $L^2$, with a rate, to the ground state of the ion, Briet \cite{Briet85} extended this to $N$ particles, and Goto \cite{Goto} obtained pointwise rates in expanding regions, also at the binding threshold. Lemma~\ref{overlap} is the analogue of \cite{CHO81}, without a rate, for an arbitrary smooth potential determined by $\rho$, with no Coulomb structure and no limit at infinity, under the hypothesis $\nabla\log\rho\in L^\infty$. Following T.~Hoffmann-Ostenhof \cite{THO}, we project onto the ground state of the confined ion; a barrier argument in $L^2(\mu)$ replaces a boundary condition at infinity. Lemma~\ref{strictlemma} then gives form bounds, and Lemma~\ref{lem:lapuniform} with Section~\ref{sec:heat} pointwise decay. Except for Section~\ref{sec:iongap}, we use the hypothesis $\nabla\log\rho\in L^\infty$ of Theorem~\ref{tail}, that is, $\beta\in L^\infty$.

\subsection{The ion has an isolated ground state}\label{sec:iongap}

Let $\nu_R$ be the infimum of $h[f]$ over normalized $f\in C_c^\infty(\{|x|>R\})$, and $\nu=\lim_{R\to\infty}\nu_R\in(-\infty,\infty]$ (the limit of a nondecreasing function).

For a self-adjoint operator $T$ bounded below with form $\mathfrak t$, we use the standard characterization
\begin{equation}\label{c2:weyl}
 \inf\sigma_\ess(T)=\inf\Big\{\liminf_{n\to\infty}\mathfrak t[f_n]:\ \|f_n\|=1,\ f_n\rightharpoonup0,\ f_n\in D(\mathfrak t)\Big\},
\end{equation}
both sides being $+\infty$ if $\sigma_\ess(T)=\emptyset$; this follows from the spectral theorem, since $P=\one_{(-\infty,c)}(T)$ has finite rank if $c<\inf\sigma_\ess(T)$ (at $c=\inf\sigma_\ess(T)$ eigenvalues may accumulate, as for hydrogen) and infinite rank (hence contains an orthonormal, weakly null sequence) if $c>\inf\sigma_\ess(T)$. Indeed, for $c<\inf\sigma_\ess(T)$ and normalized, weakly null $f_n\in D(\mathfrak t)$ we have $\mathfrak t[f_n]\geq c+(\inf\sigma(T)-c)\|Pf_n\|^2$ and $\|Pf_n\|\to0$; letting $c$ increase to $\inf\sigma_\ess(T)$ gives one inequality, and the other follows from the case $c>\inf\sigma_\ess(T)$.

\paragraph{Comparison of the energies.} We claim $2\Eion<E\leq\Eion+\nu$, so that $\Eion<\nu$. The lower bound follows from $E=\ip{\psi}{(h_x+h_y)\psi}+\ip{\psi}{W\psi}$ and $\ip{\psi}{W\psi}>0$. For the upper bound, assume $\nu<\infty$, take normalized $f_R\in C_c^\infty(\{|x|>R\})$ with $h[f_R]\leq\nu_R+1/R$ and a normalized $\varphi\in C_c^\infty(B_S)$. The normalized Slater determinant of $\varphi$ and $f_R$ with opposite spins has no exchange term and energy at most
\begin{equation}\label{c2:escape}
 h[\varphi]+h[f_R]+(R-S)^{-1}\qquad(R>S).
\end{equation}
Let $R\to\infty$ and minimize over $\varphi$ in a form core of $h$.

\paragraph{Persson's theorem.} $\inf\sigma_\ess(h)=\nu$ \cite{Persson}. For our class of potentials, which are only bounded below in the sense of forms, the localization proof goes through: the weakly null $f_R$ and \eqref{c2:weyl} give $\inf\sigma_\ess(h)\leq\nu$; conversely, with the cutoffs $\chi_R^2+\theta_R^2=1$ of the proof of Lemma~\ref{lem:forms} ($\theta_R=0$ on $B_R$, gradients $O(1/R)$), the IMS formula \eqref{ims} gives
\begin{equation}\label{persson}
 h\geq \Eion+(\nu_{R/2}-\Eion)\theta_R^2-C/R^2
\end{equation}
as forms, and along a normalized weakly null sequence of bounded energy $\|\theta_Rf_n\|\to1$ by \eqref{eq:H1} and Rellich's theorem, so \eqref{c2:weyl} gives $\inf\sigma_\ess(h)\geq\nu_{R/2}-C/R^2$ for every $R$.

\paragraph{The gap.} Hence $\Eion$ is an isolated eigenvalue of $h$. It is simple, by Steps~2--4 of the proof of Proposition~\ref{c2:twopositive} applied to $h$ in three dimensions (as in Step~5). Let $\gamma>0$ be the distance from $\Eion$ to the rest of the spectrum of $h$.

\subsection{Projection onto the ion}

Let $\phi$ be the normalized positive ground state of $h_g$ in $L^2(\mu)$. Since $\ip{U}{W_xU}\geq0$, \eqref{energy} and the gap on $\phi^\perp$ give, everywhere by continuity,
\begin{equation}\label{ugap}
 u(x)\ \geq\ \gamma\big(1-\ip{\phi}{U(x)}^2\big).
\end{equation}
This is the gap step in the Schr\"odinger inequality for $\sqrt\rho$ of Combes, M.~and T.~Hoffmann-Ostenhof \cite{CHO81} (see Goto \cite[Eq.~(3.1)]{Goto}), written for the conditional state.

Following T.~Hoffmann-Ostenhof \cite{THO}, confine the ion to the ball $B_R$: let $\Eion(R)$ be the Dirichlet ground energy of $h$ in $B_R$ and $\phi_R$ the normalized positive Dirichlet ground state in $L^2(\mu)$, extended by zero, which is smooth up to the sphere since $v$ and $g$ are smooth. The trial spaces exhaust a form core, so $\Eion(R)\downarrow\Eion$; by the gap, $1-\ip{\phi_R}{\phi}^2\leq(\Eion(R)-\Eion)/\gamma$, and since both are positive, $\|\phi_R-\phi\|\to0$. For $|x|>R$ put
\[
 a_R(x)=\ip{\phi_R}{U(x)}\in(0,1] .
\]
Since $U$ is smooth and positive off the diagonal, $a_R$ is smooth on $\{|x|>R\}$. The zero extension of $\phi_R$ is in the form domain of $h_g$, and for almost every $|x|>R$, $U(x)\in D(h_g)$. Green's formula inside $B_R$, with the outward normal derivative $\partial_n\phi_R\leq0$ and $U>0$, gives
\[
 \begin{aligned}
 \ip{h_gU(x)}{\phi_R}
 &=(\Eion(R)-\Eion)a_R(x)
 +\tfrac12\int_{\partial B_R}g^2 U(x,y)\,\partial_n\phi_R(y)\dd S(y)\\
 &\leq (\Eion(R)-\Eion)a_R(x).
 \end{aligned}
\]
Projecting \eqref{cond} onto $\phi_R$ and bounding $W_x(y)\leq(|x|-R)^{-1}$ on $B_R$ gives, everywhere by continuity,
\begin{equation}\label{ionineq}
 L_ga_R\geq (u-\eta_R)a_R,\qquad
 \eta_R(x)=\Eion(R)-\Eion+(|x|-R)^{-1}\qquad(|x|>R).
\end{equation}

\begin{lemma}\label{overlap}
For each $0<\delta<1/4$ and all sufficiently large $R$, $a_R(x)\geq1-\delta$ outside a ball whose radius may depend on $R$. In particular $U(x)\to\phi$ in $L^2(\mu)$ as $|x|\to\infty$.
\end{lemma}

\begin{proof}
\idea Where $a_R$ is not close to one, \eqref{ugap} makes it a strict supersolution, and we compare it with a slowly rising logistic profile; the finite mass of $\mu$ replaces a boundary condition at infinity.

Let $c_\delta=\gamma\big(1-(1-\delta/4)^2\big)$. Choose $R$ with $\|\phi_R-\phi\|<\delta/4$ and $\Eion(R)-\Eion<c_\delta/4$, then $r_0>R$ with $\eta_R<c_\delta/2$ on $\{|x|\geq r_0\}$, and write $a=a_R$. Where $|x|\geq r_0$ and $a\leq1-\delta/2$, we have $\ip{\phi}{U(x)}<1-\delta/4$, so $u\geq c_\delta$ by \eqref{ugap} and $L_ga\geq\frac{c_\delta}{2}a$ by \eqref{ionineq}. For $r=|x|\geq r_0$ and $k>0$ let
\[
 \sigma_k(r)=\frac{1-\delta/2}{1+K\exp(-k(r-r_0))},
\]
with $K$, independent of $k$, so large that $\sigma_k(r_0)<\min_{|x|=r_0}a$. Since $0\leq \sigma_k'\leq k\sigma_k$, $|\sigma_k''|\leq k^2 \sigma_k$ and $-\sigma_k'/r\leq0$, we have $L_g\sigma_k\leq (\frac{k^2}{2}+k\|\beta\|_\infty)\sigma_k\leq \frac{c_\delta}{2}\sigma_k$ for small $k$. Where $a<\sigma_k$, hence $a<1-\delta/2$, the ratio $Q=a/\sigma_k$ satisfies
\[
 -\Div(g^2 \sigma_k^2\nabla Q)=2g^2(\sigma_k L_ga-aL_g\sigma_k)\geq0 .
\]
Let $Q_-=(1-Q)_+\leq1$; it vanishes near $|x|=r_0$. Multiply by $\chi_n^2 Q_-$, with $\chi_n$ the inner cutoffs of the proof of Lemma~\ref{lem:forms} at scale $n$, and integrate by parts (allowed by Lemma~\ref{lem:approx}(iii), the coefficients being smooth on the exterior). Since $\nabla Q_-=-\one_{\{Q<1\}}\nabla Q$, Cauchy--Schwarz gives
\[
 \int\chi_n^2|\nabla Q_-|^2 \sigma_k^2\dd \mu
 \leq4\int Q_-^2|\nabla\chi_n|^2 \sigma_k^2\dd \mu\longrightarrow0,
\]
because $\mu$ has mass one. So $Q_-$ is constant on the connected exterior, hence zero, and $a\geq \sigma_k(|x|)\to1-\delta/2$ as $|x|\to\infty$. Finally $\ip{U(x)}{\phi}\geq a_R(x)-\|\phi_R-\phi\|\geq1-5\delta/4$ for large $|x|$, and $\|U(x)-\phi\|^2=2-2\ip{U(x)}{\phi}$.
\end{proof}

\subsection{From the overlap to a small form}

Given $0<\delta<1/4$, choose $R$ and then $r_\delta$ so that $a_R\geq1-\delta$ and $\eta_R\leq\delta^2$ on $\{|x|>r_\delta\}$, and apply Lemma~\ref{strictlemma} there with $m_0=1-\delta$ and $\tau=1-2\delta$. In \eqref{subtract} the coefficient of $\int|\nabla f|^2\,d\mu$ becomes $\delta$, and that of the zeroth-order term $2(1-\delta)\eta_R\leq2\delta^2$; in the version with $dx$ we use $|\nabla f-\beta f|^2\le2|\nabla f|^2+2\|\beta\|_\infty^2|f|^2$. Thus for every $\eps>0$ and all test functions $f$ supported outside a large ball,
\begin{equation}\label{small}
 \int u |f|^2\,d\mu
 \leq\eps\int(|\nabla f|^2+|f|^2)\,d\mu ,
\end{equation}
and likewise with $dx$. With $dx$ and translates of a fixed cutoff, $\int_{B_2(x)} u\,dx\to0$ as $|x|\to\infty$. Splitting $f$ with an exterior cutoff and bounding the continuous $u$ on a ball gives, in either measure and for every $\eps>0$,
\begin{equation}\label{eq:globalu}
 \int u|f|^2\dd\mu\leq\eps\int|\nabla f|^2\dd\mu
                            +C_\eps\int|f|^2\dd\mu
 \qquad(f\in C_c^\infty(\R^3)).
\end{equation}

\paragraph{The form domain and the signed bound.} On test functions, $h_g[f]=\frac12\int|\nabla f|^2\,d\mu+(E-2\Eion)\int|f|^2\,d\mu-\int u|f|^2\,d\mu$. By \eqref{eq:globalu} with $\eps=1/4$ and $u\geq0$, the form of $h_g$ plus a constant is equivalent to the squared $H^1(\mu)$ norm, and test functions are dense in both (Lemma~\ref{lem:approx}(i) with one position), so the form domain of $h_g$ is $H^1(\mu)$. Next, $\frac{\Delta g}{2g}=\frac12\Div\beta+\frac12|\beta|^2$, and integrating the divergence term by parts bounds its contribution to $\int\frac{\Delta g}{2g}|f|^2$ by $\|\beta\|_\infty\|f\|_2\|\nabla f\|_2$. With $v=E-\Eion+\Delta g/(2g)-u$, the $dx$ version of \eqref{eq:globalu} and Young's inequality, this proves \eqref{signed}. The estimate concerns the signed form of $v$, and the same equivalence identifies the form domain of $h$ with $H^1(\R^3)$ whether or not $v_\pm$ are separately form bounded. Finally, for $f\in H^1(\mu)$ we have $\nabla(gf)=g(\nabla f+\beta f)\in L^2(dy)$, so Hardy's inequality and the norm equivalence give
\begin{equation}\label{yhardy}
 \sup_x\|W_x f\|_{L^2(\mu)}\leq
 2\|\nabla(gf)\|_{L^2(dy)}
 \leq C\big(\|\sqrt{h_g}\, f\|+\|f\|\big).
\end{equation}

\subsection{Pointwise decay of the correction}\label{sec:pointdecay}

The smallness \eqref{small} still allows narrow peaks of $u$; we exclude them by a uniform modulus of continuity. By \eqref{eq:globalu} with $\eps=1/4$ in $dx$, \eqref{strictform} holds on all balls with $\vartheta=1/2$ and $C_0=C_{1/4}$, and $\int u\,dx$ is uniformly bounded on balls of fixed radius. Since $\beta$ is bounded, Lemma~\ref{lem:lapuniform} gives \eqref{h2} uniformly on all balls of radius two, so $\nabla_x U$ and $\sqrt{h_g}\, U$ are uniformly locally in $L^6_x$.

We apply Lemma~\ref{lem:commonboot} with $\mathcal K=L^2(\mu)$, $A=h_g+1$, $V_x=W_x$ and $u+1$ in place of $u$, to \eqref{cond} rewritten as
\[
 (-\tfrac12\Delta_x+A)U=\beta\cdot\nabla_xU+(u+1)U-W_xU .
\]
The pair bound is \eqref{yhardy}, and the domain conditions were checked in Section~\ref{construct}. On concentric balls of radii two and one this gives a common modulus of continuity of the continuous function $u$ on all unit balls. If $u\geq2c>0$ along a sequence of points tending to infinity, then $u\geq c$ on balls of a fixed radius around them, contradicting $\int_{B_2(x)}u\,dx\to0$. Hence $u(x)\to0$ as $|x|\to\infty$, which with \eqref{signed} proves the assertions of Theorem~\ref{tail} about the potential, in particular \eqref{asy}.

In the Kohn--Sham gauge $v_s=\Delta g/(2g)$ of the introduction, the occupied eigenvalue is zero and \eqref{asy} says that $\vxc+v_{\rm H}\to\Eion-E$ at infinity. When $v\to0$, it gives $v_s\to\Eion-E$; after subtracting this constant, so that the Kohn--Sham potential vanishes at infinity, the occupied eigenvalue is $E-\Eion$. This is the physics statement that the highest occupied Kohn--Sham eigenvalue is minus the ionization energy, derived by Katriel and Davidson \cite{KD}, Levy, Perdew and Sahni \cite{LPS} and Almbladh and von Barth \cite{AvB85}. The rigorous results \cite{CHO81,Briet85,Goto} concern the conditional state itself; $u$ also contains its derivatives, which is why Lemmas~\ref{lem:lapuniform} and~\ref{lem:commonboot} are needed.

\section{The spectral threshold}\label{spectral}

We prove \eqref{threshold} and the value $\alpha^2/8$ for exponentially decaying densities, which completes the proof of Theorem~\ref{tail}. Since $\rho=2g^2$, the right side of \eqref{threshold} is
\[
 \Lambda_\rho=\lim_{R\to\infty}\ \inf_{0\neq f\in C_c^\infty(\{|x|>R\})}\frac{\frac12\int|\nabla f|^2\dd\mu}{\int|f|^2\dd\mu},
\]
the least kinetic cost, measured in $\mu$, of localizing one electron far away. The two-body case of the HVZ theorem (Hunziker, van Winter, Zhislin \cite{Zhislin}) identifies $\inf\sigma_\ess(H)$ with $\Eion+\nu$ under \eqref{eq:class} alone (since $v$ need not have a limit at infinity, we include the short proof); the ground-state representation and $u\to0$ then give $\nu=E-\Eion+\Lambda_\rho$.

\paragraph{The two-body HVZ theorem.} The determinants of \eqref{c2:escape} vanish on $B_R\times B_R$, so they are weakly null, and \eqref{c2:weyl} gives $\inf\sigma_\ess(H)\leq\Eion+\nu$. For the lower bound fix $\Eion<c<\nu$. The spectral projection $P_c=\one_{(-\infty,c)}(h)$, spin included, has finite rank, and $h\geq \Eion P_c+c(1-P_c)$. Adding this in both positions, using $W\geq0$ and discarding $(c-\Eion)(1-P_c)\otimes(1-P_c)\geq0$,
\[
 H\geq (\Eion+c)I-(c-\Eion)P_c\otimes P_c
\]
as forms, also on fermions. Along a normalized weakly null sequence $P_c\otimes P_c$ tends to zero, so $\inf\sigma_\ess(H)\geq \Eion+c$ by \eqref{c2:weyl}; let $c\uparrow\nu$.

\paragraph{The threshold in terms of the density.} By \eqref{eq:conjugate} and $v=E-\Eion+\Delta g/(2g)-u$, for test functions $f$,
\[
 h[gf]-(E-\Eion)\|gf\|_2^2
   =\tfrac12\int|\nabla f|^2\dd \mu-\int u|f|^2\dd \mu .
\]
Multiplication by $g$ maps $C_c^\infty(\{|x|>R\})$ onto itself with $\|gf\|_2=\|f\|_{L^2(\mu)}$, and in the quotient defining $\nu_R$ the term with $u$ lies between $0$ and $\sup_{|x|>R}u\to0$. Hence $\nu=E-\Eion+\Lambda_\rho$, which is finite by \eqref{signed} applied to translates of a fixed test function. With the HVZ statement,
\[
 \inf\sigma_\ess(H)=\Eion+\nu=E+\Lambda_\rho ,
\]
which is \eqref{threshold}.

\paragraph{Exponential decay.} Let $\rho(x)=ce^{-\alpha|x|}(1+o(1))$. Since the ratio of the weights tends to a constant, $\Lambda_\rho$ is unchanged if $\rho$ is replaced by $e^{-\alpha|x|}$. For $f=e^{\alpha|x|/2}F$ with $F$ supported away from the origin, \eqref{eq:conjugate} with $e^{-\alpha|x|/2}$ in place of $g$ and $\Delta e^{-\alpha r/2}=(\alpha^2/4-\alpha/r)e^{-\alpha r/2}$ turn the quotient into that of $-\frac12\Delta+\frac{\alpha^2}{8}-\frac{\alpha}{2|x|}$ on $L^2(dx)$. On $\{|x|>R\}$ it is at least $\alpha^2/8-\alpha/(2R)$. Conversely, $F(x)=R^{-3/2}\zeta((x-3R\mathbf e)/R)$, with $|\mathbf e|=1$ and $\zeta$ normalized and supported in the unit ball, has quotient at most $\alpha^2/8+R^{-2}\|\nabla\zeta\|_2^2/2$. Hence $\inf\sigma_\ess(H)-E=\Lambda_\rho=\alpha^2/8$, which proves Theorem~\ref{tail}. If $v\to0$ at infinity, then $\nu=0$ and this reads $\alpha=2\sqrt{2(\Eion-E)}$, the classical relation between the decay of the density and the ionization energy (M.~and T.~Hoffmann-Ostenhof \cite{HO}, Ahlrichs, M.~and T.~Hoffmann-Ostenhof and Morgan \cite{AHHM81}, Katriel and Davidson \cite{KD}, and Levy, Perdew and Sahni \cite{LPS}). Here the same formula holds with $\Eion-E$ replaced by the distance to the essential spectrum, for potentials with no limit at infinity.

\begin{remark}
A simple ground eigenvalue can lie at the threshold of the essential spectrum. The real analytic density $\rho=C(1+|x|^2)^{-p}$, $p>3/2$, $\int\rho=2$, satisfies \eqref{eq:class} and has bounded logarithmic gradient. For $f(x)=\zeta(x/R)$ with a fixed nonzero $\zeta\in C_c^\infty(\{1<|x|<2\})$, the numerator in \eqref{threshold} is $O(R^{1-2p})$ and the denominator is at least a constant times $R^{3-2p}$, so $\Lambda_\rho=0$. Theorems~\ref{thm:main} and~\ref{inverse} give a simple ground state, and \eqref{threshold} gives $\inf\sigma_\ess(H)=E$.
\end{remark}

\section{Failure of Lieb's class and the need for ensembles}\label{sec:limits}

We give two strictly positive, real analytic densities on $\R^3$ whose admissible inverses (Theorem~\ref{thm:main}) cannot be improved. In Section~\ref{c3:sec:tail} an oscillation in the tail of the density puts the inverse outside Lieb's class $L^{3/2}+L^\infty$ \cite{Lieb}. In Section~\ref{c3:sec:ensemble} a degenerate open shell gives a density that only a mixture can represent (that degeneracy can obstruct pure representability goes back to Levy \cite{Levy82} and Lieb \cite[Theorem~3.4]{Lieb}); this proves the last part of Theorem~\ref{thm:pure}.

\subsection{Oscillations in the tail}\label{c3:sec:tail}

Throughout this subsection $s=\sqrt{1+|x|^2}$ and $\rho$ is the density \eqref{rhoexample}, with $0<\delta<\frac14$. Two derivatives turn the relative oscillation $\delta\sin(s^2)/s$ of $\rho$ into the pointwise leading term $-\delta s\sin(s^2)=\frac\delta2\frac{d}{ds}\cos(s^2)$ of $\Delta g/(2g)$ (Figure~\ref{fig:tail}). Its sign parts have local averages of order $\delta R$ at distance $R$, while the signed term is a derivative of a bounded function, whose local averages stay bounded. For one electron $v=\Delta g/(2g)$ up to a constant by \eqref{eq:one}, and the obstruction is visible at once. For general $N$ and $\lambda$ the extra work is to control the multiplier $q$ in $v=\Delta g/(2g)+q$; we do so only in averages over translated test functions, which suffices because $q$ is bounded above and $q_-$ is form bounded.

\paragraph{Earlier examples.} The explicit densities of Englisch and Englisch \cite{Englisch} that no potential in Lieb's class represents fail through a local singularity, such as a kink (one of them is reproduced in \cite[Section~IV.G, Eq.~(36)]{WBSBW14}). The three-electron density of the AI-generated preprint \cite{OpenAI278} has no noninteracting ground ensemble in Lieb's class; translated test functions are used there as well. As stated in the abstract of \cite{He26}, He gives, for each $N\geq2$, a positive, real analytic, radially decreasing and exponentially decaying density with a much faster tail oscillation, of type $\sin(e^{2t})$ with $t=\sqrt{1+|x|^2}$, that is not the density of an interacting ground state or ground ensemble for any potential in Lieb's class, because finite-energy ground-state densities satisfy $\Delta\rho\in L^1$ and his does not. Our density has $|\Delta\rho|\leq Cs\,e^{-s}$, so this necessary condition does not detect it. Proposition~\ref{prop:tail} holds for every $N\geq1$ and $\lambda\geq0$, including the Kohn--Sham case $\lambda=0$, shows that an admissible inverse exists, with a bounded signed form, and gives the exact growth of both sign parts; the exclusion of Lieb's class then uses the uniqueness theorem (Theorem~\ref{thm:continuous}) instead of an elementary necessary condition.

\begin{proposition}[Oscillations in the tail]\label{prop:tail}
Let $N\geq1$ and $\lambda\geq0$. The density \eqref{rhoexample} is strictly positive, radial, real analytic, a Schwartz function and strictly decreasing in $|x|$. In particular it satisfies condition~\textup{(ii)} of Theorem~\ref{thm:main}. Let $v$ be the admissible potential of Theorem~\ref{thm:main} representing $\rho$, which is unique up to an additive constant, and write $v_\pm=\max\{\pm v,0\}$. Then, for every choice of the constant and every $f\in C_c^\infty(\R^3)$,
\begin{equation}\label{parts}
 \int v_\pm|f_R|^2=\frac{\delta R}{\pi}\|f\|_2^2+O_f(1)\quad(R\to\infty),\qquad
 f_R(x)=f(x-Re_1),
\end{equation}
where $e_1$ is the first coordinate vector, while the signed averages stay bounded, $\int v|f_R|^2=O_f(1)$. Consequently neither $v_+$ nor $v_-$ is relatively form bounded with respect to the Laplacian. No potential in $L^{3/2}+L^\infty$, taken as a form sum, represents $\rho$ by a ground ensemble, and neither does any admissible potential that is bounded below pointwise.

For $N=2$ and $\lambda=1$, the ground state of $H(v)$ is simple, its energy $E$ is isolated, $\inf\sigma_{\ess}(H(v))-E=\frac18$, and $v$ satisfies \eqref{signed}.
\end{proposition}

\begin{proof}
\smallskip\noindent\emph{Step 1: the density and the leading term.}
Write $a(s)=s^{-1}\sin(s^2)$, so that $\rho=C_{N,\delta}e^{-s}(1+\delta a(s))$. Since $1+|x|^2>0$, $s$ is real analytic, and so is $\rho$; every derivative of $\rho$ is bounded by $e^{-s}$ times a polynomial, so $\rho$ is a Schwartz function. Since $s\geq1$,
\[
 |a|\leq1,\qquad |a'|=|2\cos(s^2)-s^{-2}\sin(s^2)|\leq3,\qquad
 -(1+\delta a)+\delta a'\leq-1+4\delta<0 .
\]
Hence $\rho>0$ and $\frac{d}{ds}\log\rho=-1+\delta a'/(1+\delta a)<0$, so $\rho$ is strictly decreasing in $|x|$. The same bounds show that $\nabla\log\rho=(-1+\delta a'/(1+\delta a))\nabla s$ is bounded, so $g=\sqrt{\rho/N}\in H^1$. For the second derivatives we use
\[
 a''(s)=-4s\sin(s^2)+O(s^{-1}),\qquad |\nabla s|^2=1-s^{-2},\qquad \Delta s=\frac2s+\frac1{s^3}.
\]
In $\Delta\log\rho$ the only unbounded contribution is $\delta a''|\nabla s|^2/(1+\delta a)=-4\delta s\sin(s^2)+O(1)$, where we used that $a\,a''$ is bounded. With $\Delta g/(2g)=\frac14\Delta\log\rho+\frac18|\nabla\log\rho|^2$ this gives
\begin{equation}\label{lead}
 \frac{\Delta g}{2g}=-\delta s\sin(s^2)+O(1).
\end{equation}
Being analytic and positive, $\rho$ satisfies condition~(ii) of Theorem~\ref{thm:main}.

\smallskip\noindent\emph{Step 2: the multiplier.}
By Section~\ref{sec:physical}, $v=\Delta g/(2g)+q$ up to a constant, with $q$ from Lemma~\ref{lem:q}. We use only $q\leq C_0$ and the bound \eqref{eq:scalar} in $H^1(g^2\dd x)$, applied to $f_R/g$: since $g\nabla(f_R/g)=\nabla f_R-f_R\nabla\log g$ and $\nabla\log g$ is bounded, $\int q_-|f_R|^2\leq\frac12\int|\nabla f_R-f_R\nabla\log g|^2+C\|f\|_2^2=O_f(1)$. Thus $\int|q||f_R|^2=O_f(1)$. A constant shift of $v$ changes \eqref{parts} by $O(\|f\|_2^2)$, and since $|v_\pm-(v_0)_\pm|\leq|v-v_0|$ for $v_0=-\delta s\sin(s^2)$, \eqref{lead} shows that replacing $v$ by $v_0$ in \eqref{parts} costs only $O_f(1)$.

\smallskip\noindent\emph{Step 3: averaging on translated supports.}
Note that $(v_0)_+=\delta s(-\sin s^2)_+$ and $(v_0)_-=\delta s(\sin s^2)_+$. Each function $(\pm\sin t)_+-1/\pi$ is $2\pi$-periodic with mean zero, so it has a bounded periodic primitive $\Pi_\pm$. On the support of $f_R$ we have $s=R+O_f(1)$, so replacing $\delta s$ by $\delta R$ in $(v_0)_\pm$ costs $O_f(1)$. After translating back to the support of $f$, the phase is $t(y)=s^2=1+|Re_1+y|^2$, with $\partial_1t=2(R+y_1)$. For $R$ larger than twice the radius of $\supp f$, an integration by parts in $y_1$ gives
\[
 \int \Pi_\pm'(t(y))|f(y)|^2\dd y
 =-\int \Pi_\pm(t(y))\,\partial_1\Big(\frac{|f(y)|^2}{2(R+y_1)}\Big)\dd y=O_f(R^{-1}).
\]
Thus $\int(\pm\sin s^2)_+|f_R|^2=\pi^{-1}\|f\|_2^2+O_f(R^{-1})$, and multiplying by $\delta R$ proves \eqref{parts}.

\smallskip\noindent\emph{Step 4: form bounds.}
Since $\|f_R\|_{H^1}=\|f\|_{H^1}$ while the integrals in \eqref{parts} tend to infinity, neither $v_+$ nor $v_-$ has a finite relative form bound with respect to $-\Delta$. In particular $v$ is unbounded below. By the uniqueness part of Theorem~\ref{thm:main}, every admissible representative of $\rho$ is $v$ plus a constant, so none of them is bounded below pointwise.

Moreover, relative to $-\frac12\Delta+v_+$ the form bound of $v_-$ is \emph{exactly one}: the infimum of the $\alpha$ for which
\[
 \int v_-|f|^2\leq\alpha\Big(\frac12\int|\nabla f|^2+\int v_+|f|^2\Big)+C_\alpha\|f\|_2^2
 \qquad\text{for all }f\in H^1\cap L^2(v_+\dd x)
\]
holds for some $C_\alpha$ is $1$, and it is attained. For $\alpha<1$, testing with $f_R$ gives $(1-\alpha)\delta R\|f\|_2^2/\pi\leq O_f(1)$ by \eqref{parts}. For $\alpha=1$ the inequality is \eqref{eq:admissible} on $C_c^\infty$, and it extends by Fatou's lemma along the approximations of Lemma~\ref{lem:approx}(iii), since $v_+\leq|\Delta g/(2g)|+C_0$ is locally bounded.

On the other hand, the signed form is bounded on $H^1$, as for every density \eqref{eq:class} with bounded $\beta=\nabla\log g$: integrating the divergence in $\Delta g/(2g)=\frac12(\Div\beta+|\beta|^2)$ by parts gives $|\int\frac{\Delta g}{2g}|f|^2|\leq\eps\|\nabla f\|_2^2+C_\eps\|f\|_2^2$. Together with $q\leq C_0$ and \eqref{eq:admissible} this gives $-\frac12\|\nabla f\|_2^2-C\|f\|_2^2\leq\int v|f|^2\leq\eps\|\nabla f\|_2^2+C_\eps\|f\|_2^2$ for $f\in C_c^\infty$, and polarization gives a bounded sesquilinear form on $H^1\times H^1$. Applied to $f_R$, whose $H^1$ norm does not depend on $R$, this gives $\int v|f_R|^2=O_f(1)$; the leading terms in \eqref{parts} cancel. This is the simplest instance of the form boundedness of distributional potentials on the energy space, characterized by Maz'ya and Verbitsky \cite{MazyaVerbitsky}.

\smallskip\noindent\emph{Step 5: exclusion of Lieb's class.}
Suppose that $\widetilde v=v_1+v_2$, with $v_1\in L^{3/2}$ and $v_2\in L^\infty$, has a ground ensemble of density $\rho$ for the form sum. Theorem~\ref{thm:main} does not apply directly, since $\widetilde v$ need not be in $L^2_\loc$. By Sobolev's inequality and since $v_1$ minus a bounded part has small $L^{3/2}$ norm, $\widetilde v$ is infinitesimally form bounded with respect to $-\Delta$; so by the KLMN theorem and Hardy's inequality the form of $H(\widetilde v)$ is closed on $H^1_{\rm as}$ with the fermionic tests as a core. Since $g$ is continuous, positive and in $H^1$, both $\widetilde v$ and $v$ belong to the class of Theorem~\ref{thm:continuous}, whose uniqueness proof (Section~\ref{sec:lowerunique}) does not use the present section. So $\widetilde v=v+c$, which contradicts \eqref{parts}, because $\int |\widetilde v||f_R|^2\leq\|v_1\|_{3/2}\|f\|_6^2+\|v_2\|_\infty\|f\|_2^2=O_f(1)$.

\smallskip\noindent\emph{Step 6: two electrons.}
For $N=2$ and $\lambda=1$ we have $\rho=C_{2,\delta}e^{-|x|}(1+o(1))$ and $\nabla\log\rho\in L^\infty$, so Theorem~\ref{tail} applies with decay rate $1$ (the quotient in \eqref{threshold} involves only $\rho$, not the limit of $\nabla\log\rho$, which does not exist). It gives \eqref{signed} and the distance $\frac18$ to the essential spectrum, and Theorem~\ref{inverse} gives simplicity. Here \eqref{asy} transfers the pointwise expansion \eqref{lead} to $v$; for general $N$ and $\lambda$ only the averaged statements are proved.
\end{proof}

\begin{remark}
The signed form of Step~4 is continuous on $H^1$, but it need not be a Lebesgue integral. For $f\neq0$ as in \eqref{parts} let $F=\sum_{n\geq n_0}n^{-1}f_{n^2}$, with $n_0$ so large that the supports are disjoint. Then $\|F\|_{H^1}^2=\sum_n n^{-2}\|f\|_{H^1}^2<\infty$, while \eqref{parts} gives $\int v_+|F|^2=\int v_-|F|^2=\infty$.
\end{remark}

\subsection{A density that requires an ensemble}\label{c3:sec:ensemble}

That degeneracy obstructs pure representability goes back to Levy \cite{Levy82} and Lieb. Lieb's Theorem~3.4 \cite{Lieb} rests on a degeneracy argument, and its proof passes from weak to physical coupling by a dilation. Lieb's Theorem~4.8 \cite{Lieb} gives a noninteracting density whose minimum over determinants exceeds the pure minimum.
The angular obstruction in our example is Lemma~\ref{lem:harmproducts}(b): two complex $d$ harmonics $F,G$ cannot have $|F|^2+|G|^2$ constant and nonzero.
Spinless lattice analogues are due to Penz and van Leeuwen \cite{Graphs,PvL}. We add spin (a spinor has four real components, so the shell needs at least five real orbitals), an explicit trap with an irreducible ground space, a positive analytic density to which Theorem~\ref{thm:main} applies, the exclusion of all admissible and distributional potentials, and a gap uniform over an interval of couplings containing $0$ and $1$ (Corollary~\ref{c3:trapuniform}). Lemmas~\ref{lem:harmproducts} and~\ref{lem:spherenode} are used again in Parts~II and~IV.

\begin{lemma}[Products of spherical harmonics]\label{lem:harmproducts}
\emph{(a)} Let $Y_1,\ldots,Y_{2\ell+1}$ be a real basis of the spherical harmonics of degree $\ell$ on $\mathbb S^2$. The products $Y_iY_j$ with $i\leq j$ are linearly independent. If the basis is orthonormal, $Y=(Y_i)_i$ and $Q$ is a real symmetric matrix, then
\[
 Y^\top Q Y=\mathrm{const}
 \quad\Longrightarrow\quad Q=\frac{\Tr Q}{2\ell+1}\,I .
\]
\emph{(b)} Let $\phi=(\phi_i)_i$ be a finite family of real functions, and consider a spinor with components $a^\top\phi$ and $b^\top\phi$ for complex vectors $a,b$. Its density is $\phi^\top Q\phi$ for a real positive semidefinite matrix $Q$ of rank at most four. In particular, a normalized spinor in a single shell, $\phi_i(x)=u(|x|)Y_i(x/|x|)$ with a common radial factor $u$, can have a radial density only if $2\ell+1\leq4$. The same holds for spinors built from the $Y_i$ on the sphere alone.
\end{lemma}

Part~(a) is the standard Clebsch--Gordan decomposition $\mathrm{Sym}^2\mathcal H_\ell\cong\bigoplus_{L=0,2,\ldots,2\ell}\mathcal H_L$ with nonvanishing Gaunt coefficients; we include the short argument. Part~(b) is the spinor version of the decomposition of a complex state into its real and imaginary parts, which Penz and van Leeuwen use for spinless states \cite[Lemma~3]{PvL}.

\begin{proof}
For (a), let $\mathcal H_L$ be the real spherical harmonics of degree $L$. Multiplication $\mathrm{Sym}^2\mathcal H_\ell\to C(\mathbb S^2)$ is rotation equivariant, and its image, the span $\mathcal L$ of the $Y_iY_j$, consists of restrictions of homogeneous polynomials of degree $2\ell$, that is, lies in $\bigoplus_{L\in\{0,2,\ldots,2\ell\}}\mathcal H_L$. This representation is multiplicity free, so the invariant subspace $\mathcal L$ is the sum of the $\mathcal H_L$ on which it has a nonzero component. It contains the square of the zonal harmonic $P_\ell(e\cdot\omega)$, whose Legendre expansion $P_\ell^2=\sum_{L}c_LP_L$ has $c_L>0$ for every even $L\leq2\ell$ (Adams' linearization formula; equivalently, the Clebsch--Gordan coefficient $\langle\ell0\,\ell0|L0\rangle$ is nonzero for even $L$). Hence $\mathcal L$ is the whole sum, of dimension $\sum_{k=0}^\ell(4k+1)=(\ell+1)(2\ell+1)$, which is the number of products $Y_iY_j$ with $i\leq j$. So these products are independent.

If the basis is orthonormal, the addition theorem gives $Y^\top Y=\sum_iY_i^2=(2\ell+1)/(4\pi)$. If $Y^\top QY=c$, then $Y^\top(Q-\frac{4\pi c}{2\ell+1}I)Y=0$, and independence of the products forces all entries of this symmetric matrix to vanish. Taking the trace identifies the scalar.

For (b), since $\phi$ is real and the imaginary part of $\bar aa^\top$ is antisymmetric, the density is $\phi^\top Q\phi$ with $Q=\operatorname{Re}(\bar aa^\top+\bar bb^\top)=\operatorname{Re}a\operatorname{Re}a^\top+\operatorname{Im}a\operatorname{Im}a^\top+\operatorname{Re}b\operatorname{Re}b^\top+\operatorname{Im}b\operatorname{Im}b^\top$, of rank at most four. For a single shell the density is $u(|x|)^2\,Y^\top QY$. Since the spinor is normalized, $u\neq0$ on a set of radii of positive measure, and on these radii a radial density forces $Y^\top QY$ to be constant on the sphere. By (a), $Q$ is a nonzero multiple of the identity, of rank $2\ell+1$, so $2\ell+1\leq4$. The argument on the sphere is the same without the radial factor.
\end{proof}

\begin{lemma}[Absence of spherical nodes]\label{lem:spherenode}\label{arg:sphere}
Let $H$ be a Schr\"odinger Hamiltonian of the form \eqref{eq:H} on $\R^3$ with an admissible external potential. Suppose that all its ground vectors belong to $H^1$, have continuous densities, and cannot vanish on a nonempty open subset of configuration space unless they are zero. Then the spherical average of every continuous ground-ensemble density is strictly positive at every positive radius.
\end{lemma}

For atoms this is \cite[Theorem~1.2]{Positive} (see also \cite{PositiveJournal}): if the density vanished on a sphere, confining all particles inside it would cost no energy and give a ground vector vanishing on an open set. Their argument applies here; we indicate the two points where the potential, which is only admissible, and the ensemble enter.

\begin{proof}
A continuous nonnegative density with zero spherical average at $r_0>0$ vanishes on the sphere $|x|=r_0$. Suppose that this happens for the density of a normalized ground vector $\Psi$ of energy $E$. In polar coordinates $x_1=r\omega$, the map $r\mapsto\Psi(r\,\cdot\,,\cdot)$, with values in $L^2$ of the angle, the other positions and the spins, is $H^1$ near $r_0$ and its norm vanishes at $r_0$, so the extension by zero of its restriction to $r<r_0$ is still $H^1$. Doing this in every position (by antisymmetry the zero occurs in each), we get
\[
 \Psi_{r_0}=\one_{\{|x_1|,\ldots,|x_N|<r_0\}}\Psi\in H^1,\qquad \nabla \Psi_{r_0}=\one_{\{|x_1|,\ldots,|x_N|<r_0\}}\nabla\Psi .
\]
This is where the potential enters: $\Psi_{r_0}$ is antisymmetric and compactly supported, so it lies in the form domain by Lemma~\ref{lem:forms}, and on its support all terms of the form are ordinary integrals by \eqref{eq:local-b} and \eqref{eq:Hardy}. Since $\Psi_{r_0}$ and its gradient are those of $\Psi$ times one indicator, the eigenvalue equation gives $0=(H-E)(\Psi_{r_0},\Psi)=(H-E)[\Psi_{r_0}]$. So $\Psi_{r_0}$ is a ground vector, nonzero by the hypothesis, and it vanishes on the open set where some $|x_i|>r_0$, a contradiction.

For an ensemble $\Gamma=\sum_kw_k|\Psi_k\rangle\langle\Psi_k|$ of orthonormal ground vectors, $\rho_\Gamma\geq w_k\rho_{\Psi_k}$ everywhere, by continuity, so a zero of the spherical average of $\rho_\Gamma$ is one of every $\rho_{\Psi_k}$ with $w_k>0$.
\end{proof}

\begin{proposition}[A fivefold open shell]\label{prop:pure}
Let $N=9$, $\lambda=1$ and $M=\R^3$. For $\kappa,\tau>0$ consider the harmonic potential with a Gaussian perturbation
\[
 v_{\kappa,\tau}(x)=\tau^2\Big(\frac12|\tau x|^2+\kappa e^{-|\tau x|^2}\Big).
\]
There are $\kappa>0$ and $\tau_0>0$ such that for every $\tau\geq\tau_0$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ground space of $H(v_{\kappa,\tau})$ has dimension ten. It carries the tensor product of the $\ell=2$ representation of $\mathrm{SO}(3)$ and the defining representation of $\mathrm{SU}(2)$, so it consists of five spin doublets.
\item The density $\rho$ of the normalized ground projection is strictly positive and real analytic, satisfies \eqref{eq:class}, and $\FLL(\rho)>\FL(\rho)$.
\item No pure ground state of any admissible potential has density $\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
\idea Eight electrons fill the $1s^21p^6$ core, and the ninth sits in a $d$ shell, which by Lemma~\ref{lem:harmproducts}(b) no single spinor fills isotropically; the rotations protect this multiplet under weak repulsion, and a dilation, as in \cite[proof of Theorem~3.4]{Lieb}, turns weak coupling into coupling one in a steeper trap.

We first work with the unscaled operator
\[
 H_\lambda=H_0+\lambda W_1,\qquad H_0=\sum_{i=1}^9(h_\kappa)_i,\qquad h_\kappa=-\frac12\Delta+\frac12|x|^2+\kappa e^{-|x|^2},\qquad W_1=\sum_{i<j}\frac1{|x_i-x_j|},
\]
on $\bigwedge^9L^2(\R^3;\C^2)$, for small $\lambda>0$, and scale at the end.

\smallskip\noindent\emph{Step 1: the one-body operator.}
In the sector of angular momentum $\ell$, the radial oscillator has the simple eigenvalues $\ell+\frac32+2n$, $n\geq0$, spaced by $2$. For $0\leq\kappa<\frac12$ the bounded perturbation $\kappa e^{-r^2}$ moves each of them by at most $\kappa$, and the perturbed eigenvalue $E_{n\ell}(\kappa)$ is simple in its sector and analytic in $\kappa$ (Kato), with derivative at $\kappa=0$ equal to the expectation $\langle e^{-r^2}\rangle_{n\ell}$ in the unperturbed radial eigenfunction. So the levels $\frac32$ ($1s$), $\frac52$ ($1p$) and $\frac72$ ($1d$ and $2s$) stay ordered and separated from the levels near $\frac92$ and above. Within the third level, by $\int_0^\infty r^ke^{-br^2}\dd r=\frac12b^{-(k+1)/2}\,\Gamma(\frac{k+1}2)$,
\[
 \langle e^{-r^2}\rangle_{1d}=\frac{\int_0^\infty r^6e^{-2r^2}\dd r}{\int_0^\infty r^6e^{-r^2}\dd r}=2^{-7/2}
 \;<\;5\cdot2^{-9/2}=\frac{\int_0^\infty r^2(r^2-\frac32)^2e^{-2r^2}\dd r}{\int_0^\infty r^2(r^2-\frac32)^2e^{-r^2}\dd r}=\langle e^{-r^2}\rangle_{2s},
\]
so $E_{02}(\kappa)<E_{10}(\kappa)$ for small $\kappa>0$, and we fix such a $\kappa$. The spectrum of $h_\kappa$ then begins with the $1s$, $1p$ and $1d$ levels, of spatial multiplicities $1$, $3$ and $5$, followed by the $2s$ level. The $1s$ orbital $\phi_{1s}$ can be chosen strictly positive, by the strong maximum principle, and the $d$ orbitals are $u(|x|)Y_i(x/|x|)$, $i=1,\ldots,5$, with one radial factor $u$ and a real orthonormal basis $(Y_i)$ of spherical harmonics of degree two.

\smallskip\noindent\emph{Step 2: zero coupling.}
The lowest eigenvalue of $H_0$ on fermions fills the $1s$ and $1p$ levels with both spins, a core of eight electrons, and puts the ninth electron in one of the ten $d$ spin-orbitals. Since $\chi\mapsto\mathrm{core}\wedge\chi$ is linear and injective on spinors orthogonal to the core, every ground vector of $H_0$ is a single determinant $\mathrm{core}\wedge\chi$ with $\chi$ in the ten-dimensional $d$ shell. A rotation or spin rotation acts on each filled multiplet by its determinant, which is one, because $\mathrm{SO}(3)$ and $\mathrm{SU}(2)$ have no nontrivial one-dimensional representations. So the ground space $\operatorname{ran}P_0$ of $H_0$ carries the irreducible representation described in~(a). Let $E_0$ be the ground energy and $g_0>0$ the gap to the rest of the spectrum, which is discrete.

The density of $\mathrm{core}\wedge\chi$ is the radial core density plus the density of $\chi$. By Lemma~\ref{lem:harmproducts}(b) the latter is $u^2\,Y^\top QY$ with $Q\geq0$ of rank at most four and $\Tr Q=1$, which is not radial. Hence no ground vector of $H_0$ has a radial density. Every such density is at least $2\phi_{1s}^2$, so it is positive at the origin.

\smallskip\noindent\emph{Step 3: the ground space under weak repulsion.}
Using one unperturbed ground determinant as a trial state, and $W_1\geq0$, we get
\[
 E_0\leq E_\lambda=\inf\sigma(H_\lambda)\leq E_0+C\lambda,\qquad
 H_\lambda\geq H_0\geq E_0+g_0(1-P_0),
\]
where $C$ is the expectation of $W_1$ in the trial state, finite by Hardy's inequality. By the lower bound, $P_0$ is injective on $\operatorname{ran}\one_{(-\infty,E_0+g_0)}(H_\lambda)$, which therefore has dimension at most ten, and is nonzero for $C\lambda<g_0$, so that $E_\lambda$ is an eigenvalue. Since $H_0$, $H_\lambda$ and $P_0$ commute with $\mathrm{SO}(3)\times\mathrm{SU}(2)$, the restriction of $P_0$ to the ground space of $H_\lambda$ is an injective intertwiner into the irreducible representation $\operatorname{ran}P_0$, hence onto it. So the ground space of $H_\lambda$ has dimension ten and carries the same representation. We write $P_\lambda$ for its projection.

\smallskip\noindent\emph{Step 4: persistence of the obstruction.}
First, there is $\eta>0$ such that
\begin{equation}\label{c3:eta}
 \ip\Psi{H_0\Psi}\geq E_0+\eta\qquad\text{for every normalized $\Psi$ in the form domain of $H_0$ with radial density.}
\end{equation}
Otherwise there are such $\Psi_n$ with $\ip{\Psi_n}{H_0\Psi_n}\to E_0$. By the lower bound in Step~3, $\|(1-P_0)\Psi_n\|_2\to0$, and since $\operatorname{ran}P_0$ is finite dimensional a subsequence converges in $L^2$ to a normalized ground vector $\Psi_*$ of $H_0$. The densities converge in $L^1$, since $\|\rho_\Psi-\rho_{\Psi'}\|_1\leq N\|\Psi-\Psi'\|_2(\|\Psi\|_2+\|\Psi'\|_2)$, so $\rho_{\Psi_*}$ is radial, contradicting Step~2. A ground vector $\Psi_\lambda$ of $H_\lambda$ satisfies $\ip{\Psi_\lambda}{H_0\Psi_\lambda}\leq E_\lambda\leq E_0+C\lambda$, since $W_1\geq0$. Hence no ground vector of $H_\lambda$ has a radial density when $C\lambda<\eta$.

For the origin we need convergence in a stronger norm. Let $\Psi_\lambda$ be a normalized ground vector. Since $H_0\geq T$, the bound $\ip{\Psi_\lambda}{H_0\Psi_\lambda}\leq E_\lambda$ controls $\|\nabla\Psi_\lambda\|_2$, and Hardy's inequality then bounds $\|W_1\Psi_\lambda\|_2$ uniformly in $\lambda$. The form domains of $H_\lambda$ and $H_0$ coincide, by KLMN and Hardy, so we may move $\lambda W_1\Psi_\lambda\in L^2$ to the right side of the eigenvalue equation in form sense. This gives $\Psi_\lambda\in D(H_0)$ and
\[
 \|(H_0-E_0)\Psi_\lambda\|_2\leq E_\lambda-E_0+\lambda\|W_1\Psi_\lambda\|_2=O(\lambda).
\]
Since $|H_0-E_0|\geq g_0$ on $\operatorname{ran}(1-P_0)$, the component $(1-P_0)\Psi_\lambda$ tends to zero in the graph norm of $H_0$, at rate $O(\lambda)$ uniformly in $\Psi_\lambda$. Along any sequence $\lambda_n\to0$, a subsequence of normalized ground vectors $\Psi_{\lambda_n}$ therefore converges in this graph norm to a normalized ground vector $\Psi_*$ of $H_0$, and the densities at the origin converge by Lemma~\ref{lem:graph}, applied with coupling $0$ and potential $\frac12|x|^2+\kappa e^{-|x|^2}$. Since $\rho_{\Psi_*}(0)>0$ by Step~2, arguing by contradiction we find $\lambda_0>0$ with $C\lambda_0<\min\{g_0,\eta\}$ such that, for $0<\lambda\leq\lambda_0$, no ground vector of $H_\lambda$ has a radial density, and every ground vector has a density that is positive at the origin.

\smallskip\noindent\emph{Step 5: the density of the ground projection.}
Let $0<\lambda\leq\lambda_0$ and let $\rho_\lambda$ be the density of $P_\lambda/10$. It is radial, because $P_\lambda$ commutes with rotations, so by Step~4 it is not the density of any ground vector of $H_\lambda$. It is positive at the origin by Step~4. Ground vectors belong to $H^1$ globally, since $H_\lambda\geq H_0\geq T$, and Proposition~\ref{prop:analytic}(b), applied to the analytic potential $\frac12|x|^2+\kappa e^{-|x|^2}$, shows that $\rho_\lambda$ and the densities of all ground vectors are real analytic. Away from the pair diagonals, each spin component of a ground vector solves an elliptic equation with real analytic coefficients, so it is real analytic there by analytic hypoellipticity (Morrey--Nirenberg). The complement of the diagonals, which have codimension three, is connected, so a ground vector vanishing on a nonempty open set vanishes identically. Lemma~\ref{lem:spherenode} now shows that the spherical averages of $\rho_\lambda$ are positive at all positive radii. Since $\rho_\lambda$ is radial, $\rho_\lambda>0$ everywhere.

\smallskip\noindent\emph{Step 6: scaling.}
Set $\tau_0=1/\lambda_0$, let $\tau\geq\tau_0$ and $\lambda=1/\tau$. The unitary dilation $(D_\tau\Psi)(y_1,\ldots,y_9)=\tau^{27/2}\Psi(\tau y_1,\ldots,\tau y_9)$ commutes with rotations and spin, and it transforms $\tau^2H_\lambda$ into
\[
 \sum_{i=1}^9\Big(-\frac12\Delta_{y_i}+v_{\kappa,\tau}(y_i)\Big)+\tau\lambda\sum_{i<j}\frac1{|y_i-y_j|},
\]
which is $H(v_{\kappa,\tau})$ at coupling $\tau\lambda=1$. This proves~(a). The density of the normalized ground projection is $\rho(y)=\tau^3\rho_\lambda(\tau y)$. It is positive and analytic, has mass nine, and $\sqrt\rho\in H^1$ by \eqref{eq:lengthcost}, since ground vectors have finite kinetic energy. So $\rho$ satisfies \eqref{eq:class}, and no ground vector of $H(v_{\kappa,\tau})$ has density $\rho$.

Since $v_{\kappa,\tau}$ is smooth and bounded below, it is admissible. By Theorem~\ref{thm:main} it is the inverse of $\rho$, unique up to a constant, and every minimizer of $\FL(\rho)$ is a ground ensemble of $H(v_{\kappa,\tau})$. If $\FLL(\rho)=\FL(\rho)$, a pure minimizer, which exists by Lemma~\ref{lem:support}, would be a ground vector of density $\rho$, which is impossible. This proves~(b). For~(c), any admissible potential with a pure ground state of density $\rho$ equals $v_{\kappa,\tau}$ up to a constant by the same theorem, and so has the same ground vectors. Together with Corollary~\ref{c3:trapuniform}, which gives the interval of couplings, this completes the example in Theorem~\ref{thm:pure}.
\end{proof}

The gap in~(b) is uniform over an interval of couplings that contains zero and one. The density $\rho$ comes from an ensemble; Section~\ref{sec:pureKS} gives densities of single interacting ground vectors with no pure Kohn--Sham state.

\begin{corollary}[A uniform gap]\label{c3:trapuniform}
Let $\kappa$ and $\tau_0$ be as in Proposition~\ref{prop:pure}. There are $c,c'>0$ such that, for every $\tau\geq\max\{\tau_0,1/c'\}$, the density $\rho$ of Proposition~\ref{prop:pure}\textup{(b)} satisfies
\[
 \FLL^\lambda(\rho)-\FL^\lambda(\rho)\geq c\tau^2\qquad(0\leq\lambda\leq c'\tau).
\]
In particular $\rho$ has no pure Kohn--Sham state, and for $0\leq\lambda\leq c'\tau$ no potential in the classes of Theorems~\ref{thm:main} and~\ref{thm:continuous} has a pure ground state of density $\rho$ at coupling $\lambda$.
\end{corollary}

\begin{proof}
We use the notation of the proof of Proposition~\ref{prop:pure}. Let $\tau\geq\tau_0$, $t=1/\tau$ and $\Gamma=P_t/10$, whose density $\rho_t$ is radial with $\rho(y)=\tau^3\rho_t(\tau y)$. Since $H_0\geq E_0$ and $E_t\leq E_0+Ct$, we have $t\Tr(W_1\Gamma)\leq Ct$, hence $\Tr(H_\mu\Gamma)\leq E_0+C\max\{t,\mu\}$ for every $\mu\geq0$. On the other hand, every normalized $\Psi\in H^1_{\rm as}$ of density $\rho_t$ has $\ip\Psi{H_\mu\Psi}\geq\ip\Psi{H_0\Psi}\geq E_0+\eta$ by \eqref{c3:eta}. All these states have the same finite external energy, so, writing $\FLL^\mu,\FL^\mu$ for the functionals with interaction $\mu W_1$,
\[
 \FLL^\mu(\rho_t)-\FL^\mu(\rho_t)\geq\eta-C\max\{t,\mu\}.
\]
The dilation $D_\tau$ maps the states of density $\rho_t$ onto those of density $\rho$ and multiplies the kinetic energy by $\tau^2$ and $W_1$ by $\tau$, so $\FLL^\lambda(\rho)=\tau^2\FLL^{\lambda/\tau}(\rho_t)$, and likewise for $\FL$. With $Cc'\leq\eta/2$, $\tau\geq1/c'$ and $0\leq\lambda\leq c'\tau$, both $t$ and $\mu=\lambda/\tau$ are at most $c'$, which gives the bound with $c=\eta/2$. The last assertions follow from Theorem~\ref{thm:distribution}. By Lemma~\ref{c6:angulardefect} one may take $\eta=g_0/900$.
\end{proof}

\section{Scalar distributions and pure states}\label{sec:rough}

For $b\in L^2_\loc$, Corollary~\ref{cor:fixedenergy} shows that a potential cannot have a pure ground state of density $\rho$ if a mixture of the same density has lower internal energy. Theorem~\ref{thm:distribution} extends this to real distributions whose fermionic form is semibounded and closable, as needed in Part~II. The point is that the length of a wave function in one position, which is $\sqrt{\rho/N}$ for every competitor, controls the whole singular contribution. Section~\ref{c3:sec:spin} gives a spin-multiplicity criterion for replacing a ground ensemble by a single ground vector.

\paragraph{Setting.} Let $b\in\mathcal D'(M)$ be real. The \emph{fermionic test form} of $b$ is
\[
 \ip\Psi{H(b)\Psi}=\ip\Psi{(T+W)\Psi}+\ip b{\rho_\Psi}
\]
on antisymmetric smooth compactly supported $\Psi$ (smooth $\Psi$ on the torus).

\begin{definition}\label{c3:def:forms}
Suppose that the fermionic test form of $b$ is bounded below and closable. We use its closure, write $H(b)$ for the associated self-adjoint operator and $H(b)[\cdot]$ for the closed form.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A vector has \emph{finite form energy} if it lies in the domain of the closed form. A decomposition $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$ has finite form energy if every $\Psi_k$ does and $\sum_k\big(H(b)[\Psi_k]+C\|\Psi_k\|^2\big)<\infty$, where $C$ is any constant with $H(b)+C\geq0$. Its energy is $\sum_kH(b)[\Psi_k]$.
\item A \emph{ground ensemble} of $b$ is a density matrix supported on the eigenspace of $H(b)$ for the eigenvalue $\inf\sigma(H(b))$.
\end{enumerate}
\end{definition}

\begin{theorem}[Fixed-density comparison]\label{thm:distribution}
Suppose that the fermionic test form of $b$ is bounded below and closable. If $b=b_0+\Div B$ with $b_0\in L^1_\loc$ and $B\in L^2_\loc(M;\R^3)$, boundedness below alone suffices, since it implies closability (Lemmas~\ref{c3:lem:closable} and~\ref{lem:fermclosure}). This applies to the inverse \eqref{eq:v}, with $\beta=\nabla g/g$, $b_0=\frac12|\beta|^2+q$ and $B=\frac12\beta$.

Let $\rho\in\mathcal D_N$, and allow both pure states and ensembles. If one state of density $\rho$ has finite form energy (Definition~\ref{c3:def:forms}), then the states of density $\rho$ with finite form energy are exactly those with finite kinetic energy. Their energy equals their internal energy plus a common finite constant.

If $b$ has a ground ensemble of density $\rho$, then its ground ensembles of density $\rho$ are precisely the minimizers of $\FL(\rho)$. In particular, if $\FLL(\rho)>\FL(\rho)$, then no such $b$ has a pure ground state of density $\rho$.
\end{theorem}

The second paragraph of Theorem~\ref{thm:distribution} is what this section proves: at a fixed density, given one state of finite form energy, finiteness of the closed form is equivalent to finite kinetic energy, and total minus internal energy is the same constant for all competitors, even when the external energy $\ip b\rho$ is not a Lebesgue integral (see the remark after Proposition~\ref{prop:tail}). The last paragraph then follows as for regular potentials. When the external energy is a finite pairing with the density, the equivalence of purity with $\FLL(\rho)=\FL(\rho)$ is known: it goes back to Levy's ensemble search \cite{Levy82} and is stated on graphs by Penz and van Leeuwen \cite[Proposition~21]{Graphs}; see also \cite[Section~VI]{PTCRL} and \cite{KvaalHelgaker}. For distributions that are form bounded from both sides with respect to the Laplacian (characterized on the energy space by Maz'ya and Verbitsky \cite{MazyaVerbitsky}), $\ip b\rho$ is defined whenever $\sqrt\rho\in H^1$, and the comparison is again immediate; this is the setting of Carvalho Corso's Hohenberg--Kohn theorem \cite{CorsoHK} and of Sutter et al.\ \cite{Sutter} in one dimension. Here we only assume that the fermionic test form of $b$ is semibounded and closable; the positive measure $\nu$ in \eqref{eq:riccati} may be singular and need not be form bounded.

Corollary~\ref{cor:fixedenergy} used local $H^1$ control and the form core of Lemma~\ref{lem:forms}; for distributions we justify both at the prescribed density. We write a shifted one-body form as a sum of squares in which a positive measure $\nu$ replaces the singular part of $b$ (Section~\ref{c3:sec:squares}), show that taking the length in the other variables commutes with the trace on $\nu$ (Lemma~\ref{lem:lengthtrace}), and place every competitor in the closure from fermionic tests (Lemma~\ref{lem:fermclosure} and the conclusion of the proof).

\subsection{Separating a singular scalar form into squares}\label{c3:sec:squares}

\paragraph{Reduction to one electron.} For $N>1$ wedge the normalized determinant of $N-1$ fixed orthonormal smooth compactly supported spin-down orbitals with a spin-up orbital $f\in C_c^\infty(M)$. The resulting map $f\mapsto\Psi_f$ is a linear isometry, and the fermionic test form at $\Psi_f$ is
\[
 \frac12\|\nabla f\|_2^2+\ip{b}{|f|^2}+e_0\|f\|_2^2+\int W_{\rm dir}|f|^2 ,
\]
where $e_0$ is the energy of the fixed determinant, there is no exchange term since the spins differ, and the direct field $W_{\rm dir}$ is bounded by \eqref{eq:Hardy}; for $N=1$ the last two terms are absent. Since these two terms are bounded by $C\|f\|_2^2$, the scalar form $\frac12\|\nabla f\|_2^2+\ip b{|f|^2}$ is bounded below on tests, and closable if the many-body form is.

\paragraph{The Riccati representation.} Choose a constant $c_b$ such that, on tests,
\[
 h[f]=\frac12\|\nabla f\|_2^2+\ip{b+c_b}{|f|^2}\geq\|f\|_2^2 ,
\]
and put $V=2(b+c_b-1)$, so that $\|\nabla f\|_2^2+\ip V{|f|^2}\geq0$. This $h$ is the shifted one-body form of $b$, as in Section~\ref{sec:physical}. For smooth $V$ the Allegretto--Piepenbrink principle (see the introduction of \cite{JMV}) gives a positive supersolution $\psi$ of $(-\Delta+V)\psi\geq0$, hence $V\geq\Div A+|A|^2$ with $A=\nabla\log\psi$. For distributions we use this conclusion directly:
\begin{equation}\label{eq:riccati}
 V=\Div A+|A|^2+\nu,\qquad A\in L^2_\loc(M;\R^3),\qquad
 \nu\ \text{a positive Radon measure}.
\end{equation}
In Euclidean space this is a theorem of Jaye, Maz'ya and Verbitsky \cite[Theorem~5.1, Eq.~(5.3)]{JMV}, whose hypothesis is the form inequality, valid with coefficient one; we apply it with identity coefficient matrix, distribution $-V$ and their vector field equal to $-A$. The remainder $\nu$ is a nonnegative distribution, hence a positive Radon measure.

On the torus we argue directly. The form inequality persists for the mollifications $V_\eps$ of $V$ by nonnegative kernels of mass one (average over translated tests), so the lowest eigenvalue $c_\eps$ of $-\Delta+V_\eps$ is nonnegative; its ground state is smooth and positive, and its logarithmic gradient $A_\eps$ satisfies
\[
 V_\eps=\Div A_\eps+|A_\eps|^2+c_\eps,
 \qquad \int |A_\eps|^2=\int V_\eps-c_\eps|M|\leq\ip V1 .
\]
For a weak limit $A$ in $L^2$ and smooth $\varphi\geq0$, weak lower semicontinuity in $\ip{V_\eps}\varphi+\int A_\eps\cdot\nabla\varphi\geq\int|A_\eps|^2\varphi$ gives $V-\Div A-|A|^2\geq0$ in $\mathcal D'$, which is \eqref{eq:riccati}.

\paragraph{The sum of squares.} Expanding the square and using $2\operatorname{Re}(\overline f\nabla f)=\nabla|f|^2$ in \eqref{eq:riccati}, we get for every test $f$
\begin{equation}\label{eq:factor}
 h[f]=\|f\|_2^2+\frac12\|\nabla f-Af\|_2^2+\frac12\int|f|^2\dd\nu .
\end{equation}
We write $D_Af=\nabla f-Af$, and $Jf$ for the test $f$ regarded as an element of $L^2(\nu)$. Thus $f\mapsto(f,D_Af,Jf)$ is an isometry from the tests with the form norm into $L^2\oplus L^2\oplus L^2(\nu)$, with the weights of \eqref{eq:factor}.

\begin{lemma}[Closability for $b_0+\Div B$]\label{c3:lem:closable}
Let $b=b_0+\Div B$ with $b_0\in L^1_\loc$ and $B\in L^2_\loc(M;\R^3)$, and suppose that the scalar form $\frac12\|\nabla f\|_2^2+\ip b{|f|^2}$ is bounded below on tests. Then it is closable. Consequently, by the reduction to one electron and Lemma~\ref{lem:fermclosure} below, the fermionic test form of $b$ is closable if it is bounded below.
\end{lemma}

\begin{proof}
\idea This is an instance of the closability, known from the theory of Dirichlet forms, of perturbations by positive measures that charge no set of zero capacity; we give the short direct argument. For a form Cauchy sequence tending to zero in $L^2$, the only question is whether the traces on $\nu$ can have a nonzero limit; we test $\nu=L^1_\loc+\Div L^2_\loc$ against $\arctan f_n$.

By \eqref{eq:riccati} and the form of $b$,
\[
 \nu=\big(2(b_0+c_b-1)-|A|^2\big)+\Div(2B-A),
\]
the sum of a function in $L^1_\loc$ and the divergence of a field in $L^2_\loc$. Let $f_n$ be real tests, Cauchy in the norm $h^{1/2}$ and tending to zero in $L^2$. By \eqref{eq:factor} on differences, $D_Af_n$ converges in $L^2$, and $Jf_n$ converges in $L^2(\nu)$ to some $t$. Since $Af_n\to0$ in $L^1_\loc$, $D_Af_n\to0$ in distributions, hence in $L^2$. Along a subsequence $f_n\to0$ almost everywhere, and
\[
 \nabla(\arctan f_n)
 =\frac{D_A f_n}{1+f_n^2}+A\frac{f_n}{1+f_n^2}
 \longrightarrow0\quad\text{in } L^2_\loc,
\]
the second term by dominated convergence. For real $\eta\in C_c^\infty(M)$, the tests $\eta\arctan f_n$ are bounded by $\frac\pi2|\eta|$ and tend to zero almost everywhere and in $H^1$. Since $\arctan$ is $1$-Lipschitz and $\nu(\supp\eta)<\infty$, $\int\eta\arctan t\,\dd\nu$ is the limit of
\[
 \int\eta\arctan f_n\,\dd\nu
 =\int\big(2(b_0+c_b-1)-|A|^2\big)\eta\arctan f_n\dd x-\int(2B-A)\cdot\nabla(\eta\arctan f_n)\dd x ,
\]
which is zero. Hence $t=0$ $\nu$-almost everywhere, all three terms in \eqref{eq:factor} tend to zero, and $h[f_n]\to0$. Complex tests are treated through their real and imaginary parts, whose form values add.
\end{proof}

\subsection{The form trace and the length of a vector}

\paragraph{Completion and localization.}
Assume from now on that the scalar form is closable, and write $h$ also for its closure and $\mathcal Q(h)$ for its domain. For $f\in\mathcal Q(h)$ and tests $f_n\to f$ in the form norm, $D_Af_n$ and $Jf_n$ converge in $L^2$ and $L^2(\nu)$, by \eqref{eq:factor} on differences; the first limit is the distributional $\nabla f-Af$, and we define $Jf$ as the second. This gives a linear operator $J:\mathcal Q(h)\to L^2(\nu)$ of norm at most $\sqrt2$, commuting with complex conjugation, and \eqref{eq:factor} holds on $\mathcal Q(h)$. Note that $Jf$ is never defined by evaluating a representative of $f$ on the support of a singular measure.

Let $\eta$ be smooth and bounded with bounded first derivatives. On tests $D_A(\eta f)=\eta D_Af+f\nabla\eta$ and $J(\eta f)=\eta Jf$, so $h[\eta f]^{1/2}\leq C(\|\eta\|_\infty+\|\nabla\eta\|_\infty)h[f]^{1/2}$. Along approximating sequences this shows that $\eta f\in\mathcal Q(h)$ for $f\in\mathcal Q(h)$, with the same two identities. This permits local testing even if $b$ has no global pairing with the density.

\paragraph{Hilbert-valued functions.} Let $\mathcal K$ be a separable Hilbert space. For functions of $x\in M$ with values in $\mathcal K$, let $h_x$ be the sum of the forms $h$ of the components in an orthonormal basis of $\mathcal K$, on the vectors whose components belong to $\mathcal Q(h)$ with summable form values. This domain is the Hilbert tensor product of $\mathcal Q(h)$ with $\mathcal K$, independent of the basis, and smooth compactly supported vectors with finitely many nonzero components are dense in it (truncate the tail, then approximate each component). The componentwise extensions of $D_A$ and $J$ give \eqref{eq:factor} with Hilbert-valued norms, in particular $JZ\in L^2(\nu;\mathcal K)$, and as before the middle term involves the distributional derivative.

\begin{lemma}[Length and trace]\label{lem:lengthtrace}
For $Z$ in the form domain of $h_x$, put $a(x)=\|Z(x)\|_{\mathcal K}$. Then
\begin{equation}\label{eq:trace}
 a\in\mathcal Q(h),\qquad h[a]\leq h_x[Z],\qquad
 Ja=\|JZ\|_{\mathcal K}\quad\nu\text{-almost everywhere}.
\end{equation}
\end{lemma}

\begin{proof}
\idea Regularize the length of an approximating smooth vector; its potential terms equal those of the vector and its kinetic term is smaller.

Let $Z_n$ be finite-component smooth compactly supported vectors converging to $Z$ in the form norm. Choose nonnegative $\eta_n\in C_c^\infty(M)$ equal to one on a neighborhood of $\supp Z_n$, and $\eps_n>0$ with $\eps_n^2h[\eta_n]\to0$. The regularized lengths $a_n=(\|Z_n\|_{\mathcal K}^2+\eps_n^2\eta_n^2)^{1/2}$ are scalar tests: near $\supp Z_n$ the radicand is at least $\eps_n^2$, and outside $\supp Z_n$ we have $a_n=\eps_n\eta_n$. Since $a_n$ is the length of $(Z_n,\eps_n\eta_n)\in\mathcal K\oplus\C$, the potential terms add exactly, and the norm inequality of Lemma~\ref{lem:length} gives $|\nabla a_n|^2\leq\|\nabla Z_n\|_{\mathcal K}^2+\eps_n^2|\nabla\eta_n|^2$. Hence $h[a_n]\leq h_x[Z_n]+\eps_n^2 h[\eta_n]\to h_x[Z]$. Moreover $|a_n-a|\leq\|Z_n-Z\|_{\mathcal K}+\eps_n\eta_n$ pointwise and $\eps_n^2\|\eta_n\|_2^2\leq\eps_n^2h[\eta_n]\to0$, so $a_n\to a$ in $L^2$. A subsequence converges weakly in $\mathcal Q(h)$, necessarily to $a$, and weak lower semicontinuity gives $a\in\mathcal Q(h)$ and $h[a]\leq h_x[Z]$. The bounded operator $J$ maps this subsequence to a sequence converging weakly to $Ja$ in $L^2(\nu)$. On the other hand, the same pointwise inequality on the support of $\nu$ gives
\[
 \big\|Ja_n-\|JZ\|_{\mathcal K}\big\|_{L^2(\nu)}
 \leq\|JZ_n-JZ\|_{L^2(\nu;\mathcal K)}
         +\eps_n\|J\eta_n\|_{L^2(\nu)}\longrightarrow0,
\]
since $\eps_n^2\|J\eta_n\|^2_{L^2(\nu)}\leq2\eps_n^2h[\eta_n]$. So $Ja=\|JZ\|_{\mathcal K}$.
\end{proof}

The inequality in \eqref{eq:trace} is a diamagnetic inequality for the fiber length. For real $f\in\mathcal Q(h)$, the case $\mathcal K=\C$ gives $J|f|=|Jf|$, so $f\geq0$ almost everywhere for $\dd x$ implies $Jf\geq0$ almost everywhere for $\nu$; applied to differences, $J$ preserves order.

\subsection{Comparison on the prescribed density}

By \eqref{eq:trace}, the contribution of $\nu$ in \eqref{eq:factor} depends only on the length. Let $Z$ be in the form domain of $h_x$ with $a=\|Z(\cdot)\|_{\mathcal K}\in H^1(M)$, not necessarily normalized. Then $a\in\mathcal Q(h)$, so $Aa=\nabla a-D_Aa\in L^2$; since $\|A(x)Z(x)\|_{\mathcal K}=|A(x)|a(x)$, also $AZ\in L^2$ and $\nabla Z=D_AZ+AZ\in L^2$. Subtract the scalar version of \eqref{eq:factor} for $a$ from the vector version for $Z$. The $L^2$ norms agree, the trace terms cancel by \eqref{eq:trace}, the terms quadratic in $A$ cancel since $\|AZ\|_2=\|Aa\|_2$, and the cross terms cancel since $\operatorname{Re}\ip{Z}{\nabla Z}_{\mathcal K}=a\nabla a$ by Lemma~\ref{lem:length}. Thus
\begin{equation}\label{eq:same}
 h_x[Z]-\frac12\|\nabla_x Z\|_2^2
      =h[a]-\frac12\|\nabla a\|_2^2 .
\end{equation}

\begin{lemma}[The fermionic closure]\label{lem:fermclosure}
Suppose that the scalar test form is closable. Then the sum of the closed one-position forms $h_{x_1},\ldots,h_{x_N}$ and the nonnegative interaction form, restricted to antisymmetric functions, is a closed form that extends the fermionic test form shifted by $Nc_b\|\cdot\|_2^2$. Consequently the fermionic test form is closable, and its closure, after adding $Nc_b\|\cdot\|_2^2$, is a restriction of this sum.
\end{lemma}

\begin{proof}
In the $i$-th position the fiber $\mathcal K$ consists of the remaining positions, all spins and, for a decomposition $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$, the index $k$. The sum of the $N$ nonnegative closed forms $h_{x_i}$ and $\|W^{1/2}Z\|_2^2$ on their common domain is closed, since a Cauchy sequence for the sum has an $L^2$ limit and each summand is closed; $L^2$ limits preserve antisymmetry.

Let $Z$ be a smooth compactly supported function of all positions, and expand the fiber of the $i$-th position in an orthonormal basis. The coefficients are smooth compactly supported functions of $x_i$. Summing \eqref{eq:factor} over them, with Parseval's identity for $\dd x$ and for $\dd\nu$, we get
\[
 h_{x_i}[Z]=\|Z\|_2^2+\frac12\|\nabla_{x_i}Z-AZ\|_2^2
               +\frac12\int\|Z(x)\|_{\mathcal K}^2\dd\nu(x)
       =\frac12\|\nabla_{x_i}Z\|_2^2
                +\ip{b+c_b}{\|Z(\cdot)\|_{\mathcal K}^2}.
\]
The middle expression is finite since $A\in L^2_\loc$ and $\nu$ is locally finite, so $Z$ is in the domain of $h_{x_i}$, with trace given by its smooth fiber values; the second equality is \eqref{eq:riccati} applied to the smooth function $\|Z(\cdot)\|_{\mathcal K}^2$. Summing over the positions and adding the interaction gives the fermionic test form plus $Nc_b\|Z\|_2^2$. A form with a closed extension is closable, and its closure is a restriction of that extension. For decompositions we take the Hilbert direct sum of the fermionic closures, with finite families of fermionic tests as a core.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:distribution}]
\idea By \eqref{eq:same}, the form energy is kinetic energy plus a constant depending only on $g$. For the converse we must place every competitor in the closure \emph{from fermionic tests}, not just in a larger closed extension; we truncate its values and use weak compactness.

Set $g=\sqrt{\rho/N}$, and treat a decomposition as one vector by including the index $k$ in the fiber.

\smallskip\noindent\emph{Finite form energy implies finite kinetic energy.}
By Lemma~\ref{lem:fermclosure}, a decomposition of density $\rho$ with finite form energy belongs to the form domain of every $h_{x_i}$, and by antisymmetry its length in the remaining variables is $g$, in every position. Since $g\in H^1$, \eqref{eq:same} applies in each position, giving finite kinetic energy, $h[g]<\infty$ and, after summing over the positions and subtracting the shift,
\[
 \text{energy}=\Tr\big((T+W)\Gamma\big)+N\Big(h[g]-c_b-\frac12\|\nabla g\|_2^2\Big).
\]
This is the constant \eqref{eq:const} of Corollary~\ref{cor:fixedenergy}, now with $h$ the closed form of the distribution $b$ and $c_b$ its shift.

\smallskip\noindent\emph{Competitors with bounded fibers.}
Conversely, assume $h[g]<\infty$. Let $\Psi$ be a compactly supported fermionic $H^1$ family whose fiber lengths in all positions are bounded by a constant $L$. As in Lemma~\ref{lem:approx}(iii), truncate the family to finitely many members and convolve in all positions with identical nonnegative mollifiers of mass one. The resulting fermionic tests $\Psi_n$ converge to $\Psi$ in $H^1$, have supports in a fixed compact set whose projection on each position is $K$, and keep the fiber bound $L$, since truncation and convolution in the other positions contract the fiber and convolution in the chosen position averages fiber vectors of length at most $L$. By \eqref{eq:factor} in each position, $h_{x_i}[\Psi_n]\leq\|\Psi_n\|_2^2+(\|\nabla\Psi_n\|_2+L\|A\|_{L^2(K)})^2+\frac12L^2\nu(K)$, and the interaction is bounded by \eqref{eq:Hardy}. So $\Psi_n$ is bounded in the closure of the shifted fermionic test form, a Hilbert space continuously embedded in $L^2$, and a weakly convergent subsequence has limit $\Psi$. Thus $\Psi$ lies in the closure.

\smallskip\noindent\emph{General competitors.}
Let $\Psi$ be a fermionic $H^1$ family of density $\rho$. Let $\pi_L$ be the nearest-point projection onto the closed ball of radius $L$ in the space of values of $\Psi$ (spin components and family members). It is $1$-Lipschitz, odd, and commutes with the permutations of spin slots. Put $\Psi_L(X)=\chi_L(X)\,\pi_L(\Psi(X))$, where $0\leq\chi_L\leq1$ is a smooth radial function of $X\in\R^{3N}$, equal to one for $|X|\leq L$ and to zero for $|X|\geq2L$, with gradient bounded by $C/L$; on the torus $\chi_L=1$. Then $\Psi_L$ is fermionic, $\Psi_L\to\Psi$ in $L^2$, and $\|\nabla\Psi_L\|_2\leq\|\nabla\Psi\|_2+CL^{-1}\|\Psi\|_2$, since $\pi_L$ does not increase speeds along coordinate lines. For fixed $L$, $\Psi_L$ has bounded fibers and bounded support, so it lies in the fermionic closure by the previous step. For a bound uniform in $L$, note that $|\Psi_L|\leq|\Psi|$, so every fiber length $a_L$ of $\Psi_L$ is at most $g$. By \eqref{eq:trace} and order preservation, $0\leq Ja_L\leq Jg$, where $g\in\mathcal Q(h)$ since $h[g]<\infty$. In each position this gives $\|A\Psi_L\|_2=\|Aa_L\|_2\leq\|Ag\|_2$, with $Ag=\nabla g-D_Ag\in L^2$, and $\|J\Psi_L\|_{L^2(\nu;\mathcal K)}=\|Ja_L\|_{L^2(\nu)}\leq\|Jg\|_{L^2(\nu)}$. Thus \eqref{eq:factor} and the $H^1$ bound control all one-position forms of $\Psi_L$ uniformly in $L$, and the interaction is bounded by that of $\Psi$. Weak compactness and strong $L^2$ convergence put $\Psi$ in the fermionic closure.

\smallskip\noindent\emph{Ground ensembles.}
If one state of density $\rho$ has finite form energy, the first step gives $h[g]<\infty$, and the other two put every state of density $\rho$ with finite kinetic energy in the form domain, with energy equal to internal energy plus the same constant. A ground ensemble of density $\rho$ therefore minimizes the internal energy at $\rho$. Then every minimizer of $\FL(\rho)$ has the lowest energy, so it is supported on the ground eigenspace, and conversely every ground ensemble of density $\rho$ has minimal internal energy. A pure ground state of density $\rho$ would give $\FLL(\rho)\leq\FL(\rho)$, that is, equality.
\end{proof}

In particular, the density of Proposition~\ref{prop:pure} has no pure ground state for any of the distributions allowed here. Uniqueness of the distributional inverse for continuous positive densities is proved in Section~\ref{sec:lowerunique}.

\subsection{When a scalar ensemble can be replaced by one vector}\label{c3:sec:spin}

A scalar density sees neither the interference between the real and imaginary parts of the coefficients of a pure state nor the occupied magnetic spin projection. This gives a test for purity at a degenerate ground energy, for complex pure vectors with any spin projection. For spinless systems its two ingredients are due to Penz and van Leeuwen: a complex pure state splits into two real parts, so that its density is a convex combination of two densities of real states \cite[Lemma~3]{PvL}, and a sufficient independence test excludes a pure representative of the central density \cite[Lemma~6]{PvL}. Proposition~\ref{prop:spin} adds the spin multiplicity: by Schur's lemma each spin-$S$ sector carries $2(2S+1)$ real coefficient vectors instead of two. Let $\mathcal C$ denote complex conjugation in the position--spin basis. It does not commute with all spin rotations ($\mathcal CS_y\mathcal C=-S_y$), but it commutes with $S_z$, $S^2$ and $S_\pm$, which have real matrices, and this is what we use.

\begin{proposition}[A spin multiplicity criterion]\label{prop:spin}
Let $H$ be a self-adjoint operator on the $N$-electron fermionic space that commutes with $\mathcal C$ and with the $\mathrm{SU}(2)$ spin action. Suppose that its ground space is finite dimensional, and let $m_S$ be the multiplicity of spin $S$ in it.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are real symmetric $m_S\times m_S$ matrices $Q_S(f)$, depending linearly on real bounded $f$, such that the ground-ensemble densities are exactly the densities $\rho$ with
\[
 \int_M f\rho=\sum_S\Tr\big(\gamma_S Q_S(f)\big)\qquad\text{for all real bounded }f,
\]
for some real positive semidefinite $\gamma_S$ with $\sum_S\Tr\gamma_S=1$. Such a density is the density of a pure ground state if and only if these equations have \emph{some} solution $(\gamma_S)_S$ with $\operatorname{rank}\gamma_S\leq2(2S+1)$ for every $S$.
\item In particular, if
\begin{equation}\label{eq:multiplicity}
 m_S\leq 2(2S+1)\qquad\text{for every } S,
\end{equation}
then every ground-ensemble density is the density of a pure ground state. For singlets and doublets the condition reads $m_0\leq2$ and $m_{1/2}\leq4$.
\item The doublet bound is sharp: the Hamiltonian of Proposition~\ref{prop:pure} has $m_{1/2}=5$, and the density of its normalized ground projection requires an ensemble.
\end{enumerate}
\end{proposition}

\begin{proof}
\idea By Schur's lemma a density sees only the real part of the reduced density matrix in each spin sector, and a pure vector has $2(2S+1)$ real coefficient vectors in the sector $S$.

Since $\mathcal C$ commutes with $H$, $S_z$ and $S_+$, the highest-weight vectors of spin $S$ in the ground space form a $\mathcal C$-invariant space, so they have a real orthonormal basis; normalized successive applications of the real operator $S_-$ complete it to a real basis in which the ground space is $\bigoplus_S\C^{m_S}\otimes\C^{2S+1}$.

For real bounded $f$, the compression of $\sum_if(x_i)$ to the ground space commutes with spin rotations, so by Schur's lemma its block at spin $S$ is $Q_S(f)\otimes I_{2S+1}$, with no other matrix elements; $Q_S(f)$ is real symmetric since the operator commutes with $\mathcal C$. For a ground ensemble $\Gamma$ let $\Gamma_S$ be its diagonal block at spin $S$, traced over the magnetic index. Its imaginary part is antisymmetric and pairs to zero with real symmetric matrices, so with the real positive semidefinite $\gamma_S=\operatorname{Re}\Gamma_S$,
\[
 \int_M f\rho_\Gamma=\Tr\Big(\Gamma\sum_if(x_i)\Big)=\sum_S\Tr\big(\gamma_S Q_S(f)\big),\qquad
 \sum_S\Tr\gamma_S=\Tr\Gamma=1 .
\]
Conversely, every family of real positive semidefinite $\gamma_S$ with $\sum_S\Tr\gamma_S=1$ is realized by a ground ensemble: place each $\gamma_S$ at a single magnetic index of its sector.

For a pure vector, write its coefficient vector at spin $S$ and magnetic index $k$ as $x_{k}+iy_{k}$ with $x_k,y_k\in\R^{m_S}$. Then $\gamma_S=\sum_{k=1}^{2S+1}(x_kx_k^{\top}+y_ky_k^{\top})$ has rank at most $2(2S+1)$. Conversely, a real positive semidefinite matrix of rank at most $2(2S+1)$ is such a sum (pair the vectors $\sqrt{\mu_j}e_j$ from its spectral decomposition as real and imaginary parts), and combining these coefficients over all spins gives a unit ground vector with the prescribed $\gamma_S$. This proves~(i). Part~(ii) follows since $\operatorname{rank}\gamma_S\leq m_S$. For~(iii), the ground space in Proposition~\ref{prop:pure} consists of five doublets, so $m_{1/2}=5>4$, and the density of the normalized ground projection is not the density of any ground vector.
\end{proof}

\begin{remark}
A refinement follows from Pataki's rank bound for extreme points of spectrahedra \cite{Pataki}, applied to the linear density equations of Proposition~\ref{prop:spin}(i); Penz and van Leeuwen \cite{PvL} write the spinless density equations in the same linear form, through the quadratic monomials of the coefficients. Let $d_S$ be the dimension of the real span of the matrices $Q_S(f)$. For a given ensemble, the real positive semidefinite $\gamma$ with $\Tr(\gamma Q_S(f))=\Tr(\gamma_SQ_S(f))$ for all $f$ form a compact convex set (compact since $Q_S(1)=NI$ fixes the trace), cut out by $d_S$ independent linear equations; by Pataki's theorem its extreme points have rank $r$ with $r(r+1)/2\leq d_S$. Hence if $d_S<(k+1)(k+2)/2$ with $k=2(2S+1)$, then $r\leq k$, and the rank condition in Proposition~\ref{prop:spin}(i) can be met in the sector $S$.

In Proposition~\ref{prop:pure} the doublet sector sits exactly at this threshold. At zero coupling, in the basis $\mathrm{core}\wedge(uY_i\uparrow)$, one has $Q_{1/2}(f)_{ij}=\delta_{ij}\int f\rho_{\rm core}+\int fu^2Y_iY_j$. Since $Q_{1/2}(1)=9I$, the span contains $Q_{1/2}(f)-I\int f\rho_{\rm core}=(\int fu^2Y_iY_j)_{ij}$ for every real bounded $f$. A real symmetric $S$ orthogonal to all of these in the trace pairing satisfies $\int fu^2\,Y^\top SY=0$ for all $f$, so $Y^\top SY=0$ on the sphere and $S=0$ by Lemma~\ref{lem:harmproducts}(a). Hence these matrices span all $15$ real symmetric $5\times5$ matrices. Since $\|(1-P_0)P_\lambda\|=O(\lambda)$ by Step~4 of that proof, real highest-weight bases of $\operatorname{ran}P_\lambda$ converge to this one (apply $P_\lambda$, which is real and commutes with $S_z$ and $S_+$, and orthonormalize), so the span stays $15$-dimensional for small $\lambda$, that is, large $\tau$. Thus $d_{1/2}=15=(k+1)(k+2)/2$ with $k=4$, and the refinement gives nothing there, consistently with the proposition.
\end{remark}

\clearpage
\part*{Part II. Lower regularity and Coulomb nuclei}
\addcontentsline{toc}{part}{Part II. Lower regularity and Coulomb nuclei}

Part~I works with densities in $H^2_\loc$, the natural class for Coulomb
systems: near a nucleus of charge $Z$ the density contains the term
$-2Z\rho(0)|x|$, whose second derivatives are of size $1/|x|$ and hence
locally square integrable. Section~\ref{sec:low} asks what survives when
$\sqrt\rho$ is only continuous and positive: the inverse still exists and is
unique, but in general only as a distribution. Sections~\ref{sec:lowerreg}
and~\ref{sec:molecules} analyze the inverse at a point nucleus. The inversion
recovers the nuclear charges at every coupling constant, and we compute the
term of the exchange--correlation potential at a nucleus that is homogeneous
of degree one, including its dependence on the direction.

A ground-state ensemble is written $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$,
and $\Psi$ denotes the family $(\Psi_k)_k$. Norms and inner products in the
variables $Y=(x_2,\dots,x_N)$ include the sums over all spins and over $k$;
thus $\|\Psi(x,\cdot)\|^2=\sum_k\int|\Psi_k(x,Y)|^2\dd Y$.

\section{The inverse for continuous densities}\label{sec:low}

With only a continuous positive amplitude $g=\sqrt{\rho/N}$, the construction
of Part~I still produces the multiplier $q$, and $v=\Delta g/(2g)+q$ is an
inverse in the sense of distributions (Theorem~\ref{thm:continuous}). Two
square-integrable derivatives of $g$ are exactly what makes $v$ a function in
$L^2_\loc$ (Theorem~\ref{thm:low}). Throughout the section, $N\geq1$ and
$\lambda\geq0$ are fixed and the Hamiltonian is \eqref{eq:H}.

\begin{theorem}[Continuous square roots]\label{thm:continuous}
Let
\begin{equation}\label{eq:continuous}
 g=\sqrt{\rho/N}\in C(M)\cap H^1(M),\qquad g>0,\qquad \int_Mg^2=1 .
\end{equation}
There is a real distribution $v$ on $M$ whose quadratic form on
antisymmetric smooth compactly supported test functions is bounded below
and closable, such that $\rho$ is the density of a ground-state ensemble of
the self-adjoint operator associated with the closure of this form. In this
class, $v$ is unique up to an additive constant. With the constant chosen
so that the ground energy is zero, it has the form
\begin{equation}\label{eq:distinverse}
 v=\frac{\Delta g}{2g}+q,\qquad
 \left\langle\frac{\Delta g}{2g},\phi\right\rangle
   =-\frac12\int\nabla g\cdot\nabla(\phi/g),\qquad
 q\leq C,\quad \int g^2|q|<\infty .
\end{equation}
Every minimizer of $\FL(\rho)$ is a ground-state ensemble of this operator,
and $\rho$ is the density of a pure ground state if and only if
$\FLL(\rho)=\FL(\rho)$.
\end{theorem}

\begin{theorem}[Locally square-integrable potentials]\label{thm:low}
Under \eqref{eq:continuous} the following are equivalent:
\begin{enumerate}
\item some admissible $v\in L^2_\loc(M)$ has a ground-state ensemble of
density $\rho$, for the Friedrichs extension of Theorem~\ref{thm:main};
\item $g\in H^2_\loc(M)$;
\item $\rho\in H^2_\loc(M)$.
\end{enumerate}
When they hold, the inverse is unique up to a constant, every minimizer of
$\FL(\rho)$ is a ground-state ensemble, and $q$ in \eqref{eq:distinverse}
belongs to $C^{0,1/2}_\loc$. The reconstruction formula \eqref{eq:inverse}
holds, and so does \eqref{eq:point} at Lebesgue points of $v$, with the
rescaled kernel of Corollary~\ref{cor:recover}. On $\R^3$ the equivalence
\eqref{eq:tail} holds. On every open set, $v$ is smooth (resp.\ real
analytic) if and only if $\rho$ is.
\end{theorem}

Theorem~\ref{thm:low} is Theorem~\ref{thm:main} together with the H\"older
continuity of $q$; its substantive assumption is that the continuous
representative of $\rho$ is positive \emph{everywhere}. This is necessary for
$\lambda=0$ (Lemma~\ref{lem:lowest}). It holds for $N\leq2$ at every coupling
and for every admissible potential (Lemma~\ref{lem:lowest} and
Proposition~\ref{c2:twopositive}), and for spherically averaged atomic
densities (Corollary~\ref{cor:atom}). Fournais, M.~and T.~Hoffmann-Ostenhof
and S{\o}rensen \cite[Remark~1.3(iii)]{Positive} expect positivity also for
unaveraged atomic and for molecular densities. For $N\geq3$ we do not know
whether it holds for general interacting ground states. In one dimension,
distributional inverses of positive densities were obtained by Sutter, Penz,
Ruggenthaler, van Leeuwen and Giesbertz \cite{Sutter}, with potentials in
$H^{-1}$ on a ring.

\subsection{The function case}\label{sec:lowcritical}

\begin{proof}[Proof of Theorem~\ref{thm:low}]
Proposition~\ref{prop:analytic} gives (1)$\Rightarrow$(3) without any
positivity. Conditions (2) and (3) are equivalent because $g$ and $\rho$ are
bounded away from zero on compact sets and first derivatives of $H^2_\loc$
functions are in $L^4_\loc$, so the products of first derivatives in the
chain rules for $\sqrt{\rho/N}$ and $Ng^2$ are in $L^2_\loc$.

Assume (2). The proof of Theorem~\ref{thm:main} applies: Section~\ref{sec:weak}
needs only \eqref{eq:continuous}, and the key estimate \eqref{eq:lowdiff} of
Proposition~\ref{prop:critical} uses only $\nabla\log g\in H^1_\loc$, so
$q\in L^2_\loc$ and $v=\Delta g/(2g)+q\in L^2_\loc$. Section~\ref{sec:fried}
then gives admissibility, closability and \eqref{eq:tail}, and
Lemma~\ref{lem:transfer} shows that every minimizer of $\FL(\rho)$ is a
ground-state ensemble. Uniqueness and the reconstruction formulas are proved
in Section~\ref{sec:forcefull} under exactly these hypotheses (for
\eqref{eq:point} only $v\in L^1_\loc$ is used). The transfer of smoothness
and analyticity is Proposition~\ref{prop:analytic}, and
Proposition~\ref{prop:bootstrap} below gives $q\in C^{0,1/2}_\loc$.
\end{proof}

\begin{corollary}[Higher local integrability]\label{cor:locp}
Under \eqref{eq:continuous}, for $2\leq p<\infty$ the inverse of
Theorem~\ref{thm:continuous} satisfies
\[
 v\in L^p_\loc\quad\Longleftrightarrow\quad
 g\in W^{2,p}_\loc\quad\Longleftrightarrow\quad
 \rho\in W^{2,p}_\loc.
\]
\end{corollary}

\begin{proof}
Each of the three conditions implies one of the conditions of
Theorem~\ref{thm:low}: for $v\in L^p_\loc\subset L^2_\loc$, the display
following \eqref{eq:v} shows that $v$ is admissible, the closure of its
fermionic test form is the form of $H(v)$ (Lemma~\ref{lem:esa}), and
Theorem~\ref{thm:continuous} gives a ground-state ensemble of $H(v)$ of
density $\rho$. By uniqueness, $v$ is then the inverse
of Theorem~\ref{thm:low} up to a constant, so $q$ is locally bounded and
$\Delta g=2g(v-q)$ with $g,1/g$ locally bounded. Hence $v\in L^p_\loc$ if and
only if $\Delta g\in L^p_\loc$, which by interior Calder\'on--Zygmund
estimates is equivalent to $g\in W^{2,p}_\loc$. Since $W^{2,p}_\loc\subset
W^{1,2p}_\loc$ for $p\geq2$, the chain rules relate $g$ and $\rho$.
\end{proof}

The endpoint $p=\infty$ fails for every $N$ and $\lambda$, because a bounded
Laplacian does not control the individual second derivatives: on $\R^3$, take
$\chi$ smooth with compact support, equal to one near the origin, and
$g=c\big(e^{-|x|^2}+\eps\chi(x)x_1x_2\log|x|\big)$ with $\eps>0$ small and
$c$ normalizing (on the torus, replace the Gaussian by a constant). Near the
origin $\Delta(x_1x_2\log|x|)=5x_1x_2/|x|^2$ is bounded, while
$\partial_1\partial_2(x_1x_2\log|x|)=\log|x|+O(1)$, and no boundary term
appears at the origin. So $g\in H^1\cap H^2_\loc$, Theorem~\ref{thm:low} gives
$v\in L^\infty_\loc$, but $g,\rho\notin W^{2,\infty}_\loc$. For $1<p<2$ the
argument lacks the initial estimate $q\in L^2_\loc$; for locally integrable
functions and measures see \eqref{eq:L1criteria} below.

\begin{remark}[An inverse in $L^2_\loc$ and in no better $L^p_\loc$]\label{c4:endpoint}
The case $p=2$ of Corollary~\ref{cor:locp} is attained. With $\chi$ smooth,
nonnegative, supported in $\{|x|<1/2\}$ and equal to one near the origin,
$r=|x|$ and $\ell=\log(e/r)$, let
\[
 g=c\big(e^{-|x|^2}+\chi(x)\,r^{1/2}\ell^{-1}\big)\ \text{on }\R^3
 \quad(\text{on the torus, }e^{-|x|^2}\text{ replaced by }1),\qquad
 \rho=Ng^2 .
\]
For $\varphi=r^{1/2}\ell^{-1}$, $\varphi'=r^{-1/2}(\frac1{2\ell}+\frac1{\ell^2})$
and $\varphi''=r^{-3/2}(-\frac1{4\ell}+\frac2{\ell^3})$, so near the origin
$|D^2\varphi|\leq Cr^{-3/2}\ell^{-1}$ and
$\Delta\varphi=r^{-3/2}(\frac3{4\ell}+\frac2{\ell^2}+\frac2{\ell^3})\geq\frac34
r^{-3/2}\ell^{-1}$, with no boundary term at the origin since
$\nabla\varphi=O(r^{-1/2})$. As $\int_0^{1/2}\frac{dr}{r\ell^2}<\infty$ and
$\int_0^{1/2}r^{2-3p/2}\ell^{-p}\dd r=\infty$ for $p>2$, $g$ is positive,
continuous and in $H^1\cap H^2_\loc$, while $\Delta g$, and hence
$\Delta\rho=2N(g\Delta g+|\nabla g|^2)$ with $|\nabla g|^2=O(r^{-1})$, is in
no $L^p_\loc$ with $p>2$. By Corollary~\ref{cor:locp}, for every $N$ and
$\lambda$ the inverse is in $L^2_\loc$ and in no $L^p_\loc$ with $p>2$. On
the cubic torus, the AI-generated FormalChem-PDE release \cite[Theorem~8B(2)]{FormalChem}
gives an $L^p$ ensemble inverse for positive densities in $W^{2,p}$,
$2<p<3$, a range that contains ordinary nuclear cusps; the torus version of
this example lies outside it.
\end{remark}

\subsection{Existence for a continuous positive square root}

\begin{proof}[Existence in Theorem~\ref{thm:continuous}]
Section~\ref{sec:multiplier} constructs $q$ under exactly the assumption
\eqref{eq:continuous}, and the change of measure of
Section~\ref{sec:physical} gives \eqref{eq:distinverse}, the lower bound for
the scalar form and, through Lemma~\ref{lem:transfer}, the ground-state
property of every minimizer, once the physical test form is closable. By
\eqref{eq:v}, $v$ is the locally integrable function $\frac12|\beta|^2+q$
plus the divergence of the field $\frac12\beta\in L^2_\loc$,
$\beta=\nabla\log g$; for such potentials a lower bound on the scalar form
implies closability (Lemma~\ref{c3:lem:closable}), and
Lemma~\ref{lem:fermclosure} gives closability of the fermionic test form.
Theorem~\ref{thm:distribution} identifies the ground-state ensembles of
density $\rho$ with the minimizers of $\FL(\rho)$, and since $\FLL(\rho)$ is
attained, a pure ground state of density $\rho$ exists if and only if
$\FLL(\rho)=\FL(\rho)$.
\end{proof}

\paragraph{When is the distribution a function?}
Let $\mathcal B$ be either $L^1_\loc$ or the space of locally finite signed
Radon measures. Then
\begin{equation}\label{eq:L1criteria}
 v\in\mathcal B\quad\Longleftrightarrow\quad
 \Delta g\in\mathcal B\quad\Longleftrightarrow\quad
 \Delta\rho\in\mathcal B .
\end{equation}
Indeed, $\Delta g=2g(v-q)$ by \eqref{eq:distinverse} and
$\Delta\rho=2N(g\Delta g+|\nabla g|^2)$, first on smooth tests and then, by
convolution, on continuous compactly supported $H^1$ tests, a class
preserved by multiplication with $g$ and $1/g$; and $q$, $|\nabla g|^2$ are
locally integrable.

The three classes are distinct for every $N$ and $\lambda$. On $\R^3$ take
$g=c_0\exp(-|x|^2-t|x_1|)$ with $t>0$. In
$v=\frac12\Div\beta+\frac12|\beta|^2+q$, the jump of $\beta_1$ across
$\{x_1=0\}$ contributes the measure $-t\,\delta_{\{x_1=0\}}$, and the rest is
locally integrable. Replacing $-t|x_1|$ by the Lipschitz function
$t\int_0^{x_1}\sin(1/s)\dd s$ gives $\Div\beta=-6+t\,\partial_1\sin(1/x_1)$,
which is not a measure, since $\sin(1/x_1)$ has infinite variation on
$(0,1)$. By the uniqueness proved next, no better representative exists.

\subsection{Uniqueness for distributions}\label{sec:lowerunique}

Assume \eqref{eq:continuous}. That everywhere positivity of the density
gives uniqueness without unique continuation is known in other classes:
Lammert's core Hohenberg--Kohn theorem \cite[Theorem~4.2]{LammertHK} proves
it for potentials containing the Kato class, by inverting the Schr\"odinger
equation where the continuous eigenfunction does not vanish, and Carvalho
Corso \cite[Theorem~2.2]{CorsoHK} proved that for Laplace form-bounded
distributions and any form-bounded interaction, for spinless fermions on a
connected domain with Dirichlet conditions, uniqueness is equivalent to quasi-everywhere
positivity. Neither covers the class of Theorem~\ref{thm:continuous}, whose
forms are only bounded below, may grow at infinity, and have a singular part
$\frac12\Div\beta$, $\beta=\nabla\log g\in L^2_\loc$, that need not be
form bounded with respect to the Laplacian; and $M$ may be the torus. We
give a short argument for this class. We first show that any two
representing distributions have the same singular part $\Delta g/(2g)$. Their
difference is then a function, and a bounded $x$-independent multiplier turns
the difference of the two Schr\"odinger equations into an eigenvalue equation
for the conditional state, whose eigenvalue must be constant. The argument is
used again in Part~IV.

Fix a minimizer of $\FL(\rho)$ with decomposition $\Psi$, so that $\Psi\in
H^1$ and $\|\Psi(x,\cdot)\|=g(x)$ for almost every $x$. Let $b$ be any
distribution representing $\rho$ in the sense of
Theorem~\ref{thm:continuous}, with ground energy $E_b$. Its ground-state
ensemble of density $\rho$ has finite form energy, so by
Theorem~\ref{thm:distribution} the ground-state ensembles of density $\rho$
are the minimizers of $\FL(\rho)$; in particular $\Psi$ is a ground-state
ensemble for $b$.

\begin{lemma}[The singular part]\label{lem:lowfixed}
Every such $b$ has the form $\Delta g/(2g)+r_b$, where $r_b$ is a function
that is bounded above and belongs to $L^1(g^2\dd x)$.
\end{lemma}

\begin{proof}
\idea Pair the Schr\"odinger equation with $\varphi(x_1)\Psi$; by
\eqref{eq:same}, the singular part of $b$ sees only the length $g$, and the
rest is a nonnegative conditional energy density.

We use the notation of Section~\ref{sec:rough} for the field $b$: the shift
$c_b$, the scalar form $h\geq1$ with its Riccati representation
\eqref{eq:riccati}, and the one-position forms $h_{x_j}$. By
\eqref{eq:riccati}, $|\ip b\phi|\leq C_K(\|\phi\|_\infty+\|\nabla\phi\|_2)$
for $\phi\in C_c^\infty(M)$ supported in a compact $K$, so $b$ acts on the
continuous compactly supported $H^1$ functions. This class is closed under
products, lies in the form domain of $h$ with the usual integral formula, and
on a fixed compact support mollifications converge uniformly, in $H^1$ and in
the form norm (apply the bound to $|u|^2$ and use $\|\nabla|u|^2\|_2\leq
2\|u\|_\infty\|\nabla u\|_2$).

Take a real $\varphi\in C_c^\infty(M)$, write $x=x_1$, and pair the shifted
Schr\"odinger equation with $\varphi(x)\Psi$ in the sum of the one-position
forms and the interaction form, taking real parts. This is legitimate: the
antisymmetric projection of $\varphi(x)\Psi$ is
$\frac1N\sum_j\varphi(x_j)\Psi$, which lies in the closure from fermionic
tests, since multiplication by $\varphi(x_j)$ is bounded for the $j$-th form
(by the localization identities following \eqref{eq:factor}), commutes with
the others and is bounded on the domain of the interaction form; by
permutation invariance the pairing is the same.

For $j>1$, $h_{x_j}(\Psi,\varphi(x)\Psi)=\int\varphi e_j$ with
$e_j(x)=\|(h_{x_j}^{1/2}\Psi)(x,\cdot)\|^2$, and $\int e_j=h_{x_j}[\Psi]$ by
Fubini; the interaction gives $\int\varphi e_W$ with $e_W(x)=\int
W(x,Y)|\Psi(x,Y)|^2\dd Y$. In the first position,
\[
 h_x(\Psi,\varphi\Psi)=h(g,\varphi g)+\int \varphi\,t_1,\qquad
 t_1(x)=\tfrac12\big(\|\nabla_x\Psi(x,\cdot)\|^2-|\nabla g(x)|^2\big)\geq0 ,
\]
as one sees from \eqref{eq:same} applied to $(1+\tau\varphi)\Psi$, of length
$(1+\tau\varphi)g$: the terms containing $\nabla\varphi$ cancel because
$\operatorname{Re}\ip{\Psi}{\nabla_x\Psi}=g\nabla g$, and the coefficient of
$2\tau$ gives the claim. With $e_b=t_1+e_W+\sum_{j>1}e_j\geq0$, integrable,
and localizing $h(g,\varphi g)$ by \eqref{eq:factor}, the equation becomes
\[
 (E_b+Nc_b)\int \varphi g^2
  =\tfrac12\int\nabla g\cdot\nabla(\varphi g)
    +\ip{b+c_b}{\varphi g^2}+\int \varphi e_b .
\]
Both sides are continuous for the uniform and $H^1$ norms on a fixed compact
support, so the identity holds for $\varphi=\phi/g^2$, $\phi\in
C_c^\infty(M)$, since $1/g^2$ is continuous and in $H^1_\loc$. This gives
\begin{equation}\label{eq:lowdecomp}
 b=\frac{\Delta g}{2g}+r_b,\qquad
 r_b=E_b+(N-1)c_b-\frac{e_b}{g^2},\qquad
 \int_M g^2|r_b|<\infty ,
\end{equation}
with the first term acting as in \eqref{eq:distinverse}. No second
derivative of $g$ was used.
\end{proof}

\begin{lemma}[Subtraction of the Schr\"odinger equations]\label{lem:lowsubtract}
For two representatives $b_1,b_2$ with ground energies $E_1,E_2$, put
$d=b_1-b_2=r_{b_1}-r_{b_2}\in L^1_\loc$. Then
\begin{equation}\label{eq:lowsubtract}
 \Big(\sum_{i=1}^N d(x_i)-(E_1-E_2)\Big)\Psi=0
                       \quad\text{almost everywhere}.
\end{equation}
\end{lemma}

\begin{proof}
\idea One sequence of tests converges to $\Psi$ in the closed form norms of
both fields, and on tests the difference of the forms is multiplication by
$\sum_id(x_i)$.

Write $\mathfrak h_b$ for the unshifted fermionic form of $b$ and
$g^{\otimes N}(\mathbf x)=\prod_ig(x_i)$, and choose a constant $\bar r_b\geq
r_b$ with $N\bar r_b\geq E_b$. For a fermionic test $\psi$, the change of
measure of Lemma~\ref{lem:transfer} gives
\[
 \big(\mathfrak h_b[\psi]-E_b\|\psi\|_2^2\big)
 +\sum_i\int(\bar r_b-r_b(x_i))|\psi|^2\dd\mathbf x
  =\E(\psi/g^{\otimes N})+(N\bar r_b-E_b)\|\psi\|_2^2 ,
\]
with both terms on the left nonnegative and $\E$ the weighted energy
\eqref{eq:energy}. By \eqref{eq:product} and Lemma~\ref{lem:approx}(ii) there
are tests $\psi_n$ with $\psi_n/g^{\otimes N}\to\Psi/g^{\otimes N}$ in the
weighted energy norm. Applied to $\psi_n-\psi_m$, the identity shows that
$\psi_n\to\Psi$ in the closed form norm of each $b_j$ and in each
$L^2((\bar r_{b_j}-r_{b_j}(x_i))\dd\mathbf x)$, hence, since
$|d|\leq|\bar r_{b_1}-\bar r_{b_2}|+\sum_j(\bar r_{b_j}-r_{b_j})$, in
$L^2(|d(x_i)|\dd\mathbf x)$. For a fermionic test $\phi$, the difference of
the two form pairings with $\psi_n$ is $\int\sum_id(x_i)\overline\phi\psi_n$,
which converges to $\int\sum_id(x_i)\overline\phi\Psi$, while the pairings
converge to $E_1\ip\phi\Psi$ and $E_2\ip\phi\Psi$. So \eqref{eq:lowsubtract}
holds against antisymmetric tests, hence against all tests since its left
side is antisymmetric and locally integrable, and it holds almost
everywhere.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:continuous}]
Let $\Phi(x)=\Psi(x,\cdot)/g(x)$ be the conditional state, a unit vector for
almost every $x$. It belongs to $H^1_\loc$ in $x$: the scalar $1/g$ is
continuous and in $H^1_\loc$, so the product rule gives
$\nabla\Phi=(\nabla_x\Psi)/g-\Psi\,\nabla g/g^2$ in $L^1_\loc$, and both terms
are locally square integrable because $g$ has a positive minimum on each
compact set and $\|\Psi(x,\cdot)\|=g(x)$, so that the second term has fiber
norm $|\nabla g|/g$. Let $\mathcal T$ be the bounded self-adjoint operator of
multiplication by $\arctan\big(\sum_{j=2}^N d(x_j)\big)$ in the spectator
variables (zero for $N=1$); it does not depend on $x$. By
\eqref{eq:lowsubtract} and Fubini, $\mathcal T\Phi(x)=\theta(x)\Phi(x)$ with
$\theta(x)=\arctan(E_1-E_2-d(x))$, for almost every $x$. The bounded
transform allows us to differentiate $\theta=\ip{\Phi}{\mathcal T\Phi}$
without any regularity of $d$: by the product rule in $W^{1,1}_\loc$,
$\nabla\theta=2\operatorname{Re}\ip{\nabla\Phi}{\mathcal T\Phi}
=\theta\,\nabla\|\Phi\|^2=0$. Since $M$ is connected, $\theta$ is constant, and injectivity of $\arctan$
shows that $d$ is constant almost everywhere.
\end{proof}

\section{The local form of the inverse at a nucleus}\label{sec:lowerreg}

We study the inverse near a Coulomb cusp of the density, which need not come
from a molecule. Place the cusp at the origin, let $Z>0$, and write
\[
     r=|x|,\qquad \omega=x/r,\qquad f(x)=e^{Zr}g(x),\qquad g=\sqrt{\rho/N}.
\]
In $v=\Delta g/(2g)+q$, a direct computation gives
\begin{equation}\label{c4:eq:onebody}
 \frac{\Delta g}{2g}
 =-\frac Zr+\frac{Z^2}{2}
    +\frac{\Delta f-2Z\omega\cdot\nabla f}{2f}.
\end{equation}
Since $q$ is continuous even at a nucleus (Proposition~\ref{prop:bootstrap}),
a Coulomb pole of $v$ can be read off from $f$ alone
(Theorem~\ref{thm:pole}). The term containing $\omega$ explains why the
spherically averaged cusp condition can hold while the correction to the
Coulomb field has a direction-dependent limit (Example~\ref{ex:angularjump}).
The expansion of $q$ in Section~\ref{subsec:tensor} identifies its term
homogeneous of degree one, which gives the exchange--correlation slopes in
Section~\ref{sec:molecules}.

\paragraph{Conventions.} The H\"older spaces $C^{k,\alpha}$ (scalar or
Hilbert-valued, $0<\alpha\leq1$, with $\alpha=1$ meaning Lipschitz) and
log-Lipschitz bounds are as in Section~\ref{sec:heat}; $C^{k,\alpha}_\loc(O)$
requires the bounds on compact subsets of $O$. A log-Lipschitz function is
H\"older continuous of every exponent below one.

\begin{lemma}[Angular factors]\label{c4:angularrule}
Let $D$ be a function on a ball about the origin with values in $\R^3$ or in
$\mathcal K^3$ for a Hilbert space $\mathcal K$, $\gamma$-H\"older continuous
for some $0<\gamma\leq1$, with $D(0)=0$. Then $\omega\cdot D(x)$, set to zero
at the origin, is $\gamma$-H\"older continuous on the same ball.
\end{lemma}

For $\R^3$-valued $D$ this is \cite[Lemma~A.1]{FHHSdensity}, taken from
\cite[Lemma~2.9]{FHHSpsi}. For Hilbert-valued $D$ write, with $|x|\leq|x'|$
and $d=|x-x'|$, $\omega\cdot D(x)-\omega'\cdot D(x')=\omega'\cdot(D(x)-D(x'))
+(\omega-\omega')\cdot D(x)$, and use $|\omega-\omega'|\leq\min(2,2d/|x|)$,
$\|D(x)\|\leq C|x|^\gamma$ and $\min(|x|^\gamma,d|x|^{\gamma-1})\leq d^\gamma$.

\begin{theorem}[Local Coulomb criterion]\label{thm:pole}
Let $v$ be admissible on $M$, and let $\Gamma$ be a ground-state ensemble of
$H(v)$ whose density $\rho$ is positive on a ball $B$ centered at the
origin (on the torus, a coordinate ball). Put $g=\sqrt{\rho/N}$, $f=e^{Zr}g$
and $q=v-\Delta g/(2g)$ on $B$, and let $0<\alpha<1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $v+Z/r$ is bounded on some ball about the origin, then $\Delta f$ is
bounded on a smaller ball, and conversely:
\begin{equation}\label{eq:polebound}
 v+Z/r\in L^\infty\ \text{near }0
    \quad\Longleftrightarrow\quad \Delta f\in L^\infty\ \text{near }0 .
\end{equation}
In this case $f\in C^{1,\gamma}$ near the origin for every $\gamma<1$; in
particular $\nabla f(0)$ exists.
\item If $v+Z/r$ is $\alpha$-H\"older continuous on some ball about the
origin, then the function in \eqref{eq:poleholder} is $C^{2,\alpha}$ on a
smaller ball; conversely, if $f$ is differentiable at the origin and this
function is $C^{2,\alpha}$ near the origin, then $v+Z/r$ is $\alpha$-H\"older
continuous near the origin:
\begin{equation}\label{eq:poleholder}
 v+Z/r\in C^{0,\alpha}\ \text{near }0
    \quad\Longleftrightarrow\quad
 f-\tfrac Z2 r\,x\cdot\nabla f(0)\in C^{2,\alpha}\ \text{near }0 .
\end{equation}
\end{enumerate}
Here ``near $0$'' means on some ball about the origin, which may shrink when
passing from one side to the other. Both sides of \eqref{eq:poleholder} imply
the corresponding side of \eqref{eq:polebound}, so part (i) gives the meaning
of $\nabla f(0)$ on the right. The right sides involve only $\rho$, so the
criteria do not depend on $\lambda$. For instance, if
$\rho=e^{-2Zr}\rho_{\rm reg}$ near the origin with $\rho_{\rm reg}>0$ in
$C^{1,1}$, then $v+Z/r$ is bounded near the origin.
\end{theorem}

For the density of a molecular eigenfunction, Fournais, M.~and
T.~Hoffmann-Ostenhof and S{\o}rensen \cite[Theorems~1.1 and~1.5]{FHHSdensity}
proved that, in our normalization, $e^{2Z|x|}\rho$ is $C^{1,1}$ near a nucleus, and $C^{2,\alpha}$
after subtraction of a term $|x|\,c\cdot x$, and derived non-isotropic cusp
conditions. Our proof of Theorem~\ref{thm:pole} follows their scheme
\cite[Section~2, Eqs.~(2.4)--(2.11)]{FHHSdensity} (exponential ansatz, drift
equation, interior regularity, explicit corrector), applied to $\sqrt\rho$
for an arbitrary admissible potential; their analysis of the inhomogeneity
\cite[Lemma~2.1]{FHHSdensity} is replaced by the continuity of $q$
(Proposition~\ref{prop:bootstrap} below). The converse directions, which read
the pole and its regularity off the density, are new.

\subsection{The conditional energy is more regular than the inverse}

We keep the operator of the other electrons as an unbounded operator instead
of treating its action on the wave function as a source.

\begin{remark}[Local $H^2$ bound without symmetry]\label{c4:graphfull}
We use Lemma~\ref{lem:graph} in its full generality: for any number $n\geq1$
of positions, without symmetry constraint, with the graph norm of
$\widetilde H$ and a passive space of spins and family indices.
\end{remark}

\paragraph{Setting.} Let $v$ be admissible, let $E$ be the fermionic ground
energy of $H(v)$, and let $\Psi$ be a decomposition of a ground-state
ensemble. Put
\[
  p(x)=\|\Psi(x,\cdot)\|^2,\qquad
  g=\sqrt p,\qquad \Phi(x)=\Psi(x,\cdot)/g(x),
\]
and work on an open set where $p>0$; there $g\in H^2_\loc$ by
Proposition~\ref{prop:analytic}. Let $\mathcal K$ be the spectator space
($L^2$ in $x_2,\dots,x_N$, with all spins and the family index), and let $H_Y$ be the Friedrichs operator on
$\mathcal K$ of the electrons $2,\dots,N$, with their kinetic energies, the
potentials $v(x_j)$, $j\geq2$, and their mutual repulsions, without symmetry
constraints; $H_Y=0$ if $N=1$. Unlike the heuristic $H_{\rm rest}(x)$ of the
introduction, it does not contain the interaction
$V_x=\lambda\sum_{j=2}^N w(x-x_j)$ of the first electron with the others.
Choose $s\geq1$ with $h=-\Delta/2+v+s\geq1$, put $c_N=(N-1)s+1$, and
\[
 A=H_Y+c_N\geq 1+\sum_{j=2}^N h_j\quad\text{(as forms)},\qquad
  q=v-\frac{\Delta g}{2g},\qquad u=E+c_N-q,\qquad \beta=\nabla\log g .
\]
The operator $A$ does not depend on $x$; $H_Y$, $s$, $c_N$ and $V_x$ are those
of Step~1 of the proof of Lemma~\ref{lem:graph}, applied with the passive
space of spins and family indices.

\begin{proposition}[Regularity of the correction]\label{prop:bootstrap}
The functions $\nabla\Phi$, $A^{1/2}\Phi$ and $q$ have locally
$1/2$-H\"older continuous representatives. Where $g$ is locally Lipschitz,
these three functions are locally log-Lipschitz, and $A^t\Phi$ for $0<t<1$
and $A^\tau\nabla\Phi$ for $0<\tau<1/2$ are locally bounded and continuous.
\end{proposition}

\begin{proof}
\idea Dividing the Schr\"odinger equation by $g$ gives a heat-type equation
for $\Phi$ with the $x$-independent operator $A$, a drift $\beta$ and a
scalar coefficient quadratic in the first derivatives of $\Phi$, which is
the setting of Lemma~\ref{lem:commonboot}.

\emph{Domains.} Let $\zeta$ be a smooth cutoff with compact support in the
open set. Since $\Psi\in\mathcal D\subset D(\bar H_{\rm d})=D(\widetilde H)$, the proof of Lemma~\ref{lem:graph}
(Step~2 gives $\zeta\Psi\in D(\bar H_\chi)$, and Step~1 gives
$D(\bar H_\chi)=D(Q)=H^2_x(L^2_Y)\cap L^2_x(D(H_Y))$),
\[
 \zeta\Psi\in H^2_x(\mathcal K)\cap L^2_x(D(A)),
\]
where $Q=-\frac12\Delta_x+(H_Y+c_N)$ is the sum of two commuting nonnegative
operators, so that both summands act in $L^2$ on $\zeta\Psi$. The same holds
for $\zeta\Phi=(\zeta/g)\cdot(\zeta'\Psi)$, with a larger cutoff $\zeta'$: the
factor $\zeta/g$ is bounded, belongs to $H^2$ and commutes with $A$, and the
$H^2$ product estimate of Step~3 in the proof of Lemma~\ref{lem:graph}
applies to a scalar times a vector.

\emph{A pair bound.} For every compact set $K_0$ of first positions,
\begin{equation}\label{eq:Vbound}
 \|V_x \xi\|\leq C_{K_0}\|A^{1/2} \xi\|,\qquad
              x\in K_0,\quad \xi\in D(A^{1/2}).
\end{equation}
For one pair, write $y=x_j$, take a smooth compactly supported $\eta(y)$ equal
to one near $K_0$, and split $\xi=\eta\xi+(1-\eta)\xi$. On the support of
$1-\eta$, $w(x-y)$ is bounded uniformly in $x\in K_0$. For the other part,
Hardy's inequality \eqref{eq:Hardy} in $y$ and the localization estimate
\eqref{eq:H1} give $\|w(x-y)\eta\xi\|\leq C\|\eta\xi\|_{H^1_y(L^2)}\leq
C_\eta\|h_j^{1/2}\xi\|\leq C_\eta\|A^{1/2}\xi\|$. Summing over pairs proves
\eqref{eq:Vbound}. (We keep the single-pair bound also when $\lambda=0$, as
Lemma~\ref{lem:commonboot} asks for it.)

\emph{The equation for $\Phi$.} Dividing the Schr\"odinger equation by $g$ in
the first position, with $-\frac12\Delta(g\Phi)=-\frac12(\Delta g)\Phi-\nabla
g\cdot\nabla\Phi-\frac12 g\Delta\Phi$, we obtain
\begin{equation}\label{eq:Fphysical}
 (-\tfrac12\Delta_x+A)\Phi=\beta\cdot\nabla \Phi+u\Phi-V_x\Phi
\end{equation}
in $L^2_\loc(\mathcal K)$, by the domain statements, $\beta\in L^6_\loc$,
$u\in L^2_\loc$ and $\|\Phi(x)\|=1$; on a ball where the cutoff equals one it
follows from the localized identity \eqref{eq:cutoff-equation}. This is the
setting of Lemma~\ref{lem:commonboot}, whose energy identity
\eqref{eq:unitenergy} reads
\begin{equation}\label{eq:qphysical}
 E+c_N-q=u=\tfrac12\|\nabla \Phi\|^2+\|A^{1/2}\Phi\|^2+
                         \ip{\Phi}{V_x\Phi} .
\end{equation}
Since $q$ is a constant minus $u$, Lemma~\ref{lem:commonboot} gives the
assertions; for the stronger ones, $\beta=\nabla\log g$ is locally bounded
where $g$ is locally Lipschitz.
\end{proof}

When the conditions of Theorem~\ref{thm:low} hold, the inverses $v_\lambda$
and $v_{\lambda'}$ at two couplings have the same term $\Delta g/(2g)$, so
\begin{equation}\label{eq:cancelq}
 v_\lambda-v_{\lambda'}=q_\lambda-q_{\lambda'}\in C^{0,1/2}_\loc ,
\end{equation}
where each potential may be shifted by a constant together with its $q$.
All singularities of $\Delta g/(2g)$ cancel, and no information on excited
states is needed.

\subsection{Detecting a nuclear pole from the density}

\begin{proof}[Proof of Theorem~\ref{thm:pole}]
We work on $B$. Since $e^{Zr}\in H^2_\loc$ and $g\in H^2_\loc\cap
L^\infty_\loc$ (Proposition~\ref{prop:analytic}), $f\in H^2_\loc$. With
$k=\Delta g/(2g)+Z/r$, the weak product rule and $\Delta r=2/r$ give the
analogue of \cite[Eq.~(2.5)]{FHHSdensity},
\begin{equation}\label{eq:fpol}
 \Delta f=2Z\omega\cdot\nabla f+(2k-Z^2)f,\qquad
 v+Z/r=k+q ,
\end{equation}
where $q$ is continuous by Proposition~\ref{prop:bootstrap}.

\emph{Part (i).} If $v+Z/r$, hence $k$, is bounded near the origin, then
\eqref{eq:fpol} and $\nabla f\in L^6_\loc$ put $\Delta f$ in $L^6_\loc$;
interior $W^{2,6}$ estimates bound $\nabla f$, and \eqref{eq:fpol} bounds
$\Delta f$. Conversely, if $\Delta f$ is bounded, so is $\nabla f$, and
dividing \eqref{eq:fpol} by $f>0$ bounds $k$. In either case $f\in
C^{1,\gamma}$ for all $\gamma<1$ near the origin, so $g$ is locally
Lipschitz and $q$ is log-Lipschitz by Proposition~\ref{prop:bootstrap}.

\emph{Part (ii).} Since $\Delta(rx_j)=4x_j/r$, the Laplacian of the function
in \eqref{eq:poleholder} is
\begin{equation}\label{c4:eq:corrected}
  2Z\omega\cdot\big(\nabla f(x)-\nabla f(0)\big)+(2k-Z^2)f ,
\end{equation}
whose first term is $\gamma$-H\"older for every $\gamma<1$ by
Lemma~\ref{c4:angularrule} (as in \cite[Eq.~(2.8)]{FHHSdensity}). If $v+Z/r$
is $\alpha$-H\"older, so is $k=v+Z/r-q$, and interior Schauder estimates give
the $C^{2,\alpha}$ bound. Conversely, if the function in
\eqref{eq:poleholder} is $C^{2,\alpha}$, then $f\in C^{1,1}$ because
$rx_j$ is homogeneous of degree two and smooth off the origin; so the first
term of \eqref{c4:eq:corrected} is Lipschitz, the second is $\alpha$-H\"older,
and dividing by $f$ shows that $k$, hence $v+Z/r=k+q$, is $\alpha$-H\"older.

Finally, if $\rho=e^{-2Zr}\rho_{\rm reg}$ with $\rho_{\rm reg}>0$ in
$C^{1,1}$, then $f=\sqrt{\rho_{\rm reg}/N}$ has bounded Laplacian and (i)
applies.
\end{proof}

\begin{example}[A cusp with a directional jump]\label{ex:angularjump}
Take $f$ affine and positive near the origin with $\nabla f(0)\neq0$, extend
$g=e^{-Zr}f$ to a positive function using a smooth cutoff and a Gaussian
away from the origin, and normalize. The spherical average of $\rho=Ng^2$
satisfies the nuclear cusp law $\overline\rho'(0^+)=-2Z\rho(0)$, because the
linear term averages to zero. Yet by \eqref{eq:fpol} and continuity of $q$,
the remainder $v+Z/r$ has the direction-dependent limit
$-Z\omega\cdot\nabla f(0)/f(0)+{\rm const}$ at the origin. The corrector in
\eqref{eq:poleholder} removes exactly this jump.
\end{example}

On the density side this is the non-isotropic cusp condition of Fournais,
M.~and T.~Hoffmann-Ostenhof and S{\o}rensen \cite[Eq.~(1.22)]{FHHSdensity}:
the radial derivative of $\rho$ at a nucleus is $-2Z\rho(0)$ (in our
normalization) plus a linear function of the direction, which averages to
zero. Their hydrogenic $2s+2p$ example in the proof of
\cite[Theorem~1.1]{FHHSdensity} shows that the linear function need not
vanish. Example~\ref{ex:angularjump} expresses this direction dependence in
terms of the inverse potential.

\subsection{The angular term at a nucleus}\label{subsec:tensor}

We work on $\R^3$ with the nucleus at the origin, in the setting of
\eqref{eq:Fphysical}--\eqref{eq:qphysical}, and compute the nonsmooth term of
$q$ at the nucleus. It is homogeneous of degree one, $r$ times a quadratic
form in $\omega$, so it is continuous and, provided the matrix $G$ below is nonzero, has a jump of
its derivative in every direction (by \eqref{eq:tensor} the jump along $t\omega$ is
$-Z(\operatorname{Tr}G+\omega\cdot G\omega)$). The regular part may still contain a linear term. Its spherical average reproduces the slope formula derived
by Qian \cite[Eq.~(2)]{Qian} under analyticity assumptions (see
Section~\ref{sec:molecules}); the angular dependence and the proof are
new. For molecules, Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen
\cite[Lemma~2.1]{FHHSdensity} showed that the inhomogeneity of the equation
for $\rho$ is a constant vector times $\omega$ plus a H\"older function. The
expansion below concerns the conditional energy $q$, gives the term
homogeneous of degree one with an explicit coefficient, and holds for every
admissible potential under the cusp hypothesis on $g$ stated in the
proposition.

\begin{heuristic}
The drift $\beta=-Z\omega+\dots$ in \eqref{eq:Fphysical} produces the source
$-Z\omega\cdot\nabla\Phi(0)$, hence, since $\Delta(rx_j)=4\omega_j$, a term
$\frac Z2r\,x\cdot\nabla\Phi(0)$ in $\Phi(x)$, whose cross term in
$\frac12\|\nabla\Phi\|^2$ is the angular term in \eqref{eq:tensor}. This
ignores the moving electron--electron poles; the lemmas below show that they
produce no further term homogeneous of degree one.
\end{heuristic}

\begin{proposition}[Nuclear expansion of the conditional energy]\label{prop:nuclearQ}
In the setting of \eqref{eq:Fphysical}--\eqref{eq:qphysical}, suppose that
on a ball about the origin
\[
  \beta=\nabla\log g=-Z\omega+\beta_{\rm reg},\qquad
  \beta_{\rm reg}\in C^{0,\alpha}_\loc\quad\text{for every }0<\alpha<1 .
\]
Let $\Theta_j=\partial_j \Phi(0)\in\mathcal K$ ($j=1,2,3$) and
$G_{ij}=\operatorname{Re}\ip{\Theta_i}{\Theta_j}$. Then on a smaller ball
\begin{equation}\label{eq:tensor}
 q(x)=q_{\rm reg}(x)-\frac{Z}{2}\,r
          \big(\Tr G+\omega\cdot G\omega\big),
 \qquad q_{\rm reg}\in C^{1,\alpha}_\loc
                \quad(0<\alpha<1),
\end{equation}
where the term homogeneous of degree one is set to zero at the origin. In
particular $q$ is locally Lipschitz.
\end{proposition}

The Gram matrix $G$ measures how fast the conditional state of the other
electrons changes as the first electron crosses the nucleus; for two
noninteracting electrons in one doubly occupied orbital, $G=0$.

In the rest of this subsection we assume the hypotheses of
Proposition~\ref{prop:nuclearQ} and take real parts of all inner products.
Since $\nabla g=g\beta$ is locally bounded, $g$ is locally Lipschitz, so by
Proposition~\ref{prop:bootstrap}, $\nabla\Phi$, $A^{1/2}\Phi$ and $u$ are
locally log-Lipschitz, and $A^t\Phi$ for $0<t<1$ and $A^\tau\nabla\Phi$ for
$0<\tau<1/2$ are locally bounded. We write $x\cdot\Theta=\sum_jx_j\Theta_j$,
$\omega\cdot\Theta=\sum_j\omega_j\Theta_j$ and $S_{\rm ang}(x)=\frac Z2\,r\,x\cdot\Theta$.

\begin{lemma}[Resolvent of an angular source]\label{lem:angular}
Let $A\geq1$ be self-adjoint on a Hilbert space $\mathcal K$, let
$R_A=(-\Delta_x/2+A)^{-1}$ on $L^2(\R^3;\mathcal K)$ as in
Section~\ref{sec:heat}, let $\chi\in C_c^\infty(\R^3)$ be equal to one near
the origin, $Z\in\R$, and let $\Theta_1,\Theta_2,\Theta_3\in D(A^\tau)$ with
$0<\tau\leq1/2$. Put $\alpha=2\tau$ if $\tau<1/2$, and let $0<\alpha<1$ be
arbitrary if $\tau=1/2$. Then, with $S_{\rm ang}=\frac Z2\,r\,x\cdot\Theta$
formed with these vectors, $F_{\rm ang}=R_A(-Z\chi\,\omega\cdot\Theta)$
satisfies, with values in $\mathcal K$,
\[
 F_{\rm ang}-\chi S_{\rm ang}\in C^{2,\alpha},\qquad
 A^{1/2}F_{\rm ang}\in C^{1,\alpha},\qquad AF_{\rm ang}\in C^{0,\alpha}.
\] The same holds for $F_{\rm ang}+R_A\sigma$, for
any compactly supported $\sigma\in C^{0,\alpha}(\R^3;\mathcal K)$.
\end{lemma}

\begin{proof}
\idea Moving $A^\tau$ onto the data lowers the order of $AR_A$ and $\nabla
A^{1/2}R_A$ from $2$ to $2-2\tau$; the explicit corrector absorbs the angular
discontinuity of the source.

\emph{Order reduction.} The source $b=-Z\chi\,\omega\cdot\Theta$ is bounded
with compact support, and so is $A^\tau b=-Z\chi\,\omega\cdot A^\tau\Theta$.
On the truncated heat integral in the proof of Lemma~\ref{lem:heat}, the
spectral calculus gives $A^\sigma e^{-tA}P_tb=A^{\sigma-\tau}e^{-tA}P_t(A^\tau
b)$ for $\sigma=1,\frac12$, and spatial derivatives commute with the spectral
factors. Thus in \eqref{eq:heatmaster} the operators $AR_A$ and $\nabla
A^{1/2}R_A$ have order $m=2-2\tau$ on the datum $A^\tau b$, with $p=q=\infty$,
and the power of $t$ in the uniform bound becomes $-1+\tau$. The increment
factor $\min(1,|\delta|/\sqrt t)$ and the integration rule in the proof of
Lemma~\ref{lem:heat} (with $\alpha$ there replaced by $2\tau$) show that
$AF_{\rm ang}$ and $\nabla A^{1/2}F_{\rm ang}$ are $2\tau$-H\"older if
$\tau<1/2$, and log-Lipschitz if $\tau=1/2$. Since $A^{1/2}F_{\rm ang}$ is
bounded by Lemma~\ref{lem:heat}(2), this gives $A^{1/2}F_{\rm ang}\in
C^{1,\alpha}$ and $AF_{\rm ang}\in C^{0,\alpha}$.

\emph{Two derivatives.} We have $\Delta(rx_j)=4x_j/r$ in the sense of
distributions, since $rx_j$ and its gradient are $O(r^2)$ and $O(r)$. Hence
$b+\frac12\Delta(\chi S_{\rm ang})$ involves only derivatives of $\chi$ and is
smooth with compact support. Put $U=F_{\rm ang}-\chi S_{\rm ang}\in H^2$. Then
\[
 (-\tfrac12\Delta+1)U=U-AF_{\rm ang}+\big(b+\tfrac12\Delta(\chi S_{\rm ang})\big).
\]
The right side belongs to $L^2\cap C^{0,\alpha}$: $AF_{\rm ang}$ by the first
step, and $U$ because $F_{\rm ang}$ has bounded first derivatives
(Lemma~\ref{lem:heat}(2) for bounded data) and $\chi S_{\rm ang}$ is
$C^{1,1}$. Lemma~\ref{lem:heat}(3) with $A$ replaced by the identity gives
$U\in C^{2,\alpha}$. A H\"older source $\sigma$ is handled by
Lemma~\ref{lem:heat}(3) with the original $A$.
\end{proof}

\begin{lemma}[Affine approximation]\label{c4:affine}
Let $\phi$ be a real function on a ball $B_0$ and $0<\alpha\leq1$. Suppose
that for every $x\in B_0$ there is $L(x)\in\R^3$ with
$|\phi(x+h)-\phi(x)-L(x)\cdot h|\leq K|h|^{1+\alpha}$ whenever $x+h\in B_0$
and $|h|\leq h_0$. Then $\phi\in C^{1,\alpha}$ on every smaller concentric
ball, with $\nabla \phi=L$.
\end{lemma}

\begin{proof}
For $x,z$ in the smaller ball with $d=|x-z|$ small, evaluate the
approximations centered at $x$ and at $z$ at the two points $z$ and $z+de_j$.
Subtracting the four inequalities gives $d|L_j(z)-L_j(x)|\leq CKd^{1+\alpha}$.
\end{proof}

\begin{lemma}[Motion of a Coulomb pole]\label{lem:movingpole}
The one-spectator densities of $\Phi(z)$ are locally bounded, uniformly for
$z$ in a compact subball. The maps $x\mapsto V_x\Phi(x)$ and
$x\mapsto A^{-1/2}V_x\Phi(x)$ are locally $\frac12$-H\"older and locally
Lipschitz, respectively.
\end{lemma}

\begin{proof}
Let $N\geq2$, since otherwise there are no pair terms.

\emph{Bounded marginals.} Let $y$ be a spectator position and $\eta$ a smooth
compactly supported function of $y$. Lemma~\ref{lem:graph} with $N-1$
positions and $\widetilde H=H_Y$ (Remark~\ref{c4:graphfull}; the first spin
and the family index are passive) gives $\|\eta \xi\|_{H^2_y(L^2)}\leq C_\eta\|A\xi\|$ for $\xi\in D(A)$, since
$\|A\xi\|$ is equivalent to the graph norm. We interpolate: for $0<s<2$ and
$s/2<t<1$, $\|\eta \xi\|_{H^s_y(L^2)}\leq C_{\eta,s,t}\|A^t \xi\|$ for
$\xi\in D(A^t)$. Indeed, with $\xi_k=\one_{[2^k,2^{k+1})}(A)\xi$, H\"older's inequality between
the orders zero and two in the Fourier integral gives
$\|\eta\xi_k\|_{H^s_y}\leq C2^{ks/2}\|\xi_k\|$, and the Cauchy--Schwarz
inequality with $\sum_k2^{k(s-2t)}<\infty$ gives the bound. Choosing
$3/2<s<2t<2$ and using $H^s_y\subset L^\infty_y$, we bound $\eta\Phi(z)$ in
$L^\infty_y(L^2)$, locally uniformly in $z$, since $A^t\Phi$ is locally
bounded for $t<1$.

\emph{Moving the pole.} For $x,x',z$ in a compact subball and
$d=|x-x'|\leq1/2$, we have $\|(V_x-V_{x'})\Phi(z)\|\leq C d^{1/2}$ and
$\|A^{-1/2}(V_x-V_{x'})\Phi(z)\|\leq C d$. For the first bound, the squared $L^2_y$ norm of $|x-y|^{-1}-|x'-y|^{-1}$ is
$Cd$ by translation and scaling; we use the bounded marginal on an enlarged
subball, and outside it the bound $O(d)$ on the difference of the kernels and
the finite mass of the marginal. The second bound follows from
\eqref{eq:weakVangular}, tested against $A^{-1/2}$ times a unit vector.

\emph{Conclusion.} Write
$V_x\Phi(x)-V_{x'}\Phi(x')=(V_x-V_{x'})\Phi(x)+V_{x'}(\Phi(x)-\Phi(x'))$. The
first term is $O(d^{1/2})$, and so is the second, by \eqref{eq:Vbound} and the
modulus of continuity of $A^{1/2}\Phi$. After applying $A^{-1/2}$ the first
term is $O(d)$, and so is the second, because $A^{-1/2}V_{x'}$, the adjoint
of $V_{x'}A^{-1/2}$, is bounded locally uniformly in $x'$, and $\Phi$ is
Lipschitz.
\end{proof}

We combine the two squares in \eqref{eq:qphysical} into one vector,
\[
 \mathfrak d=\big(\nabla \Phi,(2A)^{1/2}\Phi\big),\qquad
 \mathfrak d_{\rm ang}=(\nabla S_{\rm ang},0),
\]
so that $\frac12\|\nabla\Phi\|^2+\|A^{1/2}\Phi\|^2=\frac12\|\mathfrak d\|^2$;
powers of $A$ act componentwise.

\begin{lemma}[Two norms for the conditional state]\label{lem:twonorms}
On a smaller ball, for every $0<\alpha<1$,
\[
 \mathfrak d-\mathfrak d_{\rm ang}\in C^{1,1/2},\qquad A\Phi\in C^{0,1/2},\qquad
 A^{-1/2}(\mathfrak d-\mathfrak d_{\rm ang})\in C^{1,\alpha}.
\]
Moreover $\mathfrak d$ is Lipschitz and $A^{1/2}\mathfrak d$ is bounded.
\end{lemma}

\begin{proof}
Let $\chi$ be a smooth cutoff supported in the ball and equal to one near the
origin. Splitting $\beta=-Z\omega+\beta_{\rm reg}$ and
$\nabla\Phi=\Theta+(\nabla\Phi-\Theta)$ in \eqref{eq:Fphysical}, we get
$(-\tfrac12\Delta+A)(\chi \Phi)=-Z\chi\,\omega\cdot\Theta+\sigma_{\rm reg}$
with
\[
 \sigma_{\rm reg}=\chi\Big(\beta_{\rm reg}\cdot\nabla \Phi
       -Z\omega\cdot(\nabla \Phi-\Theta)+u \Phi-V_x\Phi\Big)
    -\nabla\chi\cdot\nabla \Phi-\tfrac12(\Delta\chi)\Phi .
\]
Since $\nabla\Phi-\Theta$ is log-Lipschitz and vanishes at the origin,
Lemma~\ref{c4:angularrule} shows that every term of $\sigma_{\rm reg}$
except the pair term has every H\"older exponent below one. With
Lemma~\ref{lem:movingpole}, $\sigma_{\rm reg}\in C^{0,1/2}(\R^3;\mathcal K)$
and $A^{-1/2}\sigma_{\rm reg}\in C^{0,\alpha}(\R^3;\mathcal K)$ for $\alpha<1$. By Proposition~\ref{prop:bootstrap}, $\Theta_j\in D(A^{1/4})$, so
Lemma~\ref{lem:angular} with $\tau=1/4$ gives $\chi\Phi-\chi S_{\rm ang}\in
C^{2,1/2}$, $A^{1/2}\chi\Phi\in C^{1,1/2}$ and $A\chi\Phi\in C^{0,1/2}$, which
are the first two assertions near the origin. For the third, apply the bounded
operator $A^{-1/2}$, which commutes with $R_A$, to the equation. Since
$A^{-1/2}\Theta_j\in D(A^{1/2})$, Lemma~\ref{lem:angular} with $\tau=1/2$
applies to the vectors $A^{-1/2}\Theta_j$ and the source $A^{-1/2}\sigma_{\rm
reg}$, and gives the full range $\alpha<1$ in this weaker norm.

The gradient $\nabla S_{\rm ang}$ is homogeneous of degree one and smooth on
the sphere, hence Lipschitz, so $\mathfrak d$ is Lipschitz. Since
$A^{1/2}\Phi$ is $C^1$, closedness of $A^{1/2}$ applied to difference
quotients gives $A^{1/2}\partial_j\Phi=\partial_j(A^{1/2}\Phi)$ everywhere;
in particular $\Theta_j\in D(A^{1/2})$. Together with the bound on $A\Phi$
this shows that $A^{1/2}\mathfrak d$ is bounded.
\end{proof}

\begin{lemma}[The pair energy]\label{lem:pairnewton}
The function $\mathcal J(x)=\ip{\Phi(x)}{V_x\Phi(x)}$ is locally
$C^{1,\alpha}$ for every $0<\alpha<1$.
\end{lemma}

\begin{proof}
\idea For a frozen vector the pair energy is a Newton potential of a bounded
density; the motion of $\Phi(x)$ adds a linear term and an $O(|h|^2)$ error.

\emph{A frozen vector.} For $\xi=\Phi(z)$ let
$\mathcal J_\xi(x)=\ip{\xi}{V_x\xi}$. This is $\lambda$ times the Newton
potential of the sum of the spectator marginals of $\xi$, so its Laplacian
is $-4\pi\lambda$ times that sum. The marginals have finite mass, so the part
outside a larger ball gives a smooth potential on the smaller ball, and by
Lemma~\ref{lem:movingpole} they are locally bounded, uniformly for $z$ in
compact subballs. The potentials are locally uniformly bounded by
\eqref{eq:Vbound}. Interior $W^{2,p}$ estimates for every $p<\infty$ give
local $C^{1,\alpha}$ bounds on $\mathcal J_\xi$, uniform in $z$, for every
$\alpha<1$.

\emph{Moving the vector.} Fix $x$, put $\xi=\Phi(x)$ and
$\delta=\Phi(x+h)-\xi$. By Lemma~\ref{lem:twonorms}, $A^{1/2}\Phi\in
C^{1,1/2}$ and $\nabla\Phi$ is Lipschitz, so $\|A^{1/2}\delta\|=O(|h|)$ and
$\|\delta-h\cdot\nabla \Phi(x)\|=O(|h|^2)$. Expanding the quadratic form,
\[
 \mathcal J(x+h)=\mathcal J_\xi(x+h)
       +2\ip{h\cdot\nabla \Phi(x)}{V_x\xi}+O(|h|^2).
\]
Indeed, the term quadratic in $\delta$ is $O(|h|^2)$ by \eqref{eq:Vbound}; in
the cross term, replacing $V_{x+h}$ by $V_x$ costs $O(|h|)\|A^{1/2}\delta\|$
by \eqref{eq:weakVangular}, and replacing $\delta$ by $h\cdot\nabla\Phi(x)$
costs $O(|h|^2)$, since $\|V_x\xi\|$ is uniformly bounded. A Taylor expansion
of $\mathcal J_\xi$ at $x$ gives an affine approximation of $\mathcal J$ at
$x$ with error $O(|h|^{1+\alpha})$, uniform in $x$, and
Lemma~\ref{c4:affine} concludes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nuclearQ}]
By \eqref{eq:qphysical}, $q=E+c_N-\frac12\|\mathfrak d\|^2-\mathcal J$, and
$\mathcal J$ is $C^{1,\alpha}$ by Lemma~\ref{lem:pairnewton}. In the square we
subtract only the angular term homogeneous of degree one:
$\mathcal S(x)=\tfrac12\|\mathfrak d(x)\|^2-\ip{\mathfrak d(0)}{\mathfrak
d_{\rm ang}(x)}$.

\emph{Regularity of $\mathcal S$.} With $\delta_h U=U(x+h)-U(x)$ and the
Lipschitz bound on $\mathfrak d$,
\[
 \delta_h \mathcal S
    =\ip{A^{1/2}\mathfrak d(x)}{\delta_h\big[A^{-1/2}(\mathfrak d-\mathfrak d_{\rm ang})\big]}
     +\ip{\mathfrak d(x)-\mathfrak d(0)}{\delta_h \mathfrak d_{\rm ang}}+O(|h|^2).
\]
By Lemma~\ref{lem:twonorms}, the first term is linear in $h$ up to an error
$O(|h|^{1+\alpha})$, uniformly in $x$. In the second term, the factor
$\|\mathfrak d(x)-\mathfrak d(0)\|\leq C|x|$ compensates for the singular
second derivatives of $\mathfrak d_{\rm ang}$. If $|x|>2|h|$, homogeneity
bounds these second derivatives on the segment by $C/|x|$, so replacing
$\delta_h\mathfrak d_{\rm ang}$ by $h\cdot\nabla\mathfrak d_{\rm ang}(x)$
costs $O(|h|^2)$. If $|x|\leq2|h|$, both the term and its linear part are
$O(|h|^2)$, since $\mathfrak d_{\rm ang}$ is Lipschitz (at $x=0$ we take the
linear part to be zero). Lemma~\ref{c4:affine} gives $\mathcal S\in
C^{1,\alpha}_\loc$.

\emph{The subtracted term.} Since $\partial_iS_{\rm ang}=\frac Z2(\omega_i\,
x\cdot\Theta+r\Theta_i)$,
\[
 \ip{\mathfrak d(0)}{\mathfrak d_{\rm ang}(x)}
  =\sum_i\ip{\Theta_i}{\partial_iS_{\rm ang}(x)}
  =\frac Z2\, r\Big(\sum_i\|\Theta_i\|^2+
                 \|\omega\cdot\Theta\|^2\Big)
  =\frac Z2\,r\big(\Tr G+\omega\cdot G\omega\big).
\]
Hence \eqref{eq:tensor} holds with $q_{\rm reg}=E+c_N-\mathcal S-\mathcal J$.
\end{proof}

\section{Coulomb molecules and Kohn--Sham inversion}\label{sec:molecules}

For a positive molecular density, switching off the interaction at fixed
density keeps the nuclear point charges in the potential, up to a locally
Lipschitz correction (Theorem~\ref{thm:molecule}). The correction is never a constant: for $N\geq2$ on $\R^3$ the potentials at two different couplings never
differ by a constant (Proposition~\ref{c4:twocouplings}), so no Kohn--Sham
potential of a molecule is a sum of point charges. For two electrons the
correction is not differentiable at the nuclei, and the averaged
exchange--correlation slope is strictly positive
(Proposition~\ref{prop:strictcusp}).

\begin{theorem}[Changing the coupling of a molecule]\label{thm:molecule}
Let $N\geq1$, $M=\R^3$, and let
\begin{equation}\label{eq:molecule}
 v_{\rm nuc}(x)=-\sum_{\nu=1}^m\frac{Z_\nu}{|x-R_\nu|},
       \qquad Z_\nu>0,\quad R_\nu\ \text{distinct}.
\end{equation}
Let $\rho$ be the density of a ground-state ensemble of $H(v_{\rm nuc})$ at
$\lambda=1$. The following are equivalent:
\begin{enumerate}
\item the continuous representative of $\rho$ is positive everywhere;
\item $\rho$ is the density of a ground-state ensemble at $\lambda=0$ for
some admissible potential;
\item for every $\lambda\geq0$, $\rho$ is the density of a ground-state
ensemble of $H(v_\lambda)$ for an admissible potential of the form
\begin{equation}\label{eq:molform}
 v_\lambda=v_{\rm nuc}+b_\lambda,\qquad
 b_\lambda\in C^{0,1}_\loc(\R^3)
       \cap C^\omega(\R^3\setminus\{R_1,\ldots,R_m\}),
\end{equation}
where $C^{0,1}_\loc$ denotes the locally Lipschitz functions.
\end{enumerate}
In this case each $v_\lambda$ is unique up to a constant, even in the class
of Theorem~\ref{thm:continuous}, and the charges are recovered by
\begin{equation}\label{eq:charge}
 Z_\nu=-\frac{\overline\rho_\nu'(0^+)}{2\rho(R_\nu)},\qquad
 \overline\rho_\nu(r)=
        \int_{\mathbb S^2}\rho(R_\nu+r\omega)\frac{d\omega}{4\pi}.
\end{equation}
At every $x\notin\{R_1,\ldots,R_m\}$, the spherical mean of $\rho$ about $x$
has zero right derivative at radius zero. Neither isolation of the ground
energy nor decay at infinity is assumed.
\end{theorem}

Condition (1) holds for $N\leq2$ and for spherically averaged atoms; for
molecules with $N\geq3$ it is open (see the discussion after
Theorem~\ref{thm:low}). Under (1), the exact exchange--correlation potential
$\vxc=b_0-\rho*|x|^{-1}+{\rm const}$ (Section~\ref{c4:slopes}) is locally
Lipschitz, hence continuous, at the nuclei of any molecule. Moore and Staroverov \cite{Moore} derived this cancellation analytically in the complete-basis limit; what is added here is the existence of the ensemble inverse and its local Lipschitz regularity; for
atoms, finiteness of the Kohn--Sham electron-interaction potential at the
nucleus was derived by Qian and Sahni \cite{QianSahni00}.

The next lemma, which gives the necessity of positivity in
Theorem~\ref{thm:ks}, is a version of Carvalho Corso's theorem
\cite[Theorem~2.4]{CorsoHK} that noninteracting ground-state densities are
positive quasi-everywhere (for Laplace form-bounded potentials, spinless
fermions and Dirichlet conditions). We need it for admissible potentials,
spin-$\frac12$ ensembles and the torus, and everywhere.

\begin{lemma}[The lowest orbital]\label{lem:lowest}
For a noninteracting system ($\lambda=0$) with an admissible potential on
$M$, the density of any ground-state ensemble, if one exists, is continuous
and strictly positive. Consequently, a density $\rho\geq0$ of mass $N$ with
$\sqrt\rho\in H^1$ is the density of a noninteracting ground-state ensemble
for some admissible potential if and only if $\rho\in H^2_\loc$ and its
continuous representative is strictly positive.
\end{lemma}

\begin{proof}
\idea Every noninteracting ground state is a superposition of ground-state
Slater determinants, each of which occupies the bottom orbital, and the bottom
orbital is positive by Harnack's inequality.

Let $h=-\Delta/2+v$ act on spinors, $h=h_{\rm sc}\otimes1_{\C^2}$, with
$h_{\rm sc}$ the scalar Friedrichs operator, and let $e_0=\inf\sigma(h)$. By
Lemma~\ref{lem:forms}(iii)--(vi), the fermionic Friedrichs operator at
$\lambda=0$ is the restriction of $\sum_ih_i$ to antisymmetric functions.

\emph{Structure of the ground states.} This is the step of
\cite[Lemma~5.3]{CorsoHK}; we give it for unbounded $h$ with spin. Let $\Psi$
be a normalized ground state with energy $E$ and one-particle density matrix
$\gamma$. Since $e^{-is\sum_ih_i}=\bigotimes_ie^{-ish}$ multiplies $\Psi$ by
$e^{-isE}$, the partial trace shows that $\gamma$ commutes with $e^{-ish}$ for
all $s$. The eigenspaces of $\gamma$ for positive eigenvalues are finite
dimensional and invariant, so $\overline{\operatorname{Ran}\gamma}$ has an
orthonormal basis of eigenvectors of $h$, and $\Psi$ lies in the $N$-fold
antisymmetric product of this closed span (the projection $P$ onto its
complement has $\sum_i\|P_i\Psi\|^2=\Tr(P\gamma)=0$). Expanding in Slater
determinants of the basis, only determinants of energy $E$ appear. Each of
them occupies an orbital of energy $e_0$: otherwise a normalized $\varphi$ in
the spectral subspace of $h$ below its lowest orbital energy, orthogonal to
the occupied orbitals, would replace an occupied orbital and lower the
energy. In particular $e_0$ is an eigenvalue.

\emph{The bottom orbital.} For real $\varphi$ in the form domain of $h_{\rm
sc}$, also $|\varphi|$ is in it and $h_{\rm sc}[|\varphi|]\leq h_{\rm
sc}[\varphi]$: approximate by real tests $\varphi_n$ in form norm, use
\eqref{eq:lengthcost} and the integral formula for the compactly supported
$|\varphi_n|$ (Lemma~\ref{lem:forms}(ii)), and lower semicontinuity of the
closed form. Since $h_{\rm sc}$ is real, real and imaginary parts of bottom
eigenfunctions, and their moduli, are bottom eigenfunctions, in $H^2_\loc$ by
Lemma~\ref{lem:graph} with one electron. A nonzero bottom eigenfunction
$\varphi_0\geq0$ is a distributional solution of
$(-\frac12\Delta+v-e_0)\varphi_0=0$ with $v\in L^2_\loc$, which lies in the
local Kato class in three dimensions. By the Harnack inequality
\cite{AizenmanSimon}, applied in coordinate balls, the sets where $\varphi_0$ is locally positive and where it
vanishes locally are open and cover $M$; since $M$ is connected and
$\varphi_0\neq0$, $\varphi_0>0$ everywhere. Hence real bottom eigenfunctions
have one sign, two of them are not orthogonal, and the bottom eigenvalue of
$h_{\rm sc}$ is simple.

\emph{Lower bound on the density.} Let $\Pi$ be the spectral projection of
$h$ for $e_0$, with range $\varphi_0\otimes\C^2$, $\|\varphi_0\|=1$. Each
determinant in the expansion of $\Psi$ contains an orbital in this range, so
$\Tr(\Pi\gamma)\geq1$. Since $\gamma$ commutes with $\Pi$, the density of
$\gamma$ is $\Tr(\Pi\gamma)\varphi_0^2$ plus a nonnegative function, so
$\rho\geq\varphi_0^2$ everywhere for the continuous representative, and the
same holds for mixtures of ground states.

Finally, Proposition~\ref{prop:analytic} gives $\rho\in H^2_\loc$, hence
continuity of $\rho$ and the necessity of $\rho\in H^2_\loc$, and
Theorem~\ref{thm:low} gives sufficiency.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:molecule}]
By Hardy's inequality \eqref{eq:Hardy}, the form domain of $H(v_{\rm nuc})$
is the fermionic $H^1$ space, with an equivalent norm. Hence ground states
have finite kinetic energy, $\sqrt\rho\in H^1$ by \eqref{eq:lengthcost}, and
Proposition~\ref{prop:analytic} gives $\rho\in H^2_\loc$ and real analyticity
away from the nuclei (see also Fournais et al.\ \cite{FHHS}).

\emph{(1)$\Rightarrow$(3).} If $\rho>0$, Theorem~\ref{thm:low} gives the
inverses $v_\lambda$ for all $\lambda\geq0$, and $v_1=v_{\rm nuc}$ up to a
constant by uniqueness. Translate one nucleus to the origin and write $Z$ for
its charge. The other nuclear terms are analytic near the origin, so
$v_{\rm nuc}+Z/r$ is $\alpha$-H\"older there for every $\alpha<1$, and
Theorem~\ref{thm:pole}(ii) applies at $\lambda=1$. Since $rx_j$ is $C^{1,1}$,
the function $f=e^{Zr}g$ is $C^{1,1}$ and positive near the origin, with
\begin{equation}\label{c4:eq:fexpansion}
 f(x)=f(0)+x\cdot\nabla f(0)+O(r^2),\qquad
 \nabla\log g=-Z\omega+\nabla\log f .
\end{equation}
Expanding $\rho=Ne^{-2Zr}f^2$ and averaging over spheres removes the linear
term and gives \eqref{eq:charge}. At every other point $\rho$ is analytic and
the first-order Taylor term averages to zero. For atoms, \eqref{eq:charge}
was derived by Steiner \cite{Steiner} from Kato's cusp condition
\cite{KatoCusp}; for molecules it is the spherical average of the
non-isotropic cusp condition \cite[Eq.~(1.22)]{FHHSdensity}. What the inverse
adds is that the same charges appear in $v_\lambda$ at every coupling.

By \eqref{c4:eq:fexpansion}, $g$ is locally Lipschitz and $\nabla\log f$ is
Lipschitz near each nucleus, so Proposition~\ref{prop:nuclearQ} applies to
$q_\lambda$ and $q_1$; both are locally Lipschitz, and so is
$b_\lambda=q_\lambda-q_1$ by \eqref{eq:cancelq}. Away from the nuclei,
$v_\lambda$ and hence $b_\lambda$ are analytic by
Proposition~\ref{prop:analytic}. Admissibility is part of
Theorem~\ref{thm:low}.

\emph{(3)$\Rightarrow$(2)$\Rightarrow$(1).} Taking $\lambda=0$ in (3) gives
(2), and Lemma~\ref{lem:lowest} gives (1). Uniqueness in the larger class
follows from Theorem~\ref{thm:continuous}.
\end{proof}

Equation~\eqref{eq:molform} gives no bound on $b_\lambda$ at infinity, and it
implies neither that $v_\lambda$ is in Lieb's class of potentials nor that the
orbital occupations at $\lambda=0$ are integers. For even $N$,
Theorem~\ref{thm:evenpure} gives a singlet Kohn--Sham ground state with the
prescribed density whenever (1) holds.

\subsection{The angular and spherical slopes of the correction}\label{c4:slopes}

Assume the equivalent conditions of Theorem~\ref{thm:molecule}, and fix the
additive constants by $v_1=v_{\rm nuc}$. Positivity is needed here: it
provides the Kohn--Sham potential $v_0$ and the expansion \eqref{eq:tensor}
at both couplings; a constrained minimizer at $\lambda=0$ alone would not
supply $v_0$. Fix a nucleus, translated to the origin, with charge $Z$. Choose
minimizers of $\FL^1(\rho)$ and $\FL^0(\rho)$, which are ground-state
ensembles of $H(v_1)$ and $H(v_0)$, and let $G_1$ and $G_0$ be the Gram
matrices of Proposition~\ref{prop:nuclearQ} for their conditional states
$\Phi_1$ and $\Phi_0$. Define
$v_{\rm H}=\rho*|x|^{-1}$ and $\vxc=v_0-v_{\rm nuc}-v_{\rm H}$, which fixes
$\vxc$ up to a constant without any differentiability of a density
functional. By Hardy's and the Cauchy--Schwarz inequality for $\sqrt\rho$, $v_{\rm H}$ is bounded, and
$-\Delta v_{\rm H}=4\pi\rho\in L^\infty_\loc$, so $v_{\rm H}\in
C^{1,\alpha}_\loc$ for every $\alpha<1$.

Since $\vxc=q_0-q_1-v_{\rm H}+{\rm const}$, \eqref{eq:tensor} at the two
couplings gives
\begin{equation}\label{eq:xcangular}
 \vxc(x)=v^{\rm reg}_{\rm xc}(x)+\frac Z2\, r
     \big(\Tr (G_1-G_0)+\omega\cdot (G_1-G_0)\omega\big),
 \qquad v^{\rm reg}_{\rm xc}\in C^{1,\alpha}_\loc\quad(0<\alpha<1).
\end{equation}
Let $\overline v_{\rm xc}(r)=\int_{\mathbb S^2}\vxc(r\omega)\,d\omega/(4\pi)$.
After averaging, the regular part has zero right derivative at $r=0$, and
$\int_{\mathbb S^2}\omega_i\omega_j\,d\omega/(4\pi)=\delta_{ij}/3$ gives
\begin{equation}\label{eq:xcaverage}
 \overline v_{\rm xc}'(0^+)=\frac{2Z}{3}\Tr(G_1-G_0).
\end{equation}

The matrices $G_\lambda$ do not depend on the chosen minimizers. Indeed, if
$G$ and $G'$ come from two minimizers at the same coupling, then, since $q$
is unique up to a constant, \eqref{eq:tensor} shows that
$x\mapsto r(\Tr(G-G')+\omega\cdot(G-G')\omega)$ is differentiable at the
origin. Being homogeneous of degree one and even, it vanishes, so
$x\cdot(G-G')x=-\Tr(G-G')|x|^2$; taking traces gives $\Tr(G-G')=0$, and then
$G=G'$. The same argument shows that $\vxc$ is differentiable at the nucleus
if and only if $G_1=G_0$.

The spherical slope was expressed in terms of kinetic energy densities by
Qian \cite[Eq.~(2)]{Qian}, and the analogous slope of the
electron-interaction potential by Qian and Sahni \cite[Eq.~(4)]{QianSahni},
by expansions that assume analyticity of the wave function at the nucleus.
We recover this formula. Let
$t_\lambda(x)=\frac N2\|\nabla_x\Psi_\lambda(x,\cdot)\|^2$ be the kinetic
energy density of the minimizer at coupling $\lambda$. Away from the nucleus,
$t_\lambda=\tfrac N2|\nabla g|^2+\tfrac{\rho}{2}\|\nabla \Phi_\lambda\|^2$.
Only the first term can have a direction-dependent limit at the nucleus, and
it is the same for both couplings. By Lemma~\ref{lem:twonorms},
$\nabla\Phi_\lambda$ is continuous at the nucleus, with
$\|\nabla\Phi_\lambda(0)\|^2=\Tr G_\lambda$. Hence \eqref{eq:xcaverage} equals
$\frac{4Z}{3\rho(0)}\lim_{x\to0}(t_1(x)-t_0(x))$. This is the coefficient of
$r$ in Qian's expansion \cite[Eq.~(2)]{Qian}, which is stated for spherical
averages; here the limit exists without averaging, and \eqref{eq:xcangular}
also gives the angular dependence. The term homogeneous of degree one comes
from $\frac12\|\nabla\Phi\|^2$ in \eqref{eq:qphysical}, the ``kinetic
potential'' in the decomposition of the exact exchange--correlation potential
of two-electron systems by Buijse, Baerends and Snijders \cite{BBS89}. Moore and Staroverov \cite{Moore} showed analytically that, in the complete-basis limit, the directional jumps of the kinetic energy densities cancel in the
exact exchange--correlation potential; above, this is the fact that the
direction-dependent term $\frac N2|\nabla g|^2$ is common to both couplings.
We do not determine the sign of the slope for general $N$.

\subsection{A strict cusp for two electrons}

For two electrons the density is positive by the Perron--Frobenius argument
(Proposition~\ref{c2:twopositive}), $G_0=0$ and $G_1$ is a Gram matrix, so
the slope $\frac{2Z}{3}\Tr G_1$ is nonnegative. What we add is that the
electron--electron cusp forces $G_1$ to be positive definite. The mechanism is local and needs no symmetry of the molecule:
after removing the nuclear cusp, the derivative of $\Phi$ in the first
position still detects the direction from which the second electron
approaches.

\begin{proposition}[Two-electron molecules]\label{prop:strictcusp}
Let $N=2$ and suppose that the fermionic Hamiltonian $H(v_{\rm nuc})$ on
$\R^3$ with full Coulomb repulsion ($\lambda=1$) has a ground state;
equivalently, by Lemma~\ref{lem:sharedsinglet}, the spatial Hamiltonian
without symmetry constraint has one. Then Theorem~\ref{thm:molecule}
applies to its density, $G_0=0$ and $G_1$ is positive definite at every
nucleus, and the spherical average of $\vxc$ has strictly positive right
derivative at radius zero. At each nucleus, $\vxc$ is locally Lipschitz and
has no two-sided derivative in any nonzero direction.
\end{proposition}

For helium, $Z=2>N-1=1$, so Zhislin's theorem \cite{Zhislin} gives a spatial
ground state, hence a fermionic one by Lemma~\ref{lem:sharedsinglet}, and the
proposition applies.

\begin{proof}
\idea The factor $e^{|x-y|/2}$ in the conditional state contributes
$-\frac12\theta\cdot y/|y|$ to its derivative in the direction $\theta$,
which changes sign along opposite rays.

The density is everywhere positive by Proposition~\ref{c2:twopositive}, so
Theorem~\ref{thm:molecule} applies, and it remains to determine $G_0$ and
$G_1$. By Lemma~\ref{lem:sharedsinglet}, the ground state is the product of a
spin singlet and a positive symmetric spatial function $\psi=e^{J}\tilde\psi$
as in \eqref{eq:commoncusp}, with $\tilde\psi>0$ in $C^{1,\alpha}_\loc(\R^6)$
for every $\alpha<1$. Here $g(x)=\|\psi(x,\cdot)\|_2=\sqrt{\rho(x)/2}$.

\emph{The physical coupling.} Translate the chosen nucleus to the origin and
let $Z$ be its charge. In a product of small balls about $(0,0)$, absorb the
smooth positive factors $e^{-Z_\nu(|x-R_\nu|+|y-R_\nu|)}$ of the other nuclei
into $\tilde\psi$, and call the result $P$, a positive $C^{1,\alpha}$
function. With $f(x)=e^{Z|x|}g(x)$ and the constant spin factor suppressed,
\[
 \Phi(x,y)=\frac{\psi(x,y)}{g(x)}
   =e^{-Z|y|+|x-y|/2}\frac{P(x,y)}{f(x)},
\]
and $f$ is positive and $C^{1,1}$ near the origin by the proof of
Theorem~\ref{thm:molecule}. Let $\theta\in\R^3$,
$\partial_\theta=\theta\cdot\nabla_x$ and
$\Theta_\theta=\partial_\theta\Phi(0,\cdot)$. For $0<|y|$ small,
\begin{equation}\label{eq:strictdirection}
 \frac{\Theta_\theta(y)}{\Phi(0,y)}
   =\partial_\theta\log P(0,y)-\partial_\theta\log f(0)
            -\frac12\,\frac{\theta\cdot y}{|y|}.
\end{equation}
To justify this, restrict $y$ to a closed annulus in the punctured ball: for
$x$ near the origin the two electrons stay apart, so $\Phi$ is $C^1$ in $x$
there, and the difference quotients converge uniformly on the annulus to a
limit that agrees with the $L^2$ derivative of
Proposition~\ref{prop:bootstrap}; and $\Phi>0$.

If $\Theta_\theta=0$, the right side of \eqref{eq:strictdirection} vanishes
for $0<|y|$ small. The two logarithmic derivatives extend continuously to
$y=0$, while the last term takes the opposite values
$\mp\frac12\theta\cdot\omega$ along the rays $y=\pm t\omega$. Hence
$\theta\cdot\omega=0$ for every $\omega$, and $\theta=0$. Therefore
$\theta\cdot G_1\theta=\|\Theta_\theta\|^2>0$ for $\theta\neq0$.

\emph{Zero coupling.} The product $g(x)g(y)$ times the singlet has density
$\rho$ and kinetic energy $\|\nabla g\|_2^2$, the minimum over all states of
density $\rho$ by \eqref{eq:product}. It therefore minimizes $\FL^0(\rho)$, and
its conditional state $g(y)$ does not depend on $x$, so $G_0=0$ (for any
minimizer, by the independence shown above).

\emph{Conclusion.} By \eqref{eq:xcaverage} the slope is $\frac{2Z}{3}\Tr
G_1>0$. By \eqref{eq:xcangular}, for every unit vector $\omega$ the
difference between the right and left derivatives of $t\mapsto\vxc(t\omega)$
at $t=0$ is $Z(\Tr G_1+\omega\cdot G_1\omega)>0$.
\end{proof}

For helium, Qian \cite[Table~1]{Qian} reports a positive exact value of the
correlation slope and a vanishing exchange slope;
Proposition~\ref{prop:strictcusp} proves the sign, without an estimate of
the magnitude.

\subsection{Two couplings never share a potential}

On $\R^3$ the inverse at fixed density changes, modulo constants, whenever
the coupling changes. At fixed density the virial $2T+\lambda W$ of the
minimizer increases strictly with $\lambda$, while for a common potential the
force balance \eqref{eq:lowforce}, tested with truncated dilations, would
make it the same. Both ingredients, the monotonicity of the interaction
energy in the coupling and the virial relation $2T+\lambda W=\int\rho\,
x\cdot\nabla v_\lambda$ at fixed density, are used in the adiabatic
connection by Laestadius et al.\ \cite[Section~II]{LaestadiusVirial}; the
cutoff below avoids the global pairing of $\rho$ with $x\cdot\nabla v_\lambda$,
which need not be defined for admissible potentials.

\begin{proposition}[Distinct couplings]\label{c4:twocouplings}
Let $M=\R^3$, $N\geq2$, and let $\rho$ satisfy \eqref{eq:continuous} with
$\rho\in H^2_\loc$. For $0\leq\lambda<\lambda'$, the inverses $v_\lambda$ and
$v_{\lambda'}$ of Theorem~\ref{thm:low} do not differ by a constant.
Equivalently, no admissible potential has ground-state ensembles of density
$\rho$ at two different couplings.
\end{proposition}

\begin{proof}
Let $\Gamma$ and $\Gamma'$ minimize $\FL^\lambda(\rho)$ and
$\FL^{\lambda'}(\rho)$, with kinetic energies $T,T'$ and unscaled repulsions
$W,W'$ (expectations of $\sum_{i<k}|x_i-x_k|^{-1}$). These are finite, since
$\sqrt\rho\in H^1$, by Hardy's inequality \eqref{eq:Hardy}. Since each
minimizer competes in the other problem,
\[
 T+\lambda W\leq T'+\lambda W',\qquad T'+\lambda'W'\leq T+\lambda'W ,
\]
that is, $\lambda(W-W')\leq T'-T\leq\lambda'(W-W')$. Hence $W\geq W'$, and
$W'>0$ because $N\geq2$, so
\[
 (2T'+\lambda'W')-(2T+\lambda W)\geq\lambda(W-W')+(\lambda'-\lambda)W'>0 .
\]

Suppose now that $v_{\lambda'}=v_\lambda+c$. By
Corollary~\ref{cor:fixedenergy}(b), $\Gamma$ and $\Gamma'$ are ground-state
ensembles of $H(v_\lambda)$ and $H(v_{\lambda'})$ at the respective
couplings, and \eqref{eq:lowforce} holds for $(\Gamma,v_\lambda)$ at coupling
$\lambda$ and for $(\Gamma',v_{\lambda'})$ at coupling $\lambda'$. Take a
smooth compactly supported $\chi$ equal to one near the origin and put
$X_R(x)=x\,\chi(x/R)$. Since $\int\Div(\rho X_R)=0$, the two right sides of
\eqref{eq:lowforce} agree, so $D_\Gamma(X_R)=D_{\Gamma'}(X_R)$, where
\eqref{eq:force} is taken at the coupling of each ensemble. We let
$R\to\infty$. The matrices $\nabla X_R(x)=\chi(x/R)I+R^{-1}x\otimes\nabla
\chi(x/R)$ are bounded uniformly in $R$ and tend to the identity, so by
dominated convergence the first term of \eqref{eq:force} tends to $-2T$
(resp.\ $-2T'$). Since $\Div X_R=\phi(x/R)$ with
$\phi(y)=3\chi(y)+y\cdot\nabla\chi(y)$, $\|\Delta\Div X_R\|_\infty=O(R^{-2})$
and the second term tends to zero. In the pair term, $X_R$ is Lipschitz
uniformly in $R$, so the integrand is bounded by $C|x_i-x_k|^{-1}$, which is
integrable against $|\Psi|^2$, and pointwise
$(X_R(x)-X_R(y))\cdot\nabla w(x-y)\to(x-y)\cdot\nabla w(x-y)=-|x-y|^{-1}$ by
homogeneity of the Coulomb potential. Hence $D_\Gamma(X_R)\to-2T-\lambda W$
and $D_{\Gamma'}(X_R)\to-2T'-\lambda'W'$, which contradicts the strict
inequality above.
\end{proof}

No differentiability in the coupling, nondegeneracy or spectral gap is
assumed. The proof uses dilations and the homogeneity of $|x|^{-1}$; on the
torus the statement fails, since a constant potential has a
translation-invariant ground-state ensemble, of constant density, at every
coupling.

\begin{corollary}[Point charges do not suffice]\label{cor:purepoint}
Let $N\geq2$, $\lambda>0$, and let $V$ and $V'$ be finite real linear
combinations of Coulomb potentials $|x-R|^{-1}$ on $\R^3$ (point charges of
either sign). No density of a ground-state ensemble of
$H(V)$ at coupling $\lambda$ is the density of a ground-state ensemble of
$H(V'+c)$ at $\lambda=0$, for any constant $c$. In particular no molecular
ground-state density, for instance that of helium, has a Kohn--Sham
potential that is a finite sum of point charges plus a constant.
\end{corollary}

\begin{proof}
Suppose $\rho$ is such a density. By Lemma~\ref{lem:lowest}, $\rho$ is
continuous and positive. The form domain of $H(V)$ is the fermionic $H^1$
space, by Hardy's inequality, so $\sqrt\rho\in H^1$ by
\eqref{eq:lengthcost}, and $\rho\in H^2_\loc$ by
Proposition~\ref{prop:analytic}. By uniqueness in Theorem~\ref{thm:low} and
\eqref{eq:cancelq}, $V-V'$ is locally bounded, so the two fields have the
same poles with the same charges, and $V'+c=V+c'$ for a constant $c'$. This
contradicts Proposition~\ref{c4:twocouplings}.
\end{proof}

For $N=2$, Proposition~\ref{prop:strictcusp} gives an independent reason: a
nuclear Kohn--Sham potential would make $\vxc=-v_{\rm H}+{\rm const}$
differentiable at the nuclei. In particular the cusp test \eqref{eq:charge},
which is necessary at every coupling by Theorem~\ref{thm:pole}, does not
detect a purely nuclear field.

\subsection{Radial atomic densities at arbitrary particle number}

Positivity of the spherically averaged density of an atom was established by
Fournais, M.~and T.~Hoffmann-Ostenhof and S{\o}rensen
\cite[Theorem~1.2]{Positive} (see also \cite{PositiveJournal}), who assume
exponential decay of the ground state for convenience
\cite[Remark~1.1]{Positive}. We use their method: at positive radius their
confinement argument (Lemma~\ref{lem:spherenode}), and at the nucleus their
total-momentum argument \cite[Eqs.~(2.5)--(2.9)]{Positive}, in which the
second variation of a rigid translation of all electrons is a multiple of
$Z\rho(0)$. What is new is only that no decay is assumed: we justify the
translation argument at the level of quadratic forms, with translated
difference quotients, Newton's theorem and Fatou's lemma, and conclude with a
commutator instead of their optimization over an auxiliary parameter. This
covers ground states at the threshold of the essential spectrum and ground
ensembles.

\begin{lemma}[Positive density at a single nucleus]\label{c4:nucleus}
Let $N\geq1$ and $v_{\rm nuc}=-Z/|x|$ with $Z>0$, at $\lambda=1$. Every
normalized ground state $\Psi$ of $H(v_{\rm nuc})$ has $\rho_\Psi(0)>0$.
\end{lemma}

\begin{proof}
\idea If $\rho_\Psi(0)=0$, translations cost $o(r^2)$, so the total momentum
maps $\Psi$ to ground states, which its commutator with $H$ forbids.

Suppose that $\rho_\Psi(0)=0$. For $z\in\R^3$ put
$\Psi_z(x_1,\ldots,x_N)=\Psi(x_1-z,\ldots,x_N-z)$, let $H=H(v_{\rm nuc})$
and $E=\inf\sigma(H)$, and write $(H-E)[\cdot]$ for the closed quadratic
form, extended by $+\infty$ outside the form domain. The kinetic energy and
the repulsion are translation invariant, and the mixed terms vanish by the
Schr\"odinger equation, so $(H-E)[\Psi_z-\Psi]=\int(v_{\rm
nuc}(x+z)-v_{\rm nuc}(x))\rho_\Psi(x)\dd x$. Averaging over $z=r\omega$ with
Newton's theorem, $\int_{\mathbb S^2}|x+r\omega|^{-1}d\omega/(4\pi)
=\max(|x|,r)^{-1}$, gives
\[
 \int_{\mathbb S^2}(H-E)[\Psi_{r\omega}-\Psi]\frac{d\omega}{4\pi}
   = Z\int_{|x|<r} \Big(\frac1{|x|}-\frac1r\Big)\rho_\Psi(x)\dd x
   \leq\frac{2\pi}{3}Zr^2\sup_{|x|<r}\rho_\Psi=o(r^2),
\]
by continuity of $\rho_\Psi$ at the origin.

Since $\Psi\in H^1$, for each $\omega$,
$(\Psi_{r\omega}-\Psi)/r\to -\omega\cdot P\Psi$ in $L^2$, where
$P_j=\sum_{i=1}^N\partial_{x_i^j}$. Divide the previous identity by $r^2$. The
form $(H-E)[\cdot]$ is nonnegative and lower semicontinuous in $L^2$, so
Fatou's lemma gives $(H-E)[\omega\cdot P\Psi]=0$ for almost every $\omega$;
taking three linearly independent such directions, every $P_j\Psi$ is a
ground state.

Away from the set where some $x_i=0$ or some $x_i=x_k$, the potential is
smooth, so $\Psi$ and $P_j\Psi$ are smooth by elliptic regularity and satisfy
the Schr\"odinger equation classically. There $P_j$ commutes with the kinetic
energy and with every pair potential, so $0=(H-E)P_j\Psi=-[P_j,H]\Psi$
becomes $Z\big(\sum_{i=1}^Nx_i/|x_i|^3\big)\Psi=0$. For fixed $x_2,\ldots,x_N$ the map $x_1\mapsto x_1/|x_1|^3$ is injective on
$\R^3\setminus\{0\}$, so the vector coefficient vanishes only on a null set,
by Fubini. Hence $\Psi=0$ almost everywhere, a contradiction.
\end{proof}

\begin{remark}[Several nuclei]
For $v_{\rm nuc}$ as in \eqref{eq:molecule} the averaged translation cost is
$\frac{2\pi}{3}\sum_\nu Z_\nu\rho_\Psi(R_\nu)r^2+o(r^2)$, so the argument
only shows that $\rho_\Psi$ cannot vanish at all nuclei at once: the field
$\nabla v_{\rm nuc}$ is real analytic and nonconstant on the connected set
$\R^3\setminus\{R_\nu\}_\nu$, so its level sets are null and
$\sum_i\nabla v_{\rm nuc}(x_i)\neq0$ almost everywhere.
\end{remark}

\begin{corollary}[Averaged atoms]\label{cor:atom}
Let an atom with a single nucleus of charge $Z>0$ have a ground-state
ensemble at $\lambda=1$. Then the spherical average of its density is
strictly positive, and it has the inverses of Theorem~\ref{thm:molecule}.
In particular this holds for every radial ground-state density, at every
particle number for which the atomic ground state exists.
\end{corollary}

\begin{proof}
Averaging the rotated density matrices against the normalized Haar measure
gives a ground-state ensemble (the integral converges in trace norm), whose
density is the spherical average of the original one. An ensemble density
dominates a positive multiple of the density of each component of positive
weight, so it suffices to treat a ground state. At the origin, the spherical
average is $\rho(0)>0$ by Lemma~\ref{c4:nucleus}. At positive radius we apply
Lemma~\ref{lem:spherenode}: ground states are in $H^1$ with continuous
densities (Proposition~\ref{prop:analytic}), and a ground state vanishing on
a nonempty open set is zero, because on the open, dense and connected set
where all $x_i\neq0$ and $x_i\neq x_k$ (the complement of finitely many
subspaces of codimension three) its spin components are real analytic by the
theorem of Morrey and Nirenberg \cite{MorreyNirenberg}. Finally
Theorem~\ref{thm:molecule} applies to the averaged density.
\end{proof}

\subsection{Extended charges and oscillatory tails}

\begin{remark}[An arbitrary charge distribution]
Let $\kappa$ be a finite positive measure with compact support in $\R^3$ and
$v_\kappa=-|x|^{-1}*\kappa$, which is admissible ($v_\kappa\in L^2_\loc$ by
Minkowski's inequality, and Hardy's inequality integrated against $\kappa$
gives the form bound). If a ground-state ensemble of $H(v_\kappa)$ at
$\lambda=1$ has an everywhere positive density, then at every $\lambda\geq0$
the density has an admissible inverse with $v_\lambda-v_\kappa$ locally
log-Lipschitz. Indeed, with $\Lambda=-|x|*\kappa$, Lipschitz with
$\Delta\Lambda=2v_\kappa$, the function $f=e^{-\Lambda}g$ satisfies
$\Delta f=-2\nabla\Lambda\cdot\nabla f-(|\nabla\Lambda|^2+2q_1)f$ with $q_1$
locally bounded, so interior $W^{2,6}$ estimates make $\Delta f$ and hence
$\nabla g$ locally bounded, and Proposition~\ref{prop:bootstrap} applies to
both terms in \eqref{eq:cancelq}.
\end{remark}

\begin{remark}[A Coulomb cusp with oscillatory tails]
Multiply the density \eqref{rhoexample} by $\exp(-2Zr e^{-r^2})$, $r=|x|$, and
normalize. The new $g$ is positive, in $H^1\cap H^2_\loc$, analytic away from
the origin, with bounded logarithmic gradient. Near the origin, $e^{Zr}g$ is a
smooth positive radial function times $\exp(Zr(1-e^{-r^2}))$, and
$r(1-e^{-r^2})$ is $r^3$ times a smooth function of $r^2$, so $\nabla(e^{Zr}g)$
vanishes at the origin with Lipschitz derivatives; by \eqref{eq:fpol} and
Proposition~\ref{prop:nuclearQ}, $v+Z/r$ is locally Lipschitz. At infinity
the added factor tends to one, and its difference from one and its first two
derivatives decay like a polynomial times $e^{-r^2}$, so they change
\eqref{lead} by $O(1)$. Since $\nabla\log g$ is bounded, the test $f_R/g$ in
\eqref{eq:scalar} still works, and the proof of Proposition~\ref{prop:tail}
and uniqueness in Theorem~\ref{thm:continuous} exclude any inverse in
$L^{3/2}+L^\infty$, at every $N$ and $\lambda$. The example says nothing about
the tails of molecular ground-state densities.
\end{remark}

\part*{Part III. Continuity of the constrained searches}
\addcontentsline{toc}{part}{Part III. Continuity of the constrained searches}

\section{Prescribing a nearby density and stability of the obstruction}\label{sec:stability}

We prove that $\FLL$ and $\FL$ are continuous for the distance $d(\rho,\sigma)=\|\sqrt\rho-\sqrt\sigma\|_{H^1}$ and that the density map is open onto its range (Theorem~\ref{thm:stable}). This answers Lieb's Question~2 \cite{Lieb} for $N\geq2$ in every permutation-invariant spin sector and for one electron with spin; for a single scalar orbital the answer is negative (Example~\ref{ex:vortex}). Continuity makes a strict gap $\FLL>\FL$ stable (Corollary~\ref{cor:stable}) and is used again in Section~\ref{sec:pureKS}. The distance $d$ is finer than that of Lieb's space $L^1\cap L^3$, on which the Lieb functional is not continuous \cite{LammertDiff}; we say nothing about the $L^1$ topology. The new ingredient is the fermionic lifting (Section~\ref{subsec:diaglift} and Lemma~\ref{lem:spinframe}). Throughout Part~III, spin is summed implicitly in $|\Psi|^2$, in inner products and in densities.

\subsection{Setting and statement}

Fix $N\geq1$ and $\lambda\geq0$. Let $M=\R^3$ or a flat torus $\R^3/\Lambda$, write $R=(x_1,\ldots,x_N)$, and let $\operatorname{diam}(R)=\max_{i<j}d_M(x_i,x_j)$, with $d_M$ the distance on $M$ and $\operatorname{diam}(R)=0$ if $N=1$. Let $\mathcal S=(\C^2)^{\otimes N}$, let $P_\pi$ be the unitary on $\mathcal S$ which moves the spin in slot $i$ to slot $\pi(i)$, and let $V\subset\mathcal S$ be a nonzero subspace with $P_\pi V=V$ for every permutation $\pi$ (individual vectors need not be fixed). With $(\pi R)_i=x_{\pi^{-1}(i)}$, the space $\mathcal H_N(V)$ consists of the $\Psi\in L^2(M^N;V)$ with
\[
 \Psi(\pi R)=\operatorname{sgn}(\pi)P_\pi\Psi(R)\qquad\text{for every permutation }\pi,
\]
and $\mathcal H_N^1(V)=\mathcal H_N(V)\cap H^1(M^N;V)$. For $V=\mathcal S$ this is the fermionic space of the introduction; the line of the all-up spin vector gives spinless fermions.

A \emph{family} of length $K\in\{1,2,\ldots\}\cup\{\infty\}$ is a sequence $\Psi=(\Psi_k)_{k=1}^K$ in $\mathcal H_N(V)$ with $\sum_k\|\Psi_k\|_2^2<\infty$, equivalently one antisymmetric function with values in $V\otimes\C^K$ (in $V\otimes\ell^2$ if $K=\infty$). Its members may be zero or nonorthogonal, so the length bounds the rank of $\Gamma=\sum_k|\Psi_k\rangle\langle\Psi_k|$ but fixes neither its rank nor its weights. We write $|\Psi(R)|^2=\sum_k|\Psi_k(R)|_V^2$, $\|\Psi\|^2=\sum_k\|\Psi_k\|_2^2$, $\|\Psi\|_{H^1}^2=\sum_k\|\Psi_k\|_{H^1}^2$, and define
\[
 \rho_\Psi(x)=N\int_{M^{N-1}}|\Psi(x,Y)|^2\dd Y,\qquad
 (T+W)[\Psi]=\frac12\|\nabla\Psi\|_2^2+\int_{M^N}W|\Psi|^2 ,
\]
with $W=\lambda\sum_{i<j}w(x_i-x_j)$ as in \eqref{eq:H}; the marginal formula also defines the density of a scalar function on $M^N$. Both quantities depend only on $\Gamma$ (for $T$ and $W\geq0$, apply $\sum_k\ip{\Psi_k}{\min(T,L)\Psi_k}=\Tr(\Gamma\min(T,L))$ and let $L\to\infty$). Since every $\Gamma\geq0$ of trace one on $\mathcal H_N(V)$ has such a decomposition, the ensemble search is a search over normalized families. With
\[
 \mathcal D_N=\Big\{\rho\geq0:\ \sqrt\rho\in H^1(M),\ \int_M\rho=N\Big\},
 \qquad d(\rho,\sigma)=\|\sqrt\rho-\sqrt\sigma\|_{H^1(M)} ,
\]
we let $F_{\mathrm{LL},V}(\rho)$ and $F_{\mathrm{L},V}(\rho)$ be the infima of $(T+W)[\Psi]$ over normalized $\Psi\in\mathcal H_N^1(V)$, respectively normalized families in $\mathcal H_N^1(V)$, with $\rho_\Psi=\rho$. For $V=\mathcal S$ these are $\FLL$ and $\FL$. The map $\rho\mapsto\sqrt\rho$ is an isometry from $(\mathcal D_N,d)$ onto
\[
 \big\{f\in H^1(M;\R):\ f\geq0,\ \|f\|_2^2=N\big\}
\]
with the relative $H^1$ topology, the range of $\Psi\mapsto\sqrt{\rho_\Psi}$ on normalized states; it has empty interior in $H^1(M)$.

\begin{theorem}[Continuity and openness]\label{thm:stable}
Let $N\geq1$, $\lambda\geq0$, and let $V\subset\mathcal S$ be a nonzero permutation-invariant subspace.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Continuity.} $F_{\mathrm{LL},V}$ and $F_{\mathrm{L},V}$ are finite on $\mathcal D_N$, both infima are attained, and both functionals are continuous on $(\mathcal D_N,d)$.
\item \emph{Lifting.} Let $K\in\{1,2,\ldots\}\cup\{\infty\}$, and assume that
\[
 N\geq2,\qquad\text{or}\qquad K\geq2,\qquad\text{or}\qquad N=1\ \text{and}\ V=\C^2 .
\]
Let $\Psi$ be a normalized family of length $K$ in $\mathcal H_N^1(V)$, and let $\rho_n\in\mathcal D_N$ with $d(\rho_n,\rho_\Psi)\to0$. Then there are normalized families $\Psi_n$ of length $K$ in $\mathcal H_N^1(V)$ such that $\rho_{\Psi_n}=\rho_n$ for every $n$ and $\Psi_n\to\Psi$ in $H^1$.
\item \emph{Openness.} Under the assumptions of \textup{(ii)} on $N$, $K$ and $V$, the map $\Psi\mapsto\rho_\Psi$ from the normalized families of length $K$ in $\mathcal H_N^1(V)$, with the $H^1$ topology, onto $(\mathcal D_N,d)$ is continuous, surjective and open. Equivalently, $\Psi\mapsto\sqrt{\rho_\Psi}$ is open onto $\{f\in H^1(M;\R):f\geq0,\ \|f\|_2^2=N\}$ with its relative topology.
\item \emph{A single scalar orbital.} If $N=1$, $K=1$ and $\dim V=1$, the map in \textup{(iii)} is continuous and surjective. On $M=\R^3$ it is not open (Example~\ref{ex:vortex}).
\end{enumerate}
\end{theorem}

For $N=1$ the assumption in (ii) says that the target space $V\otimes\C^K$ (or $V\otimes\ell^2$) of the family has complex dimension at least two; the values of $\Psi$ themselves may all lie on one complex line. In particular a scalar orbital can be lifted as a family of length two, by adjoining a zero member. For $K=1$ and $V=\mathcal S$ the continuity in (iii) is Lieb's Theorem~1.3 \cite{Lieb}.

\paragraph{What is known and what is new.} Bindini \cite[Theorem~5.1.2]{Bindini} showed that openness of the density map implies continuity of the Levy--Lieb functional, and we deduce (i) from (ii) in the same way. Bindini and De Pascale \cite{BD} proved the lifting for nonnegative and for real symmetric (bosonic) wave functions. Only their two-step plan is used here: remove the excess density by one-body factors, then fill the deficit. Their refill (one-body deficits under a square root, mollification, transport plans) differs from ours, which puts the deficit near the diagonal, in a region first emptied by Hardy's inequality, using localized Harriman determinants combined through their joint length and an ordering sign (Lemma~\ref{lem:spinframe}). This refill is new and is what makes fermions possible; to our knowledge Lieb's question had not been answered for fermions. Garrigue \cite[Conjecture~3.8]{Garrigue} conjectured continuity of both searches for this topology, for spinless fermions on Lipschitz domains and more general interactions; Part~(i) proves it for the Coulomb interaction on $\R^3$ and the torus, in every spin sector, but not on bounded domains or for other interactions.

\begin{remark}[Which spin constraints are allowed?]\label{rem:spinsectors}
Since $S^2$ and $S_z$ commute with every $P_\pi$, $V$ can be any nonzero joint eigenspace of these operators, for instance the singlet sector for even $N$ or the fully polarized sector. The prescribed density is always the spin-summed density.
\end{remark}

\subsection{The Coulomb form and compactness}\label{subsec:compactroot}

Applying \eqref{eq:Hardy} in $x_i$ with the other variables fixed, and then Minkowski's inequality, gives for $i\neq j$ and every family $\Psi$ in $H^1$
\begin{equation}\label{eq:partIIHardy}
 \|w(x_i-x_j)\Psi\|_2\leq2\|\nabla_i\Psi\|_2+C_M\|\Psi\|_2 .
\end{equation}
Since $|\int W(|\Psi|^2-|\Psi'|^2)|\leq\|\Psi-\Psi'\|_2(\|W\Psi\|_2+\|W\Psi'\|_2)$, the internal energy is continuous for the $H^1$ topology on families. Lemma~\ref{lem:searchcompact} applies to the closed subspace $\mathcal H_N(V)$, and $\|\rho_n-\rho\|_1\leq\|\sqrt{\rho_n}-\sqrt\rho\|_2\|\sqrt{\rho_n}+\sqrt\rho\|_2\leq2\sqrt N\,d(\rho_n,\rho)$. Hence both searches are lower semicontinuous on $(\mathcal D_N,d)$, and every finite infimum is attained. It remains to prove finiteness and upper semicontinuity, for which we construct competitors that correct a small error in the density.

\subsection{A small correction with prescribed spin symmetry}\label{subsec:sobcomposition}

\begin{lemma}[Composition in $H^1$]\label{lem:sobcomposition}
Let $\mathfrak X$ and $\mathfrak Y$ be separable real Hilbert spaces (complex spaces are regarded as real), let $\mathcal C\subset\mathfrak X$ be closed and convex with $0\in\mathcal C$, and let $G\colon\mathcal C\to\mathfrak Y$ be Lipschitz with $G(0)=0$. Let $\Omega$ be a Euclidean space or a flat torus, and let $Z\in H^1(\Omega;\mathfrak X)$ take values in $\mathcal C$ almost everywhere. Then $G(Z)\in H^1(\Omega;\mathfrak Y)$ and, for every coordinate direction $j$,
\[
 \|\partial_jG(Z)\|_{\mathfrak Y}\leq\operatorname{Lip}(G)\,\|\partial_jZ\|_{\mathfrak X}\qquad\text{almost everywhere.}
\]
Suppose moreover that $Z_n\to Z$ in $H^1(\Omega;\mathfrak X)$, with $Z_n$ taking values in $\mathcal C$, and that for almost every $x$ with $Z(x)\neq0$ there are an open set $U\ni Z(x)$ in $\mathfrak X$ and a Fr\'echet differentiable map $\widetilde G\colon U\to\mathfrak Y$, with derivative continuous in operator norm, which agrees with $G$ on $\mathcal C\cap U$. Then
\begin{equation}\label{eq:sobcomposition}
 G(Z_n)\longrightarrow G(Z)\quad\text{in }H^1(\Omega;\mathfrak Y).
\end{equation}
\end{lemma}

For scalar $G\colon\R\to\R$ this is classical, and the continuity \eqref{eq:sobcomposition} holds without the differentiability hypothesis by the theorem of Marcus and Mizel \cite{MarcusMizel}. For Hilbert-valued $G$ we include the short line-by-line argument; the differentiability hypothesis holds in all our applications.

\begin{proof}
\emph{Regularity.} As in the proof of Lemma~\ref{lem:length}, on almost every line parallel to $e_j$ the continuous representative of $Z$ is locally absolutely continuous with derivative $\partial_jZ$ and takes values in $\mathcal C$. Let $(f_k)$ be an orthonormal basis of $\mathfrak Y$ and $P_m$ the projection onto $f_1,\ldots,f_m$. On each such line, simultaneously for all $m$, $P_mG(Z)$ is locally absolutely continuous with values in a finite-dimensional space, since $\|P_m(G(Z(t))-G(Z(s)))\|\leq\operatorname{Lip}(G)\int_s^t\|\partial_jZ\|$, so it has almost everywhere a derivative $a_m$ satisfying $\|a_m\|\leq\operatorname{Lip}(G)\|\partial_jZ\|$, a bound uniform in $m$. The $a_m$ are the truncations of the sequence $a$ of coordinatewise derivatives, so by Parseval's identity $a$ is a $\mathfrak Y$-valued function with $\|a\|=\sup_m\|a_m\|\leq\operatorname{Lip}(G)\|\partial_jZ\|$, and dominated convergence in $P_m(G(Z(t))-G(Z(s)))=\int_s^ta_m$ gives $G(Z(t))-G(Z(s))=\int_s^ta$. By Fubini's theorem $a=\partial_jG(Z)$ weakly. Also $\|G(Z)\|\leq\operatorname{Lip}(G)\|Z\|$.

\emph{Convergence.} The $L^2$ convergence follows from the Lipschitz bound. For the derivatives, given a subsequence, pass to a further one with $\sum_n\|Z_n-Z\|_{H^1}<\infty$. Then $Z_n\to Z$ and $\partial_jZ_n\to\partial_jZ$ almost everywhere, and $\|\partial_jG(Z_n)\|\leq\operatorname{Lip}(G)\big(\|\partial_jZ\|+\sum_{n'}\|\partial_jZ_{n'}-\partial_jZ\|\big)$, an $L^2$ bound. At almost every point where $Z\neq0$, $Z_n$ lies for large $n$ in the neighborhood $U$ of the hypothesis, and the chain rule for $\widetilde G$ on lines gives $\partial_jG(Z_n)=D\widetilde G(Z_n)\partial_jZ_n\to D\widetilde G(Z)\partial_jZ=\partial_jG(Z)$ almost everywhere. On $\{Z=0\}$, $\partial_jZ=0$ almost everywhere, so $\|\partial_jG(Z_n)\|\leq\operatorname{Lip}(G)\|\partial_jZ_n\|\to0=\|\partial_jG(Z)\|$. Dominated convergence gives convergence along the subsequence, hence of the whole sequence.
\end{proof}

\begin{remark}[Continuity of the square root of the density]\label{c5:normcont}
Let $\Psi$ be a family in $\mathcal H_N^1(V)$. Regard $\sqrt N\,\Psi$ as a function of $x_1$ with values in the Hilbert space of the remaining variables, spin and family index, and take $G$ to be the norm, which is Fr\'echet $C^1$ away from the origin. Lemma~\ref{lem:sobcomposition} gives $\sqrt{\rho_\Psi}\in H^1(M)$ with $\|\nabla\sqrt{\rho_\Psi}\|_2^2\leq N\|\nabla_1\Psi\|_2^2=\|\nabla\Psi\|_2^2$, and shows that $\Psi\mapsto\sqrt{\rho_\Psi}$ is continuous from $H^1$ to $H^1(M)$. For $V=\mathcal S$ and single vectors this is Lieb's Theorem~1.3 \cite{Lieb} (see also \cite[Theorem~5.1.1]{Bindini}).
\end{remark}

The next lemma produces a wave function of prescribed density living near the diagonal. On $\R^3$ let $\eps_M=1$; on $\R^3/\Lambda$ let $\eps_M=\min\{1,\ell_\Lambda/4\}$, where $\ell_\Lambda$ is the length of the shortest nonzero vector of $\Lambda$.

\begin{lemma}[Prescribing a density close to the diagonal]\label{lem:spinframe}
Let $0<\eps\leq\eps_M$, and let $\sigma\geq0$ be a function on $M$ with $\sqrt\sigma\in H^1(M)$. There exists $\Xi\in\mathcal H_N^1(V)$ such that
\begin{equation}\label{eq:partIIfill}
 \begin{gathered}
 \rho_\Xi=\sigma,\qquad
 \Xi(R)=0\quad\text{if }\operatorname{diam}(R)>\eps,\\
 \|\Xi\|_{H^1}^2\leq C_{M,N}\Big(\|\nabla\sqrt\sigma\|_2^2+\eps^{-2}\int_M\sigma\Big).
 \end{gathered}
\end{equation}
The constant $C_{M,N}$ depends only on $M$ and $N$, not on $\sigma$, $\eps$ or $V$. If $V$ contains a real unit vector, $\Xi$ can be chosen real.
\end{lemma}

\begin{proof}
\idea Take the $\ell^2$ length $L$ of Harriman's determinants \cite{Harriman} localized to small cubes, and restore antisymmetry by the sign of the permutation ordering the particles by a common coordinate $\theta$; the sign costs nothing, since the determinants vanish at ties of $\theta$. Multiplying a symmetric function by an ordering sign is the device of Girardeau's Bose--Fermi mapping \cite{Girardeau60}, where the bosonic function vanishes at coincidences; the localization, the joint length and the use of the Vandermonde zeros at ties are new.

\emph{Step 1: one determinant with a common ordering.} Let $\theta$ be the ordering coordinate of Lemma~\ref{rem:harriman}: the first Cartesian coordinate in free space, and on the torus the folded first lattice coordinate $\theta=\min(s,1-s)$, with $s\in[0,1)$ the first lattice coordinate. Folding makes $\theta$ continuous and piecewise affine across the periodic seam, so that a change of the order of the $\theta(x_i)$ passes through a tie.

For every $\sigma'\geq0$ with $\sqrt{\sigma'}\in H^1(M)$ we construct a scalar antisymmetric function $A[\sigma']$ on $M^N$ with
\begin{equation}\label{eq:orderdet}
 \begin{gathered}
 \rho_{A[\sigma']}=\sigma',\qquad \|A[\sigma']\|_{H^1}^2\leq C_{M,N}\|\sqrt{\sigma'}\|_{H^1}^2,\\
 A[\sigma'](R)=0\quad\text{whenever } \theta(x_i)=\theta(x_j)\ \text{for some } i\neq j .
 \end{gathered}
\end{equation}
Put $A[0]=0$. Otherwise let $\nu=\int\sigma'$ and $f=\sqrt{\sigma'/\nu}$, let $\tau$ be the cumulative distribution function of $\theta$ under $f^2\dd x$, and let $\Theta_k=\exp(2\pi ik\,\tau\circ\theta)$, $0\leq k<N$. By Lemma~\ref{rem:harriman}, Harriman's orbitals $\phi_k=f\Theta_k$ are orthonormal in $L^2(M)$, even if $f$ vanishes on open sets, and $\|\nabla\Theta_k\|_\infty\leq C_{M,N}(1+\|\nabla f\|_2)$. Set
\[
\begin{aligned}
 A[\sigma'](R)&=\Big(\frac{\nu}{N\cdot N!}\Big)^{1/2}\det\big(\phi_{k-1}(x_i)\big)_{i,k=1}^N\\
 &=\Big(\frac{\nu}{N\cdot N!}\Big)^{1/2}\prod_{i=1}^Nf(x_i)\prod_{i<j}\big(e^{2\pi i\tau(\theta(x_j))}-e^{2\pi i\tau(\theta(x_i))}\big),
\end{aligned}
\]
a Vandermonde determinant. By orthonormality, $\|A[\sigma']\|_2^2=\nu/N$, $\rho_{A[\sigma']}=(\nu/N)\sum_k|\phi_k|^2=\sigma'$ and $\|\nabla A[\sigma']\|_2^2=(\nu/N)\sum_k\|\nabla\phi_k\|_2^2$; since $\|\nabla\phi_k\|_2\leq C_{M,N}(1+\|\nabla f\|_2)$ and $\nu\|\nabla f\|_2^2=\|\nabla\sqrt{\sigma'}\|_2^2$, the $H^1$ bound follows. Since $\tau$ is Lipschitz (its derivative is the bounded marginal density of Lemma~\ref{rem:harriman}), the last product is a bounded Lipschitz function of $(\theta(x_1),\ldots,\theta(x_N))$ which vanishes at every tie.

\emph{Step 2: a partition of unity at scale $\eps$.} We choose smooth $\eta_j\geq0$, locally finitely many nonzero at each point, with
\[
 \sum_j\eta_j^2=1,\qquad \sum_j|\nabla\eta_j|^2\leq C_M\eps^{-2},\qquad \operatorname{diam}(\supp\eta_j)\leq\eps .
\]
In free space take $\eta_j(x)=\zeta(x/\delta-j)\big(\sum_{i\in\mathbb Z^3}\zeta(x/\delta-i)^2\big)^{-1/2}$, $j\in\mathbb Z^3$, with $\delta=\eps/(2\sqrt3)$ and a fixed $\zeta\in C_c^\infty((-\frac14,\frac54)^3)$, $\zeta\geq0$, positive on $[0,1]^3$. On the torus use the same construction in lattice coordinates with mesh $1/k$, $k$ the smallest integer giving supports of diameter at most $\eps$; since $\eps\leq\ell_\Lambda/4$, $k\geq2$, so the supports embed in the torus, and $k\leq C_\Lambda/\eps$. Using $\eps\leq1$,
\[
 \sum_j\|\eta_j\sqrt\sigma\|_{H^1}^2\leq2\|\nabla\sqrt\sigma\|_2^2+\big(1+2C_M\eps^{-2}\big)\int\sigma\leq C_M\Big(\|\nabla\sqrt\sigma\|_2^2+\eps^{-2}\int\sigma\Big).
\]

\emph{Step 3: the length.} Let $A_j=A[\eta_j^2\sigma]$ and $L(R)=\big(\sum_j|A_j(R)|^2\big)^{1/2}$. Since $A_j$ vanishes unless all $x_i$ lie in $\supp\eta_j$, $L(R)=0$ when $\operatorname{diam}(R)>\eps$. By Tonelli's theorem $\rho_L=\sum_j\rho_{A_j}=\sigma$, and by Lemma~\ref{lem:length} applied to $(A_j)_j$, \eqref{eq:orderdet} and Step~2,
\[
 \|L\|_{H^1}^2\leq\sum_j\|A_j\|_{H^1}^2\leq C_{M,N}\sum_j\|\eta_j\sqrt\sigma\|_{H^1}^2\leq C_{M,N}\Big(\|\nabla\sqrt\sigma\|_2^2+\eps^{-2}\int\sigma\Big).
\]
The function $L$ is symmetric.

\emph{Step 4: the sign and the spin.} Fix a unit vector $e\in V$, real if possible. When the $\theta(x_i)$ are distinct, let $\pi_R$ be the permutation with $\theta(x_{\pi_R(1)})<\cdots<\theta(x_{\pi_R(N)})$, and set
\[
 \Xi(R)=\operatorname{sgn}(\pi_R)\,L(R)\,P_{\pi_R}e ,
\]
with $\Xi=0$ at ties. Since $(\pi R)_{\pi(k)}=x_k$, we have $\pi_{\pi R}=\pi\circ\pi_R$ off ties, and $L(\pi R)=L(R)$; hence $\Xi(\pi R)=\operatorname{sgn}(\pi)P_\pi\Xi(R)$, and $\Xi$ takes values in $V$. Moreover $|\Xi|=L$, so $\rho_\Xi=\sigma$ and $\Xi$ has the required support. If $e$ is real, $\Xi$ is real, since the $P_\pi$ are real and $L\geq0$.

Since setting $\Xi=0$ on the null tie set cannot by itself prevent a jump, we work on lines on which one particle $x_i$ moves along a Cartesian (or lattice) coordinate direction while the others are fixed. By Step~1, $A_j$ is the product of $\prod_kf_j(x_k)$, where $f_j$ is the normalized amplitude of $\eta_j^2\sigma$, with a bounded Lipschitz function of the $\theta(x_k)$ that vanishes at ties. On almost every such line, simultaneously for the countably many $j$, the varying factor $f_j(x_i)$ is locally absolutely continuous and the fixed factors are finite, so the product formula gives locally absolutely continuous line representatives of all $A_j$, vanishing at every tie because two rows of the Vandermonde factor agree there. Only finitely many $A_j$ are nonzero on a bounded segment, so the same holds for $L$. Since $\theta$ is piecewise affine, on a bounded segment of almost every line the ordering permutation is piecewise constant with finitely many breakpoints, possibly with intervals of ties where $L=0$, and a change of order passes through a tie. For $s<t$ on the segment, either $\pi_R$ is constant on $[s,t]$, or $L(t_0)=0$ for some $t_0\in[s,t]$ and then $|\Xi(t)-\Xi(s)|\leq L(t)+L(s)$; in both cases $|\Xi(t)-\Xi(s)|\leq\int_s^t|\partial L|$. So $\Xi$ is locally absolutely continuous on almost every line, with $|\partial\Xi|=|\partial L|$ almost everywhere (the tie set is null). By Fubini's theorem $\Xi\in H^1$ with $|\nabla\Xi|=|\nabla L|$ almost everywhere, and \eqref{eq:partIIfill} follows from Step~3.
\end{proof}

\subsection{Lifting with two or more particles}\label{subsec:diaglift}

Let $N\geq2$, let $\Psi$ be a normalized family of length $K$ in $\mathcal H_N^1(V)$ with density $\rho$, and let $\rho_n\in\mathcal D_N$ with $d(\rho_n,\rho)\to0$. The correction will be added to the first member of the family, so the length does not change. Let $g=\sqrt{\rho/N}$ and $g_n=\sqrt{\rho_n/N}$, so that $\|g_n-g\|_{H^1}\to0$ and $\int_{M^{N-1}}|\Psi(x,Y)|^2\dd Y=g(x)^2$.

\paragraph{Removing the excess.}
Set
\[
 h_n=\min\Big\{1,\frac{g_n}{g+1/n}\Big\},\qquad
 \widetilde\Psi_n(R)=\Psi(R)\prod_{i=1}^Nh_n(x_i).
\]
The symmetric real factor preserves $\mathcal H_N(V)$, and $\rho_{\widetilde\Psi_n}\leq h_n^2\rho\leq\rho_n$ since $h_ng\leq g_n$. For fixed $n$ the map $(y,z)\mapsto\min\{1,z/(y+1/n)\}$ is Lipschitz on $[0,\infty)^2$, so $h_n$ is bounded with $\nabla h_n\in L^2$, and on $\{h_n<1\}$
\[
 g\nabla h_n=\frac{g}{g+1/n}\Big(\nabla(g_n-g)+(1-h_n)\nabla g\Big),
 \qquad\text{hence}\qquad
 g|\nabla h_n|\leq|\nabla(g_n-g)|+(1-h_n)|\nabla g| ,
\]
and only this inequality extends to $\{h_n=1\}$, where $\nabla h_n=0$ almost everywhere. Below we use strong convergence $\nabla(g_n-g)\to0$ in $L^2$ and dominated convergence for $(1-h_n)\nabla g$. We show $\widetilde\Psi_n\to\Psi$ in $H^1$. Take an arbitrary subsequence, and pass to a further subsequence along which $g_n\to g$ almost everywhere; along it $h_n\to1$ almost everywhere on $\{g>0\}$, while $\nabla g=0$ almost everywhere on $\{g=0\}$. By dominated convergence the right side above tends to zero in $L^2$ along it. In the product rule for $\nabla\widetilde\Psi_n$, the term with the gradient on $h_n(x_i)$ has squared norm at most $\int_Mg^2|\nabla h_n|^2\to0$, and in the others $\Psi$ or $\nabla\Psi$ is multiplied by $\prod_kh_n(x_k)\in[0,1]$, which tends to one almost everywhere where all $g(x_k)>0$, while $\Psi=\nabla\Psi=0$ almost everywhere elsewhere. So $\widetilde\Psi_n\to\Psi$ in $H^1$ along the further subsequence; since the first subsequence was arbitrary, the whole sequence converges.

\paragraph{Clearing space for the correction.}
Fix $0<\eps\leq\eps_M$. The correction will live in $\{\operatorname{diam}(R)\leq\eps\}$ and costs $\eps^{-2}$ times the restored mass, so we remove $\Psi$ from this region, removing mass $o(\eps^2)$. Choose a smooth $\alpha\colon[0,\infty)\to[0,\pi/2]$ equal to $0$ on $[0,1]$ and to $\pi/2$ on $[2,\infty)$, and put
\[
 \chi_{\rm out}=\sin\alpha\big(\operatorname{diam}(R)/\eps\big),\qquad
 \chi_{\rm in}=\cos\alpha\big(\operatorname{diam}(R)/\eps\big).
\]
These are symmetric Lipschitz functions with $\chi_{\rm out}^2+\chi_{\rm in}^2=1$, $\chi_{\rm out}=0$ on $\{\operatorname{diam}(R)\leq\eps\}$, $\chi_{\rm in}=0$ on $\{\operatorname{diam}(R)\geq2\eps\}$, and gradients bounded by $C_N/\eps$. For the \emph{fixed} family $\Psi$, Hardy's inequality \eqref{eq:partIIHardy} and $1/d_M(x,y)\leq C_M+w(x-y)$ give
\[
 \eps^{-2}\int_{\operatorname{diam}(R)\leq2\eps}|\Psi|^2\leq4\int_{\operatorname{diam}(R)\leq2\eps}\frac{|\Psi|^2}{d_M(x_1,x_2)^2}\longrightarrow0\qquad(\eps\to0),
\]
by dominated convergence, since $N\geq2$ and the sets shrink to the null diagonal; likewise $\int_{\operatorname{diam}(R)\leq2\eps}|\nabla\Psi|^2\to0$. These control every term in which a derivative falls on a cutoff, and since $1-\chi_{\rm out}\leq\chi_{\rm in}$,
\begin{equation}\label{eq:tubecost}
 \chi_{\rm out}\Psi\to\Psi,\qquad \chi_{\rm in}\Psi\to0\quad\text{in }H^1,\qquad
 \|\chi_{\rm in}\Psi\|_2=o(\eps)\qquad(\eps\to0).
\end{equation}

\paragraph{A small reserve.}
The square root of a difference of densities can amplify errors, even when the square roots of the two densities are close in $H^1$. We therefore keep a fraction $\eps^4$ of the mass in reserve and let $n\to\infty$ before $\eps\to0$. With $\beta=\sqrt{1-\eps^4}$ we retain $\beta\chi_{\rm out}\widetilde\Psi_n$, and the missing density is
\[
 \sigma_{n,\eps}=\rho_n-\beta^2\rho_{\chi_{\rm out}\widetilde\Psi_n}\ \geq\ \eps^4\rho_n ,
\]
since $\rho_{\chi_{\rm out}\widetilde\Psi_n}\leq\rho_{\widetilde\Psi_n}\leq\rho_n$. On the closed convex cone $\{0\leq z\leq y\}\subset\R^2$ the function $(y,z)\mapsto\sqrt{y^2-\beta^2z^2}$ vanishes at the origin and is at least $\eps^2y$, so its partial derivatives are bounded by $\eps^{-2}$; it is Lipschitz, and smooth on the open set $\{y^2>\beta^2z^2\}$, which contains every nonzero point of the cone. For fixed $\eps$, $\chi_{\rm out}\widetilde\Psi_n\to\chi_{\rm out}\Psi$ in $H^1$, so $\sqrt{\rho_{\chi_{\rm out}\widetilde\Psi_n}}\to\sqrt{\rho_{\chi_{\rm out}\Psi}}$ in $H^1(M)$ by Remark~\ref{c5:normcont}. Lemma~\ref{lem:sobcomposition}, applied to this function of $(\sqrt{\rho_n},\sqrt{\rho_{\chi_{\rm out}\widetilde\Psi_n}})$, and $\rho=\rho_{\chi_{\rm out}\Psi}+\rho_{\chi_{\rm in}\Psi}$ give
\[
 \sqrt{\sigma_{n,\eps}}\longrightarrow\sqrt{\sigma_\eps}\quad\text{in }H^1(M)\quad(n\to\infty),\qquad
 \sigma_\eps=\rho_{\chi_{\rm in}\Psi}+\eps^4\rho_{\chi_{\rm out}\Psi}.
\]
Since $\sqrt{\sigma_\eps}$ is the norm of $x_1\mapsto\sqrt N\big(\chi_{\rm in}\Psi(x_1,\cdot),\eps^2\chi_{\rm out}\Psi(x_1,\cdot)\big)$, Remark~\ref{c5:normcont} and \eqref{eq:tubecost} give, as $\eps\to0$,
\begin{gather*}
 \|\sqrt{\sigma_\eps}\|_{H^1}^2\leq N\Big(\|\chi_{\rm in}\Psi\|_{H^1}^2+\eps^4\|\chi_{\rm out}\Psi\|_{H^1}^2\Big)\to0,\\
 \eps^{-2}\int\sigma_\eps=N\eps^{-2}\Big(\|\chi_{\rm in}\Psi\|_2^2+\eps^4\|\chi_{\rm out}\Psi\|_2^2\Big)\to0 .
\end{gather*}

\paragraph{Restoring the mass.}
Let $\Xi_{n,\eps}$ be the function of Lemma~\ref{lem:spinframe} for $\sigma_{n,\eps}$ and $\eps$. It vanishes where $\operatorname{diam}(R)>\eps$, while $\chi_{\rm out}=0$ where $\operatorname{diam}(R)\leq\eps$, so the product of $\Xi_{n,\eps}$ with $\chi_{\rm out}\widetilde\Psi_n$ vanishes almost everywhere. Adding $\Xi_{n,\eps}$ to the first member of $\beta\chi_{\rm out}\widetilde\Psi_n$ therefore creates no interference term, and the resulting family $\Psi_{n,\eps}$ has density $\beta^2\rho_{\chi_{\rm out}\widetilde\Psi_n}+\sigma_{n,\eps}=\rho_n$; it is normalized since $\int\rho_n=N$. By \eqref{eq:partIIfill},
\[
 \limsup_{n\to\infty}\|\Xi_{n,\eps}\|_{H^1}^2\leq C_{M,N}\Big(\|\nabla\sqrt{\sigma_\eps}\|_2^2+\eps^{-2}\int\sigma_\eps\Big)\xrightarrow[\eps\to0]{}0 .
\]
Since $\beta\chi_{\rm out}\widetilde\Psi_n\to\beta\chi_{\rm out}\Psi$ as $n\to\infty$ for fixed $\eps$, and $\beta\chi_{\rm out}\Psi\to\Psi$ as $\eps\to0$, we obtain $\lim_{\eps\to0}\limsup_{n\to\infty}\|\Psi_{n,\eps}-\Psi\|_{H^1}=0$. Hence the $H^1$ distance from $\Psi$ to the normalized families of length $K$ in $\mathcal H_N^1(V)$ with density $\rho_n$ tends to zero, and choosing for each $n$ a family within $1/n$ of this distance gives the lifts $\Psi_n$. If $\Psi$ is real and $V$ contains a real unit vector, the retained part $\beta\chi_{\rm out}\widetilde\Psi_n$ and the correction $\Xi_{n,\eps}$ are real (the intermediate determinants $A_j$ of Lemma~\ref{lem:spinframe} are complex, but only their length enters), so the lifts can be chosen real.

\begin{remark}[Complex bosonic wave functions]\label{c5:bosons}
The same construction applies to symmetric scalar wave functions $\psi\in H^1\cap L^2_{\rm sym}(M^N)$, $N\geq2$, with the symmetric length $L$ of Lemma~\ref{lem:spinframe}, Step~3, as correction; no ordering sign is needed. The removal factors are real, symmetric and nonnegative, and the retained and restored parts have disjoint supports, so every complex symmetric $\psi\in H^1$ can be lifted, with nonnegative lifts for nonnegative $\psi$. Bindini and De Pascale \cite{BD} proved the lifting for nonnegative and for real symmetric wave functions, in every dimension; the extension to complex $\psi$ is ours, and it is restricted to $\R^3$ and the flat torus by our use of the three-dimensional Hardy inequality \eqref{eq:partIIHardy}.
\end{remark}

\subsection{One electron and two complex directions}\label{c5:oneelectron}

Let $N=1$. Both minima equal $\frac12\|\nabla\sqrt\rho\|_2^2$: the lower bound is $|\nabla|\Psi||\leq|\nabla\Psi|$ (Lemma~\ref{lem:length}), and $\sqrt\rho\,e$ with a unit vector $e\in V$ is a competitor. This proves Theorem~\ref{thm:stable}(i) for $N=1$. For the lifting we must change the length of a prescribed orbital while keeping its direction. Let $\mathfrak K=V\otimes\C^K$ (or $V\otimes\ell^2$) be the target space of a family of length $K$, and assume $\dim_\C\mathfrak K\geq2$. We perturb $u\in\mathfrak K$ by the length error in a random direction and normalize; averaging over the direction controls near cancellations in mean square. This is the random-projection trick of Hardt, Kinderlehrer and Lin, in the form of Petrache \cite[Proposition~9.10]{Petrache} and Petrache and Rivi\`ere \cite[Proposition~2.2]{PR}; only its application to Lieb's question is new.

Fix a two-dimensional complex subspace $\mathfrak K_2\subset\mathfrak K$ with orthogonal projection $\Pi$, let $\omega$ be uniformly distributed on the unit sphere of $\mathfrak K_2$ (a real three-sphere), and for $u\in\mathfrak K$, $a\geq0$ put
\begin{equation}\label{eq:projectspin}
 u_\omega=u+(a-|u|)\,\omega,\qquad G(u,a)(\omega)=a\,\frac{u_\omega}{|u_\omega|},
\end{equation}
with the value zero if $u_\omega=0$, which for $(u,a)\neq(0,0)$ happens for at most one $\omega$. We claim that $G$ is Lipschitz from $\mathfrak K\times[0,\infty)$ into $L^2_\omega(\mathfrak K)$. Let $z=a-|u|$ and $(u,a)\neq(0,0)$. Then $|u_\omega|^2=|u|^2+z^2+2z\operatorname{Re}\ip{\Pi u}{\omega}$, and $\operatorname{Re}\ip{\Pi u}\omega$ has the law of $|\Pi u|X$, where $X$ has density $(2/\pi)\sqrt{1-x^2}$ on $[-1,1]$. Hence $|u_\omega|^2/(|u|^2+z^2)$ has the law of $1+\gamma X$ with $\gamma=2|z||\Pi u|/(|u|^2+z^2)\in[0,1]$, and symmetrizing in $X$,
\begin{equation}\label{eq:averagespin}
 \mathbb E\,\frac{|u|^2+z^2}{|u_\omega|^2}
 =\mathbb E\,\frac1{1-\gamma^2X^2}
 \leq\frac2\pi\int_{-1}^1\frac{\dd x}{\sqrt{1-x^2}}=2 .
\end{equation}
For nonzero inputs $(u,a)$, $(u',a')$, adding and subtracting $a\,u'_\omega/|u'_\omega|$ and using $|v/|v|-v'/|v'||\leq2|v-v'|/|v|$ gives almost surely $|G(u,a)(\omega)-G(u',a')(\omega)|\leq|a-a'|+2a|u_\omega-u'_\omega|/|u_\omega|$. Since $a^2\leq2(|u|^2+z^2)$ and $|u_\omega-u'_\omega|\leq2|u-u'|+|a-a'|$, \eqref{eq:averagespin} gives $\mathbb E|G(u,a)-G(u',a')|^2\leq C(|u-u'|^2+|a-a'|^2)$. If one input is zero, use $|G(u,a)(\omega)|=a$.

Now let $\Psi$ be the given family, so that $|\Psi|=\sqrt\rho$, and let $\rho_n\to\rho$ in $d$. Near a point $(u,|u|)$ with $u\neq0$ the denominator $|u_\omega|$ is bounded away from zero uniformly in $\omega$, so \eqref{eq:projectspin} defines a $C^1$ map into $L^\infty_\omega(\mathfrak K)\subset L^2_\omega(\mathfrak K)$ near $(u,|u|)$, and $G(u,|u|)=u$. Lemma~\ref{lem:sobcomposition}, applied to $Z_n=(\Psi,\sqrt{\rho_n})\to Z=(\Psi,|\Psi|)$ in $H^1(M;\mathfrak K\times\R)$, gives
\[
 \mathbb E_\omega\big\|G(\Psi,\sqrt{\rho_n})(\omega)-\Psi\big\|_{H^1}^2\longrightarrow0 ,
\]
where $H^1(M;L^2_\omega(\mathfrak K))=L^2_\omega(H^1(M;\mathfrak K))$ isometrically by Fubini's theorem, applied to the weak derivative identities tested against a countable dense set of test functions. By Fubini's theorem again, $|G(\Psi,\sqrt{\rho_n})(\omega)|^2=\rho_n$ almost everywhere for almost every $\omega$. Choosing such an $\omega_n$ with squared error at most the mean, $\Psi_n=G(\Psi,\sqrt{\rho_n})(\omega_n)$ takes values in $\mathfrak K$, has density $\rho_n$, is normalized, and $\Psi_n\to\Psi$ in $H^1$.

Two complex directions are needed: on $\mathbb S^{d-1}\subset\R^d$ the first coordinate has density proportional to $(1-x^2)^{(d-3)/2}$, so at $\gamma=1$ the expectation in \eqref{eq:averagespin} is finite exactly when $d\geq4$, and Example~\ref{ex:vortex} shows that one complex direction is insufficient for any method.

\subsection{Proof of Theorem~\ref{thm:stable}}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
\emph{(i)} Lemma~\ref{lem:spinframe} with $\sigma=\rho$ and fixed $\eps$ gives a normalized $\Xi\in\mathcal H_N^1(V)$ with $\rho_\Xi=\rho$ and finite energy by \eqref{eq:partIIHardy}, so both searches are finite, attained and lower semicontinuous (Section~\ref{subsec:compactroot}). For $N=1$ the minima were computed in Section~\ref{c5:oneelectron}. For $N\geq2$ and $d(\rho_n,\rho)\to0$, lift a minimizer of $F_{\mathrm{LL},V}(\rho)$ (respectively a minimizing family for $F_{\mathrm{L},V}(\rho)$) by Section~\ref{subsec:diaglift}; by continuity of the internal energy the energies of the lifts converge to the minimum at $\rho$, which gives upper semicontinuity. This is Bindini's argument \cite[Theorem~5.1.2]{Bindini}.

\emph{(ii)} This was proved in Section~\ref{subsec:diaglift} for $N\geq2$ and in Section~\ref{c5:oneelectron} for $N=1$, where $\dim_\C\mathfrak K\geq2$ holds exactly under the stated assumption.

\emph{(iii)} Continuity is Remark~\ref{c5:normcont}, and surjectivity follows from Lemma~\ref{lem:spinframe} with $\sigma=\rho$, with $\Xi$ as first member and zeros elsewhere. Given surjectivity, the lifting property at $\Psi$ is equivalent to openness at $\Psi$: if openness fails, there are $r>0$ and $\rho_n\to\rho_\Psi$ in $d$ that are not densities of families within $r$ of $\Psi$, so no lift converges; conversely, if the image of the ball of radius $1/j$ around $\Psi$ contains the $d$-ball of radius $\delta_j$ around $\rho_\Psi$, with $\delta_j\downarrow0$, a diagonal choice of $j=j(n)\to\infty$ gives the lifts. Thus (ii) implies (iii).

\emph{(iv)} Continuity is Remark~\ref{c5:normcont}, $\sqrt\rho\,e$ gives surjectivity, and non-openness follows from Example~\ref{ex:vortex} and the equivalence in (iii).
\end{proof}

\begin{example}[Failure of scalar lifting]\label{ex:vortex}
The obstruction is the phase obstruction for circle-valued Sobolev maps of Bourgain, Brezis and Mironescu \cite{BBM}; we give the short argument for one electron with a fixed spin direction on $\R^3$. With $r^2=x_1^2+x_2^2$, let
\[
 \psi=c_0(x_1+ix_2)e^{-|x|^2},\qquad
 g_n=c_n\sqrt{r^2+n^{-2}}\,e^{-|x|^2},
 \qquad \|\psi\|_2=\|g_n\|_2=1,
\]
with constants $c_0,c_n>0$. Then $g_n\to|\psi|$ in $H^1$ by dominated convergence, since $|\partial_r\sqrt{r^2+n^{-2}}|\leq1$. Suppose that there are scalar $\psi_n$ with $|\psi_n|=g_n$ and $\psi_n\to\psi$ in $H^1$. Then $u_n=\psi_n/g_n\in H^1_\loc$, $|u_n|=1$, and the current $j_n=\operatorname{Im}(\overline{u_n}\nabla u_n)$ satisfies $\operatorname{curl}j_n=2\,\nabla\operatorname{Re}u_n\times\nabla\operatorname{Im}u_n=0$ in distributions (by mollification; the gradients are linearly dependent since $|u_n|^2=1$).

Away from the axis $\{r=0\}$, $1/g_n\to1/|\psi|$ locally in $C^1$, so $j_n$ converges in $L^1_\loc$ there to the current $(-x_2,x_1,0)/r^2$ of $(x_1+ix_2)/r$. With a smooth compactly supported radial $k(r)$ equal to one near $r=0$ and $\varphi\in C_c^\infty(\R)$ with $\int\varphi=1$, the field $X=k(r)\varphi(x_3)(0,0,1)$ has compactly supported curl $\varphi(x_3)k'(r)(x_2,-x_1,0)/r$, vanishing near the axis, so
\[
 0=\int j_n\cdot\operatorname{curl}X\longrightarrow-2\pi\int_0^\infty k'(r)\dd r=2\pi ,
\]
a contradiction. So the map $\psi\mapsto|\psi|^2$ is not open at $\psi$, although the minimum $\frac12\|\nabla\sqrt\rho\|_2^2$ is continuous.
\end{example}

\subsection{Application to the local inverse problem}

We return to $V=\mathcal S$ and the distributional potentials of Theorem~\ref{thm:distribution}. As Garrigue observed after \cite[Conjecture~3.8]{Garrigue}, continuity makes a strict gap between the two searches stable, so a symmetry used to construct an example can be broken without losing the gap.

\begin{corollary}[Stability of the strict gap]\label{cor:stable}
Fix $M$, $N$ and $\lambda$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The gap $\FLL-\FL$ is continuous and nonnegative on $(\mathcal D_N,d)$. If it is strictly positive at $\rho$, then $\rho$ is not the density of a pure ground state of any potential in the class of Theorem~\ref{thm:distribution}, even if $\rho$ has zeros.
\item Let $\rho\in\mathcal D_N$ be the density of a ground-state ensemble of some potential in this class. Then $\rho$ is the density of a pure ground state of that potential if and only if $\FLL(\rho)=\FL(\rho)$. Thus, among such densities, those of pure ground states form the zero set of the gap, which is relatively closed. The same holds with the class replaced by any subclass of potentials.
\item Let $M=\R^3$, $N=9$, $\lambda=1$, and let $\rho_9$ be the nine-electron density of Proposition~\ref{prop:pure} for a fixed $\tau\geq\tau_0$. There are $\delta,\kappa>0$ such that, for every $\sigma\in\mathcal D_9$,
\begin{equation}\label{eq:robust}
 d(\sigma,\rho_9)<\delta
 \quad\Longrightarrow\quad
 \FLL(\sigma)-\FL(\sigma)\geq\kappa .
\end{equation}
No density in this ball is the density of a pure ground state at $\lambda=1$ for any potential in the class of Theorem~\ref{thm:distribution}.
\end{enumerate}
By Theorem~\ref{thm:continuous}, (2) applies to every density satisfying \eqref{eq:continuous}, relative to the distributional potentials of Theorem~\ref{thm:distribution}. By Theorem~\ref{thm:low}, it applies relative to the admissible potentials in $L^2_\loc$ to the densities satisfying \eqref{eq:continuous} that in addition lie in $H^2_\loc$.
\end{corollary}

Parts (1)--(2) make Garrigue's observation unconditional. All three parts concern the distance $d$, not the $L^1$ topology on densities.

\begin{proof}
Continuity is Theorem~\ref{thm:stable}(i), and $\FLL\geq\FL$. By Theorem~\ref{thm:distribution}, if a potential $b$ in the class has a ground ensemble of density $\rho$, its ground ensembles of density $\rho$ are exactly the minimizers of $\FL(\rho)$. If the two minima coincide, a minimizer of $\FLL(\rho)$, which exists by Theorem~\ref{thm:stable}(i), minimizes $\FL(\rho)$ and is a pure ground state of $b$. Conversely, a pure ground state of density $\rho$ of a potential in the class minimizes $\FL(\rho)$ by the same theorem, so $\FLL(\rho)=\FL(\rho)$. This proves (1) and (2), using only that $b$ belongs to the class; the applications follow from the existence statements of Theorems~\ref{thm:continuous} and~\ref{thm:low}. For (3), the gap at $\rho_9$ is positive by Proposition~\ref{prop:pure}; take $\kappa$ equal to half of it and $\delta$ by continuity (for $d$, not for $L^1$).
\end{proof}

\part*{Part IV. Pure Kohn--Sham states}
\addcontentsline{toc}{part}{Part IV. Pure Kohn--Sham states}

\section{Pairing, shell occupations and one-nucleus examples}\label{sec:occupations}

We ask when a Kohn--Sham ensemble can be replaced by a single noninteracting ground state: always for even $N$ (Theorem~\ref{thm:evenpure}); for odd $N$ a partly filled shell imposes a rank condition with four real directions (Proposition~\ref{prop:oddoccupations}), which underlies the examples of Proposition~\ref{prop:pure}, Section~\ref{sec:pureKS} and Propositions~\ref{prop:hydrogendet} and~\ref{prop:pureatom}. Throughout Part~IV, spin is summed implicitly in $|\Psi|^2$, in inner products and in densities, and $h=-\frac12\Delta+v$ is the one-body operator on $L^2(M)$.

\subsection{An even number of electrons}

\begin{theorem}[Pairing]\label{thm:evenpure}
Let $N$ be even, with unrestricted spin. Every fermionic ensemble of finite kinetic energy has the same spin-summed density and the same kinetic energy as some normalized real spin singlet in $H^1$. This pure state may be a superposition of several determinants, and the spin state and the two spin-resolved densities of the ensemble need not be preserved. In particular,
\[
 \FLL^0(\rho)=\FL^0(\rho)\qquad(\rho\in\mathcal D_N).
\]
Moreover, every noninteracting ground-ensemble density of an admissible potential is the density of a real singlet ground state of the same potential. Consequently, $\rho\in\mathcal D_N$ is the density of a pure noninteracting ground state for some admissible potential if and only if $\rho\in H^2_\loc$ and its continuous representative is everywhere positive.
\end{theorem}

\paragraph{What is known.} Coleman \cite{Coleman} characterized the one-particle density matrices of ensembles, and Smith \cite{SmithPair} showed that for even $N$ paired occupations are realized by a pure state, a superposition of doubly occupied determinants. Tensoring the spin-summed one-particle density matrix with $\frac12I_{\C^2}$ pairs the occupations of every ensemble, so Smith's construction applies. In finite orbital dimension, a (not necessarily real) singlet with the same spin-summed one-particle density matrix, hence the same density and one-body energies, is also provided by Altunbulak and Klyachko's pure-state theorem for the spin-zero diagram, which has two columns of height $N/2$ \cite[Theorem~4]{AltunbulakKlyachko}; its majorization condition reduces to $0\leq n_i\leq2$, $\sum_in_i=N$. We give a direct version for countably many orbitals with Smith's paired determinants, preserving the real part of the spatial one-particle matrix, which gives a \emph{real} singlet and suffices for the density and the real one-body forms used here. Monotone truncation, applied separately to the kinetic operator and to the shifted one-body Hamiltonian, gives the kinetic and the ground-state assertions, starting from any normalized ensemble. Spin is essential: $\FLL^0=\FL^0$ can fail for odd $N$ (Proposition~\ref{prop:pureatom} at $\lambda=0$), and Garrigue's computations for two spinless fermions in Lieb's example indicate that it fails without spin \cite[Section~5.4.3]{Garrigue}.

\begin{proof}
\idea Choose $N/2$ natural orbitals of $A$ at random with inclusion probabilities $n_i/2$, and superpose the corresponding doubly occupied determinants with amplitudes $\sqrt{p_I}$.

\emph{The real part.} Let $\Gamma$ be any normalized fermionic ensemble, with no assumption on its kinetic energy, $\gamma$ the spin trace of its one-particle density matrix, and $A=\frac12(\gamma+\overline\gamma)$, where the bar denotes conjugation by complex conjugation in position space. Each spin orbital has occupation at most one, so $0\leq\gamma\leq2$, and $A$ is a real trace-class operator with $0\leq A\leq2$ and $\Tr A=N$. If $B$ is a bounded self-adjoint operator on $L^2(M)$ commuting with complex conjugation (a \emph{real} operator), the expectation $\Tr(\gamma B)$ of $\sum_iB_i$ is real and $\Tr(\overline\gamma B)=\overline{\Tr(\gamma B)}$, so
\[
 \Tr\Big(\Gamma\sum_iB_i\Big)=\Tr(AB)\qquad\text{for every real bounded self-adjoint }B .
\]
Real multiplication operators show that $A$ determines the spin-summed density.

\emph{Systematic sampling.} Diagonalize $A$ in real orthonormal eigenvectors $\phi_i$ (natural orbitals) with eigenvalues $n_i\in(0,2]$, $\sum_in_i=N$. Partition $[0,N/2)$ into consecutive half-open intervals of lengths $n_i/2$. For $t$ uniform in $[0,1)$, mark the intervals containing one of the points $t,t+1,\ldots,t+N/2-1$. Each interval has length at most one and so contains at most one point; hence exactly $N/2$ intervals are marked, and interval $i$ is marked with probability $n_i/2$, the sum of the lengths of its intersections with the $[k,k+1)$. Let $p_I$ be the probability that the marked set is $I$; since the marked set changes only at countably many $t$, at most countably many $p_I$ are positive.

\emph{The pure state (Smith).} For a set $I$ of $N/2$ indices let $\Psi_I$ be the normalized determinant in which $\phi_i\otimes{\uparrow}$ and $\phi_i\otimes{\downarrow}$ are occupied for every $i\in I$, and put $\Psi=\sum_I\sqrt{p_I}\,\Psi_I$. The $\Psi_I$ are orthonormal, so $\|\Psi\|=1$. Each doubly occupied orbital transforms under $\mathrm{SU}(2)$ by the determinant of the spin rotation, so $\Psi$ is a singlet, and it is real. Two different $\Psi_I$ differ in at least two spin orbitals, so by the Slater--Condon rule the cross terms vanish, and for real bounded self-adjoint $B$,
\[
 \ip{\Psi}{\textstyle\sum_iB_i\Psi}
  =\sum_Ip_I\,2\sum_{j\in I}\ip{\phi_j}{B\phi_j}
  =\sum_jn_j\ip{\phi_j}{B\phi_j}=\Tr(AB),
\]
which passes from finite partial sums to $\Psi$ since $\|\sum_iB_i\|\leq N\|B\|$. In particular $\rho_\Psi=\rho_\Gamma$.

\emph{Unbounded operators.} Let $Q\geq0$ be self-adjoint on $L^2(M)$ and commute with complex conjugation. Applying the identity to $\min(Q,L)$ and letting $L\to\infty$, monotone convergence in the joint spectral representation shows that the form of $\sum_iQ_i$ takes the same value, possibly $+\infty$, at $\Psi$ and on $\Gamma$. We use this for two choices of $Q$ separately.

\emph{(a) Kinetic energy.} For $Q=-\frac12\Delta$, if $\Gamma$ has finite kinetic energy then $\Psi\in H^1$ with the same kinetic energy. Applied to a minimizer of $\FL^0(\rho)$ this gives $\FLL^0(\rho)\leq\FL^0(\rho)$, and the reverse inequality is trivial.

\emph{(b) Ground states.} Let $\Gamma$ be a ground ensemble of $H(v)$ at $\lambda=0$ for an admissible $v$; it need not a priori have finite kinetic energy, so (a) does not apply. Take $Q=h+C\geq0$, which is real since $v$ is real and form closure preserves reality. By Lemma~\ref{lem:forms}, $\sum_iQ_i=H(v)+NC$ at zero coupling, so its form value at $\Psi$ is $\inf\sigma(H(v))+NC$: $\Psi$ lies in the form domain and is a ground state.

\emph{The characterization.} If $\rho\in\mathcal D_N$ lies in $H^2_\loc$ and is everywhere positive, Theorem~\ref{thm:main} at $\lambda=0$ gives an admissible $v$ with a ground ensemble of density $\rho$, and (b) turns it into a real singlet ground state. Conversely, the density of a noninteracting ground state is in $H^2_\loc$ and positive by Lemma~\ref{lem:lowest}.
\end{proof}

\begin{corollary}[Simple Coulomb ground states]\label{cor:puresimple}
Suppose the spin-independent Coulomb Hamiltonian of Theorem~\ref{thm:molecule} at $\lambda=1$ has a simple ground eigenvalue. Its density is the density of a pure Kohn--Sham ground state for an admissible potential if and only if it is everywhere positive. In that case a real singlet suffices.
\end{corollary}

\begin{proof}
First, $N$ is even, by elementary spin symmetry: on $\C^2$ the flip $X$ of the basis vectors and $Z=\operatorname{diag}(1,-1)$ anticommute. Their $N$-fold tensor powers preserve the fermionic space and commute with the Hamiltonian, so they act on the ground line as nonzero scalars and commute there; since $X^{\otimes N}Z^{\otimes N}=(-1)^NZ^{\otimes N}X^{\otimes N}$, $(-1)^N=1$. Now apply Theorem~\ref{thm:molecule}, by which positivity is equivalent to a noninteracting ground-ensemble representation by an admissible potential, and Theorem~\ref{thm:evenpure}. Conversely, the density of a noninteracting ground state is positive by Lemma~\ref{lem:lowest}.
\end{proof}

\begin{remark}\label{c5:onlyeven}
Simplicity is used only to show that $N$ is even. Thus, \emph{for even $N$, every everywhere positive ground-ensemble density of the molecule at $\lambda=1$ is the density of a real singlet pure Kohn--Sham ground state}, even if the Kohn--Sham ground energy is degenerate. Simplicity at fixed spin projection gives no parity conclusion, because a spin flip exchanges opposite spin projections. Gonis \cite{Gonis19} argues that without degeneracy a single noninteracting Slater determinant suffices; Corollary~\ref{cor:puresimple} gives a pure state that may need several determinants, and the two notions differ (Proposition~\ref{prop:hydrogendet}).
\end{remark}

\begin{remark}[Degeneracy arguments and spin]\label{c5:liebremark}
Lieb's argument for the nonconvexity of the pure-state functional \cite[Theorem~3.4]{Lieb} uses a degenerate ground level, comparing the averaged density of the level with the densities of single ground vectors. At zero coupling, no argument of this kind can succeed for an even number of spin-$\frac12$ electrons: by Theorem~\ref{thm:evenpure}, every noninteracting ground-ensemble density is then the density of a ground vector, and $\FLL^0=\FL^0$ is convex. Degeneracy alone is therefore not enough; one needs an averaged density outside the set of densities of \emph{all} ground vectors. Penz and van Leeuwen point out this gap in Lieb's argument with an example on a complete graph \cite[Section~VI.D]{Graphs}. For odd $N$ such densities exist (Propositions~\ref{prop:pure} and~\ref{prop:pureatom}), and Proposition~\ref{prop:spin} makes the role of the spin multiplicity explicit.
\end{remark}

\subsection{The partly filled shell}

For odd $N$ the unpaired electron restricts the occupations through four real directions (two spin components, each with a real and an imaginary part), as in Proposition~\ref{prop:spin}. Let $v$ be admissible, let $\lambda=0$, and \emph{assume that $H(v)$ has a ground state} $\Psi$. We recall the aufbau structure of the ground space, with the short proof needed because $v$ is only admissible and the shell may be infinite dimensional. By the proof of Lemma~\ref{lem:lowest}, the one-particle density matrix $\gamma$ of $\Psi$ commutes with $h\otimes I_{\C^2}$, so $\overline{\operatorname{Ran}\gamma}$ is spanned by eigenvectors, and $\Psi$ lies in its $N$th exterior power (if $P$ projects onto $\ker\gamma$, then $\sum_i\|P_i\Psi\|^2=\Tr(P\gamma)=0$). Expanding $\Psi$ in determinants of these eigenvectors, each determinant with a nonzero coefficient is a ground state. Let $e_{\rm F}$ be the highest occupied one-particle energy of one of them, $\Pi_<$ the spectral projection of $h$ onto $(-\infty,e_{\rm F})$, and $\mathfrak S=\ker(h-e_{\rm F})$ the \emph{shell}, with projection $\Pi_{\mathfrak S}$; $\mathfrak S$ may be infinite dimensional when $e_{\rm F}$ is a spectral threshold. The determinant occupies all of $X=\operatorname{ran}\Pi_<\otimes\C^2$: its occupied space $O$ is spanned by eigenvectors, so if $X\not\subset O$ some unit $f\in X$ is orthogonal to $O$, and replacing an occupied spin orbital of energy $e_{\rm F}$ by $f$ lowers the energy. Hence $\operatorname{ran}\Pi_<$ is finite dimensional, and the other $k=N-2\dim\operatorname{ran}\Pi_<$ occupied spin orbitals lie in $\mathfrak S\otimes\C^2$. With $E$ the ground energy and $n_c$ the number operator of $c$, for $c$ in an orthonormal eigenbasis of $X$ with eigenvalues $\mu_c$,
\[
 H(v)-E=\sum_c(e_{\rm F}-\mu_c)(1-n_c)+\sum_{i=1}^N\big((h-e_{\rm F})_+\big)_i
\]
as quadratic forms, with both terms nonnegative. So a ground vector fills the \emph{core} $X$ and has no electron above $e_{\rm F}$, and the ground space is the filled core wedged with $\bigwedge^k(\mathfrak S\otimes\C^2)$.

For a ground ensemble, let $A$ be the real part of the spin-summed one-particle density matrix of its shell part, an operator on $\mathfrak S$. The operators $A$ realized by ground ensembles of density $\rho$ are exactly the real trace-class solutions of
\begin{equation}\label{eq:shelltest}
 0\leq A\leq2I_{\mathfrak S},\quad \Tr A=k,\qquad
 \int_Mf\rho=2\Tr(\Pi_<f\Pi_<)+\Tr_{\mathfrak S}(A\,\Pi_{\mathfrak S}f\Pi_{\mathfrak S})
 \quad(f\in L^\infty(M;\R)).
\end{equation}
Necessity follows by taking the partial trace. Conversely, given a solution, diagonalize $A$ over the reals and give each spin copy of the $i$th eigenvector occupation $n_i/2$; the systematic sampling of Theorem~\ref{thm:evenpure}, with total length $k$ and applied to these spin orbitals individually, gives a mixture of shell determinants, hence a ground ensemble of density $\rho$. This converse produces a mixture, not a vector, and we now ask which solutions come from a single ground vector.

\begin{proposition}[An odd number of electrons in the open shell]\label{prop:oddoccupations}
Suppose $k=2r+1$, let $A$ be a real trace-class operator on $\mathfrak S$ with $0\leq A\leq2$ and $\Tr A=k$, and list its eigenvalues $n_1\geq n_2\geq\cdots$, padding with zeros if necessary.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If
\begin{equation}\label{eq:fourodd}
 \sum_{i\in J}\min\{n_i,2-n_i\}\geq1
 \quad\text{for some set $J$ of at most four indices},
\end{equation}
then $A$ is the real part of the spin-summed one-particle density matrix of some normalized vector in $\bigwedge^k(\mathfrak S\otimes\C^2)$. If $A$ solves \eqref{eq:shelltest}, wedging this vector with the core gives a pure ground state of density $\rho$. Condition \eqref{eq:fourodd} holds in particular if at most four of the $n_i$ lie strictly between $0$ and $2$.
\item If $A$ is the real part of the spin-summed one-particle density matrix of a normalized vector in $\bigwedge^k(\mathfrak S\otimes\C^2)$, then
\begin{equation}\label{eq:tailodd}
 \sum_{i>r+4}n_i\leq2\sum_{i=1}^{r}(2-n_i).
\end{equation}
If $\mathfrak S$ is finite dimensional, the same inequality holds for the holes, that is, with the nonincreasing eigenvalues of $2I_{\mathfrak S}-A$ in place of the $n_i$ and with $k$ replaced by $2\dim\mathfrak S-k$.
\item For one electron ($k=1$), $A$ is realized by a vector as in \textup{(1)} if and only if $\operatorname{rank}A\leq4$. For one hole ($k=2\dim\mathfrak S-1$) the criterion is $\operatorname{rank}(2I_{\mathfrak S}-A)\leq4$.
\end{enumerate}
At the level of densities, $\rho$ is the density of a pure ground state if and only if some solution of \eqref{eq:shelltest} is realized by a vector; so in \textup{(3)} one solution passing the rank test suffices, and an obstruction requires every solution to fail it.
\end{proposition}

For $k\geq3$, \eqref{eq:fourodd} is sufficient and \eqref{eq:tailodd} is necessary; neither is claimed to be a characterization. Part~(3), the four-direction count for one electron or one hole, is elementary. The phases $1$ and $i$, which remove cross terms between two real states, are the device of Garrigue's proof that a ground space of dimension one or two contains a pure state of the ensemble density \cite[Theorem~2.2(iii)]{Garrigue}; here they are combined with the two spin directions. Pure-state constraints on occupation numbers are the generalized Pauli constraints of Altunbulak and Klyachko \cite{AltunbulakKlyachko}; for odd particle numbers compare Ruskai and Harriman \cite{RuskaiHarriman}. Our object, the real part of the spin-summed shell matrix, carries less information than the spin-orbital one-particle density matrix, and we have not compared our conditions with theirs.

\begin{proof}
\idea For sufficiency, put the unpaired electron in at most four real orbitals, distinguished by the four combinations of spin and phase $1,i$, which kill all cross terms, and pair the other electrons as in Theorem~\ref{thm:evenpure}. For necessity, apply the same count to the component in which the $r$ most occupied orbitals are full, and use Ky Fan's maximum principle.

\emph{Sufficiency.} Rounding each $n_i$ to the nearer of $0$ and $2$ changes their odd sum $k$ into an even number, hence by at least one; since the rounding error $\min\{n_i,2-n_i\}$ vanishes unless $n_i\in(0,2)$, the last assertion of (1) follows.

Assume \eqref{eq:fourodd} and choose $0\leq p_j\leq\min\{n_j,2-n_j\}$ for $j\in J$ with $\sum_jp_j=1$, $p_i=0$ for $i\notin J$, discarding from $J$ the indices with $p_j=0$. We place the unpaired electron in orbital $j$ with probability $p_j$ and pair the other electrons away from $j$. Each orbital $i$ is singly occupied, paired or empty, with desired probabilities
\[
 p_i,\qquad q_i=\tfrac12(n_i-p_i),\qquad 1-p_i-q_i\qquad(\text{all nonnegative}),
\]
and the first two columns sum to $1$ and $r$. We need a probability distribution over outcomes with \emph{exactly} one single and $r$ pairs having these marginals. For finitely many rows the row and column sums are integers, and by integrality of the transportation polytope (a Birkhoff--von Neumann type statement) the table is a convex combination of $0$--$1$ tables with the same sums. For infinitely many rows, keep a finite initial segment containing $J$ such that the tail sum $q=\sum_iq_i$ is at most one, replace the tail by the row $(0,q,1-q)$, and whenever this row is paired choose the tail orbital $i$ with probability $q_i/q$.

Let $\phi_i$ be real orthonormal eigenvectors of $A$, let $p_{j,I}$ be the probability of a single electron in $\phi_j$ and pairs in $I$, and assign to the indices $j\in J$ distinct labels $(\sigma_j,z_j)\in\{({\uparrow},1),({\uparrow},i),({\downarrow},1),({\downarrow},i)\}$. With $\Psi_I$ as in the proof of Theorem~\ref{thm:evenpure} ($\Psi_\varnothing$ the vacuum if $r=0$), let
\[
 \Phi=\sum_{j,I}z_j\sqrt{p_{j,I}}\,(\phi_j\otimes\sigma_j)\wedge\Psi_I ,
\]
a normalized combination of orthonormal determinants. For a real bounded self-adjoint $B$ on $\mathfrak S$ the expectation of $\sum_iB_i$ is real, and its cross terms vanish: for the same $j$ and different pair sets two spin orbitals differ; different spins $\sigma_j\neq\sigma_{j'}$ give different $S_z$; and for $j\neq j'$ with the same spin the matrix element between the two real determinants is real, while $\overline{z_j}z_{j'}=\pm i$, so the two conjugate cross terms cancel in pairs. The diagonal terms give $\sum_i(p_i+2q_i)\ip{\phi_i}{B\phi_i}=\Tr(AB)$. Wedging with the core gives a ground state of $H(v)$, of density $\rho$ if $A$ solves \eqref{eq:shelltest}.

\emph{Necessity.} Let $\Phi$ be as in (2), $\phi_i$ real orthonormal eigenvectors of $A$, and $d_{\rm h}=\sum_{i=1}^r(2-n_i)$, the expected number of holes in the $2r$ spin orbitals $\phi_i\otimes\sigma$, $i\leq r$. The component $\Phi_{\rm full}$ of $\Phi$ in which all of these are occupied has $\|\Phi_{\rm full}\|^2\geq1-d_{\rm h}$, and since $k=2r+1$ it is the wedge product of these spin orbitals with one spinor $\chi=\chi_\uparrow\otimes{\uparrow}+\chi_\downarrow\otimes{\downarrow}$ orthogonal to them. As in Lemma~\ref{lem:harmproducts}(b), the real and imaginary parts of $\chi_\uparrow,\chi_\downarrow$ span a real subspace $F\subset\mathfrak S$ of dimension at most four, orthogonal to the real $\phi_1,\ldots,\phi_r$. The spin-summed number operator of $F$ commutes with that of the first $2r$ spin orbitals, so its expectation $\Tr(A\Pi_F)$ in $\Phi$ is at least $\|\Phi_{\rm full}\|^2\geq1-d_{\rm h}$; by Ky Fan's maximum principle on the complement of $\phi_1,\ldots,\phi_r$ it is at most $\sum_{i=r+1}^{r+4}n_i$. Since $\sum_{i>r}n_i=1+d_{\rm h}$, we get $\sum_{i>r+4}n_i\leq2d_{\rm h}$, which is \eqref{eq:tailodd}.

\emph{Holes.} In finite dimension, the particle--hole (Hodge) duality $\star$, which maps each determinant of a real orthonormal spin-orbital basis $\phi_i\otimes\sigma$ to the complementary one with the sign of the permutation ordering the combined basis, is unitary from $\bigwedge^k$ onto $\bigwedge^{2\dim\mathfrak S-k}$ and independent of the real basis, since real orthogonal changes of the spatial basis act on spin orbitals with determinant one. In a basis containing a real unit $f\in\mathfrak S$ it replaces the spin-summed occupation of $f$ by two minus its value, so by real polarization the real occupation operator of $\star\Phi$ is $2I_{\mathfrak S}-A$, and \eqref{eq:tailodd} for $\star\Phi$ is the hole inequality.

\emph{One electron or hole.} For $k=1$, $r=0$ and \eqref{eq:tailodd} says $\operatorname{rank}A\leq4$. Conversely, if $\operatorname{rank}A\leq4$, the nonzero eigenvalues are at most one and sum to one, so \eqref{eq:fourodd} holds. The one-hole case follows by complementation.
\end{proof}

For instance, assume that the core density is radial and that $\mathfrak S$ consists of five real $d$ orbitals $R(s)Y_{2j}(\omega)$ with a common radial factor and let $k=1$. An isotropic density requires $A=\frac15I_5$ on their span (Lemma~\ref{lem:harmproducts}(a)), realized by the uniform mixture of the ten $d$ spin orbitals but, by (3), by no vector, since its rank is five. This is the degeneracy mechanism of Levy and Lieb \cite{Levy82,Lieb}, with the spin counted. The argument uses that the energy is one-body at zero coupling.

\subsection{A pure singlet density requiring several determinants}

Ullrich and Kohn \cite{UK} call a density pure-state representable if it is the density of a ground-state Slater determinant, a materially different convention from ours. Lieb \cite[Theorem~4.8]{Lieb} already gives a noninteracting ground-state density whose minimal kinetic energy over determinants exceeds that over all pure states.
Here we use the angular obstruction (Lemma~\ref{lem:harmproducts}) with unrestricted spin and a real singlet: two spinors give at most eight real directions, hence the nine-dimensional subshell $\ell=4$. The distributional uniqueness theorem (Theorem~\ref{thm:continuous}) then rules out a determinant even after changing the potential. Multi-determinant pure Kohn--Sham states in place of ensembles also occur in quantum chemistry, e.g.\ in the work of Schipper, Gritsenko and Baerends \cite{SGB99}.

For $-\frac12\Delta-Z/|x|$ the negative eigenvalues are $-Z^2/(2n^2)$, with spatial multiplicity $n^2$, and level $n$ is spanned by $R_{n\ell}(s)Y_{\ell j}(\omega)$, $0\leq\ell<n$, where $s=|x|$, $\omega=x/s$, the $Y_{\ell j}$ are real orthonormal spherical harmonics of degree $\ell$, and $s^{-\ell}R_{n\ell}(s)$ tends to a nonzero constant at the origin. Both examples below use the following test for $m\geq1$ spinors $u_1,\ldots,u_m$ from level $n$:
\begin{equation}\label{eq:hydrogenrank}
 \sum_{j=1}^m|u_j(x)|_{\C^2}^2=\frac{m}{4\pi}R_{n,n-1}(s)^2
 \quad\Longrightarrow\quad 2n-1\leq4m .
\end{equation}
Indeed, each spin component of each $u_j$ is $O(s^{n-1})$ at the origin, and so is its projection onto every spherical harmonic; for $\ell<n-1$ this projection is a multiple of $R_{n\ell}(s)$, of exact order $s^\ell$, so it vanishes. Hence all components lie in the subshell $\ell=n-1$, and the left side is $R_{n,n-1}(s)^2\,Y^\top MY$ for a real positive semidefinite $M$, with $Y=(Y_{n-1,j})_j$. By Lemma~\ref{lem:harmproducts}(a), $M=\frac{m}{2n-1}I_{2n-1}$, of rank $2n-1$, and by part~(b) each spinor contributes rank at most four. For $m=2$ the first excluded level is $n=5$, which explains the particle number below.

\begin{proposition}[A $62$-electron density requiring several determinants]\label{prop:hydrogendet}
Let $Z>0$, $N=62$, $\lambda=0$ and $M=\R^3$. There is a strictly positive radial density $\rho$ which is the density of a real singlet ground state of $H(-Z/|x|)$, such that for every potential $b$ in the class of Theorem~\ref{thm:continuous} no Slater determinant of density $\rho$ is a ground state of $H(b)$ at $\lambda=0$.
\end{proposition}

\begin{proof}
Fill the first four levels with $2(1+4+9+16)=60$ electrons, and at level $n=5$ take the superposition, with equal amplitudes $1/3$, of the nine determinants that add a pair in one of the real orbitals $R_{54}Y_{4j}$. This is a real singlet ground vector of $H(-Z/|x|)$, and as in the proof of Theorem~\ref{thm:evenpure} its real occupation operator on level five is $\frac29$ times the projection onto the $\ell=4$ subspace. By the addition theorem $\sum_jY_{4j}^2=9/(4\pi)$, its density is $\rho=\rho_{\rm core}+\frac1{2\pi}R_{54}^2$, with $\rho_{\rm core}$ the density of the filled levels; it is radial, continuous, strictly positive because $1s$ is filled, and $\sqrt\rho\in H^1$, so $\rho$ satisfies \eqref{eq:continuous}.

Let $b$ be in the class and suppose that a determinant $D$ of density $\rho$ is a ground state of $H(b)$ at $\lambda=0$. Then $\rho$ is a ground-ensemble density for $b$ and for $-Z/|x|$, and the uniqueness in Theorem~\ref{thm:continuous} gives $b=-Z/|x|+\mathrm{const}$. So $D$ is a ground state of $H(-Z/|x|)$ and, by the previous subsection, contains the filled core, whose spin orbitals then lie in the occupied space of $D$. An orthonormal basis of this space starting with the core leaves two spinors $u_1,u_2$ at level five with $|u_1|^2+|u_2|^2=\rho-\rho_{\rm core}=\frac{2}{4\pi}R_{54}^2$, and \eqref{eq:hydrogenrank} with $n=5$, $m=2$ would give $9\leq8$.
\end{proof}

\subsection{A 27-electron ion with no pure Kohn--Sham state}\label{sec:pureatom}

The first three hydrogenic levels hold $28$ electrons, so $27$ electrons leave one of the $18$ spin orbitals of the third level empty. We extend the large-$Z$ method of Friesecke and Goddard \cite{FGlarge,FG}, who treated the first two shells (lithium to neon), to the third shell: we restrict the repulsion to the degenerate one-hole space and show that it selects a $3d$ hole. Rotational averaging then requires five real directions where a single spinor has only four (the Levy--Lieb mechanism of Proposition~\ref{prop:oddoccupations}(3)), and compactness at the spectral gap makes the energy gap uniform over an interval of couplings. For numerical evidence of fractional occupations in open-shell atoms see Kraisler, Makov, Argaman and Kelson \cite{Kraisler09}. Like all our examples, this one uses a degenerate ground level; for a simple positive Coulomb ground state there is no obstruction (Corollary~\ref{cor:puresimple}).

\begin{proposition}[A $27$-electron ion with no pure Kohn--Sham state]\label{prop:pureatom}
There are $c,\delta>0$ and $Z_0\geq1/\delta$ with the following property. Let $N=27$, $M=\R^3$ and $Z\geq Z_0$. The Hamiltonian $H(-Z/|x|)$ at $\lambda=1$ has ground states. Let $\rho_Z$ be the rotational average of the density of any ground state or ground ensemble. Then for every $0\leq\lambda\leq\delta Z$,
\[
 \FLL^\lambda(\rho_Z)-\FL^\lambda(\rho_Z)\ \geq\ cZ^2 .
\]
Thus $\rho_Z$ is everywhere positive and has an ensemble inverse at every coupling, but it has no pure inverse for $\lambda\in[0,\delta Z]$, even in the distributional class of Theorem~\ref{thm:continuous}. The interval contains $0$ and $1$.
\end{proposition}

\begin{proof}
\emph{The one-hole space.} In the variables $Zx_i$, with energies divided by $Z^2$, the Hamiltonian at $\lambda=1$ is $H_Z=H_0+Z^{-1}W_1$ with
\[
 H_0=\sum_{i=1}^{27}\Big(-\frac12\Delta_i-\frac1{|x_i|}\Big),
 \qquad W_1=\sum_{i<j}\frac1{|x_i-x_j|} .
\]
Let $E_0=\inf\sigma(H_0)$. The one-particle energies $-1/(2n^2)$ have spin multiplicities $2n^2$, so the fermionic ground space of $H_0$ consists of a full $n=1,2$ core and $17$ electrons in the $18$ spin orbitals with $n=3$. The rest of the spectrum starts at $E_0+g_0$ with $g_0=\frac1{18}-\frac1{32}=\frac7{288}$, the cost of promoting a third-level electron to $n=4$ (exciting the core costs $\frac18-\frac1{18}=\frac5{72}$, ionization $\frac1{18}$). Let $\Pi_0$ be the ground projection of $H_0$. Every normalized ground vector of $H_0$ is a determinant with one missing orbital: contraction of a fixed unit volume element of the third level with a spin orbital $u$ is an antilinear isometry from this $18$-dimensional space onto its $17$th exterior power, and in an orthonormal basis starting with $u$ the image of $u$ is the complementary determinant up to a phase. Its density is the density $\rho_{\rm full}$ of the full $28$-electron determinant minus $|u|^2$.

\emph{Ordering the holes.} Let $D[u]$ be the repulsion removed from the full determinant by deleting $u$, so that $W_1$ equals $W_{\rm full}-D[u]$ at the corresponding ground vector. By antilinearity of the contraction, $D$ extends to a Hermitian form in $u$, invariant under $\mathrm{SO}(3)\times\mathrm{SU}(2)$ since the full determinant only changes by a phase. The $3s$, $3p$ and $3d$ subspaces, tensored with $\C^2$, are inequivalent irreducible representations of $\mathrm{SO}(3)\times\mathrm{SU}(2)$ (angular momenta $0,1,2$, spin $\frac12$), so by Schur's lemma
\[
 D[u]=\sum_{\ell=0}^2D_\ell\|u_\ell\|^2 ,
\]
with $u_\ell$ the component of $u$ in the subshell $\ell$. The lowest repulsion corresponds to the \emph{largest} $D_\ell$. The calculation in Section~\ref{subsec:holesplitting}, reproduced in \hyperref[sec:checks]{\texttt{arith15.py}}, gives
\[
 D_2-D_0=\frac{5840392358037}{16000000000000},
 \qquad
 D_2-D_1=\frac{2775734881249}{12000000000000}.
\]
Hence the minimum $\kappa_W>0$ of $W_1$ on unit vectors of $\ker(H_0-E_0)$ is attained exactly at the $3d$ holes (the configuration $3d^9$, whose only term is ${}^2D$).

\emph{Existence and the limiting density.} By the spectral theorem and $W_1\geq0$, $H_Z\geq E_0+g_0(1-\Pi_0)+Z^{-1}W_1$. Let $Z>\kappa_W/g_0$. A $3d$ hole has energy $E_0+\kappa_W/Z<E_0+g_0$, and $\Pi_0$ is injective on the spectral subspace of $H_Z$ below $E_0+g_0$, which therefore has dimension between one and $18$. Hence the ground energy of $H_Z$ is a discrete eigenvalue, and every normalized ground vector $\Psi_Z$ satisfies
\[
 g_0\|(1-\Pi_0)\Psi_Z\|^2+Z^{-1}W_1[\Psi_Z]\leq H_Z[\Psi_Z]-E_0\leq\kappa_W/Z .
\]
Along any sequence $Z\to\infty$, a subsequence of $\Psi_Z$ converges in norm to a unit ground vector $\Psi_\infty$ of $H_0$, by finite dimension of $\operatorname{ran}\Pi_0$; truncating $W_1$ gives $W_1[\Psi_\infty]\leq\kappa_W$, so $\Psi_\infty$ has a $3d$ hole. Densities converge in $L^1$, rotational averaging is an $L^1$ contraction, and every $3d$ hole has the same averaged density, since the average of $|u|^2$ for a unit $u$ in the $3d$ subshell is $R_{3d}^2/(4\pi)$. For the scaled averaged density $\widetilde\rho_Z(x)=Z^{-3}\rho_Z(x/Z)$ we conclude
\[
 \widetilde\rho_Z\ \longrightarrow\ \rho_\infty=\rho_{\rm full}-\frac{R_{3d}(|x|)^2}{4\pi}\quad\text{in }L^1\qquad(Z\to\infty),
\]
uniformly in the ground vector (a violating sequence would have a subsequence as above), and by convexity also for ground ensembles. No unit ground vector of $H_0$ has density $\rho_\infty$, since its single missing spinor would contradict \eqref{eq:hydrogenrank} with $n=3$, $m=1$.

\emph{A uniform gap at the prescribed density.} Consequently there are $\eta>0$ and $Z_1$ such that for $Z\geq Z_1$ every normalized pure state $\Phi$ of density $\widetilde\rho_Z$ satisfies $H_0[\Phi]\geq E_0+\eta$; otherwise states $\Phi_k$ of density $\widetilde\rho_{Z_k}$ with $H_0[\Phi_k]-E_0\to0$ would have $\|(1-\Pi_0)\Phi_k\|\to0$, and the compactness argument would produce a unit ground vector of $H_0$ of density $\rho_\infty$. Let
\[
 \delta=\frac{\eta}{2\kappa_W},\qquad c=\frac\eta2,\qquad Z_0=\max\Big\{Z_1,\ \frac1\delta,\ \frac{2\kappa_W}{g_0}\Big\},
\]
and $Z\geq Z_0$. As ensemble competitor take the scaled, rotationally averaged ground ensemble $\Gamma_Z$, of density $\widetilde\rho_Z$. Since $H_0-E_0\geq0$ and $W_1\geq0$,
\[
 \Tr\big((H_0-E_0+\lambda Z^{-1}W_1)\Gamma_Z\big)
 \leq\max\{1,\lambda\}\Tr\big((H_Z-E_0)\Gamma_Z\big)
 \leq\max\{1,\lambda\}\,\frac{\kappa_W}{Z}\leq\frac\eta2
\]
for $0\leq\lambda\leq\delta Z$, using $Z\geq1/\delta$ when $\lambda\leq1$, while every pure competitor costs at least $\eta$ above $E_0$. In the scaled variables the internal energy at coupling $\lambda$ is $Z^2(T+\lambda Z^{-1}W_1)$ and $H_0=T-\sum_i|x_i|^{-1}$; the nuclear attraction has the same finite expectation $-\int\widetilde\rho_Z/|x|$ for all states of density $\widetilde\rho_Z$, by Hardy's inequality. Subtracting it and restoring the factor $Z^2$ proves the bound with $c=\eta/2$, and $\delta Z\geq1$. Finally, Corollary~\ref{cor:atom} gives strict positivity of $\rho_Z$ and its ensemble inverses at every coupling, and the last assertion of Theorem~\ref{thm:continuous} excludes a pure inverse, since the two minima differ.
\end{proof}

\subsection{Direct and exchange integrals for the three holes}\label{subsec:holesplitting}

We compute the repulsion energies $D_0,D_1,D_2$ of Proposition~\ref{prop:pureatom}, in exact rational arithmetic for reproducibility. Write $a=(3,\ell)$ for the subshell of the deleted orbital and $b=(n,\ell')$ for any filled subshell before deletion. The $R_b$ are the normalized hydrogenic radial functions at unit charge, $R_b(s)=p_b(s)e^{-s/n}/\sqrt{\nu_b}$ with $p_b=1,\,2-s,\,s,\,27-18s+2s^2,\,6s-s^2,\,s^2$ for $1s,2s,2p,3s,3p,3d$ and $\nu_b=\int_0^\infty p_b^2e^{-2s/n}s^2\dd s$. With $s_<=\min(s,t)$ and $s_>=\max(s,t)$ let
\[
 F^0(a,b)=\iint
 R_a(s)^2R_b(t)^2\frac{s^2t^2}{s_>}\dd s\dd t ,\qquad
 G^k(a,b)=\iint
 (R_aR_b)(s)(R_aR_b)(t)\frac{s_<^k}{s_>^{k+1}}s^2t^2\dd s\dd t ,
\]
over $(0,\infty)^2$. Then
\begin{equation}\label{eq:purehole}
 D_\ell=\sum_b(2\ell'+1)
 \Big(2F^0(a,b)-\sum_k
       \Big(\frac12\int_{-1}^1P_\ell P_{\ell'}P_k\Big)G^k(a,b)\Big),
\end{equation}
where $k$ runs from $|\ell-\ell'|$ to $\ell+\ell'$ in steps of two and $P_j$ is the Legendre polynomial with $P_j(1)=1$.

Formula \eqref{eq:purehole} is the textbook average interaction of one electron with closed subshells (Slater's direct and exchange integrals): the removed repulsion is the sum of direct minus exchange terms over the pairs containing the deleted spin orbital, averaged over the $2\ell+1$ angular choices of the hole, and the Legendre expansion of the Coulomb kernel with coefficients $s_<^k/s_>^{k+1}$ produces the angular factor, the square of a Wigner $3j$ symbol (\href{https://dlmf.nist.gov/34.3.E21}{NIST DLMF, Eq.~34.3.21}),
$\frac12\int_{-1}^1P_\ell P_{\ell'}P_k=\big(\begin{smallmatrix}\ell&\ell'&k\\0&0&0\end{smallmatrix}\big)^2$. All integrals converge absolutely by Hardy's inequality.

The integrals are evaluated exactly by splitting at $s=t$ and integrating the resulting polynomial--exponential integrands in closed form (\hyperref[sec:checks]{\texttt{arith15.py}}). As a check, $F^0(1s,1s)=5/8$. Substitution in \eqref{eq:purehole} yields
\begin{gather*}
 D_0=\frac{5790155083387}{2880000000000}\simeq 2.01047,\\
 D_1=\frac{61752493363339}{28800000000000}\simeq 2.14418,\\
 D_2=\frac{342071285391683}{144000000000000}\simeq 2.37550,
\end{gather*}
and subtracting gives the two differences used in Proposition~\ref{prop:pureatom}.

\section{An interacting pure-state density with no pure Kohn--Sham state}
\label{sec:pureKS}

The density in Proposition~\ref{prop:pureatom} is already a mixture at
physical coupling. Here we start from a single interacting ground vector
and show that its density can cease to be a pure ground-state density
when the interaction is switched off. By Theorem~\ref{thm:distribution}
this is a statement about the \emph{kinetic gap}
$\mathcal G(\rho)=\FLL^0(\rho)-\FL^0(\rho)\geq0$ (the superscript is the
coupling): if $\mathcal G(\rho)>0$, no local scalar potential whose
fermionic test form is semibounded and closable, distributions
included, has a pure Kohn--Sham ground state of density $\rho$. By
Theorem~\ref{thm:stable}, $\mathcal G$ is continuous for
$\|\sqrt\rho-\sqrt\sigma\|_{H^1}$, which carries a gap over to nearby
examples.

We consider nine electrons, in Hartree atomic units, in the field of a
charge measure $\mu_{\rm ch}\geq0$,
\[
 H=\sum_{i=1}^9\Big(-\tfrac12\Delta_{x_i}+v(x_i)\Big)
   +\sum_{1\leq i<j\leq 9}\frac1{|x_i-x_j|},
 \qquad v=-|\cdot|^{-1}*\mu_{\rm ch},
\]
on antisymmetric spinors, without restriction on the spin sector.

\begin{theorem}[Change of coupling for a pure input]\label{thm:pureKS}
Let $A$ be the pure angular kinetic minimum defined before
\eqref{eq:angularconstant}, so that $\frac1{450}\leq A-9\leq\frac29$, and put
\[
 c=\frac{A-9}4\ \Big(\geq\frac{1}{1800}\Big),\qquad C=\frac13 .
\]
There is $t_0>0$ such that for every $t\geq t_0$ the following holds;
all choices below may depend on $t$, and in (ii) also on $k$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform shell.} If $\mu_{\rm ch}$ is the uniform surface
charge of total mass $100$ on the sphere of radius $t$, then $H$ has
an isolated ground energy of finite multiplicity, and the density
$\rho$ of every normalized ground vector satisfies
\begin{equation}\label{eq:physgap}
 c\,t^{-2}\leq\mathcal G(\rho)\leq C\,t^{-2}.
\end{equation}
\item \emph{Unit point charges.} There is $k_0(t)$ such that for every
integer $k\geq k_0(t)$ there are $24k^2$ distinct points on the sphere
of radius $t$ and an open neighborhood of this configuration in
$(\R^3)^{24k^2}$ such that, for unit point charges at any positions in
this neighborhood, the conclusions of (i) hold.
\item \emph{Regular charges.} There are strictly positive, radial,
real analytic charge densities, of total mass larger than and
arbitrarily close to $100$, for which the conclusions of (i) hold and,
in addition, the density of every normalized ground vector is strictly
positive and real analytic and has a real analytic Kohn--Sham
\emph{ensemble} potential, unique up to an additive constant. The same
holds, with smoothness in place of real analyticity, for a suitable
nonnegative smooth radial charge density of compact support, of total
mass larger than and arbitrarily close to $100$.
\item \emph{Asymptotics.} The choices in (ii) and (iii) can be made
such that in all three cases $t^2\,\mathcal G(\rho)\to A-9$ as
$t\to\infty$, uniformly over the normalized ground vectors (and, in
(ii), over the positions in the neighborhood).
\end{enumerate}
The exact value of $A$ and the thresholds $t_0$ and $k_0(t)$ are not
determined here.
\end{theorem}

All three systems are positive ions. Only in (iii) do we know that the
density is everywhere positive, so that the ensemble inverse of
Theorem~\ref{thm:main} exists; for the shell, Lemma~\ref{lem:spherenode}
gives positivity at every positive radius (its hypotheses are checked
as for (iii) at the end of the proof) but not at the center, and for
point nuclei positivity is open. Since nine is odd, the spin symmetries
in the proof of Corollary~\ref{cor:puresimple} rule out a simple ground
energy, so the conclusions are stated for every ground vector.

\paragraph{Relation to earlier work.}
That the density of an interacting state may need a Kohn--Sham ensemble
has been observed numerically and heuristically in quantum chemistry:
for $\mathrm{C}_2$, $\mathrm{CH}_2$ and $\mathrm{H}_2+\mathrm{H}_2$ by
Schipper, Gritsenko and Baerends \cite{SGB98,SGB99}, for the beryllium
series by Ullrich and Kohn \cite{UK02} and Morrison \cite{Morrison02},
within approximate functionals by Kraisler et al.\ \cite{Kraisler09},
and recently for the Hubbard triangle by Nevalaita, Penz, M\"akinen and
van Leeuwen \cite{NPMvL26}. Related failures were found earlier for
Hubbard-type clusters by Schindlmayr and Godby \cite{SchindlmayrGodby},
whose densities were not noninteracting $v$-representable in their
parametrization, and for two-electron triplets by Katriel, Roy and
Springborg \cite{KRS04}, where filling the Kohn--Sham orbitals from
below does not give the ground state. In these works ``pure'' means a
single determinant, real orbitals or a fixed spin sector, and the
electron numbers are mostly even; once all noninteracting ground
vectors are admitted, Theorem~\ref{thm:evenpure} gives, in the
continuum, a pure state for even $N$ whenever an ensemble exists (and
\cite{NPMvL26}, with three electrons on a lattice, note that complex
orbitals restore a pure Kohn--Sham state in their example). This is why
$N$ is odd here. Gonis \cite{Gonis19} argued that a nondegenerate
interacting ground-state density is the density of a single
determinant, an argument questioned in \cite{PTCRL};
Theorem~\ref{thm:pureKS} does not bear on this claim, since its ground
spaces are degenerate. Penz et al.\ \cite{PTCRL} describe the overlap
of interacting and noninteracting $v$-representability as poorly
understood. As far as we know,
Theorem~\ref{thm:pureKS} is the first rigorous example of an individual
interacting ground vector whose density is not the density of any
noninteracting ground vector, for any potential in the class above.

\paragraph{Strategy.}
In units of $t$ the Hamiltonian becomes $t^{-2}(T+t\mathcal W)$
(Section~\ref{c6:aux}), and as $t\to\infty$ the electrons concentrate
at nine-point Thomson minimizers on the unit sphere. The real spherical
harmonics of degrees $0,1,2$ span a space of dimension $9$, and their
evaluation determinant is nonzero at every minimizer
(Lemma~\ref{lem:puregeometry}); its smoothed sign makes antisymmetry
cost $o(1)$, while angular momentum costs order one, so the fermionic
ground states are rotation invariant (Lemma~\ref{lem:purerotor}). On
the layer scale $t^{-1/3}$ the one-electron radial probability
converges along subsequences to a density positive on the allowed
interval (Lemma~\ref{lem:pureradial}). Both constrained searches then
contain the same radial term $K_t$, and the remainders tend to the
ensemble and pure minima $9<A$ of an angular problem on $\mathbb S^2$
(Lemmas~\ref{c6:angulardefect} and~\ref{lem:purekinetic}).
Sections~\ref{sec:pureinteger}--\ref{sec:purecenter} transfer the gap to
unit point charges and to regular charges. The new ingredients are the
evaluation determinant, which does double duty (it makes antisymmetry
cheap, and through $9=\dim(s\oplus p\oplus d)$ it makes a uniform angular
density expensive for a pure state), and the common radial cost $K_t$.
The classical limit, the radial profile, the point-charge approximation
and the perturbation arguments are standard in kind and kept brief.

\subsection{An alternating sign without classifying the minimizers}
\label{sec:puregeometry}

The nine-point Thomson problem has been studied numerically since
Cohn \cite{HarveyCohn}. Computer-assisted proofs that the minimizer is
the tricapped trigonal prism (also called the triaugmented triangular
prism) have been reported recently, as Zenodo records and Lean projects
that we have not checked: in their paper on eleven points, Xie, Wu and
Xie \cite{XWX26} attribute optimality and uniqueness for nine points to
K.~Xie, and Graham's Hexagon preprint on ten points
\cite{GrahamThomson} builds on a Lean proof of nine-point optimality
directed by A.~Karthigeyan and also cites a Lean-verified proof by
J.~Huang. With the minimizer known up to symmetry, the next lemma could
be checked by evaluating the determinant there. We give a proof that uses none of
these results and no classification of the minimizers: we combine an
explicit upper bound on the minimal energy with a rank constraint, in
the linear programming framework of Delsarte, Goethals and Seidel
\cite{DGS} with Yudin's energy minorants by Hermite interpolation
\cite{Yudin}; see Cohn and Kumar \cite{CohnKumar} for this framework.
The rank constraint is the Welch bound, in the form of the
frame-potential inequality of Benedetto and Fickus
\cite{BenedettoFickus}.

\begin{lemma}[A determinant on the sphere]\label{lem:puregeometry}
Let $Y_1,\dots,Y_9$ be a real orthonormal basis, with respect to the
surface probability measure, of the spherical harmonics of degrees
$0,1,2$. Every tuple attaining
\begin{equation}\label{eq:purethomson}
 C_*=\min_{\omega_1,\ldots,\omega_9\in\mathbb S^2}
                   \sum_{i<j}|\omega_i-\omega_j|^{-1}
\end{equation}
satisfies $\det(Y_j(\omega_i))_{i,j=1}^9\neq0$.
\end{lemma}

\begin{proof}
\idea
A vanishing determinant forces large off-diagonal Gram entries, and a
polynomial minorant of the Coulomb kernel containing the squared Gram
kernel then gives a lower bound on $C_*$ above an explicit upper bound.

\emph{Upper bound.}
Take two equilateral triangles in the planes at heights $\pm1/\sqrt2$,
on the same three meridians, and a third equilateral triangle on the
equator, rotated by $60^\circ$ (a tricapped trigonal prism,
Figure~\ref{c6:fig:trial}). The inner
products $u=\omega_i\cdot\omega_j$ of the $36$ pairs take six values,
with the following multiplicities and upper bounds for
$|\omega_i-\omega_j|^{-1}=(2-2u)^{-1/2}$:
\[
\begin{array}{c|cccccc}
 u&1/4&0&-3/4&-1/2&1/(2\sqrt2)&-1/\sqrt2\\ \hline
 \text{number of pairs}&6&3&6&3&12&6\\
 10^5(2-2u)^{-1/2}<&81650&70711&53453&57736&87947&54120
\end{array}
\]
Each bound follows by squaring, using $\sqrt2>1.41421$ in the last two
columns, and summing gives $C_*<25.76043<25.761$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
 \draw[gray!45] (0,0) circle (1);
 \foreach \h/\lab in {0.7071/{$1/\sqrt2$},0/{$0$},-0.7071/{$-1/\sqrt2$}}
   \node[left,font=\footnotesize] at (-1.1,\h) {\lab};
 \foreach \h in {0.7071,-0.7071} {
   \draw[blue!45] (-0.7071,\h) -- (0.7071,\h);
   \foreach \a in {0,120,240} \fill[blue!60!black] ({0.7071*cos(\a+20)},\h) circle (1.4pt);}
 \draw[gray!70] (-1,0) -- (1,0);
 \foreach \a in {60,180,300} \fill (({cos(\a+20)},0) circle (1.4pt);
 \node[font=\footnotesize] at (0,1.3) {side view};
 \begin{scope}[xshift=3.2cm]
 \draw[gray!45] (0,0) circle (1);
 \draw[blue!60!black] (90:0.7071) -- (210:0.7071) -- (330:0.7071) -- cycle;
 \foreach \a in {90,210,330} \fill[blue!60!black] (\a:0.7071) circle (1.4pt);
 \draw (30:1) -- (150:1) -- (270:1) -- cycle;
 \foreach \a in {30,150,270} \fill (\a:1) circle (1.4pt);
 \node[font=\footnotesize] at (0,1.3) {view from the north pole};
 \end{scope}
\end{tikzpicture}
\caption{The trial configuration for the upper bound on $C_*$. The
upper and lower triangles (blue) project onto the same three points in
the right panel; the equatorial triangle (black) is rotated by
$60^\circ$.}\label{c6:fig:trial}
\end{figure}

\emph{The rank constraint.}
Let $P_\ell$ be the Legendre polynomial of degree $\ell$ with
$P_\ell(1)=1$, and put $G_9=1+3P_1+5P_2$. By the addition theorem the
Gram matrix of the nine rows $(Y_j(\omega_i))_{j}$ has entries
$G_9(\omega_i\cdot\omega_j)$; its diagonal entries equal $9$, so its
trace is $81$. If the determinant vanishes, the Gram matrix has at
most eight nonzero eigenvalues, and Cauchy--Schwarz applied to them
shows that the sum of the squares of all entries is at least $81^2/8$
(the Welch, or frame-potential, bound \cite{BenedettoFickus} with rank
eight in place of nine), that is,
\[
 \sum_{i\neq j}G_9(\omega_i\cdot\omega_j)^2
 \geq\frac{81^2}8-9\cdot9^2=\frac{729}8 .
\]
For each degree $\ell\geq1$ we also have
$\sum_{i\neq j}P_\ell(\omega_i\cdot\omega_j)\geq-9$, since by the
addition theorem the sum including the diagonal is a sum of squares.

\emph{A polynomial minorant.}
We need a minorant of the Coulomb kernel $f(u)=(2-2u)^{-1/2}$ on
$[-1,1)$ containing a positive multiple of $G_9^2$. Let $p$ be the
polynomial of degree at most four that interpolates $f$ at $-1$, and
$f$ and $f'$ at
\[
 u_-=-\tfrac{31}{50},\qquad u_+=\tfrac{7}{25}.
\]
(distances $9/5$ and $6/5$, near the two groups of trial inner
products). By the Hermite remainder formula, for $-1\leq u<1$,
\[
 f(u)-p(u)=\frac{f^{(5)}(\bar u)}{5!}\,(u+1)(u-u_-)^2(u-u_+)^2\geq0
\]
for some $\bar u$ between the extreme interpolation and evaluation
points, since all derivatives of $f$ are positive on $(-1,1)$.

Write $p=c_0+c_1P_1+c_2P_2+c_3P_3+c_4G_9^2$. With $D_0=98227302912$
the coefficients are
\[
 \begin{aligned}
 D_0(c_0,c_1,c_2)&=(79128515250,\,45452325069,\,20336210775),\\
 D_0(c_3,c_4)&=(6088954500,\,132245000).
 \end{aligned}
\]
They can be checked by substituting $p(-1)=1/2$,
$(p(u_-),p'(u_-))=(5/9,(5/9)^3)$ and $(p(u_+),p'(u_+))=(5/6,(5/6)^3)$,
where we used $f'=f^3$. All coefficients are positive.

\emph{Conclusion.}
At a minimizer, $2C_*=\sum_{i\neq j}f(\omega_i\cdot\omega_j)$, the sum
running over the $72$ ordered pairs. If the determinant vanished,
summing $f\geq p$ over these pairs and using the two bounds above with
$c_1,\dots,c_4>0$ would give
\[
 C_*\geq\tfrac12\Big(72c_0-9(c_1+c_2+c_3)+\tfrac{729}8c_4\Big)
       =\frac{771590689}{29942784}>25.768,
\]
contradicting the upper bound. The rational comparisons and the
interpolation coefficients are verified by the program
\texttt{arith16.py}, see \hyperref[sec:checks]{the section on exact
arithmetic}.
\end{proof}

\subsection{Two auxiliary problems and their classical limit}
\label{c6:aux}

Write physical positions as $tx_i$ and put $r_i=|x_i|$,
$X=(x_1,\ldots,x_9)\in\R^{27}$ and $T=-\tfrac12\sum_i\Delta_{x_i}$.
After this unitary change of variables, $t^2$ times the Hamiltonian has
a factor $t$ in front of each Coulomb term, the density becomes
$\rho_t(x)=t^3\rho(tx)$, and since the same dilation acts in both
kinetic searches,
\begin{equation}\label{eq:gscale}
               \mathcal G(\rho_t)=t^2\mathcal G(\rho).
\end{equation}
We use two auxiliary Hamiltonians $T+t\mathcal W$, with
\[
 \mathcal W(X)=\sum_{i<j}|x_i-x_j|^{-1}
      -Q\sum_{i=1}^9\frac1{\max(1,r_i)} :
\]
\begin{center}
\small
\begin{tabular}{@{}lclll@{}}
problem & $Q$ & domain for each electron & $J$ & used for\\ \hline
surface charge & $100$ & $\R^3$ & $\R$ & the shell and the regular charges\\
Dirichlet wall & $0$ & unit ball & $(-\infty,0)$ & unit point charges
\end{tabular}
\end{center}
In the surface charge problem the external potential is that of the
uniform charge $Q$ on the unit sphere, by Newton's theorem. In the ball
problem the Hamiltonian acts on $H^1_0$ of the product of balls, and
wave functions and densities are extended by zero when compared with
full-space ones; Section~\ref{sec:pureinteger} obtains the wall as a
limit of Coulomb fields. The interval $J$ is the limiting range of the
normal coordinate $s=(r-1)/\delta$, $\delta=t^{-1/3}$
(Section~\ref{sec:pureradial}).

\paragraph{Classical minimizers.}
The minimum of $\mathcal W$, over the closure of the domain in the ball
problem, is $\mathcal W_*=C_*-9Q$, attained exactly on the set
$\mathcal K$ of ordered minimizers of \eqref{eq:purethomson}, viewed as
points of $\R^{27}$ with all $r_i=1$. Indeed, in the shell problem
$Q/2>C_*$, so $\mathcal W>\mathcal W_*$ as soon as some $r_i\geq2$, and
the minimum is attained by lower semicontinuity. With all points but one
fixed at a minimizer, $\mathcal W$ is, inside the unit sphere (and in the
shell problem also outside), a harmonic function of the free point up to
a constant; it is nonconstant on every open set, being real analytic off
the other points (and the origin), where it diverges. So by the strong minimum principle the free
point lies on the sphere. By compactness, $\mathcal W-\mathcal W_*$ has a
positive lower bound outside every neighborhood of $\mathcal K$.

\paragraph{Spectral isolation and concentration.}
Let $E_t$ be the fermionic ground energy of $T+t\mathcal W$, and
$E_t^{\rm sc}$ the infimum of its form over normalized scalar
functions without symmetry constraint, with the same boundary
condition; by Hardy's inequality the forms are closed on $H^1$, or
$H^1_0$ in the ball. The standard semiclassical bounds
\begin{equation}\label{eq:pureclassical}
 t\mathcal W_*\leq E_t^{\rm sc}\leq E_t\leq t\mathcal W_*+O(t^{2/3})
\end{equation}
follow from $T\geq0$ and $\mathcal W\geq\mathcal W_*$, from applying the
scalar bound to each spin component, and from a trial state: bumps of
radius $t^{-1/3}$ about the points of a minimizer moved inward by
$2t^{-1/3}$, all spins up, antisymmetrized (the permuted products have
disjoint supports); its kinetic energy is $O(t^{2/3})$, and by local
Lipschitz continuity of $\mathcal W$ near $\mathcal K$ so is the change
of $t\mathcal W$.

\begin{lemma}[Finite rank below a threshold]\label{c6:compact}
Let $H$ be a self-adjoint operator on a closed subspace of
$L^2(\R^n;\C^d)$, whose form domain is contained in $H^1$, and assume
$H\geq c_1T+\Lambda-C_1\one_{\mathcal B}$ in the sense of forms for some
$c_1>0$, $C_1\geq0$, $\Lambda\in\R$ and a bounded set
$\mathcal B\subset\R^n$. Then the spectral projection of $H$ onto
$(-\infty,\Lambda')$ has finite rank for every $\Lambda'<\Lambda$.
\end{lemma}

\begin{proof}
This is the usual Rellich argument (compare Persson \cite{Persson}): an
orthonormal sequence in the range is bounded in $H^1$ and tends weakly
to zero, hence strongly in $L^2(\mathcal B)$, so the lower limit of its
energies is at least $\Lambda>\Lambda'$.
\end{proof}

In the shell problem $\mathcal W\geq-9Q$ everywhere and
$\mathcal W\geq-9Q+Q/2$ outside the product $\mathcal B$ of balls of
radius two, so Lemma~\ref{c6:compact} applies with
$\Lambda=t(-9Q+Q/2)$, $c_1=1$ and $C_1=tQ/2$, and $E_t<\Lambda$ for large $t$ by \eqref{eq:pureclassical};
in the ball the resolvent is compact. Hence, for large $t$, $E_t$ and $E_t^{\rm sc}$ are isolated
eigenvalues of finite multiplicity, and for every normalized scalar or
fermionic ground vector, \eqref{eq:pureclassical} and $T\geq0$ give
\begin{equation}\label{eq:thomsonconcentration}
 \langle \mathcal W-\mathcal W_*\rangle=O(t^{-1/3}),\qquad
 \Pr(X\notin\mathcal O)\leq C_{\mathcal O}t^{-1/3}
     \quad(\mathcal O\supset\mathcal K\text{ open}),
\end{equation}
where the probability refers to $|\Psi|^2$ and the second bound uses
the positive lower bound of $\mathcal W-\mathcal W_*$ off $\mathcal O$.

\subsection{The cost of antisymmetry and the cost of rotation}\label{sec:purerotor}

For electrons localized near a rigid configuration, the compatibility of
its symmetries with antisymmetry decides which angular momenta are
cheap, as in the physics of rotating Wigner molecules
\cite{YannoulasLandman}. Here Lemma~\ref{lem:puregeometry} provides an
alternating function that is nonzero on all minimizers, and zero angular
momentum results.

\begin{lemma}\label{lem:purerotor}
For all sufficiently large $t$, in either auxiliary problem, every
fermionic ground vector of $T+t\mathcal W$ is invariant under
simultaneous rotation of the nine positions, with the spin variables
left unchanged. In particular every such vector has a radial density.
\end{lemma}

\begin{proof}
\idea
A smoothed sign of the determinant of Lemma~\ref{lem:puregeometry}
gives $E_t-E_t^{\rm sc}=o(1)$, while angular momentum $M\neq0$ forces
$|M||\Psi|\leq|X|\,|\nabla\Psi-n\nabla|\Psi||$, whose square measures
the excess over $E_t^{\rm sc}$.

\emph{The cost of antisymmetry.}
Let $\Psi_t^{\rm sc}$ be a normalized, nonnegative, symmetric scalar
ground vector; it exists since the modulus of a scalar ground vector
is again one, and so is the sum over permutations of this modulus.

Extend each $Y_j$ of Lemma~\ref{lem:puregeometry} to a smooth compactly
supported function on $\R^3$ by multiplying $Y_j(x/|x|)$ by a radial
cutoff that vanishes near zero and equals one near the unit sphere. The
evaluation determinant $D(X)=\det(Y_j(x_i))_{i,j}$ is then smooth,
bounded with bounded derivatives, and alternating under permutations of
the positions. By Lemma~\ref{lem:puregeometry} and compactness of
$\mathcal K$, $d_{\mathcal K}=\min_{\mathcal K}|D|>0$. Let
$f_0:\R\to[-1,1]$ be smooth and odd with $f_0=1$ on
$[d_{\mathcal K}/2,\infty)$. Then $\Theta=f_0(D)$ is alternating,
has bounded gradient, and is locally constant with values $\pm1$ on
the open neighborhood $\{|D|>d_{\mathcal K}/2\}$ of $\mathcal K$.

The product of $\Theta\Psi_t^{\rm sc}$ with the all-spins-up state is
fermionic, and its squared norm tends to one by
\eqref{eq:thomsonconcentration}. Since $\Theta\Psi_t^{\rm sc}$ and
$\Theta^2\Psi_t^{\rm sc}$ lie in the form domain (also $H^1_0$ in the
ball), testing the equation of $\Psi_t^{\rm sc}$ with
$\Theta^2\Psi_t^{\rm sc}$ gives the IMS localization identity
\[
 (T+t\mathcal W-E_t^{\rm sc})[\Theta \Psi_t^{\rm sc}]
    =\frac12\int |\nabla\Theta|^2 (\Psi_t^{\rm sc})^2\dd X=o(1),
\]
where the right side tends to zero because $\nabla\Theta$ is bounded and
vanishes near $\mathcal K$. Hence
\begin{equation}\label{eq:purerotorcost}
 0\leq E_t-E_t^{\rm sc}=o(1).
\end{equation}

\emph{The cost of rotation.}
Suppose that for arbitrarily large $t$ some fermionic ground vector
$\Psi'$ is not invariant under the rotations $R_\vartheta$ about some
axis $e$, acting on all positions. Since
$\vartheta\mapsto\Psi'(R_\vartheta\,\cdot)$ is continuous into $L^2$
and not constant, some Fourier mode
\[
  \int_0^{2\pi} e^{-iM\vartheta}\Psi'(R_\vartheta X)\,\frac{\dd\vartheta}{2\pi},
  \qquad M\in\mathbb Z\setminus\{0\},
\]
is nonzero, and its normalization $\Psi$ is a ground vector with
$\Psi(R_\vartheta X)=e^{iM\vartheta}\Psi(X)$.

Let $F=|\Psi|$ be the length in spin space and $n=\Psi/F$ where $F>0$,
$n=0$ elsewhere. The scalar function $F$ is normalized, has the same
potential energy as $\Psi$ and lies in the form domain ($H^1_0$ in the
ball, by the norm inequality for the zero extension), so its energy is
at least $E_t^{\rm sc}$, and the exact remainder \eqref{eq:lengthcost}
gives
\begin{equation}\label{eq:purerotorgradient}
 \tfrac12\|\nabla\Psi-n\nabla F\|_2^2
  =\tfrac12\left(\|\nabla\Psi\|_2^2-\|\nabla F\|_2^2\right)
  \leq E_t-E_t^{\rm sc}.
\end{equation}
With $e\times X=(e\times x_1,\ldots,e\times x_9)$, so that
$|e\times X|\leq|X|$, differentiating the rotation identities of $\Psi$
and of $F=F\circ R_\vartheta$ at $\vartheta=0$ gives
\[
 (e\times X)\cdot\nabla\Psi=iM\Psi,\qquad (e\times X)\cdot\nabla F=0
\]
almost everywhere (pair with test functions and differentiate those).
Hence $iM\Psi=(e\times X)\cdot(\nabla\Psi-n\nabla F)$ and
$|M||\Psi|\leq|X|\,|\nabla\Psi-n\nabla F|$. Since $|M|\geq1$,
\eqref{eq:purerotorgradient} gives
\[
 \int_{|X|^2<18}|\Psi|^2
 \leq 18\|\nabla\Psi-n\nabla F\|_2^2
 \leq 36(E_t-E_t^{\rm sc}) .
\]
The right side tends to zero by \eqref{eq:purerotorcost}. The left side
tends to one by \eqref{eq:thomsonconcentration}, since $|X|^2=9$ on
$\mathcal K$; both bounds are uniform in the axis and in the ground
vector. This contradiction proves the lemma.
\end{proof}

\subsection{The profile across the sphere}\label{sec:pureradial}

Concentration of the radii at one would still allow the radial
probability to split into disjoint layers. We rule this out on the
scale $\delta=t^{-1/3}$ of the layer, where the problem is a sum of
one-dimensional problems with linear (Airy-type) potentials. The
argument is the usual harmonic approximation, with a kink in place of a
quadratic well; it needs neither a unique minimizing configuration nor
the spectrum of the tangential motion.

\paragraph{The tent potentials.}
For a configuration $\xi\in(\mathbb S^2)^9$ without collisions and
$i=1,\ldots,9$ put
\[
 \lambda_i(\xi)=\tfrac12\sum_{j\neq i}|\xi_i-\xi_j|^{-1},\qquad
 \tau_{i,\xi}(s)=\lambda_i(\xi)\,(-s)_++\big(Q-\lambda_i(\xi)\big)\,s_+,
 \qquad s\in J.
\]
At unit radii the derivative of $|r_i\xi_i-r_j\xi_j|^{-1}$ in $r_i$ is
$-1/(2|\xi_i-\xi_j|)$, and in the shell problem the external field adds
$Q$ on the outer side, so $\delta\,\tau_{i,\xi}(s)$ is the first-order
change of $\mathcal W$ when $r_i$ moves from $1$ to $1+\delta s$. All
distances are at most $2$, so $\lambda_i\geq2$, and on $\mathcal K$,
$\lambda_i\leq C_*/2<13$. Fix a compact collision-free neighborhood
$\mathcal K'$ of $\mathcal K$ on which $2\leq\lambda_i\leq14$. Since
only $s<0$ occurs in the ball, and $Q-\lambda_i\geq86$ in the shell
problem,
\[
 2|s|\leq\tau_{i,\xi}(s)\leq100|s|\qquad(s\in J,\ \xi\in\mathcal K').
\]
Let $\psi_{i,\xi}$ be the positive normalized ground state of
$-\tfrac12\partial_s^2+\tau_{i,\xi}$ in $L^2(J)$, with Dirichlet
condition at a finite endpoint, and $e_i(\xi)$ its energy. By the
linear growth these operators have compact resolvent, and their ground
states are simple and positive in the interior of $J$. The forms are
comparable, uniformly on $\mathcal K'$ and with factors tending to one,
to the limiting form, so min--max and compactness of $\mathcal K'$ give
continuity of the first two eigenvalues, a uniform gap $\gamma>0$
between them, and continuity of $\psi_{i,\xi}$ in $L^2$, hence uniformly
by $\|\phi\|_\infty^2\leq2\|\phi\|_2\|\phi'\|_2$. Put
\[
 e(\xi)=\sum_ie_i(\xi),\qquad
 e_*=\min_{\xi\in \mathcal K}e(\xi),\qquad
 m_\xi(s)=\tfrac19\sum_i\psi_{i,\xi}(s)^2 .
\]

\begin{lemma}[Radial limit]\label{lem:pureradial}
In either auxiliary problem, let $\Psi_t$ be a normalized fermionic
ground vector, with density $\rho_t$, radial for large $t$ by
Lemma~\ref{lem:purerotor}. Let
\[
 m_t(s)\dd s=\frac{4\pi}{9}\,r^2\rho_t(r)\dd r,\qquad r=1+\delta s,
\]
be the radial probability of one electron in the variable $s$, extended
by zero outside the range of $s$. Then, uniformly in the ground vector,
\begin{equation}\label{eq:pureairyenergy}
 E_t=t\mathcal W_*+t^{2/3}(e_*+o(1)),\qquad
 \frac{4\pi}{9}\int_0^\infty\rho_t(r)\dd r\longrightarrow1 .
\end{equation}
Along every sequence $t\to\infty$ there is a subsequence on which
$m_t$ converges in $L^1(\R)$ and uniformly to a probability density
$m$ that is strictly positive throughout $J$.
\end{lemma}

The second limit says $\int r^{-2}m_t(s)\dd s\to1$, $r=1+\delta s$.

\begin{proof}
\idea
With the angles frozen, the radial problem is to leading order a sum of
nine tent problems; matching bounds put the ground state asymptotically
in their ground space, so $m_t$ is, up to $o(1)$ in $L^1$, an average of
the positive profiles $m_\Omega$.

\emph{Polar coordinates.}
Write $x_i=r_i\omega_i$, $\Omega=(\omega_1,\ldots,\omega_9)$, and let
$\Psi^{\rm pol}=(\prod_ir_i)\Psi$, in $L^2$ for
$\prod_i\dd r_i\dd\omega_i$ with surface area measure $\dd\omega_i$. The
kinetic form becomes
$\tfrac12\sum_i\int(|\partial_{r_i}\Psi^{\rm pol}|^2+r_i^{-2}|\nabla_{\omega_i}\Psi^{\rm pol}|^2)$,
first for smooth functions supported away from all $r_i=0$, which are
dense in the form domain, and then by completion, with zero radial
traces at $r_i=0$ and, in the ball, at $r_i=1$.

\emph{Upper bound.}
Let $\xi\in\mathcal K$ attain $e_*$. Take the product of approximants of
the $\psi_{i,\xi}$ in $C_c^\infty(J)$, rescaled unitarily by
$r_i=1+\delta s_i$, with normalized angular bumps in disjoint caps of
radius $\delta^{3/4}$ about the $\xi_i$, put all spins up and
antisymmetrize. The angular kinetic energy is $O(\delta^{-3/2})$. Since
$\xi$ is a critical point of the repulsion at unit radii, one-sided
Taylor expansion gives
$\mathcal W-\mathcal W_*=\delta\sum_i\tau_{i,\xi}(s_i)
+O(\delta^{3/2}+\delta^{7/4}+\delta^2)$ on the support. As
$t\delta=\delta^{-2}$, letting $t\to\infty$ and then the approximants
converge gives $E_t\leq t\mathcal W_*+\delta^{-2}(e_*+o(1))$.

\emph{Lower bound at the actual angles.}
Drop the angular kinetic energy and treat the angles as parameters. For
$\Omega\in\mathcal K'$ let
$H_{\rm rad}(\Omega)=\sum_i(-\tfrac12\partial_{s_i}^2+\tau_{i,\Omega}(s_i))$
on $L^2(J^9)$, and let $P_\Omega$ be the projection onto the product of
the $\psi_{i,\Omega}$ (componentwise in spin). Then
$H_{\rm rad}(\Omega)\geq e(\Omega)+\gamma(1-P_\Omega)$.
By \eqref{eq:thomsonconcentration} choose $h_t\downarrow0$ with
$\delta/h_t\to0$ such that the event
$\Omega\in\mathcal N_t:=\{\operatorname{dist}(\Omega,\mathcal K)<h_t\}$,
$\max_i |r_i-1|<h_t$ has probability tending to one; then
$\mathcal N_t\subset\mathcal K'$ for large $t$. Let $\zeta_t$ be a smooth
cutoff in the radii, equal to one on $\{\max_i|r_i-1|<h_t\}$, zero
outside the doubled box, with $|\nabla_r\zeta_t|\leq C/h_t$. For
$\Omega\in\mathcal N_t$ and radii in the doubled box, $\mathcal
W\geq\mathcal W_*$ at unit radii, bounded second radial derivatives on
each side of the sphere and $\tau_{i,\Omega}(r-1)\geq2|r-1|$ give
\[
 \mathcal W-\mathcal W_*\geq(1-Ch_t)\sum_i \tau_{i,\Omega}(r_i-1).
\]
Set
$\widetilde\Psi_t(s,\Omega)=\delta^{9/2}\one_{\mathcal N_t}(\Omega)
(\zeta_t \Psi_t^{\rm pol})(1+\delta s,\Omega)$, so
$\|\widetilde\Psi_t\|_2\to1$. The upper bound gives
$\delta\|\nabla_r\Psi_t^{\rm pol}\|_2=O(1)$, and the cutoff costs
$O(\delta/h_t)=o(1)$ in the scaled norm. The shifted potential energy
can only decrease under restriction and cutoff, and for almost every
$\Omega$ the function $\widetilde\Psi_t(\cdot,\Omega)$ is in the radial
form domain. Since $t\delta^3=1$ and the $\tau_{i,\Omega}$ are
homogeneous,
\[
\begin{aligned}
 \delta^2(E_t-t\mathcal W_*)&\geq(1-Ch_t)
 \int_{\mathcal N_t} H_{\rm rad}(\Omega)[\widetilde\Psi_t(\cdot,\Omega)]\dd\Omega-o(1)\\
 &\geq(e_*-o(1))\|\widetilde\Psi_t\|_2^2+
 \gamma\int_{\mathcal N_t}\|(1-P_\Omega)\widetilde\Psi_t(\cdot,\Omega)\|^2\dd\Omega-o(1),
\end{aligned}
\]
where the bracket is the radial quadratic form, summed over spins, and
we used $e\geq e_*-o(1)$ on $\mathcal N_t$. With the upper bound, this
proves the energy asymptotics in \eqref{eq:pureairyenergy}, and the last
integral tends to zero.

\emph{The radial probability.}
The average of the nine one-coordinate radial marginals of
$|\Psi_t^{\rm pol}|^2$, in the variable $s$, is $m_t$. Restriction,
cutoff and $P_\Omega$ change it by $o(1)$ in $L^1$, by
$\||\phi_1|^2-|\phi_2|^2\|_1\leq(\|\phi_1\|_2+\|\phi_2\|_2)\|\phi_1-\phi_2\|_2$,
and the marginals of a multiple of $\prod_i\psi_{i,\Omega}$ average to
$m_\Omega$, so
\[
 \Big\|m_t-\int_{\mathcal N_t}\|P_\Omega \widetilde\Psi_t(\cdot,\Omega)\|^2\,
                   m_\Omega\dd\Omega\Big\|_{L^1(\R)}
         \longrightarrow0 ,
\]
with weights of total mass tending to one. Uniformly on $\mathcal K'$,
$\int_J |s|\,m_\Omega\dd s\leq C$ (from $\tau_{i,\Omega}(s)\geq|s|$),
and on each compact interval $L$ in the interior of $J$, $m_\Omega$ has
a common positive lower bound. So the $m_t$ are tight, and every $L^1$
limit has that lower bound on $L$. By Lemma~\ref{lem:length} in each
radial variable, $\int_\R |(\sqrt{m_t})'|^2\dd s\leq\frac{\delta^2}{9}
\sum_i\|\partial_{r_i}\Psi_t^{\rm pol}\|_2^2=O(1)$, so Rellich's theorem
and tightness give a subsequence along which $\sqrt{m_t}$ converges in
$L^2(\R)$ and uniformly; the limit of $m_t$ is continuous and strictly
positive on $J$.

\emph{Control near the origin.}
Let $\zeta_0$ be a radial cutoff equal to one on $\{r\leq1/2\}$ and zero
on $\{r\geq3/4\}$. Testing the ground state equation with the antisymmetric function $\frac19\sum_{j=1}^9\zeta_0(x_j)^2\Psi_t$ (a single labelled factor would break antisymmetry), and using that permutation symmetry makes the nine contributions equal, gives for each $i$ the localization identity
\[
 \tfrac12\sum_j\|\nabla_j(\zeta_0\Psi_t)\|_2^2+
 \int(t\mathcal W-E_t)|\zeta_0\Psi_t|^2
 =\tfrac12\int|\nabla_i\zeta_0|^2|\Psi_t|^2=o(1).
\]
The second term is nonnegative for large $t$, since
$\mathcal W-\mathcal W_*$ is bounded below by a positive constant on the
support of $\zeta_0$, so Hardy's inequality in $x_i$ gives
$\int_0^{1/2}\rho_t(r)\dd r=o(1)$. On $[1/2,\infty)$ the weight $r^{-2}$
is bounded and continuous at $r=1$, where the radial probability
concentrates. This proves the second limit in \eqref{eq:pureairyenergy}.
\end{proof}

\subsection{The strict kinetic gap}\label{sec:purekinetic}

The prescribed density fixes the leading radial cost for both
constrained searches, and the difference is identified by a problem on
the sphere.

\paragraph{The angular problem.}
Let $A$ be the infimum of $\frac12\sum_i\|\nabla_{\omega_i}\Phi\|_2^2$
over normalized antisymmetric spinors $\Phi$ on $(\mathbb S^2)^9$, with
surface area measure, whose spin-summed one-particle density is the
constant $9/(4\pi)$. Then
\begin{equation}\label{eq:angularconstant}
                         9+\tfrac{1}{450}\leq A\leq 9+\tfrac29 .
\end{equation}
The angular kinetic energies $\frac12\ell(\ell+1)$ of the $s,p,d$
orbitals are $0,1,3$, so the free fermionic ground energy is
$6\cdot1+3=9$, and every free ground vector is the filled $s,p$ core
wedged with a single $d$ spinor. The ensemble of the core with
occupation $1/10$ in each of the ten $d$ spin orbitals has uniform
density and energy $9$, which is therefore the ensemble minimum. A
single $d$ spinor has density $\mathbf Y^\top \mathsf Q\mathbf Y$, where
$\mathbf Y$ is a real orthonormal basis of the $d$ shell in $L^2(\nu)$
and $\mathsf Q$ is the \emph{real part} of its spin-summed coefficient
matrix (the imaginary part is antisymmetric and invisible in the
density); uniform density would need $\mathsf Q=I_5/5$, whereas
$\mathsf Q$ has rank at most four (Lemma~\ref{lem:harmproducts}). Compare Lieb's noninteracting example in which the minimum over
determinants exceeds the pure minimum \cite[Theorem~4.8]{Lieb}.
The following lemma quantifies it. The infimum $A$ is attained, by
compactness of $H^1\hookrightarrow L^2$ on $(\mathbb S^2)^9$ (the density
constraint passes to $L^2$ limits), but we shall not need this.

\begin{lemma}[The missing angular direction]\label{c6:angulardefect}
Let $\nu=\dd\omega/(4\pi)$ be the surface probability measure. For a
normalized antisymmetric $\Psi$ define its angular density $n_\Psi$
with respect to $\nu$, of mass $9$: $n_\Psi=4\pi\rho_\Psi$ on
$(\mathbb S^2)^9$, and $n_\Psi(\omega)=4\pi\int_0^\infty\rho_\Psi(r\omega)r^2\dd r$
on $(\R^3)^9$. Consider either
\begin{enumerate}[label=\textup{(\alph*)}]
\item the sphere: $H=\frac12\sum_i(-\Delta_{\omega_i})$ on antisymmetric
spinors on $(\mathbb S^2)^9$, with ground energy $E=9$ and gap $g_0=2$; or
\item the trap: $H=H_0$ in the proof of Proposition~\ref{prop:pure},
before dilation, with ground energy $E=E_0$ and gap $g_0>0$.
\end{enumerate}
Let $P$ be the ground projection of $H$. Every normalized
antisymmetric $\Psi$ with $n_\Psi\equiv9$ (in (b), for instance, every
$\Psi$ with radial density) satisfies
\[
 1-\|P\Psi\|^2\geq\frac1{900},\qquad
 \langle\Psi,H\Psi\rangle-E\geq\frac{g_0}{900}
\]
(the second for $\Psi$ in the form domain). In particular
$A-9\geq1/450$.
\end{lemma}

\begin{proof}
\idea
For a real $d$ harmonic $Y$ missing from the $d$ spinor of a ground
determinant $\Phi$, the bounded observable $B_Y=\sum_iY(\omega_i)^2$ has
expectation $9$ at uniform density and $9-\frac27$ in $\Phi$. In a
determinant only one-orbital replacements contribute to its variance,
which is therefore much smaller than the square of its range, so $\Psi$
cannot be close to $\Phi$.

\emph{Two moments.} A real harmonic of degree two is
$Z(\omega)=\omega\cdot \mathsf M\omega$ with $\mathsf M$ real, symmetric and traceless.
By $\mathrm O(3)$ invariance of $\nu$, $\int Z^2\dd\nu$ is a multiple of
$\Tr\mathsf M^2$, and $\int Z^4\dd\nu$ is an invariant polynomial of degree four
in $\mathsf M$, hence a combination of $(\Tr\mathsf M^2)^2$ and $\Tr\mathsf M^4$; by the
Cayley--Hamilton theorem, $\Tr\mathsf M^4=\frac12(\Tr\mathsf M^2)^2$ for traceless
$3\times3$ matrices. Hence $\int Z^4\dd\nu=\kappa(\int Z^2\dd\nu)^2$,
and $Z=P_2(\omega_3)=\frac12(3\omega_3^2-1)$, whose second and fourth
moments under $\frac12\dd z$ on $[-1,1]$ are $1/5$ and $3/35$, gives
$\kappa=15/7$. For $Y$ of norm one and $Z\perp Y$ in $L^2(\nu)$, the
coefficients of $s^2$ in this identity for $Y+sZ$ give
\begin{equation*}
 \int Y^2Z^2\dd\nu=\tfrac57\|Z\|_2^2 .
\end{equation*}
By the addition theorem $\sum_mY_m^2=5$ for an orthonormal basis of the
$d$ shell, so $Y^2\leq5$ for every real $Y$ of norm one.

\emph{The ground vectors.} In (a) a $p\to d$ excitation costs $3-1=2$,
and every other excitation costs at least as much, so $g_0=2$. In
both cases (for (b), by Step~2 of the proof of
Proposition~\ref{prop:pure}) every normalized ground vector is a single
determinant $\Phi=\mathrm{core}\wedge\chi$, with
$\chi=(4\pi)^{-1/2}(\phi_\uparrow,\phi_\downarrow)$ on the sphere and
$\chi=(4\pi)^{-1/2}u(|x|)(\phi_\uparrow,\phi_\downarrow)(x/|x|)$ in the
trap. Here $u$ is the radial factor of the $d$ orbitals, normalized by
$\int_0^\infty u^2r^2\dd r=1$, and $\phi_\uparrow,\phi_\downarrow$ are
complex $d$ harmonics, normalized jointly by
$\|\phi_\uparrow\|^2+\|\phi_\downarrow\|^2=1$ in $L^2(\nu)$.
By the addition theorem the filled core contributes the constant $8$ to
$n_\Phi$, so
\[
 n_\Phi=8+n_\chi,\qquad n_\chi=\sum_{k=1}^4Z_k^2,\qquad \int n_\chi\dd\nu=1,
\]
where $Z_1,\ldots,Z_4$ are the real and imaginary parts of
$\phi_\uparrow,\phi_\downarrow$. Choose a real $d$ harmonic $Y$ of norm
one orthogonal to $Z_1,\ldots,Z_4$, put $b=Y^2-1$ as a function of
$\omega=x/|x|$, and let $B_Y=\sum_iY(\omega_i)^2$ be the corresponding
one-body operator, so $0\leq B_Y\leq45$. Since $\langle\Psi',B_Y\Psi'\rangle=\int
Y^2n_{\Psi'}\dd\nu$ for every state, the moment identity gives
\begin{equation}\label{c6:separation}
 \langle\Psi,B_Y\Psi\rangle=9,\qquad \langle\Phi,B_Y\Phi\rangle=8+\tfrac57,
 \qquad \int Y^2n_\chi\dd\nu=\tfrac57 .
\end{equation}

\emph{The variance in a determinant.} Let $\phi_1,\ldots,\phi_9$ be the
occupied orthonormal spin orbitals of $\Phi$ and $\Pi$ their span. By the
Leibniz rule, $(B_Y-9)\Phi$ is the sum over $j$ of the determinants in
which $\phi_j$ is replaced by $b\phi_j$. Split
$b\phi_j=\Pi b\phi_j+(1-\Pi)b\phi_j$: an occupied component $\phi_k$,
$k\neq j$, gives zero by antisymmetry, and $\phi_j$ itself reproduces
$\Phi$ with the factor $\langle\phi_j,b\phi_j\rangle$; these factors add
up to $\langle\Phi,(B_Y-9)\Phi\rangle$. For $j\neq k$, the determinants in
which $\phi_j$, respectively $\phi_k$, is replaced by a vector
orthogonal to $\Pi$ are orthogonal, since the overlap matrix has a zero
row, and such a replacement has norm $\|(1-\Pi)b\phi_j\|$. Hence
\[
 \big\|(B_Y-\langle\Phi,B_Y\Phi\rangle)\Phi\big\|^2
 =\sum_j\|(1-\Pi)b\phi_j\|^2\leq\int b^2n_\Phi\dd\nu
 =8\int(Y^2-1)^2\dd\nu+\int(Y^2-1)^2n_\chi\dd\nu .
\]
The first term is $8(\frac{15}7-1)=\frac{64}7$. In the second, $Y^4\leq
5Y^2$ and \eqref{c6:separation} give at most $5\cdot\frac57-2\cdot\frac57+1
=\frac{22}7$. So the variance of $B_Y$ in $\Phi$ is at most $\frac{86}7$.

\emph{Conclusion.} If $P\Psi=0$ there is nothing to prove. Otherwise let
$\Phi=P\Psi/\|P\Psi\|$, a ground vector, hence a determinant as above,
and write
\[
 \Psi=\sqrt{1-a^2}\,\Phi+a\,\Phi',\qquad \Phi'\perp\Phi,\quad
 \|\Phi'\|=1,\quad a^2=1-\|P\Psi\|^2 .
\]
Put $B_0=B_Y-\frac{61}7$, so $\langle\Phi,B_0\Phi\rangle=0$ and
$-\frac{61}7\leq B_0\leq45-\frac{61}7=\frac{254}7$. By
\eqref{c6:separation},
\[
 \tfrac27=\langle\Psi,B_0\Psi\rangle
 =2\sqrt{1-a^2}\,a\,\mathrm{Re}\,\langle\Phi',B_0\Phi\rangle+a^2\langle\Phi',B_0\Phi'\rangle
 \leq2\sqrt{\tfrac{86}7}\,a+\tfrac{254}7\,a^2 ,
\]
where $|\langle\Phi',B_0\Phi\rangle|\leq\|(1-|\Phi\rangle\langle\Phi|)B_0\Phi\|$
is at most the square root of the variance. The right side increases
with $a$, and at $a=\frac1{30}$ it is smaller than $\frac27$: indeed
$0<\frac{86}{7\cdot225}<(\frac27-\frac{254}{6300})^2$, with
$\frac27-\frac{254}{6300}>0$. Hence
$a^2>\frac1{900}$. The energy bound follows from
$H-E\geq g_0(1-P)$, and the bound on $A$ from (a), since every competitor
for $A$ has $n_\Psi\equiv9$.
\end{proof}

The lower bound $1/450$ is far from the upper bound $2/9$ below; we have
not tried to compute $A$.

\paragraph{A trial vector with two determinants.}
The missing fifth direction is supplied by exciting one $p$ electron in
a small part of the state. Let $p_1,p_2,p_3$ and $d_1,\ldots,d_5$ be real
orthonormal bases of the $p$ and $d$ shells, and choose the normalized
spinors
\[
 \phi_p=\tfrac1{\sqrt3}(p_1+ip_2,\,p_3),\qquad
 \phi_d=\tfrac12(d_1+id_2,\,d_3+id_4).
\]
By the addition theorem $|\phi_p|^2$ is constant, while
$|\phi_d|^2=\tfrac14\sum_{j=1}^4d_j^2$. Let $\Phi_0$ be the
determinant of the filled core and $\phi_d$, written in an occupied
basis of the $p$ shell that contains $\phi_p$. Let $\Phi_1$ be obtained
from $\Phi_0$ by replacing $\phi_p$ and $\phi_d$ by $d_5$ with spin up
and $d_5$ with spin down. The two determinants differ by two orthogonal
replacements, so they are orthogonal and all one-body cross terms
between them vanish. In the unit vector $\Phi=\sqrt{8/9}\,\Phi_0+\tfrac13\Phi_1$ the core
contributes a constant density minus $|\phi_p|^2/9$, which is constant,
and the $d$ contribution
$\tfrac89|\phi_d|^2+\tfrac29 d_5^2=\tfrac29\sum_{j=1}^5 d_j^2$ is also
constant. The determinants have energies $9$ and $11$ (one $p$ electron
fewer, one $d$ electron more), so $\Phi$ has energy $(8\cdot9+11)/9=9+2/9$. With Lemma~\ref{c6:angulardefect} this
proves \eqref{eq:angularconstant}.

\begin{lemma}[Limit of the kinetic gap]\label{lem:purekinetic}
In either auxiliary problem, uniformly over the densities $\rho_t$ of
normalized fermionic ground vectors,
\[
                 \mathcal G(\rho_t)\longrightarrow A-9\qquad(t\to\infty).
\]
Both constrained searches are over all of $\R^3$; in the ball problem
the density is extended by zero.
\end{lemma}

\begin{proof}
\idea
By \eqref{eq:lengthcost} both searches contain the same radial term
$K_t$, fixed by the density; the excess radial energy, which may depend
on the competitor, forces it into a common radial mode, and the angular
problem leaves the minima $K_t+9+o(1)$ and $K_t+A+o(1)$.

\emph{The cost fixed by the density.}
With $m_t$ as in Lemma~\ref{lem:pureradial}, put $w_t=\sqrt{m_t}$ and
$R_t(r)=\delta^{-1/2}w_t((r-1)/\delta)$, so that every one-coordinate
radial distribution of a competitor of density $\rho_t$ is
$R_t(r)^2\dd r$, and let
\[
 K_t=\frac9{2\delta^2}\int_\R|w_t'(s)|^2\dd s,\qquad
 I_t=\int_0^\infty \frac{R_t(r)^2}{r^2}\dd r\longrightarrow1 ,
\]
the limit being \eqref{eq:pureairyenergy}. Lift a competitor of the
pure angular problem of energy at most $A+\eps$, or the uniform
ensemble of energy $9$, to three dimensions by multiplying each vector
by $\prod_iR_t(r_i)/r_i$. This preserves norm and antisymmetry, the
lift has density exactly $\rho_t$ by uniformity of the angular density,
and the polar form of the kinetic energy (proof of
Lemma~\ref{lem:pureradial}) gives, as $\eps\to0$,
\begin{equation}\label{eq:pureangularbound}
 \FL^0(\rho_t)\leq K_t+9 I_t,\qquad
 \FLL^0(\rho_t)\leq K_t+A I_t .
\end{equation}
(The polar formula applies to the lift after a radial cutoff to
$\{r_0\leq r_i\leq1/r_0\}$, with error controlled by
$\int_{(0,2r_0)\cup(1/(2r_0),\infty)}(|R_t'|^2+r^{-2}R_t^2+R_t^2)\to0$,
and separate smoothing of the radial and angular factors.)

\emph{Projection onto a common radial mode.}
Take any sequence $t\to\infty$ and a pure or ensemble competitor
$\Phi_t$ of density $\rho_t$ whose kinetic energy is within $o(1)$ of
the respective minimum; for an ensemble we take a decomposition
$\Gamma_t=\sum_k|\Phi_{t,k}\rangle\langle\Phi_{t,k}|$ and collect the
family $(\Phi_{t,k})_k$ into one vector with an extra index. Pass to a
subsequence as in Lemma~\ref{lem:pureradial} and put
$\widetilde\Phi_t(s,\Omega)=\delta^{9/2}(\prod_i r_i)\,
\Phi_t(r_1\omega_1,\ldots,r_9\omega_9)$, $r_i=1+\delta s_i$, extended by
zero outside the allowed radial range (in the ball problem a competitor
vanishes when a position lies outside the ball, since its density
does). For fixed $s_i$, the norm of
$\widetilde\Phi_t$ in the other eight radial variables, all angles,
spins and ensemble indices is $w_t(s_i)$. Hence \eqref{eq:lengthcost}
identifies the kinetic energy in excess of the common term $K_t$ as
\[
 \frac1{2\delta^2}\sum_i\left\|\partial_{s_i}\widetilde\Phi_t-
                \frac{w_t'(s_i)}{w_t(s_i)}\widetilde\Phi_t\right\|_2^2
       +\frac12\sum_i\int r_i^{-2}|\nabla_{\omega_i} \widetilde\Phi_t|^2 ,
\]
with zero quotients where $w_t=0$. By \eqref{eq:pureangularbound} both
terms are bounded.

On a compact interval $L$ of positive length in the interior of $J$,
$w_t$ converges uniformly to a strictly positive function, so
$w_t^{\otimes9}(s)=\prod_iw_t(s_i)$ is bounded above and away from zero
on $L^9$ for large $t$. Absolute continuity on almost every radial line
gives
\[
 \partial_{s_i}\big(\widetilde\Phi_t/w_t^{\otimes9}\big)
 =\frac1{w_t^{\otimes9}}\left(\partial_{s_i}\widetilde\Phi_t-
                  \frac{w_t'(s_i)}{w_t(s_i)}\widetilde\Phi_t\right)
 =O_L(\delta)\quad\text{in }L^2(L^9\times(\mathbb S^2)^9).
\]
Poincar\'e's inequality on $L^9$, applied componentwise, bounds the
distance of $\widetilde\Phi_t/w_t^{\otimes9}$ from its radial average by
$O_L(\delta)$. After multiplication by $w_t^{\otimes9}$, the distance of
$\widetilde\Phi_t$ on $L^9$ from the space of products of
$w_t^{\otimes9}$ with angular vectors is $O_L(\delta)$.

Exhaust $J$ by compact intervals $L_t$, increasing so slowly that this
distance is still $o(1)$ and $r_i\to1$ uniformly on $L_t^9$. The squared norm outside $L_t^9$ is at
most $9\int_{J\setminus L_t}m_t=o(1)$, by $L^1$ convergence. Let
$\pi_t$ be $\one_{L_t^9}w_t^{\otimes9}$ normalized in $L^2(J^9)$, and let
$\Phi_t^{\rm ang}(\Omega)$ be the partial inner product of
$\widetilde\Phi_t$ with $\pi_t$ in the radial variables. Then
$\|\widetilde\Phi_t-\pi_t\Phi_t^{\rm ang}\|_2=o(1)$ and
$\|\Phi_t^{\rm ang}\|_2\to1$, each ensemble component of
$\Phi_t^{\rm ang}$ is antisymmetric since $\pi_t$ is symmetric, and,
since the radial projection commutes with angular derivatives and
$r_i\to1$ on the box, the angular term above is at least
$(1-o(1))\frac12\sum_i\|\nabla_{\omega_i}\Phi_t^{\rm ang}\|_2^2$. For
an ensemble this is at least $(9-o(1))\|\Phi_t^{\rm ang}\|_2^2$,
by the free fermionic ground energy on $(\mathbb S^2)^9$. For a pure
competitor, a further subsequence of $\Phi_t^{\rm ang}$ converges
strongly in $L^2$, by compactness of the embedding, to a normalized
limit of uniform density (the angular density of $\widetilde\Phi_t$ is
uniform, as $\rho_t$ is radial, and the projection error tends to zero),
and weak lower semicontinuity gives the lower bound $A$. With
\eqref{eq:pureangularbound}, the minima are $K_t+9+o(1)$ and
$K_t+A+o(1)$. The argument applies to every sequence of ground vectors,
so the convergence is uniform.
\end{proof}

Since $0<A-9\leq2/9<1/4$, Lemma~\ref{lem:purekinetic} gives, for
$c_0=(A-9)/2$ and $t_0$ large enough,
\begin{equation}\label{eq:auxgap}
           c_0\leq \mathcal G(\rho_t)\leq\tfrac14\qquad(t\geq t_0)
\end{equation}
for the density of every normalized ground vector, in either auxiliary
problem. Scaling back by \eqref{eq:gscale} proves (i) of
Theorem~\ref{thm:pureKS}, with $c_0\geq c$.

\subsection{Realizing the ball with nuclei of charge one}\label{sec:pureinteger}

A uniform charge $N_{\rm nuc}$ on the unit sphere produces a flat well
inside and a barrier growing with $N_{\rm nuc}$ outside. Replacing it by
unit nuclei makes an unbounded pointwise error, but the Coulomb kernel
is the divergence of a \emph{bounded} field, $1/|z|=\Div(z/(2|z|))$; a
quadrature rule for that field and one integration by parts give an
error tending to zero in form norm. This is the usual way of proving
form-boundedness of Coulomb terms, applied to a difference.

\begin{lemma}[Point charges and the Dirichlet limit]\label{lem:pureinteger}
For each positive integer $k$ there are $N_{\rm nuc}=24k^2$ distinct
points $y_1,\ldots,y_{N_{\rm nuc}}$ of $\mathbb S^2$ with the following
property. For every fixed $t>0$ consider the fermionic Hamiltonian on
the full space
\begin{equation}\label{eq:pureinteger}
 T+t\sum_{i<j}|x_i-x_j|^{-1}
 +t\sum_{i=1}^9\Big(N_{\rm nuc}-\sum_{j=1}^{N_{\rm nuc}}|x_i-y_j|^{-1}\Big).
\end{equation}
For all sufficiently large $k$ its ground energy is an isolated
eigenvalue of finite multiplicity, and these energies converge, as
$k\to\infty$, to the fermionic Dirichlet ground energy of
$T+t\sum_{i<j}|x_i-x_j|^{-1}$ in the product of unit balls. For any
sequence of normalized ground vectors as $k\to\infty$ there is a
subsequence converging strongly in $H^1$ to the zero extension of a
normalized Dirichlet ground vector. All conclusions continue to hold
if each $y_j$ is displaced by at most $k^{-3}$, in any direction.
\end{lemma}

\begin{proof}
\emph{Equal weights.}
Each of the six faces of a cube centered at the origin, radially
projected onto $\mathbb S^2$, has a smooth parametrization $\Xi$ by
$[0,1]^2$ with constant surface Jacobian $4\pi/6$ and Lipschitz
inverse: compose the projection with the inverse of the triangular map
$(u,v)\mapsto(\int_0^u\bar\kappa/\int_0^1\bar\kappa,\,
\int_0^v\kappa(u,\cdot)/\bar\kappa(u))$, where $\kappa>0$ is the
Jacobian of the projection and $\bar\kappa(u)=\int_0^1\kappa(u,w)\dd w$.
Divide the square into $k^2$ cells of side $1/k$, and in each take the
images under $\Xi$ of the four tensor-product two-point Gauss nodes, the
center plus $(\pm 1/(2\sqrt3k),\pm 1/(2\sqrt3k))$; their average
reproduces the cell average of every polynomial of degree at most
three. The $24k^2$ points are distinct, the cells have diameter at most
$C_0/k$ and area $4\pi/(6k^2)$, and a ball of radius $R\geq1/k$ meets at
most $C(Rk)^2$ cells.

\emph{Quadrature of a bounded field.}
With $\sigma$ the surface probability measure, Newton's theorem gives
\begin{equation}\label{eq:purequadrature}
 \frac{N_{\rm nuc}}{\max(1,|x|)}-\sum_j\frac1{|x-y_j|}=\Div\mathbf E_k(x),
 \qquad
 \mathbf E_k(x)=N_{\rm nuc}\int \frac{x-y}{2|x-y|}\dd\sigma(y)-\sum_j \frac{x-y_j}{2|x-y_j|}.
\end{equation}
Each cell has mass four under $N_{\rm nuc}\sigma$, so its contribution
to $\mathbf E_k$ is at most four, and at most $Ck^{-4}\sum_{j=1}^4d^{-j}$
if the cell has distance $d>0$ from $x$: the surface average over a
cell equals the parameter average, the Gauss rule integrates the Taylor
polynomial of degree three exactly, and the derivatives of the kernel,
homogeneous of degree zero, are bounded by $C_j|z|^{-j}$. (A rule exact
only on affine functions would give $O(k^{-2})$ per cell, hence $O(1)$
in total.) For $|x|\leq2$, the boundedly many cells within distance
$1/k$ contribute $O(1)$, and those at distance between $R$ and $2R$,
$1/k\leq R\leq3$, at most $Ck^{-2}R^{-2}$, which sums over dyadic $R$ to
a bounded total. Thus $\mathbf E_k$ is uniformly bounded and tends to
zero off the sphere, and it is $O(k^{-2})$ for $|x|>2$, so
\[
 \|\mathbf E_k\|_*:=\|\mathbf E_k\|_{L^3(|x|\leq2)}+\|\mathbf E_k\|_{L^\infty(|x|>2)}
       \longrightarrow0 .
\]

\emph{One integration by parts.}
For a separable Hilbert space $\mathfrak h$ (below, $L^2$ of the other
eight positions and the spins) and $\Psi\in H^1(\R^3;\mathfrak h)$,
H\"older's and Sobolev's inequalities for $\|\Psi\|$ give
\begin{equation}\label{eq:pureabsorb}
 \left|\int (\Div\mathbf E_k)\|\Psi\|^2\right|
 =\left|\int \mathbf E_k\cdot\nabla\|\Psi\|^2\right|
 \leq C \|\mathbf E_k\|_* \|\Psi\|_{H^1}^2 ;
\end{equation}
the identity holds for smooth $\Psi$ and extends by approximation, the
Coulomb integrals converging by Hardy's inequality. By
$\big||x-y|^{-1}-|x-y'|^{-1}\big|\leq|y-y'|/(|x-y||x-y'|)$,
Cauchy--Schwarz and Hardy's inequality, moving the $24k^2$ nuclei by at
most $k^{-3}$ changes the left side of \eqref{eq:purequadrature}, in
expectation, by at most $96k^{-1}\|\nabla\Psi\|_2^2$.

\emph{Spectral compactness.}
Let $\theta(r)=1-1/\max(1,r)$. By \eqref{eq:purequadrature}, the
one-body potential in \eqref{eq:pureinteger}, without the factor $t$,
is $N_{\rm nuc}\theta(|x|)+\Div\mathbf E_k$ up to the displacement
error. For fixed $t$ and large $k$, \eqref{eq:pureabsorb} and
positivity of the repulsion bound the form from below by
$\tfrac12 T+tN_{\rm nuc}\sum_i\theta(|x_i|)-C_t$, with $C_t$ independent
of $k$. The zero extension of a Dirichlet minimizer, on whose support
$\theta=0$, shows that the upper limit of the ground energies is at
most the Dirichlet ground energy. Since $\sum_i\theta(|x_i|)\geq1/2$
outside the product of balls of radius two, Lemma~\ref{c6:compact} with
$\Lambda=tN_{\rm nuc}/2-C_t$ shows that the spectrum below any fixed
energy above the Dirichlet ground energy is discrete, of finite total
multiplicity and, by the upper bound, nonempty.

For normalized ground vectors as $k\to\infty$, the same form bound gives
bounded $H^1$ norms and $\langle\sum_i\theta(|x_i|)\rangle=O(1/N_{\rm
nuc})$, so the mass outside the product of balls of radius two is
$O(1/N_{\rm nuc})$, and by Rellich's theorem a subsequence converges
weakly in $H^1$ and strongly in $L^2$ to
a normalized fermionic vector vanishing outside the closed product of
unit balls, hence (the product being convex) in $H^1_0$ of the open
product. The errors vanish by \eqref{eq:pureabsorb}, and lower
semicontinuity of the kinetic energy and of the repulsion show that the
limit is a Dirichlet minimizer and that the energies converge. Each of
the three lower semicontinuous contributions (kinetic, repulsion,
barrier) then converges, and convergence of the kinetic energies
upgrades weak to strong $H^1$ convergence.
\end{proof}

\subsection{Unit point charges and small radial perturbations}\label{sec:puretransfer}

Strong $H^1$ convergence of normalized wave functions implies strong
$H^1$ convergence of the square roots of their densities, by
\eqref{eq:sobcomposition} applied to the norm of the one-position
sections, so by Theorem~\ref{thm:stable} the kinetic gaps converge, also
for limits whose densities vanish outside a ball.

\paragraph{Unit point charges.}
Increase $t_0$ in \eqref{eq:auxgap} so that $1/t_0<\min(c_0/2,1/12)$, and
fix $t\geq t_0$. For all sufficiently large $k$, the density of every
normalized ground vector of \eqref{eq:pureinteger}, for all allowed
displacements of the nuclei, has scaled gap $\mathcal G(\rho_t)$ within
$1/t$ of the gap of the density of some Dirichlet ground vector at this
$t$; otherwise Lemma~\ref{lem:pureinteger} and continuity of the gap
give a contradiction. Removing the constant $9tN_{\rm nuc}$ and undoing
the scaling gives unit charges at the points $ty_j$; displacements by
less than $tk^{-3}$, shrunk if necessary to keep the nuclei distinct,
form the neighborhood in Theorem~\ref{thm:pureKS}(ii).

\paragraph{Small radial perturbations.}
For (iii) we return to the shell at a fixed $t\geq t_0$ and use the
following elementary form of Kato's stability of an isolated eigenvalue.

\begin{lemma}[Stability of an isolated ground space]\label{c6:perturb}
Let $H$ be self-adjoint with isolated ground energy $E$, finite-rank
ground projection $P$, and $H\geq E+\gamma_0$ on $(\operatorname{Ran}
P)^\perp$ for some $\gamma_0>0$. Let $H'=H+B$ with $B$ bounded and
self-adjoint, $\|B\|<\gamma_0/2$, and $E'=\inf\sigma(H')$. Then
$|E'-E|\leq\|B\|$; $P$ is injective on the spectral subspace of $H'$
below $E+\gamma_0/2$, so $E'$ is an isolated eigenvalue of finite
multiplicity; and every normalized ground vector $\Psi$ of $H'$
satisfies
\[
 \|(H-E)\Psi\|_2\leq2\|B\|,\qquad
 \|(1-P)\Psi\|_2\leq 2\|B\|/\gamma_0 .
\]
\end{lemma}

\begin{proof}
The first bound is min--max. Since $H'>E+\gamma_0/2$ on
$(\operatorname{Ran}P)^\perp$, this subspace meets the spectral subspace
of $H'$ below $E+\gamma_0/2$ only in zero, which gives injectivity. So the
spectrum of $H'$ below $E+\gamma_0/2$ consists of eigenvalues of total
multiplicity at most $\operatorname{rank}P$, and it contains
$E'\leq E+\|B\|<E+\gamma_0/2$. For a ground vector, $(H-E)\Psi=(E'-E-B)\Psi$, and
$\gamma_0\|(1-P)\Psi\|\leq\|(1-P)(H-E)\Psi\|\leq2\|B\|$.
\end{proof}

As $\|B\|\to0$, normalized ground vectors of $H'$ therefore converge
along subsequences, in the graph norm of $H$, to ground vectors of $H$;
for our shell Hamiltonians this is $H^2$ convergence, by Hardy's
inequality and the Kato--Rellich theorem. A radial change of the
one-body field by at most $\eta$ in sup norm gives $\|B\|\leq9\eta$, so
by compactness there is $\eta_t>0$ such that every radial change of the
field smaller than $\eta_t$ in sup norm preserves isolation of the
ground energy and keeps the scaled gap of every normalized ground
vector within $1/t$ of the gap of some unperturbed shell ground vector.
It also preserves rotation invariance: for a new ground vector $\Psi$
and a rotation $R$, $\Psi(R\,\cdot)-\Psi$ is a new ground vector, and
$P(\Psi(R\,\cdot)-\Psi)=0$ since $P$ commutes with rotations and the
old ground vectors are invariant (Lemma~\ref{lem:purerotor}); so
$\Psi(R\,\cdot)=\Psi$ by injectivity.

\subsection{Forcing a nonzero value at the center}\label{sec:purecenter}

Lemma~\ref{lem:spherenode} excludes zeros of a radial density on
spheres of positive radius, but not at the center. We perturb the
charge so that the potential seen by a spectator electron has
derivative jumps at a dense set of radii; through the mixed derivatives
of $|x-y|^{-1}$ these jumps detect successive $x$-derivatives at $x=0$
of the wave function, and strong unique continuation then excludes a
zero at the center. We smooth the field only afterwards.

\begin{lemma}\label{lem:central}
In the surface charge problem add concentric uniform positive surface
charges of masses $\eps 2^{-j}$ on spheres of distinct radii $\beta_j$,
$j=1,2,\ldots$, dense in $(2,3)$. For every $\eps>0$, each nonzero
fermionic eigenvector $\Psi$, at any eigenvalue, satisfies
\[
  \Psi(0,\cdot)\neq0
   \quad\text{in } L^2\big((\R^3)^8;(\C^2)^{\otimes9}\big) .
\]
Equivalently, $\rho_\Psi(0)=9\|\Psi(0,\cdot)\|^2>0$ by antisymmetry.
\end{lemma}

\begin{proof}
\idea
The central values of $x$-derivatives satisfy second-order equations in
the radius $r$ of a spectator, with the rough coefficient $2V(r)$; if
all values below some order vanish, an identity between two of them
would make $V$ continuously differentiable on an interval unless the
next derivative vanishes in the spectator's direction.

\emph{Setting.}
The one-electron potential, including the factor $t$, is
\[
 V(r)=-\frac{100t}{\max(1,r)}
       -t\eps\sum_{j\geq1}\frac{2^{-j}}{\max(\beta_j,r)}.
\]
It is bounded, Lipschitz and constant for $r<1$, and at each $\beta_j$
its one-sided derivatives differ by $t\eps2^{-j}/\beta_j^2$ (the
Lipschitz bounds are summable). Since the $\beta_j$ are dense, $V$ is
not $C^1$ on any subinterval of $(2,3)$.

Suppose a nonzero eigenvector $\Psi$ vanishes at $x=x_1=0$ as a vector
in the remaining variables. Choose an open product of small balls,
with $x$ near zero and the eight spectators in mutually disjoint balls
in the shell $2<|x_i|<3$, such that the positions of the first three
spectators are linearly independent throughout. On this product every
$\partial_x^\alpha\Psi$ is locally in $H^2$: $\Psi\in H^2$ by the
Coulomb bound, all $x$-derivatives of the potential are bounded on
smaller products, and we iterate interior $H^2$ regularity. By
$H^2_x\hookrightarrow C^0_x$, with values in spectator $H^2$, the
\emph{central values} $(\partial_x^\alpha\Psi)(0,\cdot)$ are well
defined. Everything applies componentwise in spin.

\emph{The equation for the central values.}
Single out one of the first three spectators, write its position as
$r\omega$ with $r>0$ and $\omega\in\mathbb S^2$, write $Z$ for the
other seven spectator positions, and put $\Upsilon=r\Psi$ to remove
the first radial derivative. With primes denoting $r$-derivatives, the
eigenvalue equation, multiplied by two, reads
\begin{equation}\label{eq:purejets}
 \Upsilon''=\big(\mathcal L+2V(r)\big)\Upsilon-\Delta_x \Upsilon+\mathcal U\Upsilon,
 \qquad
 \mathcal U=2V(0)+2t\Big(\frac1{|x-r\omega|}
                         +\sum_{z\in Z}\frac1{|x-z|}\Big),
\end{equation}
using $V(|x|)=V(0)$ for $|x|<1$. The operator $\mathcal L$ collects
$-r^{-2}\Delta_{\mathbb S^2}$, $-\Delta_Z$, the remaining external and
pair terms and the energy shift; it differentiates only in
$(\omega,Z)$, does not depend on $x$, and has smooth coefficients except
for the bounded multiplications $2V(|z|)$, $z\in Z$, which do not depend
on $r$.

For a constant-coefficient differential operator $\mathsf P$ in $x$
write $\Upsilon_{\mathsf P}=(\mathsf P\Upsilon)(0,\cdot)$. By the
continuity into spectator $H^2$ just proved, evaluation at $x=0$
commutes with the spectator operators, and
\[
 \Upsilon_{\mathsf P}''=\big(\mathcal L+2V\big)\Upsilon_{\mathsf P}+S_{\mathsf P},
 \qquad S_{\mathsf P}=\big(\mathsf P(-\Delta_x \Upsilon+\mathcal U\Upsilon)\big)(0,\cdot).
\]
By the Leibniz rule $S_{\mathsf P}$ is a linear combination of central
values with coefficients smooth in $(r,\omega,Z)$.

\emph{Regularity after pairing.}
For test functions $\varphi(r,\omega,Z)$ on a smaller polar product,
and pairings in $(\omega,Z)$, the functions
$r\mapsto\langle\Upsilon_{\mathsf P},\varphi\rangle$ and
$r\mapsto\langle S_{\mathsf P},\varphi\rangle$ are $C^2$, and
$r\mapsto\langle\mathcal L\Upsilon_{\mathsf P},\varphi\rangle$ is $C^1$.
Indeed, $\Upsilon_{\mathsf P}$ is $C^1$ in $r$ with values in $L^2$;
moving the spectator derivatives of $\mathcal L$ onto $\varphi$ shows
that the pairings of $\mathcal L\Upsilon_{\mathsf P}$ are $C^1$; the
pairing of $\Upsilon_{\mathsf P}''$ is then continuous by the equation,
and $S_{\mathsf P}$ is a combination of central values.

\emph{Induction at the center.}
We show by induction on $n\geq1$ that all central values of order less
than $n$ vanish; for $n=1$ this is the assumption. Assume it for some
$n$. For $|\beta|<n$ the equation for $\Upsilon_{\partial^\beta}=0$
gives $S_{\partial^\beta}=0$, and by the Leibniz rule
$(\Delta_x\partial_x^\beta\Upsilon)(0,\cdot)=0$. Fix $|\alpha|=n-1$ and put
\[
 \mathbf g=(\nabla_x\partial_x^\alpha \Upsilon)(0,\cdot),\qquad
 \mathbf b=2\nabla_x\mathcal U(0,\cdot).
\]
Applying the equation to the vanishing central value
$\Upsilon_{\Delta_x\partial^\alpha}$ gives $S_{\Delta_x\partial^\alpha}=0$,
that is,
\[
 (\Delta_x^2\partial_x^\alpha \Upsilon)(0,\cdot)
 =\big(\Delta_x\partial_x^\alpha(\mathcal U\Upsilon)\big)(0,\cdot)= \mathbf b\cdot \mathbf g.
\]
In the Leibniz expansion of the middle term, all terms containing
$\partial_x^\beta\Upsilon$ or $\Delta_x\partial_x^\beta\Upsilon$ with
$|\beta|<n$ vanish, which leaves only the cross term
$2\nabla_x\mathcal U\cdot\nabla_x\partial_x^\alpha\Upsilon$.

The central value $\mathbf b\cdot\mathbf g$ and the components of
$\mathbf g$ satisfy equations with the \emph{same} rough coefficient
$2V(r)$, so differentiating $\mathbf b\cdot\mathbf g$ twice and
inserting both equations cancels the terms with $V$:
\begin{equation}\label{eq:roughdetect}
 2\mathbf b'\cdot \mathbf g'= S_{\Delta_x^2\partial^\alpha}-\mathbf b\cdot \mathbf S
 +[\mathcal L,\mathbf b]\cdot \mathbf g-\mathbf b''\cdot \mathbf g ,
\end{equation}
where $\mathbf S$ collects the three sources of the components of
$\mathbf g$, and
$[\mathcal L,\mathbf b]\cdot \mathbf g=\mathcal L(\mathbf b\cdot \mathbf g)-\mathbf b\cdot \mathcal L\mathbf g$.
This commutator has smooth coefficients, because the multiplication
terms of $\mathcal L$, including the rough ones, commute with
$\mathbf b$. Transferring spectator derivatives to the test function,
we see that all pairings of the right side are $C^2$. Hence the
pairings of $\mathbf b'\cdot\mathbf g'$ are $C^2$, and differentiating
once and subtracting $\mathbf b''\cdot\mathbf g'$ shows that the
pairings of $\mathbf b'\cdot \mathbf g''$ are $C^1$. But
\[
 2V\, \mathbf b'\cdot \mathbf g=\mathbf b'\cdot \mathbf g''-\mathbf b'\cdot(\mathcal L\mathbf g+\mathbf S),
\]
and every pairing on the right is $C^1$. If a pairing of
$\mathbf b'\cdot\mathbf g$, which is a $C^2$ function of $r$, were
nonzero somewhere, dividing by it would make $V$ continuously
differentiable on an interval inside $(2,3)$, which is impossible.
Thus $\mathbf b'\cdot \mathbf g=0$.

Now $\mathbf b'=-8t\,\omega/r^3$, from the interaction of $x$ with
$r\omega$. Dividing by $r$ in $\Upsilon=r\Psi$, we get
$\omega\cdot(\nabla_x\partial_x^\alpha\Psi)(0,\cdot)=0$. Repeating the
argument with the other two chosen spectators, whose directions are
independent of $\omega$ on the whole product, gives
$(\nabla_x\partial_x^\alpha\Psi)(0,\cdot)=0$. This completes the
induction.

For an interior spectator configuration $X'_0$, Taylor's formula in
$x$, with values in $L^2$ of a smaller spectator product about $X'_0$,
gives $\|\Psi(x,\cdot)\|_2=O_n(|x|^n)$ for every $n$, so the squared
$L^2$ norm of $\Psi$ on $27$-dimensional balls of radius $R$ about
$(0,X'_0)$ is $O_n(R^{2n+3})$.

\emph{Strong unique continuation.}
We use Garrigue's theorem in its corrected version
\cite[Theorem~1.1, Eq.~(1)]{GarrigueU}, in dimension $27$. Each spin
component of $\Psi$ is in $H^2$ and solves $-\Delta\Psi+\mathcal V\Psi=0$
(after subtracting the eigenvalue and multiplying by two), against
arbitrary test functions by antisymmetrization, with
$\mathcal V\in L^2_\loc$. Hardy's inequality in each pair gives, for
$\phi\in H^2(\R^{27})$,
\[
 \|\mathcal V \phi\|_2^2
 \leq C_t(\|\nabla \phi\|_2^2+\|\phi\|_2^2)
 \leq \eps'\|(-\Delta)^{5/8}\phi\|_2^2+C_{t,\eps'}\|\phi\|_2^2
\]
for every $\eps'>0$, by Fourier interpolation. This is the hypothesis
of \cite[Theorem~1.1]{GarrigueU} with exponent $3/4-1/8=5/8$ (take
$\eps'$ below the constant there), on every ball, so vanishing to infinite order at $(0,X'_0)$ implies $\Psi=0$, a
contradiction.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:pureKS}]
Item (i) was proved after \eqref{eq:auxgap}, and item (ii) in
Section~\ref{sec:puretransfer}, with $1/t<\min(c_0/2,1/12)$: the scaled gap of
every ground vector lies in $[c_0-1/t,\,1/4+1/t]\subset[c_0/2,\,1/3]$.

For (iii), take $\eps$ in Lemma~\ref{lem:central} with
$t\eps/2<\eta_t/2$; the added field has sup norm at most $t\eps/2$,
since $\beta_j>2$. By Section~\ref{sec:puretransfer} every ground
vector is rotation invariant with scaled gap within $1/t$ of an
unperturbed shell gap, and by Lemma~\ref{lem:central} it has a nonzero
value at $x_1=0$. The last property survives further uniformly small
radial perturbations, even if the degeneracy changes: evaluation at
$x_1=0$ is continuous from $H^2$, the unit sphere of the ground space
is compact, and ground vectors converge in $H^2$ under small
perturbations (Section~\ref{sec:puretransfer}).

Now convolve the total charge measure with either a smooth nonnegative
radial approximate identity of compact support, or a normalized
Gaussian of variance tending to zero. The potential is convolved with
the same kernel (Tonelli) and converges uniformly to $V$, by the
Lipschitz bound. In the first case charge and field are smooth and the
charge has compact support; in the second the charge is strictly
positive with finite mass, and both are real analytic, since Gaussian
convolutions of a finite measure or a bounded function extend
holomorphically to bounded complex balls. Fix either regularization so
far along that the change from the shell field is below $\eta_t$ and
the central value stays nonzero for every ground vector; the total mass
is $100+\eps$, with $\eps$ as small as we like. The radial density is
positive at zero, and at every positive radius by
Lemma~\ref{lem:spherenode}, whose hypotheses hold since the density is
continuous by $H^2$ regularity and the bounds in the proof of
Lemma~\ref{lem:central} give unique continuation
\cite[Theorem~1.1]{GarrigueU}.

Pushing the charge forward under $x\mapsto tx$ returns to physical
positions, and \eqref{eq:gscale} gives \eqref{eq:physgap} in all three
cases, with $c=c_0/2=(A-9)/4$ and $C=1/4+1/12=1/3$. Since the scaled
gaps differ from gaps of the auxiliary problems by at most $1/t$,
Lemma~\ref{lem:purekinetic} gives the uniform limit in (iv), with
$k_0(t)$ and the charges in (iii) chosen as above for each $t$. For the
regular charges, Proposition~\ref{prop:analytic} gives the regularity
of the density and the norm inequality gives $\sqrt\rho\in H^1$, so
$\rho$ satisfies \eqref{eq:class}; at zero coupling
Theorem~\ref{thm:main} gives an ensemble Kohn--Sham potential, unique
up to a constant and smooth or real analytic accordingly, while
Theorem~\ref{thm:distribution} and $\mathcal G(\rho)>0$ exclude every
pure inverse.
\end{proof}

\begin{remark}[Dependence on the coupling]
In each example the strict gap persists for small couplings: if
$\Gamma_0$ minimizes $\FL^0(\rho)$ (Theorem~\ref{thm:stable}) and $w_0$
is its (finite) Coulomb repulsion, positivity of the interaction gives
$\FLL^\lambda(\rho)-\FL^\lambda(\rho)\geq\mathcal G(\rho)-\lambda w_0$. At
coupling one the gap vanishes, since by Theorem~\ref{thm:distribution}
the interacting ground vector minimizes $\FL^1(\rho)$, its potential
having a semibounded test form by Hardy's inequality. We do not locate
the coupling at which the gap closes. Neutral molecules remain open.
\end{remark}

\phantomsection

\appendix
\section{Exact arithmetic}\label{sec:checks}
Both programs below use only the Python~3 standard library. The \LaTeX{} source of this paper contains three verbatim blocks: joining the first two gives \texttt{arith15.py} and the third is \texttt{arith16.py}. The first program checks the radial polynomials, normalizations, shell counts, the excitation gap, the three hole energies and their differences used in Proposition~\ref{prop:pureatom}. The second checks the six pair counts, the trial energy bound, the interpolation conditions and the lower bound in Lemma~\ref{lem:puregeometry}. They verify numerical identities and inequalities only; both run and pass with Python~3.

\medskip
\noindent\textbf{Hydrogenic shells}\hfill\texttt{arith15.py}
{\fontsize{9}{10}\selectfont
\begin{verbatim}
# Exact arithmetic for the 27-electron ion. Python 3, standard library.
from fractions import Fraction as Q
from math import factorial as fac

# Subshells 1s, 2s, 2p, 3s, 3p, 3d. Polynomials in ascending powers.
n = (1, 2, 2, 3, 3, 3)
ell = (0, 0, 1, 0, 1, 2)
p = ([1], [2,-1], [0,1], [27,-18,2], [0,6,-1], [0,0,1])
def mul(f, g):
    c = [0]*(len(f)+len(g)-1)
    for i, a in enumerate(f):
        for j, b in enumerate(g):
            c[i+j] += a*b
    return c

norm = []
for m, l, f in zip(n, ell, p):
    # Radial hydrogen equation after removing exp(-r/m).
    for j in range(len(f)+1):
        a = f[j] if j < len(f) else 0
        b = f[j-1] if j else 0
        assert (j*(j+1)-l*(l+1))*a + 2*(1-Q(j,m))*b == 0
    norm.append(sum(c*fac(j+2)*Q(m,2)**(j+3)
                    for j, c in enumerate(mul(f,f))))
assert norm == [Q(1,4), 8, 24, Q(19683,4), Q(19683,8), Q(98415,8)]
assert Q(1,8)-Q(1,18) == Q(5,72)
assert min(Q(1,8)-Q(1,18), Q(1,18)-Q(1,32), Q(1,18)) == Q(7,288)
assert sum(2*(2*l+1) for l in ell) == 28
assert sum(2*m*m for m in range(1,5))+2 == 62

# Legendre recurrence and half the integral of P_l P_m P_k on [-1,1].
P = [[1],[0,1]]
for j in range(1,8):
    f = [0]+[Q(2*j+1,j+1)*x for x in P[j]]
    for i,x in enumerate(P[j-1]):
        f[i] -= Q(j,j+1)*x
    P.append(f)
def angular(l,m,k):
    c = mul(mul(P[l],P[m]),P[k])
    return sum(c[i]*Q(1,i+1) for i in range(0,len(c),2))
assert [(2*j+1)*angular(4,4,j) for j in range(0,9,2)] == [
    Q(1,9),Q(100,693),Q(162,1001),Q(20,99),Q(490,1287)]

# Integrate the wedge r<s using x=r and y=s-r. This binomial expansion
# makes the x and y integrals independent moments of exponentials.
def wedge(i,j,a,b):
    assert min(i,j) >= 0
    return sum(Q(fac(j)*fac(i+h),fac(h)) /
               (a+b)**(i+h+1)/b**(j-h+1) for h in range(j+1))
\end{verbatim}
}
\clearpage
\noindent\textbf{Radial integrals and removal energies}\hfill\texttt{arith15.py} (continued)
{\fontsize{9}{9.7}\selectfont
\begin{verbatim}
def radial(i,j,k=0,exchange=False):
    a,b = Q(2,n[i]),Q(2,n[j])
    f,g = mul(p[i],p[i]),mul(p[j],p[j])
    if exchange:
        f = g = mul(p[i],p[j])
        a = b = (a+b)/2
    return sum(u*v*(wedge(h+2+k,t+1-k,a,b)+wedge(t+2+k,h+1-k,b,a))
               for h,u in enumerate(f) if u
               for t,v in enumerate(g) if v) / norm[i]/norm[j]
assert radial(0,0) == Q(5,8)
assert radial(0,1) == Q(17,81)
assert radial(0,1,0,True) == Q(16,729)
assert radial(0,2) == Q(59,243)
assert radial(5,3,2,True) == Q(35,1536)

def removed(i):
    l = ell[i]
    return sum((2*m+1)*(2*radial(i,j)-sum(
        angular(l,m,k)*radial(i,j,k,True)
        for k in range(abs(l-m),l+m+1,2))) for j,m in enumerate(ell))
D = [removed(i) for i in (3,4,5)]
assert D == [Q(5790155083387,2880000000000),
             Q(61752493363339,28800000000000),
             Q(342071285391683,144000000000000)]
assert D[0] < D[1] < D[2]
assert D[2]-D[0] == Q(5840392358037,16000000000000)
assert D[2]-D[1] == Q(2775734881249,12000000000000)
print('D0, D1, D2:',*D)
print('D2-D0, D2-D1:',D[2]-D[0],D[2]-D[1])
\end{verbatim}
}
\medskip
\noindent\textbf{Nine points on the sphere}\hfill\texttt{arith16.py}
{\fontsize{9}{9.7}\selectfont
\begin{verbatim}
# Section 16. Rational certificates for the nine-point upper and lower bounds.
from fractions import Fraction as R
# Values and derivatives of 1, P1, P2, P3 and (1 + 3 P1 + 5 P2)^2.
def values(u):
    p2=(3*u*u-1)/2
    b=1+3*u+5*p2
    return ((1,u,p2,(5*u**3-3*u)/2,b*b), (0,1,3*u,(15*u*u-3)/2,2*b*(3+15*u)))
c=[R(v,98227302912) for v in (79128515250,45452325069,20336210775,6088954500,132245000)]
for u,v in [(R(-1),R(1,2)),(R(-31,50),R(5,9)),(R(7,25),R(5,6))]:
    a,h=[sum(ci*ri for ci,ri in zip(c,row)) for row in values(u)]
    assert a==v and (u==-1 or h==v**3) and (2-2*u)*v*v==1
assert R(81**2,8)-9*81==R(729,8)
assert (72*c[0]-9*sum(c[1:4])+R(729,8)*c[4])/2==R(771590689,29942784)>R(25768,1000)
# Dot products represented as a + b sqrt(2). Meridians measured in multiples of pi/3.
from collections import Counter
pts=[(i,h) for h in (-1,1) for i in (0,2,4)]+[(i,0) for i in (1,3,5)]
def dot(p,q):
    (i,h),(j,k)=p,q
    cosine=R([2,1,-1,-2,-1,1][(i-j)%6],2)
    if h*k: return ((h*k+cosine)/2,0)
    if h or k: return (0,cosine/2)
    return (cosine,0)
counts=Counter(dot(p,q) for i,p in enumerate(pts) for q in pts[:i])
assert counts=={(R(1,4),0):6,(0,0):3,(R(-3,4),0):6,(R(-1,2),0):3,
                (0,R(1,4)):12,(0,R(-1,2)):6}
# Bound the last two dot products from above using s < sqrt(2).
bounds=(81650,70711,53453,57736,87947,54120)
s=R(141421,100000)
assert s*s<2
for u,a in zip((R(1,4),0,R(-3,4),R(-1,2),1/(2*s),-s/2),bounds):
    assert (2-2*u)*a*a>10**10
v=sum(a*n for a,n in zip(bounds,(6,3,6,3,12,6)))
assert v==2576043<2576100
\end{verbatim}
}

\end{document}